\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage[a4paper,hmargin=29mm,vmargin=29mm]{geometry}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdfinfoomitdate
\fi
\hypersetup{pdftitle={Tidal returns and the instability of oscillatory singularities in vacuum cosmology}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\EE}{\mathcal E}
\newcommand{\BB}{\mathcal B}
\newcommand{\WW}{\mathcal W}
\newcommand{\RR}{\mathcal R}
\newcommand{\AAc}{\mathcal A}
\newcommand{\CC}{\mathcal C}
\newcommand{\LL}{\mathcal L}
\newcommand{\HH}{\mathcal H}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}

\newcommand{\dd}{\mathrm d}
\newcommand{\ind}{\mathbf 1}
\newcommand{\sk}{S_{\rm K}}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\sech}{sech}
\DeclareMathOperator{\sgn}{sgn}

\DeclareMathOperator{\Ric}{Ric}
\allowdisplaybreaks[2]
\title[Tidal returns in vacuum cosmology]{Tidal returns and the instability of oscillatory singularities in vacuum cosmology}
\newcommand{\affiliation}{\address}
\makeatletter
\newcommand{\printaffiliations}{%
  \begingroup\centering\footnotesize
  \def\email##1##2{\def\contact{##2}}%
  \def\address##1##2{\textit{##2}\par\smallskip}%
  \addresses
  \texttt{\contact}\par
  \endgroup
  \global\let\addresses\@empty}
\g@addto@macro\@setauthors{\printaffiliations}
\makeatother
\author{Yi-kun Li}
\email{liyikun@xao.ac.cn}
\affiliation{State Key Laboratory of Radio Astronomy and Technology,\\
Xinjiang Astronomical Observatory, CAS, 150 Science 1-Street,
Urumqi 830011, China}
\affiliation{College of Astronomy and Space Science,
University of Chinese Academy of Sciences,\\
No.1 Yanqihu East Road,
Beijing 101408, China}
\dedicatory{Preprint, revised 21 December 2026}
\date{}
\begin{document}
\begin{abstract}
We construct inhomogeneous vacuum cosmologies on the three-torus
with two commuting spacelike Killing fields and nonzero twist.
The Kasner geometry changes infinitely often in finite proper
time. A quadratic Weyl invariant diverges in modulus uniformly
on the spatial slices. In the marked normal frame the two tidal
tensors give a global clock and a circular coordinate.
For almost every solution in this family and
almost every timelike geodesic, two cuts of a complex curvature scalar, the
speciality index, count transitions and eras. The crossing values
give the incoming Kasner parameter \(q\). On bounded intervals
the limiting count per unit double logarithm of inverse remaining
proper time is \(6\,\dd q/(\pi^2q)\). At two exceptional labels
the tides are purely electric. There the measured sequence
follows the spike map and has half the rate.
Two scalar transport laws and
a transverse flux calculation give absolute continuity of the
era phase even at fixed spatial geometry. In expansion units
the transitions approach Taub solutions. One measurement of the
Weyl tensor predicts both the interval to the next crossing of
the same kind and the time left to the singularity with vanishing
relative error. On causally disjoint arcs a small change
\(\epsilon\) in log expansion typically breaks agreement.
Two early readings locate the first unequal bit and the
first unequal era length exactly. At either site all launches
eventually agree to exponentially many places in the
recovered phase, even with controlled matrix errors.
With \(g\) bits in common, waiting cuts the precision per
reading from order \(g\) decimal places to \(2\log_{10}g\)
to leading order. For every failure tolerance between zero
and one half we find the exact precision needed to predict
both dates at prescribed notice. The round number and two
current readings attain the same minimum error as a full
archive supplied with the change in expansion. One observer
can measure the optimal error levels by counting bit
patterns after long eras.
The matrix accuracy has a separate inverse square dependence
on the launch Lorentz factor.
On every radial solution almost every particle approaches one
of the two transverse light directions. Finite transverse
light travel is equivalent to an invertible limit for positions
and momenta, symplectic on an open set of full measure.

In the larger space of smooth data with the same symmetries and
twist, every oscillating member of the family is a limit of data
for which the oscillations end on regions of arbitrarily large
length fraction. Along subsequences of a single approximation
the final Kasner parameter can converge almost everywhere to
any measurable spatial profile. Near a branch of homogeneous
Kasner data one can prescribe both the region of oscillations
and the final shapes elsewhere. We match spatial jets by solving
back from the singularity through a series of reflections.
\end{abstract}
\maketitle
\clearpage
\pdfbookmark[1]{Contents}{toc}
\begingroup
\makeatletter
\renewcommand{\@pnumwidth}{2.5em}
\renewcommand{\l@section}{\@tocline{1}{1pt}{0pt}{2.4em}{\bfseries}}
\renewcommand{\l@subsection}{\@tocline{2}{0pt}{1.6em}{3.1em}{}}
\let\plaincontentsline\tocsection
\renewcommand{\tocsubsection}[3]{%
  \plaincontentsline{#1}{#2}{#3}\nobreak\hskip.6em
  \leaders\hbox to .72em{\hss\textcolor{black!40}{.}\hss}\hfill}
\makeatother
\fontsize{9.5}{10.1}\selectfont
\hypersetup{linktoc=all}
\tableofcontents\par\removelastskip
\endgroup
\clearpage
\section{What an observer can count}\label{sec:results}

A Kasner universe has a changing tidal strength and a fixed tidal shape.
The oscillatory picture of Belinskii, Khalatnikov and Lifshitz
\cite{BKL,BKL2} replaces this shape by a succession of shapes, each
almost stationary for a time, separated by intervals of spatial
curvature. Two questions arise even if one knows the rule taking one
shape to the next. Does a given observer live through infinitely many
such intervals? How much time is left when the observer sees the
hundredth instance of a specified change?

We answer these questions for a family of compact inhomogeneous vacuum
solutions. A local measurement selects the transitions. Counting them
gives a law in the remaining proper time of the observer. We then
change the Cauchy data on one fixed regular slice. Arbitrarily small
changes allow the transitions to end over almost the entire slice.
A single sequence of such changes suffices. Even after a prescribed
finite part of the record, selecting a subsequence lets us choose
how the final Kasner shape varies from place to place.

\subsection{A clock made of curvature}
The shape parameter \(q\ge1\) has a simple meaning in a nonflat
Kasner metric \(-\dd t^2+\sum_i t^{2p_i}(\dd x^i)^2\). The
conditions \(\sum p_i=\sum p_i^2=1\) give the ordered exponents
\[
  (p_1,p_2,p_3)=\frac{(-q,1+q,q(1+q))}{1+q+q^2}.
\]
Indeed \(p_3<1\) off the flat point \((0,0,1)\), so
\(2p_2\ge p_1+p_2>0\). Setting \(q=p_3/p_2\) in
\(p_1(p_2+p_3)=-p_2p_3\) gives these proportions.

An observer with unit timelike tangent \(v\) measures the electric
and magnetic tides \(\EE_{ij}=C_{iajb}v^av^b\) and
\(\BB_{ij}={}^\star C_{iajb}v^av^b\) in an orthonormal rest frame.
We use \(C_{abcd}=g(e_a,R(e_c,e_d)e_b)\) in vacuum,
with \(R(X,Y)=[\nabla_X,\nabla_Y]-\nabla_{[X,Y]}\).
Dualizing the first pair with \(\epsilon_{0123}=1\) and
\(e_0=v\) gives
\[
 \EE_{ij}=C_{i0j0},\qquad
 \BB_{ij}=-\tfrac12\sum_{a,b=1}^3\epsilon_{iab}C_{abj0}.
\]
A comoving Kasner observer thus measures electric eigenvalues
\(p_i(1-p_i)/t^2\).
The matrix \(\WW=\EE+i\BB\) represents the self-dual curvature
operator. Its spectrum \(\{\lambda_1,\lambda_2,\lambda_3\}\)
is observer independent. Reversing orientation conjugates it
\cite{DB,BCJ}.

Plot one complex number, the speciality index \cite{BC},
\begin{equation}\label{shape}
      S=6\,\frac{(\tr\WW^3)^2}{(\tr\WW^2)^3}.
\end{equation}
In nonflat Kasner it lies in \((0,1]\), reaching one at \(q=1\).
Bini, Cherubini, Geralico and Jantzen~\cite{Bini} traced the loops
it makes outside this interval during curvature transitions. We
use two cuts of their plot:
\begin{itemize}
\item A crossing of \((-\infty,0)\) marks a passage.
\item A crossing of \((1,\infty)\) marks the end of an era.
\end{itemize}
We count only transverse crossings, in either direction. Write
\(q_{\rm W}\) for the ratio of the largest to the smallest
eigenvalue modulus. At a crossing we can read this ratio
directly from the index:
\begin{equation}\label{alignment}
 S_{\rm p}(q)=-\frac{27q^4}{4(q^2-1)^3}\quad(q>1),
 \qquad
 S_{\rm e}(q)=\frac{27q^2}{4(q^2-1)^3}\quad(1<q<2).
\end{equation}
We will show that every late transition gives one passage.
Precisely when its incoming parameter is below two, it gives
a subsequent era crossing as well. The two readings recover the
same parameter to vanishing error. In fact the negative axis
alone suffices. A passage below \(-4\) announces an era crossing
before the next passage. If it is below \(-27\), the announced
value will exceed \(27/2\).

There is a simple geometry behind the two cuts. The three
eigenvalues add to zero and so form the sides of a triangle
in the complex plane. At a passage the two longer sides agree
in length; at an era crossing the two shorter ones agree. Through
the limiting transition two sides have constant length ratio
\(q\). In units of the shorter of these, the third decreases
from \(q+1\) to \(q-1\) (Figure~\ref{fig:align}).
Between the two ties this moving side is neither the longest
nor the shortest. Thus a single reading anywhere in that
interval gives \(q\). We will quantify the accuracy of this
rule in the evolving spacetime.

\begin{figure}[tb]
\centering
\definecolor{transit}{RGB}{13,97,125}
\definecolor{era}{RGB}{160,64,24}
\begin{tikzpicture}[x=36pt,y=36pt,font=\small,line cap=round,line join=round]
 \draw[black!60,line width=.5pt] (-2.79,0)--(2.81,0) (0,0)--(0,2.8);
 \node[anchor=west] at (2.83,0) {\(\operatorname{Re}\mu\)};
 \node[anchor=west] at (0,2.8) {\(\operatorname{Im}\mu\)};
 \draw[transit,dashed,line width=.82pt] (-.5,0)--(-.5,2.8);
 \draw[era,dashed,line width=.82pt] (0,0) arc (0:180:1);
 \draw[line width=.9pt] (1.5,0) arc (0:180:1.5);
 \draw[line width=.9pt] (2.5,0) arc (0:180:2.5);
 \node[below] at (-.5,-.03) {\(-1/2\)};
 \node[below] at (1.5,-.03) {\(3/2\)};
 \node[below] at (2.5,-.03) {\(5/2\)};
 \fill[transit] (-.5,{sqrt(2)}) circle[radius=2.3pt];
 \fill[transit] (-.5,{sqrt(6)}) circle[radius=2.3pt];
 \fill[era] (-1.125,{sqrt(63)/8}) ++(-.06,-.06) rectangle ++(.12,.12);
 \begin{scope}[shift={(4.4,.9)},x=46pt,y=46pt]
   \draw[line width=.85pt] (0,0)--(1/3,{sqrt(8)/3});
   \draw[transit,line width=1.35pt] (1/3,{sqrt(8)/3})--(1.5,0)--(0,0);
   \node at (.01,.56) {\(1\)};
   \node[transit] at (1.07,.57) {\(q\)};
   \node[transit] at (.75,-.21) {\(q\)};
   \node[transit] at (.75,1.32) {\(S<0\)};
 \end{scope}
 \begin{scope}[shift={(7.25,.9)},x=46pt,y=46pt]
   \draw[line width=.85pt] (0,0)--(1.5,0);
   \draw[era,line width=1.35pt] (0,0)--(.75,{sqrt(7)/4})--(1.5,0);
   \node[era] at (.24,.48) {\(1\)};
   \node[era] at (1.26,.48) {\(1\)};
   \node at (.75,-.21) {\(q\)};
   \node[era] at (.75,1.32) {\(S>1\)};
 \end{scope}
\end{tikzpicture}
\caption{\label{fig:align}Two ways to see the counting rule. In a
Taub transition the ratio \(\mu\) of two Weyl eigenvalues follows
a semicircle of radius \(q\) from right to left, up to conjugation.
Both paths cross \(\operatorname{Re}\mu=-1/2\) (disks). Only the
inner path crosses \(|1+\mu|=1\) (square). At right are the
triangles with sides \(1,q,|1+\mu|\) at these two crossings
for \(q=3/2\).}
\end{figure}

To check the rule algebraically, let \(\mu\) be a ratio of
two eigenvalues. Then \cite{BCJ}
\begin{equation}\label{speciality}
 S(\mu)=\frac{27\mu^2(1+\mu)^2}{4(1+\mu+\mu^2)^3}.
\end{equation}
Normalize the sides to \((-(1+\mu),1,\mu)\), and put
\(X=|\mu|^2,\ Y=|1+\mu|^2,\ D_*=|1+\mu+\mu^2|^2\).
Two factorizations give the rule and its transversality:
\begin{equation}\label{cutfactor}
 \begin{aligned}
 2D_*&=(X-Y)^2+(X-1)^2+(Y-1)^2,\\
 4D_*^3\operatorname{Im}S
   &=27\operatorname{Im}\mu\,(X-Y)(X-1)(Y-1)(XY+X+Y).
 \end{aligned}
\end{equation}
For a nondegenerate triangle with \(X=q^2>1\) only \(Y=X\)
and \(Y=1\) can give real values. Substitution gives respectively
\(S_{\rm p}(q)\) and \(S_{\rm e}(q)\); in the latter case the
triangle inequality requires \(q<2\). A real ratio gives
\(0\le S\le1\), as follows by factoring the numerator of
\(1-S\) as \((\mu-1)^2(\mu+2)^2(2\mu+1)^2\) over the
denominator in \eqref{speciality}.

For comparison put \(I_2=\operatorname{Re}\tr\WW^2\).
In terms of the quadratic curvature invariants \cite{DB},
our choice of dual gives
\[
    8\tr\WW^2=C_{abcd}C^{abcd}
                    +i C_{abcd}\,{}^\star C^{abcd}.
\]
Indeed in the ordered pairs \(i0\) and \(jk\), with \(ijk\)
cyclic, the two block rows of \(C\) are
\((\EE,-\BB)\) and \((-\BB,-\EE)\). Duality on the first
pair replaces the rows by the negative of the second and
the first, respectively. Contract with weights \(-1,1\)
on each pair and count both orders of each pair.
In Kasner the comoving magnetic tide vanishes, and for expansion
\(\Theta=1/t\) the electric eigenvalues give
\begin{equation}\label{KS}
 S=\sk(q)=\frac{27q^2(1+q)^2}{4(1+q+q^2)^3},\qquad
 I_2/\Theta^4=8\sk(q)/27 .
\end{equation}
We use the same expression for \(0<q<1\) since
\(\sk(q)=\sk(1/q)\).

\subsection{An independent length measurement}
Consider vacuum spacetimes with a free isometric two-torus action,
spatial topology \(\T^3\) and nonzero twist. The orbit area \(R\),
in fixed units, tends to zero to the past. Label the unit normals
to constant \(R\) by points \(x\) of the initial quotient circle.
These observers need not be geodesic. We use the expansion
\(\Theta>0\) of the future normal and count towards the past.
The twist is a covector on the two-dimensional Killing algebra,
up to an overall factor. Its kernel picks a Killing field \(X\)
up to constant rescaling.

A second way to time a passage is to follow the length \(|X|\)
to a nondegenerate local maximum. On a normal, measure there
\begin{equation}\label{ratio}
 \RR=\frac{|\BB|^2}{|\EE|^2},\qquad
 \mathfrak r(q)=\frac{q^2+1+q^{-2}}{3},\qquad
 \widehat q=\mathfrak r^{-1}(\max\{1,\RR\}),\quad q\ge1 .
\end{equation}
Use the Euclidean tensor norm and put \(\widehat q=\infty\)
if \(\EE=0\). The calibration follows from the exact curvature
at a maximum. This ratio depends on the observer; for a highly
boosted geodesic it can lose essentially all sensitivity to \(q\).

\subsection{Results}
A family used throughout the paper is given explicitly in
\eqref{polar}--\eqref{reconstruct}. It rotates a geodesic in the
\emph{dual} hyperbolic plane once as \(x\) traverses the circle.
At fixed initial area its parameters are a signed radius \(s\), its
momentum \(p\), a positive density \(n\) and a positive twist energy
\(\phi\). We call the solutions radial. The two labels at angles
\(0,\pi\) are called poles; their torus orbits are regular.
We exclude \(s=p=0\).
In parameter space we use Lebesgue measure in \((s,p,n,\log\phi)\).
At any fixed area our almost sure assertions also hold on \(s=0\)
with Lebesgue measure in the three remaining coordinates. On the
initial circle we use normalized proper length \(\nu_0\) of the
quotient metric.

\begin{theorem}[Tidal returns]\label{thm:returns}
In a radial spacetime two functions of \(\WW\) in the marked
normal frame give global coordinates on the quotient by the
Killing fields, as in \eqref{tidalcoordinates}. Fix the period,
the twist \(K\), the additive shear \(Q_0\) and the initial
connections on a given slice. Then one such matrix at a known
spatial label determines the area of the event and the whole
solution within this family.

On every area slice the complex
curvature scalar \(\tr\WW^2\) is nowhere zero and winds twice
around the origin along the spatial circle. The spacetime
differentials of its real and imaginary parts can be dependent
at no more than six points of any slice. The modulus diverges
uniformly on the whole circle. With \(T=-\log R\) and \(\Delta\tau\) the proper time
left on the normal at the event, we have for all sufficiently
large \(T\)
\begin{equation}\label{uniformblowup}
  \frac{R^6|\tr\WW^2|}{K^4\omega^2}\ge aT^2,\qquad
  \frac{(\Delta\tau)^8|\tr\WW^2|^3}{K^4\omega^8 T^8}
        \ge e^{c\sqrt T}.
\end{equation}
Here \(K>0\) is the twist component in the basis of
Sec.~\ref{sec:geometry} and \(\omega\) the spatial frequency in
\eqref{polar}. The constants \(a,c>0\) and the starting time
can be chosen uniformly on compact sets of the initial radial
parameters, initial area and positive frequency.
On every nonpolar normal \(|X|\) has infinitely many nondegenerate
maxima in finite past proper time. At each sufficiently late maximum
the magnetic tide is strictly stronger than the electric tide
for \emph{every} observer at the event. Infinitely many of
these maxima follow a nonflat Kasner interval. Along a subsequence
the magnitude of \(\operatorname{Im}\tr\WW^2\) grows at least as
the inverse fourth power of the remaining proper time.
A causal curve traversing a sufficiently late passage on a
closed arc away from the poles crosses the surface of these
maxima exactly once. One scalar reading there determines the
rates of the Taub metric and both Kasner windows with the
uniform errors of Section~\ref{sec:passagemetric}. With
\(q=q_{\rm sc}\) from this reading, \eqref{curve} gives the
incoming value and the integral to vanishing error for all
\(q>1\), and the outgoing value for \(q\ge1+\nu\) with any
fixed \(\nu>0\). The quadratic curvature in expansion units
obeys \eqref{KS} at both centers to vanishing absolute error
for every \(q>1\), including departures arbitrarily close to flatness.
Either both values of \(I_2/\Theta^4\) tend to \(1/4\), or along
a common subsequence the drop from arrival to departure
has a limit of at least \(24\sqrt2/343\).

For almost every choice of parameters the following statements
hold on any closed arc away from the two poles.
\begin{enumerate}
\item At late times the two cuts \eqref{alignment} select
spacelike graphs. There is one passage per length maximum on
the normals. Each graph is crossed once by every causal curve
traversing the corresponding sweep within the arc. At a length maximum either the normal strength ratio or the
frame-independent scalar \eqref{scalar} recovers the same
incoming parameter as the passage, with exponentially small
error.
\item Use \(q=q_{\rm W}\) at passages, or \(q=\widehat q\)
or \(q_{\rm sc}\) at normal length maxima. Let \(N_B\) count passages with reading
in a bounded interval \(B\subset[1,\infty)\). Now let
\(\Delta\tau\) denote the observer's own remaining proper time
and fix a time unit \(\tau_0>0\). Along normals and freely falling
observers starting sufficiently late over the arc,
\begin{equation}\label{rate}
 \lim\frac{N_B}{\log T}
 =\lim\frac{N_B}{\log\log(\tau_0/\Delta\tau)}
 =\frac{6}{\pi^2}\int_B\frac{\dd q}{q}.
\end{equation}
The limits are taken towards the singularity. For the curvature
record the first limit holds even along arbitrary causal curves
remaining in the arc at late times. With arbitrary acceleration
the normal rate bounds the upper limit in proper time. If this
rate exists for one interval of positive length, it exists for
all intervals and equals the normal rate times a common factor
in \([0,1]\). Every factor occurs even at fixed transverse position.
\item Every late sweep has incoming and outgoing Kasner
windows. Let \(S_-,S_+\)
be the two readings and put
\[
 \mathcal I=\int_-^+\CC\,\dd\eta,\qquad
 \CC=-{}^{(3)}\!{\rm Scal}/\Theta^2,\qquad
 \dd\eta=\Theta\,|\dd\tau_{\rm normal}| ,
\]
using the intrinsic scalar curvature of the area slices and their
normal time separation. The triple \((S_-,S_+,\mathcal I)\)
differs by \(o(1)\) from
\begin{equation}\label{curve}
 q\longmapsto
 \left(\sk(q),\ \sk(q-1),\
       \log\frac{q^2+q+1}{q^2-q+1}\right).
\end{equation}
This holds along the entire record. On any bounded interval
of positive length in \([1,\infty)\), its law by event count
is the image of normalized \(\dd q/q\).
\item Keep the passages with \(q<2\), equivalently \(\RR<7/4\)
for \eqref{ratio}. One can instead sample \(q_{\rm W}\) at
any one time from the retained passage through the ensuing
era crossing. For every fixed block length \(k\), the
successive values of \(q-1\) have empirical law
\begin{equation}\label{gausslaw}
 [z\mapsto(z,Gz,\ldots,G^{k-1}z)]_*\gamma,\qquad
 Gz=\{1/z\},\qquad \dd\gamma(z)=\frac{\dd z}{(1+z)\log 2},
 \quad 0<z<1 .
\end{equation}
There is one retained passage per late Kasner era.
\end{enumerate}
At the two poles the normals are geodesics with \(\BB=0\).
There \(\tr\WW^2\to+\infty\) and \(S\) varies on every tail
without crossing either cut. For almost every
choice of parameters, record \(q=\sk^{-1}(S)\) whenever
\(|X|\) increases through any fixed positive length towards
the past. At either pole the count has \emph{half} the rate
\eqref{rate}, and the two records interleave in area time to give all the
incoming shapes to vanishing error. The two length thresholds
may differ. The combined record gives \eqref{gausslaw} after
the same selection \(q<2\) and can select the window pairs
in item~3 away from the poles.
\end{theorem}

The windows are spacetime neighborhoods of fixed positive size in
units of the local expansion length, with errors tending to zero
in every fixed \(C^m\) norm. At the intervening maximum the
rescaled spacetime approaches
the Bianchi II transition \eqref{taub} with the measured parameter.
For example, take \(5/2<q<3\). The limiting support of
the two readings lies in the disjoint bands
\[
     0.44<\operatorname{Re} S_-<0.56,\qquad
     0.70<\operatorname{Re} S_+<0.89 ,
\]
with \(I_2/\Theta^4>0.13\) on arrival and \(>0.20\) on
departure. These pairs occur at rate
\(6\log(6/5)/\pi^2\) in \eqref{rate}. Thus the change is visible in a
spacetime scalar, with nonvanishing strength in expansion units. The
total measure in \eqref{rate} is infinite. The law \eqref{gausslaw}
instead has mass one; it counts eras, which can contain many passages.
In fact a single era can outnumber all earlier passages by an
arbitrarily large factor. Removing the longest observed era gives
a law for the total count (Corollary~\ref{cor:trim}).
The radial energy also records the information in a string
of era lengths. At any late starting era the difference
between the information and the logarithmic energy loss
fluctuates over exactly one bit as the string grows
\eqref{onebit}.

One value on either cut predicts a string of later observations.
At the end of era \(a\), measure the value on the positive cut
or the preceding value on the negative cut to relative precision
\(10^{-a}\). Either measurement fixes about \(0.97a\) future
era lengths. The coefficient \(6\log2\log10/\pi^2\) occurs in
Lochs' comparison of decimals and continued fractions \cite{Lochs}.
Here the input changes from era to era, the heights are unbounded,
and their conversion to a continued fraction phase is approximate.
An exact reading predicts exponentially many eras in \(a\)
(Corollary~\ref{cor:watch}). Even with a fixed absolute error
in the tidal matrix the forecast grows at the same exponential
rate in every fixed launch direction. On almost every geodesic
it reaches the same asymptotic length. Five real numbers from
one sample between announcement and bit give both the forecast
and the time left to the singularity
(Proposition~\ref{prop:precision} and Corollary~\ref{cor:wait}).
The first unequal bit and the first unequal length of two
records are predictable down to the integer. At almost
every base two early readings suffice for a set of changes
of expansion of right density one (Theorem~\ref{thm:forecast}).
In each late sampling window all launches at a given site
agree to exponentially many places in the recovered phase,
even with errors satisfying \eqref{launchnoise}.
Waiting lowers the cost per reading from order
\(m=\log(1/\epsilon)\) decimal places to \(2\log_{10} m\)
to leading order. The next term sets the warning in eras.
Measure its coefficient \(c\) in units of
\(\log_{10}\log m\) places.

An observer can read the entire sequence of optimal error
levels from one record. Select eras of length at least
\(H\). Starting at the bit that ends each selected era,
score one for the string \(11(01)^{j-1}\) and one more if
a zero follows. Call the limiting average per selected era
\(\alpha_j\), taking first a long record and then large
\(H\). For \(w\) eras of warning the least upper density
of errors is
\[
            \alpha_j\qquad\text{if}\qquad
             2(w+j)<c\le2(w+j+1),\quad j\ge1 .
\]
A deterministic rule achieves it with the round number
and the two current readings alone. Keeping the entire
digital archive and learning the change in expansion do
not improve this bound, even for a prescribed pair of
launches. Giving up one era of warning cuts the minimum
error by over half. The key is to decide between two adjacent
dates when three continuations give identical histories
(Theorem~\ref{thm:dates}).

At one percent tolerance the exact condition is \(c>2w+10\).
For any \(0<\alpha<1/2\), take the first \(j\ge1\) with
\(\alpha_j\le\alpha\). The coefficient must exceed
\[
             2(w+j)=2w+\frac{2\log10}{\kappa_{\rm b}}\log_{10}(1/\alpha)+O(1),
             \qquad 2\log10/\kappa_{\rm b}\simeq4.966 .
\]
The remainder lies in \([-1.21,1.41]\). Only a one can
hide an arbitrarily long era. Of the strings with a given
number of ones, the most frequent alternates ones and zeros.
Dividing \(\log N\) by the number of ones in the longest
such string in the first \(N\) bits gives \(\kappa_{\rm b}\)
in the limit.

With calibrated readings, predicting the length date alone
requires the coefficient to
exceed \(2(w+1)\), even if the bit date is known. To
decide the order given the earlier date, \(2w\) is the
threshold for \(w\ge1\).
Any diverging coefficient suffices for diverging warning
on a set of changes of right density one. If the coefficient
is bounded above, even observers who keep every reading
and know the change in expansion and the first unequal
length cannot list a fixed number of candidates for the
bit date with bounded error at density one
(Theorems~\ref{thm:power} and~\ref{thm:dates}).
There is a separate cost in velocity. A boost can make
an arbitrarily small matrix error change the index to any
prescribed value (Proposition~\ref{prop:boostcost}).
Counting passages between bits
can reveal a change that every bit misses. Even a single
extra passage can resolve steps smaller than the usual scale
\(Q_n^{-2}\) by a factor exceeding \(n^2\log^2 n\) infinitely
often. With repeated sampling the records themselves tell us
when either prediction is reliable (Sec.~\ref{sec:exceptions}).
Conversely the two records can give opposite bits throughout
a growing string of identical lengths. Every such length is
two. In this stretch, losing a single entry from each list
can restore perfect agreement (Sec.~\ref{sec:streak}).

For the geodesics the choice of initial velocity on the late
slice is unrestricted (Corollary~\ref{cor:fall}). Even from an
arbitrary fixed regular slice the law holds for almost every
geodesic. For each fixed pair of Killing momenta we use ordinary
area \(\dd x\,\dd\pi\), where \(\pi\) is the transverse covariant
momentum of a unit timelike tangent. On every radial solution
the final mechanical momentum has exactly the same distribution
as \(\pi\) in this area measure. Almost every particle approaches
one of the two transverse light directions. With zero Killing
momenta the exceptions approach rest and trace out a simple
closed curve in the launch cylinder, one point for each final
meridian. These conclusions require no bound on light travel.
A finite distance available to transverse light signals allows
us to recover \emph{every} launch from its limiting data. The
map preserves area, and off a set of measure zero the elapsed
proper time generates the change of canonical coordinates
(Proposition~\ref{prop:liouville}).

An observer can read more than the order of events. At a late
crossing a single measurement of \(\EE,\BB\) determines the
remaining proper time to vanishing relative error. It predicts
the interval to the next crossing of the same kind just as
accurately (Corollary~\ref{cor:instant}). The eigenvalues set
the scale and the eigenvectors correct for motion. The simple
expression \eqref{fastclock} applies to almost every geodesic
even though its Lorentz factor relative to the normal diverges.

We now keep the initial slice and its labelling fixed. Convergence of
smooth constrained data means convergence in \(C^\infty\) of the
metric and second fundamental form on that slice. All statements
also give approximation in every fixed finite Sobolev order. The
Killing basis, period lattice and twist constants are fixed.

\begin{theorem}[Ending the oscillations]\label{thm:stop}
Let \(\mathcal D\) be \emph{any} nontrivial smooth periodic radial
datum. Prescribe a measurable function \(q_*(x)\in[1,\infty)\).
There are smooth vacuum data \(\mathcal D_j\to\mathcal D\) and
finite unions of closed arcs \(E_j\), with \(\nu_0(E_j)\to1\), on
which the normals in the new solutions approach nonflat Kasner states.
On each \(E_j\), uniformly as \(R\to0\),
\begin{equation}\label{terminal}
   |\BB|/\Theta^2\to0,\qquad
   |\EE|/\Theta^2\to e_\infty(x)>0,\qquad
   S\to\sk(q_{\rm f}(x)).
\end{equation}
For almost every \(x\), eventually \(x\in E_j\) and the terminal
parameters satisfy
\begin{equation}\label{target}
                 q_{{\rm f},j}(x)\longrightarrow q_*(x).
\end{equation}
One may keep any prescribed finite set of strict observations on
compact regular time intervals, including the independence of two
curvature invariants.

For each fixed pair of Killing momenta and almost every initial
\((x,\pi)\), the geodesic with these launch data has an eventually
strictly increasing \(|X|\) towards the singularity and a nonflat
Kasner limit of \(S\) in all sufficiently large members of the
same sequence. More precisely, there are typical radial data
approaching \(\mathcal D\) such that, writing \(x_{\infty,j}\)
for the geodesic's limiting label in these radial solutions, its
terminal parameter in the new solutions satisfies
\[
       |q_{{\rm f},j}^{\rm geo}-q_*(x_{\infty,j})|<2^{-j}
       \qquad\text{eventually}.
\]
For constant \(q_*\) the limiting readings converge to \(\sk(q_*)\).

For almost every radial datum one can take \(x_{\infty,j}=x_\infty\),
the limiting label in the original solution. Thus the readings
converge to \(\sk(q_*(x_\infty))\). One can also designate a measurable part of the circle
on which to retain the original radial geometry near the singularity
instead of prescribing a terminal state. This alternative holds
eventually for almost every normal and almost every such geodesic
whose original label for a normal, or original limiting label
for a geodesic, lies in that part.
\end{theorem}

The order of limits matters. In each new spacetime take the
observer all the way to the singularity. Only then take the limit
of the initial data. For example, one can approach the same
oscillatory data with final tidal shapes tending almost everywhere
to the largest Kasner value \(1\), or to an arbitrarily small
positive constant. The length conclusions also hold for the
perturbed initial metrics since their densities converge uniformly.

\begin{theorem}[Starting the oscillations]\label{thm:start}
Consider a homogeneous Kasner solution in the marked class with
constant orbit shear, with \(X\) in the negative Kasner direction, and
with distinct positive exponents. For every such solution there are
smooth vacuum data converging to its data on the same regular slice,
with \eqref{rate}--\eqref{gausslaw} on a closed arc of initial length
fraction tending to one. On this arc the real and imaginary parts
of \(\tr\WW^2\) have independent differentials outside a set
of at most six points on each sufficiently late slice. On a separate arc
of positive length one may retain the original Kasner geometry
near the singularity.

More generally, prescribe a measurable region of oscillations
and a measurable final Kasner parameter \(q_*\in[1,\infty)\) on
its complement. There is a sequence approaching the homogeneous
data such that almost every normal in the region eventually has
\eqref{rate}--\eqref{gausslaw}, and almost every normal outside
eventually has \eqref{terminal} with \eqref{target}. The same
alternative holds for almost every geodesic at fixed Killing
momenta, using its limiting label in the homogeneous solution
and the scalar readings for free fall.
\end{theorem}

The homogeneous branch is specified in Section~\ref{sec:local}.
Both theorems concern approximation in the full marked
two-symmetry constraint class. The finite-dimensional parameter
measure in Theorem~\ref{thm:returns} gives no probability measure
on the space of arbitrary smooth Cauchy data.

\medskip
\noindent\textit{One sequence for all profiles.}
In the spatial prescriptions of Theorems~\ref{thm:stop}
and~\ref{thm:start} one can fix the entire approximating sequence
and its reference solutions before specifying any targets.
For each \(j\), now choose a measurable region \(O_j\) of
oscillations, a measurable terminal parameter \(q_j\ge1\)
elsewhere, a tolerance \(\eps_j>0\) and a momentum bound \(L_j>0\).
There is a subsequence along which the following holds at step
\(j\), with \(e_j=\min(\eps_j,2^{-j})\).
The normal label or the limiting particle label in the reference
selects the outcome. On \(O_j\) the observer sees the oscillating
record. Elsewhere the final
parameter differs from \(q_j\) at that label by less than \(e_j\).
For general radial data the oscillating geometry is that of the
corresponding typical reference. For typical radial data one can
always keep the original geometry there.

The exceptional normal labels have coordinate length at most
\(e_j\). For each pair of Killing momenta
\(\mu=(\mu_1,\mu_2)\) with \(\|\mu\|_\infty\le L_j\), the exceptional
launches in \(|\pi|\le\max(j,L_j)\) have \(\dd x\,\dd\pi\)
area at most \(e_j\). Thus for any sequence of allowed Killing
momenta, almost every fixed launch point eventually realizes
every successive prescription. The subsequence works for all such
momentum sequences. The null set can depend on the sequence.

Two further choices of the subsequence preserve these error
bounds. The first concerns individual observers. Before any
requests one can fix increasing sets \(G_k\) of normal labels
and \(V_{k,\mu}\) of launches such that
\begin{equation}\label{chosen}
 \big|[0,P)\setminus G_k\big|\le 2^{1-k},\qquad
 \big|\{|\pi|\le k\}\setminus V_{k,\mu}\big|\le 2^{1-k}
 \quad(\|\mu\|_\infty\le k).
\end{equation}
Here \(P\) is the period, the launch cylinder has \(0\le x<P\),
and both estimates use outer measure. Give the profile \(q_j\)
the value zero on \(O_j\). At step \(j\) choose any closed part of the
label circle on which this function is continuous, and any integer
\(k_j\ge0\). Every observer in \(G_{k_j}\) or \(V_{k_j,\mu}\)
whose reference label lies in that part gets the requested
outcome, with the same precision. The unions over \(k\) have full
measure. With fixed references we can thus name any finite list
of observers from these unions at each step. Take the closed set
of their reference labels and assign one outcome per label.

The second choice separates measure and Baire category.
On a dense \(G_\delta\) set of normal labels, every finite list
from \(\{0\}\cup[1,\infty)\) occurs to arbitrary accuracy in
arbitrarily late consecutive members of the subsequence.
Each zero gives an infinite oscillating record. For example,
the terminal parameter can converge to the same constant at
almost every label while a dense \(G_\delta\) of length zero
exhibits every list. The lists run across nearby spacetimes.
Within each spacetime the normal is followed to the singularity.

\medskip
\noindent\textit{What the clocks retain.}
The change in the final state in Theorems~\ref{thm:stop}
and~\ref{thm:start} can occur with arbitrarily small error in
the \emph{entire} clock history. Start the clocks at zero on
the common slice \(T_0\). Match normals by label and timelike
geodesics by launch position and all three canonical momenta.
Write \(\tau(T)\) for elapsed proper time and
\(\tau(\infty)\) for the lifetime. Along the approximating
sequences, even before selecting a profile,
\begin{equation}\label{allclocks}
 \sup_{\text{clocks}}\ \sup_{T_0\le T\le\infty}
  \max\big\{|\tau_j(T)-\tau(T)|,\,
    |\Delta\tau_j(T)-\Delta\tau(T)|\big\}\longrightarrow0 .
\end{equation}
The supremum includes arbitrarily large initial boosts. For the tidal tensors
fix a compact set of launch data and any finite \(B>T_0\).
At the \emph{same elapsed proper times} as in the original
solution up to \(B\), the area times and the entries of both
tidal tensors converge uniformly. Use the marked normal axes
and, in free fall, their pure boost to the instantaneous rest
frame.

\subsection{Relation to earlier work}
Weaver, Isenberg and Berger~\cite{WIB} found numerical evidence of
local Mixmaster evolution in an inhomogeneous magnetic model.
Berger and Moncrief~\cite{BM} generated inhomogeneous vacuum
solutions from homogeneous oscillating seeds, with a common sequence
of epoch lengths at different spatial points. In the vacuum
two-symmetry problem Berger, Isenberg and Weaver~\cite{BIW} derived
transition rules and asked whether the bounces continue indefinitely.
Simulations without imposed symmetry \cite{Garfinkle}, work on
asymptotic silence \cite{Silence} and recent simulations of fluids
with two symmetries \cite{Marshall} give a wider physical context.
Here a spatial gradient enters the exact evolution at every turn.
A second gradient in the reconstructed geometry supplies the measured
curvature pulse. The two processes are separated in time.

Heinzle, Uggla and Lim~\cite{HUL} found that applying the BKL
map twice gives the map for recurring spikes. Heinzle and
Uggla~\cite{HU} calculated the distribution of the resulting era
lengths. We find both sequences in the same spacetime. On a
slice where most observers have reached the new Kasner state,
a narrowing region around one pole still contains the full
transition in the spatial profile of its tides. Each pole samples
every other incoming state. Section~\ref{sec:poles} derives the
spike statistics from these measurements.

Statistical predictions for the ideal dynamics include those of
Lifshitz, Lifshitz and Khalatnikov~\cite{LLK}, Khalatnikov
et al.~\cite{Sinai} and Damour and Lecian~\cite{DL}. For homogeneous
vacuum Bianchi IX, see the attractor
theorem of Ringstr\"om~\cite{Ring} and Li's recent work on era
statistics for the exact flow~\cite{LiIX}. In our problem an orbit
calculation gives the Kasner map only up to a small error. Very small
errors by themselves permit exceptional continued fractions. We use
a bound on the volume crossing a given interval of \emph{measured}
speeds. On the resulting sets we prove that a single variation
of the expansion changes the limiting phase by a locally
bi-Lipschitz map, even with the intrinsic three-geometry fixed
(Proposition~\ref{prop:ac}). The argument compares the exponentially
small return error with the subexponential growth of variations
of the radial flow.

There is also a well developed theory of final Kasner behavior.
Ames, Beyer, Isenberg and LeFloch~\cite{ABIL} construct half-polarized
solutions from singular data. Stability results within polarized
symmetry~\cite{Polar} and the analysis of bounces in Gowdy symmetry
by Li~\cite{LiG} concern different restrictions on the available
transitions. Petersen \cite{Pet} identifies the linearized Taub
transition as the fastest growing mode about Kasner. Here the
nonlinear perturbations in Theorem~\ref{thm:start} give an
infinite statistical history on a set of large initial length.

In Theorem~\ref{thm:stop} the regular data to be approximated
have already been fixed. We first treat typical radial solutions,
using a long era to choose a slice. A finite reflection sequence matches an
arbitrarily high but finite spatial jet there while imposing a
constant limiting polarization on a small interval. For sufficiently
many derivatives the gain on small intervals exceeds the growth in evolving back
to the original slice. The incoming Kasner parameter minus an
integer determines the final shape. This gives the freedom to choose
different final states in different regions. Taking limits of
typical radial data gives the approximation for every member
of the family.

Sections~\ref{sec:geometry}--\ref{sec:passage} give the reduction, a
scalar estimate through a turn and the curvature calculation.
Section~\ref{sec:statistics} derives the statistics of the
returns. Section~\ref{sec:observers} shows how to count and
time them in free fall, completing Theorem~\ref{thm:returns}.
Section~\ref{sec:local} places the oscillations near Kasner data.
The local inverse construction in Section~\ref{sec:inverse} and
the comparison on the whole circle in Section~\ref{sec:stop}
give the spatial prescriptions in both theorems.

\section{Area normals and the vacuum equations}\label{sec:geometry}

\subsection{A marked metric}
Fix a basis \(X=\partial_{\xi^1},\,\partial_{\xi^2}\) of the Killing
algebra with twist components \((0,K)\), \(K>0\). Put
\(X_2=\partial_{\xi^2}\). Our convention for the twist covector is
\(V\mapsto\epsilon_{abcd}X^a X_2^b\nabla^d V^c\),
with the same orientation as for the magnetic tide.
We take a fixed rectangular
period lattice in this basis. Give \(x\) period \(P_0\) and transport
it along the area normals. With \(\theta^a=\dd\xi^a+A^a\dd x\) we write
\begin{equation}\label{metric}
 g=-N^2\dd T^2+b^2\dd x^2+
 Y(\theta^1+Q\theta^2)^2+R^2Y^{-1}(\theta^2)^2,\quad
 R=e^{-T},\quad Y=e^f .
\end{equation}
The shift vanishes, \(N,b>0\), and all coefficients depend on
\((T,x)\) only. We use
\begin{equation}\label{density}
 n=\frac{Rb}{N},\quad D=\frac{KN\sqrt Y}{R^2},\quad
 l=\log n,\quad d=\log D,\quad c=\frac{R}{n},\quad Z=\frac{R}{Y}.
\end{equation}
At fixed \(\dd x\) on a slice the two orbit squares vanish
together for \(\dd\xi^a=-A^a\dd x\). Thus \(b|\dd x|\) is the
minimum length over lifts, and \(c\) is the maximal coordinate
speed across the orbits. The initial probability measure is
\(b\,\dd x/\int b\,\dd x\). Since \(|X|=\sqrt Y\), the length maximum test is \(f_T=0\),
\(f_{TT}<0\).

\subsection{Two polarization potentials}
Collect the four velocities and gradients in \(U=(w,u,y,z)\), with
\[
 w=f_T,\qquad F=Q_x,\qquad M=nZ^{-2}Q_T,\qquad
 (u,y,z)=(ZM/n,cf_x,YF/n).
\]
The vacuum equations and the one spatial constraint in this gauge are
\begin{align}
 (nw)_T&=R^2(f_x/n)_x+n(u^2-z^2),&
 Q_T&=Z^2 M/n,\label{pde1}\\
 M_T&=(Y^2 F/n)_x,& F_T&=(Z^2 M/n)_x,\label{pde2}\\
 l_T&=-D^2/2,&d_T&=1+(D^2-|U|^2)/4,\label{pde3}\\
 2nd_x&=-nw f_x-FM,\label{mom}\\
 A^2_T&=nD^2/K,& A^1_T&=-Q A^2_T .\label{connection}
\end{align}
For clarity, in the area equations of Isenberg and
Weaver~\cite[Sec.~2]{IW}, take
\(U_{\rm IW}=f/2,\ A_{\rm IW}=Q,\ \alpha=n^{-2}\),
\(\beta_{\rm IW}=d+\log(R/K)\), and the signed constant \(-K\).
Replacing \(\partial_R\) by \(-R^{-1}\partial_T\) in the two wave
equations gives, respectively,
\[
 w_T-c^2(f_{xx}-l_x f_x)
    =-l_Tw+u^2-z^2,\qquad
 Q_{TT}+(2+2w+l_T)Q_T
    =c^2(Q_{xx}+(2f_x-l_x)Q_x).
\]
These are the first equations of \eqref{pde1}, \eqref{pde2} in
divergence form. The three equations for \(\alpha,\beta_{\rm IW}\)
give \eqref{pde3}, \eqref{mom}; the two auxiliary equations give
\eqref{connection}. In particular the initial connection can be
specified freely. Even before imposing \eqref{mom}, the evolution
preserves its residual,
\begin{equation}\label{constraint}
       \partial_T(2nd_x+nw f_x+FM)=0 .
\end{equation}
We will see this directly from the two transport laws below.
Periodicity requires
\(\int F\,\dd x=0\), preserved by \eqref{pde2}.

On the universal cover introduce a dual potential \(\chi\) by
\begin{equation}\label{dual}
       \chi_x=M,\qquad \chi_T=Y^2 F/n .
\end{equation}
The one-form is closed by \eqref{pde2}. Integrating first along
one time slice and then at fixed \(x\) gives a smooth primitive on
the whole cover. Its increment over one period is the conserved
quantity
\[
     \mathcal M=\int_0^{P_0} M\,\dd x ,
\]
since the time derivative integrates to a boundary difference.
Thus \(\mathcal M=0\) is necessary and sufficient for a single-valued
potential on the circle. For the metric
\(\dd f^2+e^{-2f}\dd\chi^2\) of the hyperbolic plane put
\(\Psi=(\chi,Y)\). Then
\begin{equation}\label{wave}
 \nabla_T(n\Psi_T)=\nabla_x(R^2\Psi_x/n),\qquad
 2d_x=-\langle\Psi_T,\Psi_x\rangle .
\end{equation}
Indeed the additional term in the \(f\) component is
\(e^{-2f}(n\chi_T^2-R^2\chi_x^2/n)=n(z^2-u^2)\);
the other equation is the equality of the mixed derivatives of \(Q\).
The roles of time and space for the second polarization have been
exchanged. This will turn a velocity at the origin of the dual plane
into spatial curvature of the physical slice.

For later use, the first order equations for \(U\) are
\begin{equation}\label{firstorder}
 U_T=c\,\mathsf P U_x+\tfrac12 D^2 U+
    (u^2-z^2,\;-(1+w)u+yz,\;-y,\;wz-yu),
\end{equation}
where the constant symmetric matrix \(\mathsf P\) interchanges
the first and third, and the second and fourth components. Together
with \eqref{pde3} this is a symmetric hyperbolic system, with speeds
\(0,\pm c\). To recover the potentials integrate \(f_T=w\) and
\(Q_T=Zu\). The errors \(cf_x-y\) and \(cQ_x-Zz\), in that order,
satisfy \(e_T=(D^2/2-1)e\) once the preceding error is zero.

\emph{Local evolution.}
Write \(\omega=D^2/2\). In \(\log c,\log\omega,w\pm y,u\pm z\)
the equations are autonomous and diagonal. Indeed
\[
  (\log c)_T=\omega-1,\qquad
  (\log\omega)_T=2+\omega-|U|^2/2.
\]
Smooth periodic data have a smooth solution on a time interval
controlled by the initial \(C^1\) bound~\cite{Taylor}. Here is a
direct construction for any smooth system
\(v_{i,T}+\lambda_i(v)v_{i,x}=g_i(v)\).
Fix \(b_0\) larger than all absolute speeds on the initial
supremum norm ball enlarged by one. For a signed time step \(h\)
replace each component of the smooth profile by
\[
 \sum_{\pm}\frac{1\mp\lambda_i(v(x))/b_0}{2}\,
       v_i(x\pm b_0h)+h g_i(v(x)).
\]
The leading term at every derivative order is a convex average.
Each differentiated weight multiplies a difference of translates,
at most \(2b_0|h|\) times the norm of the next derivative of the
translated function. Thus the profile and its first derivative
grow by at most \(C|h|\) per step until either norm increases by
one. On the resulting common interval the increment in the norm
of \(\partial_x^k v\), \(k\ge2\), is at most
\(C_k|h|(1+\|\partial_x^k v\|_\infty)\) once the lower derivatives
are bounded. Indeed only one factor can have order \(k\).
Induction bounds every spatial derivative. Taylor expansion now
gives the step quotient \(g_i-\lambda_i v_{i,x}+O(|h|)\) in every
spatial \(C^k\) norm. The linear time interpolants and all their
spatial derivatives are equicontinuous. Take a common uniformly
convergent subsequence on a period and integrate the step quotients
in time. The limit satisfies the equations, which supply all time
derivatives.

In particular, continuation across a finite endpoint requires
only bounds for \(v\) and \(\partial_x\lambda_i(v)\).
Differentiating once gives a linear system for \(v_x\) with
bounded coefficients along the respective characteristics.
Its supremum norm stays bounded by Gronwall's inequality, so
one can restart before the endpoint with uniform lifetime.

\emph{Comparison.} In the variables
\[
 V=(n^{-1},\, n^2D^2,\, w\pm y,\, u\pm z,\,
     Y^{-1},\, Q,\, A^1,\, A^2)
\]
the system has the diagonal form
\(\partial_T V_i+c_i(T,V)\partial_x V_i=F_i(T,V)\)
with polynomial speeds and sources at fixed time.
On a compact time interval containing \(A\), compare a periodic
solution \(V\) with any other solution of the same period. Their
difference \(v=\widetilde V-V\) satisfies
\[
 \min\{1,|v(T,x)|_\infty\}
 \le e^{k|T-A|}\sup_y |v(A,y)|_\infty ,
\]
with \(k\) depending only on \(V\) and the interval. Indeed along
the \(i\)-th speed of \(\widetilde V\) the derivative of \(v_i\)
is the difference of
\(F_i(T,\cdot)-c_i(T,\cdot)\partial_x V_i\)
at the two states. Its magnitude is at most \(L|v|_\infty\) when
\(|v|_\infty\le1\). Take \(k>L\) and maximize the left side
weighted by \(e^{-k(T-A)}\) for \(T\ge A\). At a positive maximum
after \(A\), the error is at most one since it is strictly below
one at all earlier times. Along a straight line of the indicated
speed through this point, a signed component attaining the norm
therefore has left derivative at least \(k|v|_\infty\), a
contradiction. Reverse time for the other half.

The same estimate holds in every spatial \(C^j\) norm for
sufficiently close initial data, with a constant depending on the
reference solution and \(j\). Indeed, adjoining \(\partial_x V\)
gives another diagonal system with the same speeds and smooth
sources. Iterate and express time derivatives by the equations.
This controls every mixed derivative of order at most \(j\).
For a smooth one-parameter family the bounds are locally uniform
in the parameter by continuity, hence uniform on compact parameter
intervals. In particular the metric and curvature depend
Lipschitz continuously on the parameter in every finite order.

For local agreement use the speeds of the known solution \(V\)
alone. Let \(b(T)>0\) bound them in absolute value on
\(|x-x_0|\le r(T)\), with \(r'=-b\).
Along these speeds the difference of speeds multiplies
\(\partial_x\widetilde V_i\), so the same maximum argument
applies on the shrinking interval with \(L\) depending on both
solutions. Even at a boundary maximum \((T,x)\), the test curve
\[
   y(t)=x+\frac{c_i(T,V(T,x))}{b(T)}\,[r(T)-r(t)]
\]
stays in the interval at earlier times and has the required
tangent at \(T\). Thus initial agreement persists. This works
in either time direction, for different periods or a local
reference solution, and for the reduced fields alone.

\emph{The full area range.}
For smooth periodic data satisfying \eqref{mom}, positive initial
wave energy gives a solution for every \(R>0\)
\cite{BCIM,IW}. We give the argument since it shows how the waves
control the coordinate speed of light. Set
\[
 E=|U|^2,\qquad J=wy+uz,\qquad C=w^2-y^2-u^2+z^2,\qquad
 P_\pm=E\pm2J=(w\pm y)^2+(u\pm z)^2 .
\]
In the two directions the cubic terms cancel separately:
\[
 (\partial_T\mp c\partial_x)P_\pm=(2\omega-1)P_\pm+C .
\]
Subtracting gives \(J_T=c E_x/2+(2\omega-1)J\).
The term \(c E_x/2\) cancels in the evolution of
\(m=c(\log\omega)_x+J\), so \(m_T=(2\omega-1)m\).
The residual in \eqref{constraint} is \(nm/c\), and
\((\log(n/c))_T=1-2\omega\), proving the identity.
Adding the transport laws and integrating over the circle gives
\[
 \begin{array}{ll}
 I=\displaystyle\int E\,\frac{\dd x}{c},&
 I'=\displaystyle\int(\omega E+C)\,\frac{\dd x}{c},\\[4pt]
 \HH=\displaystyle\int(E+2\omega)\,\frac{\dd x}{c},&
 \HH'=\displaystyle\int(C+6\omega)\,\frac{\dd x}{c}.
 \end{array}
\]
The second identity eliminates the product \(\omega E\).
Since \(|C|\le E\), we have \(|\HH'|\le3\HH\); on any finite time
interval write \(M_0\) for the resulting bound on \(\HH\).
The constraint gives
\(\operatorname{osc}_x\log\omega\le I/2\le M_0/2\).
As \(I'\ge-I\), positive initial \(I\) stays positive toward
smaller area, and in that direction
\[
 \partial_T\log(e^T I)\ge\min_x\omega
             \ge e^{-M_0/2}\max_x\omega .
\]
Thus \(\max_x\omega\) has bounded time integral and
\((\log c)_T=\omega-1\) bounds \(c\) from above. In the other
direction \((\log c)_T\ge-1\) suffices. Now
\(2P_0\max_x\omega\le e^{M_0/2}\HH\max_x c\) in both directions.
As \(|C|\le(P_++P_-)/2\), integration along the two families of
rays bounds both powers. This bounds the rates of both logarithms;
finally \((\log c)_{xT}=-\omega J/c\) bounds \(c_x\).
The continuation criterion applies, and \eqref{connection}
determines the two remaining potentials by quadrature.

For comparison with Ref.~\cite[Sec.~2]{IW}, in the unit-period
coordinate \(\vartheta=-x/P_0\) one has
\[
 \alpha_{\rm IW}=(P_0 n)^{-2},\quad
 (G_{\rm IW},H_{\rm IW})=-P_0(A^1,A^2),\quad
 K_{\rm IW}=K .
\]
Their wave energy density is \(P_0 nE/(4R^2)\), with integral
\(I/(4R)\). Any nonconstant initial \(Q\) ensures \(I>0\).

\emph{Twist and scale.}
Given a solution
\(g_1\) at unit twist, keep \(Y,Q,n,D\) and divide \(N,b,A^1,A^2\)
by \(K\). On the universal cover this gives
\[
 g_K=K^{-2}\mathcal D_K^*g_1,\qquad
 \mathcal D_K(T,x,\xi)=(T,x,K\xi).
\]
The coefficients remain periodic for the original lattice.
In fact the two initial connections can be chosen independently
at the two scales. By \eqref{connection} the difference
\(K A_K^a-A_1^a\) depends only on \(x\). Add its primitive to
the \(a\)th component of \(K\xi\) in \(\mathcal D_K\).
Each orthonormal one-form is still the pullback of its old value
divided by \(K\). Thus corresponding geodesics have the same
frame velocities, proper times divided by \(K\), and tidal
matrices multiplied by \(K^2\). The crossings are unchanged.
Even with the entire transverse path prescribed, the set of
proper times attainable by causal curves scales by \(1/K\).
The primitive need not be periodic since one may lift a path
before the comparison and project it back afterwards.

\subsection{The local frame}
Use the orthonormal coframe given by the two orbit squares of
\eqref{metric}, followed by \(b\,\dd x\), and denote the dual spatial
frame by \(e_i\). Let \(k\) denote the expansion tensor of the future
normal \(-N^{-1}\partial_T\), so that
\(k=-(2N)^{-1}\partial_T g_{\rm space}\) in the coordinate frame.
Writing \(L=N\Theta\) and \(\Pi=k/\Theta\) gives
\begin{align}
 L&=1+\frac{w}{2}+\frac{|U|^2+D^2}{4}\ge\frac34,\qquad
 (\log(nN))_T=-L,\qquad \dd\eta=L\,\dd T,\label{expansion}\\
 2L\Pi&=
 \begin{pmatrix}
 -w&-u&0\\
 -u&2+w&-D\\
 0&-D&2(L-1)
 \end{pmatrix},
 &\CC&=\frac{y^2+z^2}{2L^2}.\label{matrix}
\end{align}
The last formula follows either from the spatial connection or from
the Hamiltonian constraint \(\CC=1-\tr\Pi^2\). In particular
\(\Pi_{11}=-\dd\log|X|/\dd\eta\).

In the same frame, with \(\LL=nN\), the nonzero spatial brackets up to
antisymmetry are
\begin{equation}\label{brackets}
 \LL[e_1,e_3]=\tfrac12 ny\,e_1,\qquad
 \LL[e_2,e_3]=nz\,e_1-\tfrac12 ny\,e_2,\qquad
 \LL e_3=R\partial_x\quad\text{on invariant scalars}.
\end{equation}
There is a local energy law behind the last Einstein equation.
Put \(H=n(L-w/2)\). Taking the scalar product of
\eqref{firstorder} with \(nU/2\) and using \eqref{pde3}, all
terms in \(D\) cancel, leaving
\[
 H_T=\tfrac R2\partial_x(wy+uz)-\tfrac n2(u^2+y^2).
\]
The obstruction to a periodic dual potential measures part of
the loss. Write \(Z_2=\int nY^2\,\dd x\) and
\(\lambda_0=R\mathcal M/Z_2\), integrating over one period.
Since \(nYu=RM\), completing a square gives
\[
 -\frac{\dd}{\dd T}\int H\,\dd x
   =\frac{R^2\mathcal M^2}{2Z_2}
    +\frac12\int n\big[(u-\lambda_0Y)^2+y^2\big]\,\dd x .
\]
Equality of the two endpoint energies on any nontrivial
interval holds precisely when \(u=y=z=0\) throughout.
Indeed \(u=y=0\) forces \(z_x=w_x=0\) in the interior by
\eqref{firstorder}. At an extremum of \(Q\) we have \(z=0\),
and the conclusion extends to the endpoints by continuity.
In particular any spatial variation of \(Q\), even on an
endpoint slice, forces strict loss.

For the local geometric identity, complete \eqref{brackets} with
\(e_0=N^{-1}\partial_T\):
\[
 \begin{aligned}
 N[e_0,e_1]&=-\tfrac12 w e_1,&
 N[e_0,e_2]&=-u e_1+(1+w/2)e_2,\\
 N[e_0,e_3]&=c(\log N)_x e_0-D e_2+(L-1)e_3 .
 \end{aligned}
\]
These brackets also fix the twist sign. For \(V=u_1 X+u_2 X_2\)
and \(\epsilon_{0123}=1\), the twist of \(V\) is
\(R\,\dd(V^\flat)(e_0,e_3)\). Both \(V^\flat(e_0)\) and
\(V^\flat(e_3)\) vanish. The bracket contributes
\(R D\,g(V,e_2)/N=R^2 D u_2/(N\sqrt Y)=K u_2\).

The Koszul formula and \eqref{pde1}--\eqref{connection} give
zero Ricci components except possibly
\[
 nN^2\Ric_{00}=-nN^2\Ric_{33}
 =H_T+R^2\partial_x(d_x/n)+\tfrac n2(u^2+y^2).
\]
This vanishes by the energy law since
\(2Rd_x/n=-(wy+uz)\) by \eqref{mom}.

We compute the Weyl tensors from the vacuum Gauss and Codazzi equations,
choosing the sign of \(\BB\) by the spatial orientation:
\begin{equation}\label{weyl}
 \EE={}^{(3)}\!\Ric+\Theta k-k^2,\qquad
 \BB_{ij}=\epsilon_i{}^{ab}\nabla_a k_{bj}.
\end{equation}
Here the derivative is intrinsic to the slice. Indeed
\(C_{abj0}=C_{j0ab}=-\nabla_a k_{bj}+\nabla_b k_{aj}\) for
spatial \(a,b,j\), giving the sign in \eqref{weyl}. Reversal
of the magnetic sign leaves all the real readings unchanged.

\subsection{Time left on a clock}\label{sec:lifetime}

The focusing bound \(3/m\), where \(m=\min_x\Theta(T_0,x)\),
applies even to a traveller who can accelerate at will
\cite{HE}. Here the twist takes away a further amount of
proper time. To measure it one only needs a short strip
\(T_0\le T\le T_0+\Delta\). Choose \(\Delta,\kappa>0\) so that
throughout this strip
\[
  m\Delta N\le1,\qquad D/N=K\sqrt Y/R^2\ge\kappa .
\]
Such a choice exists by compactness. The proper time \(\ell\)
along \emph{any} past causal arc starting on \(T_0\) satisfies
\[
 m\ell\le 3-\tfrac12\Delta\gamma,\qquad
 \gamma=\sqrt{4+(\kappa/m)^2}-2>0 .
\]
At an initial minimum of \(\Theta\), \(mN=L\ge(3+D^2)/4\).
Thus \(\Delta\le4/3\) and \(\kappa/m\le D/L<2\), so
\(\gamma<1\). We need only consider clocks with \(m\ell\ge2\).

\emph{The longest clock.}
Fix any final slice \(T_1>T_0\). Dropping the two orbit squares
in \eqref{metric} gives
\[
   x'=cr,\qquad \tau'=Nv,\qquad r^2+v^2\le1 ,
\]
where primes are area time derivatives and \(\tau\) is elapsed
proper time. First maximize \(\int_{T_0}^{T_1}Nv\,\dd T\)
over continuous controls in this disk with both positions free.
Write
\[
 h=b_T/b=1-L,\qquad j=N_x/b=-\tfrac12[(1+w)y+uz],
 \qquad e=N_T/N=D^2/2-L .
\]
Along any such path solve backwards
\[
 p'=-hp-j(v+pr),\qquad p(T_1)=0,\qquad
 (\widehat r,\widehat v)=\frac{(p,1)}{\sqrt{1+p^2}} .
\]
An integrating factor bounds \(p,p'\) uniformly on this finite
strip. Thus both hatted components have a common Lipschitz bound
\(M\) independent of the path.

To see that a maximum exists, take any competitor \((r_*,v_*)\)
and impose the extra condition
\[
 |r(t)-r(s)|\le |r_*(t)-r_*(s)|+M|t-s|
\]
and likewise for \(v\). This class is compact by Arzel\`a--Ascoli.
The initial position ranges over one period and the equation
for \(x\) depends continuously on the data, so there is a
maximizer in the class. Vary the initial position and controls
smoothly in a parameter \(\lambda\). The solution depends smoothly
on \(\lambda\) by the integral equation for \(x\), a contraction
on sufficiently short intervals. Write a dot for
\(\partial_\lambda\) and \(\zeta=b\dot x\). Keeping \(p\)
fixed and using \(bc=N\), we obtain
\[
 \zeta'=(h+jr)\zeta+N\dot r,\qquad
 (\dot\tau+p\zeta)'=[j(v+pr)+ph+p']\zeta+N(\dot v+p\dot r).
\]
The bracket vanishes at \(\lambda=0\). Move the initial position
by \(\lambda p(T_0)\) and interpolate linearly towards the hatted
controls. For \(0\le\lambda\le1\) these variations stay in the
class, using periodicity at the initial point. The right derivative
of the length is therefore
\[
 0\ge b(T_0,x(T_0))p(T_0)^2+
 \int_{T_0}^{T_1}N\big(\sqrt{1+p^2}-v-pr\big)\,\dd T\ge0 .
\]
Hence \(p(T_0)=0\) and \((r,v)=(\widehat r,\widehat v)\).
Every competitor is thus matched or exceeded by a pair with
Lipschitz bound \(M\). Taking \(r_*=v_*=0\) gives a maximum
over all continuous controls.

\emph{The loss due to twist.}
On this maximizing arc write \(\sigma=Nv\),
\(\rho(T)=\int_T^{T_1}\sigma\,\dd T\) and \(\ell=\rho(T_0)\).
Rotate \((r,v)\) towards \((v,-r)\) through the signed angle
\(\lambda\alpha(T)\), where
\[
 \alpha=-v-hv^2\rho/N .
\]
Choose the initial displacement so that
\(\zeta(T_0)=\ell\) at \(\lambda=0\).
Since \(v'=rv(j+hr)\), the displacement equation gives
\(\zeta=v\rho\). Differentiate the length variation once more.
Using \(r=pv\) and \(p=0\) at both ends gives
\[
 0\ge\int_{T_0}^{T_1} J_2\,\dd T,\qquad
 J_2=\frac{v}{b}(j_x+rh_x)\rho^2-\frac N v\alpha^2 .
\]
The vacuum equations now enter through just one identity.
Differentiating \(h,j\) by \eqref{firstorder}, \eqref{pde3}
and \eqref{mom} gives
\[
 -h_T+he-h^2+cj_x=D^2/2-h-(y^2+z^2)/2 .
\]
Multiplying by \(v^2\) and subtracting \(e+2jr+hr^2+1/2\)
gives half the sum of squares
\[
 S_*=(1+w+ry)^2+(u+rz)^2+D^2v^2 .
\]
Consequently the product rule, with \(r'=-v^2(j+hr)\), gives
\[
 J_2+3\sigma=
 \left(\frac{(hv^2-1)\rho^2}{\sigma}\right)'
 +\frac{(\rho-2\sigma)^2+S_*\rho^2}{2\sigma}.
\]
The integrated derivative is \(\Theta(T_0,x(T_0))\ell^2\).
Since \(m\ell\ge2\), the arc spans the first strip. At most
\(1/m\) elapses there, so \(\rho\ge\ell/2\ge1/m\).
Even when the first two squares vanish, the twist gives
\(S_*\ge\kappa^2\sigma^2\) on this strip.
Subtracting \(\gamma\rho\) from the last fraction leaves at least
\((\rho-(2+\gamma)\sigma)^2/(2\sigma)\).
Thus \(3\ell\ge m\ell^2+\Delta\gamma\ell/2\), as required.

\emph{Arbitrary causal arcs.}
For an absolutely continuous lift in any parameter the inequality
\((b\dot x)^2+\dot\tau^2\le N^2\dot T^2\), \(\dot T\ge0\),
holds almost everywhere, now with dots for that parameter.
On each subarc where \(c\le C\) and \(N\le N_*\), integration
of the two-component velocity gives
\[
 (\Delta x/C)^2+(\Delta\tau/N_*)^2\le(\Delta T)^2 .
\]
Thus \(x,\tau\) are Lipschitz functions of \(T\), even through
stops. To retain the speed bound under smoothing, average each
over \([q,q+\delta]\) with
\[
 d_*=\delta e^{H_*(T-T_0)},\qquad q=T-d_*+\delta .
\]
Take \(H_*(T_1-T_0)\ge1\) and \(\delta>0\) small enough that
\(q'=1-H_*d_*>0\). Then \(q(T_0)=T_0\), \(q(T_1)+\delta\le T_1\).
Each averaged derivative is \(q'/\delta\) times the corresponding
increment. For \(F=c,N\) and \(s\in[q,q+\delta]\) we have
\(q'F(s,x(s))\le F(T,\bar x(T))\).
Indeed the two arguments differ by \(O(d_*)\) with constant
independent of \(H_*\), and \(F\) has a positive minimum and bounded
derivatives. Taking \(H_*\) large absorbs this error. The increment
inequality now gives the disk constraint for the averaged pair.
Their clock readings converge at both ends, proving the bound.

\section{A radial motion and its return map}\label{sec:motion}

\subsection{Exact solutions with spatial gradients}
In \eqref{wave} let the target point move along a signed geodesic
through \((0,1)\) and let the direction of the geodesic rotate in
space. There is a geometric pitfall here. Rotational equivariance
of the ordinary Gowdy wave map can describe a locally homogeneous
circular loop spacetime, as explained by Rendall~\cite{Rendall}.
We impose it on the dual map \eqref{dual} with nonzero Einstein
twist, and check inhomogeneity by spacetime curvature below.
With \(\theta=\omega x\), \(\omega P_0=2\pi\), set
\begin{equation}\label{polar}
 Y^{-1}=\cosh s-\cos\theta\sinh s,\qquad
 \chi=Y\sin\theta\sinh s,\qquad s=s(T).
\end{equation}
The geometry is transparent on the unit hyperboloid:
\[
 \mathcal P=\frac{1}{2Y}(1+\chi^2+Y^2,\ \chi^2+Y^2-1,\ 2\chi)
   =(\cosh s,\cos\theta\sinh s,\sin\theta\sinh s).
\]
Each meridian is a unit speed geodesic. At \(s\ne0\) the image
of the spatial circle runs once around the circle of radius
\(|s|\). The target metric pulls back to
\(\dd s^2+\sinh^2s\,\dd\theta^2\), so \eqref{mom} permits
\(d,n\) independent of \(x\). Define
\begin{equation}\label{radialvars}
 \dd T=n\,\dd\lambda,\qquad p=s',\quad
 \phi=n^2 D^2,\quad J=\omega R\sinh s,\quad E=p^2+J^2,\quad
 H=n+\frac{E+\phi}{4n},
\end{equation}
where prime denotes \(\dd/\dd\lambda\). Then the complete evolution is
\begin{align}
 R'&=-nR,& s'&=p,& p'&=-(\omega R)^2\sinh s\cosh s,\label{motion}\\
 n'&=-\phi/2,&(\log\phi)'&=4n-2H,&
 H'&=-J^2/2,\qquad E'=-2nJ^2 .\label{energy}
\end{align}
Indeed \eqref{wave} says that the following vector is normal
to the hyperboloid:
\[
 \mathcal P''-R^2\mathcal P_{xx}
   =(p^2-J^2)\mathcal P
      +\big[p'+(\omega R)^2\sinh s\cosh s\big]\mathcal P_s .
\]
Only the second coefficient must vanish, even at \(s=0\).
The target metric gives \(n^2|U|^2=E\) and \(wy+uz=0\).
In \(E'\) the two terms involving \(p\) cancel; differentiating
\(H\) now gives the remaining identity.

To see the physical orbit metric explicitly, put
\begin{equation}\label{hj}
 h=Y(\sinh s-\cos\theta\cosh s),\qquad \zeta=Y\sin\theta,
 \qquad h^2+\zeta^2=1 .
\end{equation}
One has \(f_s=-h\), \(h_s=\zeta^2\), \(\partial_\theta h=Y\zeta\).
In the new time \eqref{dual} reads
\(\chi'=Y^2 Q_x,\ R^2\chi_x=Y^2Q'\).
Since \((Y_s,\chi_s)=Y(-h,\zeta)\) and
\((Y_\theta,\chi_\theta)=-Y\sinh s\,(\zeta,h)\), these two
derivatives determine \(Q\) up to a constant:
\begin{equation}\label{reconstruct}
 \begin{gathered}
 n(w,z)=p(-h,\zeta),\qquad n(u,y)=-J(h,\zeta),\qquad
 nL=H-ph/2,\\
 F=p\sin\theta,\qquad
 Q=Q_0+(2H-p\cos\theta)/\omega .
 \end{gathered}
\end{equation}
In particular \(Q\) is periodic. At \(s=0\) the dual map is
constant across the entire circle, while the physical gradient
\(F\) is maximal in magnitude at the equator.

Within the radial family even one pole suffices to specify
the motion. Fix the marking, including the initial connections,
and the angular coordinate. On any given area slice read
\((f,w,n,d,Q)\) at \(\theta=0\). There
\[
  s=f,\qquad p=nw,\qquad \phi=n^2e^{2d},\qquad
  Q_0=Q-(2H-p)/\omega .
\]
The radial equations then determine all slices by
Lemma~\ref{lem:virial}. Integrating \eqref{connection}
completes the solution.

\emph{Varying the expansion at fixed geometry.}
At \(s=0\) we can place several such motions on one slice.
Keep \(p\ne0,\phi>0\) fixed and adjust \(Q_0\) to give
\(Q=Q_c-p\cos\theta/\omega\) with the same \(Q_c\).
Set \(A^a=0\) initially. The spatial metric is now independent
of \(n\), since \(Y=1,\ b=R\sqrt\phi/K\). Allow \(n\) to be any
positive smooth periodic function constant near the poles.
For \(P=p\cos\theta,\ F=p\sin\theta\), take
\[
 n(w,u,y,z)=(P,V,0,F),\qquad
 V=\frac{2Rn_x}{F},\qquad D=\sqrt\phi/n,
\]
setting \(V=0\) near the poles. One can check the constraints
directly on this single spatial geometry. The only bracket is
\([e_2,e_3]=(F/\LL)e_1\), with \(\LL=Rb\) constant. By the
Koszul formula the sectional curvatures in the \(12,13,23\)
planes are \(1,1,-3\) times \(F^2/(4\LL^2)\), respectively.
In particular the scalar curvature varies around the circle
for every choice of \(n\). Substitution of \eqref{matrix} gives
\[
 (\tr k)^2-\tr(k^2)=\frac{F^2}{2\LL^2},\qquad
 \operatorname{div} k-\dd\tr k=\frac{FV-2Rn_x}{2\LL^2}\,b\,\dd x=0 .
\]
Both \(\LL\) and \(k_{11}=-P/(2\LL)\) are fixed, whereas
\(k_{11}+k_{22}=n/\LL\) varies. In fact the initial proper time
derivative of \(|X|\) at any fixed past unit velocity with normal
component \(\Gamma\) is \(\Gamma P/(2\LL)\), since its spatial
gradient vanishes. On each open plateau the data agree exactly
with the corresponding radial solution.
For example take \(\omega=1\), \(0<d_0<\pi/2\),
\(r_*=\sin(d_0)/4\), and interpolate \(\log n\) smoothly as a
function of \(\sin x\), constant on each side of
\([-2r_*,-r_*]\). Consider the arcs \([d_0,\pi-d_0]\) and its
translate by \(\pi\), with signs \(\sigma=1,-1\), respectively.
Since \(b\) is constant here, their fraction of the initial
quotient length is \(1-2d_0/\pi\).
In each plateau solution choose a smooth upper bound \(B(T)\)
on the remaining angular travel with \(B(A)<r_*\), \(B\ge0\) and \(-B'\ge c=R/n\).
For instance \(B(T)=2e^{-T/2}\) works on sufficiently late slices
if \(n\ge T^{-2}\) thereafter.

The comparison in Section~\ref{sec:geometry} gives the plateau
solution throughout \(\sigma\sin x>3r_*\): the backward cone
has angular radius at most \(B(A)\) and sine is 1-Lipschitz.
Along any absolutely continuous causal curve towards zero area,
\[
             \big(\sigma\sin x-3r_*-B(T)\big)_+
\]
is nondecreasing. Indeed, wherever positive it has nonnegative
derivative almost everywhere by \(|\dot x|\le c\dot T\). Thus the
entire causal cones of the two arcs stay disjoint. The bound
passes from one local lift to the next since it uses only
\(\sin x\), and holds through any relay of signals. In particular,
changing the second plateau leaves the geometry unchanged on
the whole region reachable from the first. From a fixed
starting label the reachable labels at time \(T\)
form exactly the interval of radius
\(\int_A^T c(t)\,\dd t\) about that label. Take
\(\dd x/\dd T=v c\), \(-1\le v\le1\), and
\(\dd\xi^a=-A^a\dd x\). The endpoints are reached on null
curves. A freely falling observer with a given initial velocity
follows the same trajectory as in the plateau solution: in
area time the geodesic equation on the unit mass shell is a
smooth ordinary differential equation.

\subsection{Bounds on the excursions}
We first analyze every nontrivial orbit, without excluding small
initial sets. We will need uniform estimates as well as recurrence.

\begin{lemma}\label{lem:virial}
The radial solution exists for all \(T\in\R\), satisfies
\(H\le C/(1+T)\) for \(T\ge0\), and has
successive simple zeros \(s(T_j)=0\) with \(T_j\to\infty\).
Between successive zeros there is precisely one turn \(p=0\).
Write \(\Delta=\sqrt E/(\omega R)\), \(\Delta_j=\Delta(T_j)\).
The least kinetic fraction of a harmonic oscillator released
at zero displacement is
\[
 \beta_*=\min_{u>0}\,\frac1u\int_0^u\cos^2 v\,\dd v
          \in(3/8,1/2).
\]
For every \(T\ge T_j\) we have
\begin{equation}\label{amplification}
 \int_{T_j}^T p^2\,\dd T\ \ge\ \beta_*\int_{T_j}^T E\,\dd T,\qquad
 \big[1-\beta_*+\beta_* e^{-2(T-T_j)}\big]\Delta(T)^2\ge\Delta_j^2 .
\end{equation}
No larger coefficient works in either inequality. This remains
true with the initial area, frequency and marking fixed and
\(T-T_j\) restricted to an arbitrarily short positive interval
starting at zero.
For \(\Lambda=\log(2\Delta)\) and all sufficiently large \(T\),
\begin{equation}\label{amplitude}
 \sqrt{\frac{c(1+T)}C}\le\Lambda\le T,\qquad
 \frac{c}{T^2}\le\frac{c}{\Lambda^2}\le H\le\frac{C}{1+T}.
\end{equation}
The positive constants and the starting time may be chosen uniformly
on compact sets of nontrivial initial parameters.
\end{lemma}

\begin{proof}
Since \(H\) decreases and
\(H\ge\sqrt{E+\phi}\), the variables in \eqref{motion} stay bounded
on bounded \(\lambda\)-intervals. There \(\phi\) stays positive and
\(n\ge\phi/(4H)\), so continuation is possible. We have
\begin{equation}\label{amplprime}
 (\Delta^2)'=2np^2/(\omega R)^2,\qquad
 (2H-\sigma p)'=\tfrac12(\omega R)^2(1-e^{-2\sigma s})
 \quad(\sigma=\pm1).
\end{equation}
If \(T\) were bounded, the first identity would give a positive
lower bound on \(E\), hence on \(n\), a contradiction.

In the other direction
\[
 (e^{2T}H)'=\tfrac12 e^{2T}(4n^2+p^2+\phi)>0.
\]
Thus \(H\) stays bounded on every finite interval of area time
towards larger area. There \(n\) is bounded below by its starting
value, so the interval takes bounded \(\lambda\)-time and the
same continuation argument applies. Uniqueness identifies this
extension with the development of the given periodic data.

Write \(H_0,R_0\) for the values on a reference slice \(T_0\).
From this slice towards zero area, \(e^{|s|}\le1+2|\sinh s|\)
and \(|J|\le H_0\) give
\[
 t=T+\log(R_0+2H_0/\omega)+2\ge|s|+2,\qquad
 \ell=\tfrac12\log(4H_0 n/\phi)\ge0 .
\]
The decreasing quantity that controls the return times is
\begin{align}
 \mathcal V&=tH-sp/2+n(\ell+1/2)\ \ge\ tH/2,\notag\\
 \mathcal V'&=-\tfrac12(t-1-s\coth s)J^2-\tfrac12\ell\phi
                \ \le\ 0 .\label{virial}
\end{align}
We use \(s\coth s\le1+|s|\), with the continuous value at zero.
Thus for every \(T\ge0\), even before the reference slice,
\[
 (1+T)H\le
 \max\left\{2\mathcal V_0+|1+T_0-t_0|H_0,\ e^{2T_0}H_0\right\}.
\]
The first bound applies after the slice by \eqref{virial},
the second before it by \(1+T\le e^{2T}\) and the monotonicity
of \(e^{2T}H\).
Both are continuous in the initial parameters, including
the wave number.

If \(\sigma s\ge0\) forever after
some time, the second identity of \eqref{amplprime} makes the
positive quantity \(2H-\sigma p\) nondecreasing, yet it tends to
zero. Thus crossings continue. Uniqueness precludes a double zero
or accumulation in finite time. Between crossings \(\sigma p\)
decreases strictly for the sign \(\sigma\) of \(s\).

To bound the energy share starting at a zero, choose
\(\sqrt{3/8}<b<1/\sqrt2\) such that
\[
  (1-2b^2)\arccos(-b)=b\sqrt{1-b^2}.
\]
At the left endpoint the angle exceeds \(2\pi/3>2\), while
the right hand side is at most \(1/2\). At the other endpoint
the left hand side vanishes. Set \(a=1-2b^2\) and
\[
 \psi(z)=\tfrac12\left(z+a\,\frac{\arccos z}{\sqrt{1-z^2}}\right)
             \quad(-b\le z<1),\qquad \psi(z)=0\quad(z<-b).
\]
The first formula gives \(\psi(-b)=\psi'(-b)=0\) and
\[
 z\psi-(1-z^2)\psi'=z^2-b^2,\qquad 0\le \psi'\le\tfrac12
          \qquad(-b\le z<1).
\]
Indeed, for \(u=\arccos z,\ v=\sin u\) one has
\(2v^3 \psi'=v^3-a(v-zu)\). The upper bound follows from
\(zu\le v\). The right hand side increases on \([-b,0]\),
with derivative \(-3zv+au\), and is nonnegative for \(z\ge0\)
since \(v\le u\) and \(v(1-z)\le v^3\).
In particular \(0\le \psi\le1\) and \(\psi-z\psi'\ge0\).

This choice makes \(b^2=\beta_*\). For \(0<u\le u_*=\arccos(-b)\)
the integral of \(\cos^2 u-b^2\) from zero is
\(\sin u\,\psi(\cos u)\), nonnegative with equality at \(u_*\).
It increases from there to \(\pi\), and each full half period
adds \(a\pi/2\).

Where \(s\ne0\) set \(z=(\sgn s)p/\sqrt E\), and use
the continuous multiplier
\[
   W=n|s|\sqrt E\,\psi(z),\qquad W=0\quad(s=0).
\]
For \(s\ne0\), differentiation and \(n'\le0\) give
\[
 \frac{W'}{nE}\le
 z\psi-(1-z^2)\left[s\coth s\,\psi'
       +\frac{n|s|}{\sqrt E}(\psi-z\psi')\right]\le z^2-b^2 .
\]
Here \(s\coth s\ge1\), and for \(z<-b\) the left side vanishes.
Integrate between zeros and add, using continuity at the zeros.
With \(r=\omega R\)
and \(r_0=r(T_j),\ E_j=E(T_j)\) we obtain
\[
 0\le 2W\le 2\int_{T_j}^T(p^2-b^2 E)\,\dd T
 \le (1-b^2)r_0^2(\Delta^2-\Delta_j^2)+b^2(E-E_j),
\]
where the last step uses \eqref{amplprime} and \(r\le r_0\).
This gives both inequalities in \eqref{amplification}.
By the time the area halves from its value at a zero,
the squared amplitude has grown by a factor of at least \(32/23\).
Since zeros recur and \(\Delta\) is nondecreasing, \(\Delta\to\infty\).

For sharpness take \(r=1,\ s=0,\ p=n=\epsilon>0,\ \phi=\epsilon^2\)
at \(\lambda=0\). On \(0\le\lambda\le u_*\) the bounds
\(H\le3\epsilon/2,\ E\le\epsilon^2\) give
\(n=\epsilon+O(\epsilon^2)\) and \(r=1+O(\epsilon)\).
Now \(r\cosh s=\sqrt{r^2+J^2}=1+O(\epsilon)\), so
\[
  p'=-J+O(\epsilon^2),\qquad J'=p+O(\epsilon^2).
\]
Variation of constants gives \(p=\epsilon\cos\lambda+O(\epsilon^2)\),
\(J=\epsilon\sin\lambda+O(\epsilon^2)\). With any fixed \(\beta\)
in place of \(b^2\), both the integral with its factor \(2\)
and the final expression in the preceding bound are therefore
\(2\epsilon^3 u_*(\beta_*-\beta)+O(\epsilon^4)\) at \(u_*\).
Both are negative for \(\beta>\beta_*\) and small \(\epsilon\),
although the area time has advanced by at most \(4\epsilon\).
To start at any prescribed area and frequency, put
\(k=\omega R(T_j)\) and replace
\[
  (r,s,p,n,\phi)(\lambda)
    \quad\text{by}\quad (kr,s,kp,kn,k^2\phi)(k\lambda).
\]
This preserves the equations, area time differences and \(\Delta\),
and multiplies both energy integrals by \(k^2\).
The twist normalization, phase, additive potential and
initial connections can be fixed throughout.

The lower bound for \(H\) comes from the size of an excursion.
At a turn \(|s|=\operatorname{arsinh}\Delta\), and throughout the
motion \(e^{|s|}\le1+2\Delta\). Hence \(|s|\le\Lambda+1\) once
\(\Lambda\ge0\). We have \(\Lambda'=np^2/E\). To control the
loss near the turn set
\[
 m=\log\Lambda,\quad A=2\Lambda(\Lambda-4m),\quad
 B=\Lambda-3m,\quad d=1-3/\Lambda,\quad g=\Lambda-2m-2 .
\]
On the tail \(m\ge4,\ \Lambda\ge32m\) consider
\[
 \mathcal U=AH-Bsp-\tfrac n2(\Lambda^2-ds^2).
\]
Here \(d s^2\le\Lambda^2,\ |ds|\le\Lambda,\ B|s|\le\Lambda^2\).
Thus \(H\Lambda^2/4\le\mathcal U\le3H\Lambda^2\).
We claim that \(\mathcal U\) increases. Since
\(B'=d\Lambda'\) and \(n-\Lambda'=nJ^2/E\), differentiation gives
\[
 \begin{aligned}
 \mathcal U'={}&
  \left(4gH-n\Lambda+\frac{3ns^2}{2\Lambda^2}\right)\Lambda'
     +\frac{dsnpJ^2}E+\tfrac\phi4(\Lambda^2-ds^2)\\
 &\quad-Bp^2+B r^2 s\sinh s\cosh s-\tfrac A2J^2.
 \end{aligned}
\]
By \(4nH=E+4n^2+\phi\) and \(g\ge3\Lambda/4\) the first line is at least
\[
 gp^2+\frac{\Lambda}E(2n^2p^2-n|p|J^2)
 \ \ge\ gp^2-\tfrac{\Lambda}8J^2 .
\]
For the second line write \(z=|s|-\Lambda+m\).
Then \(e^{-2z}J^2\le E/\Lambda^2\), and hence
\(zJ^2\ge J^2/2-E/(2\Lambda^2)\).
As \(B|s|-A/2=Bz+3m^2\) and \(\Lambda/2\le B\le\Lambda\),
the last two terms together are at least
\(\Lambda J^2/4-E/2\). Adding gives
\[
 \mathcal U'\ge(m-2)p^2+\tfrac{\Lambda}8J^2-E/2\ge0 .
\]
Consequently \(H\Lambda^2\ge H_*/12\) after any reference
time on this tail with \(H=H_*\). Also \(\Lambda\le T\) once \(2H\le\omega\).
Together with the upper bound for \(H\) this proves \eqref{amplitude}.

To see uniformity, for each initial datum choose one finite
time at which \(\Lambda\) is strictly above a common threshold
for the preceding estimates and \(2H<\omega\). Continuous dependence
gives a neighborhood with both inequalities and with a common
positive lower bound for \(H\) at that time. The two inequalities
persist by monotonicity. A finite subcover suffices.
\end{proof}

\subsection{Two scalars through a turn}
The twist can be large during the turn. We will follow two
quantities whose rates of change are small even when the
curvature and the twist reach their maxima together.
At a zero write \(R_j=e^{-T_j}\) and put
\begin{equation}\label{speed}
 v_j=|p(T_j)|,\qquad H_j=H(T_j),\quad
 r_j=\frac{v_j}{H_j+\sqrt{H_j^2-v_j^2}}\in(0,1),\qquad
 \Delta_j=\frac{v_j}{\omega R_j}.
\end{equation}
The reciprocal Kasner map on \([0,1]\) is
\[
 \mathcal F(r)=\min\{r/(1-r),(1-r)/r\},
 \qquad \mathcal F(0)=\mathcal F(1)=0 .
\]

\begin{proposition}\label{prop:turn}
Write \(v=v_j,\ w=v_{j+1}\), and suppose
\(d_*=\Delta_j^2\ge1\). Put \(K=2+\log(1+4d_*)\). Then
\begin{align}
 0\le\ell&:=H_{j+1}-H_j+(v+w)/2\le Kv/(2d_*),\label{returnH}\\
 |w-v(1-r_j)|&\le4\ell,\label{returnv}\\
 (1-r_{j+1}y)|r_{j+1}-y|&\le21K/d_*,\qquad y=\mathcal F(r_j).\label{returnr}
\end{align}
In particular \(|r_{j+1}-y|\le\sqrt{21K/d_*}\).
Every nontrivial orbit obeys the alternative
\begin{equation}\label{phasegap}
  r_j\longrightarrow g:=\frac{\sqrt5-1}{2}
  \qquad\text{or}\qquad
  \limsup_j r_j\ge\frac1{\sqrt2}.
\end{equation}
\end{proposition}

\begin{proof}
On the excursion set
\[
 \sigma=\sgn p(T_j),\quad P=\sigma p,\quad
 A_\pm=(\omega R/2)e^{\pm\sigma s},\qquad g_*=H-P/2 .
\]
Then \(J^2=(A_+-A_-)^2\), \(P'=A_-^2-A_+^2\) and
\(g_*'=A_-(A_+-A_-)\). In particular
\(0\le g_*'\le A_+A_-\) and \(g_*\) increases by \(\ell\).
To control the integral in one step, put
\(z=4d_* A_-/A_+\), \(B=2+\log(1+z)\). We have
\[
 (-PB)'=(A_+^2-A_-^2)B+\frac{2z}{1+z}P^2
                  \ \ge\ 4d_* A_+A_- .
\]
For \(z\ge1\) the sum dominates \(J^2+P^2\), which suffices by
\eqref{amplprime}. For \(z\le1\) we have \(A_-\le A_+/4\),
so the first term alone dominates \(zA_+^2\). At both zeros
\(B=K\), and \(w\le v\) by \eqref{energy}. Hence
\begin{equation}\label{drift}
 \ell\le\int A_+A_-\,\dd\lambda\le K(v+w)/(4d_*).
\end{equation}

The second scalar carries the speed through the turn. Set
\(\mathcal I=(2g_*-P)E-2nJ^2\). The constraint
\(4n(H-n)=E+\phi\) and the evolution equations give
\begin{equation}\label{scalartransport}
 2n\mathcal I=(E-2nP)^2+\phi E,\qquad
 \mathcal I'=4(E-2nP)g_*' .
\end{equation}
Thus \(\mathcal I>0\), and with \(G=2H_j-v>H_j\ge n\),
\[
 |(\sqrt{\mathcal I})'|\le2\sqrt{2n}\,g_*'
                           \le3\sqrt G\,g_*' .
\]
At the two zeros, writing \(u=v(1-r_j)\), we have
\[
 \mathcal I_j=v^2(G-v)=u^2(G+u),\qquad
 \mathcal I_{j+1}=w^2(G+2\ell+w).
\]
The middle equality uses \(2H_j r_j=v(1+r_j^2)\).
Removing \(2\ell\) in the last square root costs at most
\(w\ell/\sqrt G\le\ell\sqrt G\). The function
\(x\sqrt{G+x}\) has slope at least \(\sqrt G\) for \(x\ge0\).
This proves \eqref{returnv} without a separation condition.

Let \(f(x)=2x/(1+x^2)\), \(y=\mathcal F(r_j)\) and
\(H_*=(G-u)/2\). Substitution gives \(H_*f(y)=u\) and
\begin{equation}\label{oneenergy}
 \frac{H_{j+1}}{H_j}
 =\frac{H_*}{H_j}+O(\ell/H_j)
 =\frac{(1-r_j)^2+r_j^2}{1+r_j^2}+O(K/d_*).
\end{equation}
Indeed \(|H_{j+1}-H_*|\le3\ell\), so
\(H_{j+1}|f(r_{j+1})-f(y)|\le7\ell\).
On \([0,1]\), factoring the difference gives
\[
 |x-y|^2\le(1-xy)|x-y|\le2|f(x)-f(y)|.
\]
Since \(v<G=2H_{j+1}+w-2\ell<3H_{j+1}\), this
gives \eqref{returnr}.

We next show that the wave energy exceeds \(H^2/2\) arbitrarily
late. Suppose \(2E\le H^2\) on a tail. In units of the twist, the difference
\(H-2n\) obeys
\[
 Z_*=\frac{H-2n}{\sqrt\phi},\qquad
 Z_*'=\frac{H^2-E-J^2/2}{\sqrt\phi}\ge\frac n4 .
\]
Here \((H-2n)^2+\phi=H^2-E\) by \eqref{radialvars}.
Since \(T\to\infty\), eventually \(Z_*\ge1\), whence
\(H-2n\ge H/2\). The relative twist energy then satisfies
\[
 (\log(\phi/E))'=4n-2H+2nJ^2/E\le-H/2,\qquad
 (\log n)'=-\phi/(2n)\ge-2H\phi/E\ge 4(\phi/E)' .
\]
Thus \(\log n-4\phi/E\) increases, contradicting \(n\le H\to0\).

If \(3v_j\le H_j\) throughout a tail, then on each excursion
\(E\le v_j^2\) and \(H\ge H_{j+1}\ge H_j-v_j\) by
\eqref{returnH}. This gives \(4E\le H^2\), already excluded.
Hence \(r_*=\limsup_j r_j>0\). If \(r_*<1/\sqrt2\), along any subsequence with \(r_j\to r_*\),
\eqref{returnr} gives \(r_{j+1}\to\mathcal F(r_*)\) and
\(r_{j+2}\to\mathcal F^{\circ 2}(r_*)\). Both limits are at most
\(r_*\). The first inequality gives \(r_*\ge g\). For
\(g<x<1/\sqrt2\),
\[
  \mathcal F^{\circ 2}(x)=
  \min\left\{\frac{1-x}{2x-1},\frac{2x-1}{1-x}\right\}>x .
\]
Thus \(r_*=g\). For any \(1/2<b<g\), choose \(c>g\) so close
that \(\mathcal F(c)>b\). All late values are below \(c\).
Once one of them exceeds \(b\), every subsequent value does
too, by \eqref{returnr} and monotonicity on the right branch.
This proves \eqref{phasegap}.
\end{proof}

There is a geometric reason for the choice of scalars. The
symmetric matrix
\begin{equation}\label{outermatrix}
 \mathsf M_J=\begin{pmatrix}
 -P/2&\sigma J/2&0\\
 \sigma J/2&P/2-n&\sqrt\phi/2\\
 0&\sqrt\phi/2&n-g_*
 \end{pmatrix}
 \quad\text{satisfies}\quad
 \det(X\mathbf1-\mathsf M_J)=X^3+g_*X^2-\mathcal I/8 .
\end{equation}
The missing linear term is the Kasner constraint. We will see
this matrix in the expansion tensor away from a passage.

\section{From a crossing to a tidal record}\label{sec:passage}

A zero of \(s\) is convenient for the equations but an observer need
not see a maximum of \(|X|\) there. We first locate the maximum and
then compute its curvature. Throughout this section the estimates are
uniform on compact subarcs of \(\sin\theta\ne0\).

\subsection{The observer's section}
Set \(\xi=s+\log|\tan(\theta/2)|\). Then
\[
   h=\tanh\xi,\quad
   \zeta=\sgn(\sin\theta)\sech\xi,\quad
   Y^{-1}=|\sin\theta|\cosh\xi .
\]
At late turns \(p=0\) the length \(|X|\) has a minimum: \(s\) is
then large in absolute value with the same sign as \(h\).
On the monotone segment between two such turns \(\xi=0\) occurs
exactly once and gives a strict maximum. In fact
\begin{equation}\label{axial}
 a=\Pi_{11}=\frac{ph}{2H-ph},\qquad
 \left.\frac{\dd a}{\dd\eta}\right|_{h=0}=\frac{p^2}{2H^2}.
\end{equation}
Thus each sufficiently late zero of \(s\) labels exactly one
passage for each of these observers.

There is room on both sides of the passage. Put
\[
  a_j=\tfrac14\log\Delta_{j-1},\qquad
  \sigma_j=\sgn p(T_j).
\]
On this monotone segment take the centers of the two windows at
\(s=-\sigma_j a_j,\ \sigma_j a_j\), respectively.
Both levels lie strictly between the turns since
\(\Delta=|\sinh s|\) at a turn and \(\Delta\) increases.
For any point on the monotone segment let \(\Delta_*\) be the minimum of
\(\Delta\) between that point and the zero. Then
\begin{equation}\label{frozen}
 2|H-H_j|\le v_j-|p|,\qquad
 0\le v_j^2-p^2\le v_j^2\frac{\sinh^2s}{\Delta_*^2}.
\end{equation}
Indeed \(|2H'|=J^2\le |p'|\), and \(|p|\) is largest at
the zero. On the incoming side \(E\ge v_j^2\), so use
\(p^2=E(1-\sinh^2s/\Delta^2)\). On the outgoing side,
\(E'=[(\omega R)^2]'\sinh^2 s\). Bounding \(\sinh^2 s\)
by its value at the endpoint gives
\(p^2\ge v_j^2-(\omega R_j)^2\sinh^2s\).

Since \(\Delta_*\ge e^{4a_j}\), between the two levels we have
\[
 \frac{|J|+\omega R\cosh s}{\sqrt E}\le 2 e^{-3a_j},\qquad
 \left|\frac{p}{p(T_j)}-1\right|\le e^{-6a_j},\qquad
 \left|\frac{H}{H_j}-1\right|\le\tfrac12 e^{-6a_j}.
\]
For bounded offsets \(|s|\le C_1\) the relative changes are
\(O_{C_1}(\Delta_*^{-2})\), exponentially small in \(T_j\) whenever
the local lower bound for \(\Delta\) is exponentially large.

\subsection{Area and position from the tidal tensors}\label{sec:snapshot}
The full Weyl tensor has a simple dependence on the angle. Write \(W=\omega R\cosh s\), \(v=(p,J,0)^{\rm t}\)
and \(\varpi=h+i\zeta\), of modulus one. In the spatial frame
of Section~\ref{sec:geometry} we have
\begin{equation}\label{pencil}
 \begin{aligned}
  4\LL^2\WW&=\varpi\mathsf A(\varpi),\qquad
  \mathsf A(\varpi)=\mathsf B+\varpi(E\,{\rm Id}-3vv^{\rm t}),\\
  \mathsf B&=
  \begin{pmatrix}
  2Hp-2JW &2(H-n)J+2Wp&\sqrt\phi\,J\\
  2(H-n)J+2Wp&-2(H-n)p+2JW&-\sqrt\phi\,p\\
  \sqrt\phi\,J&-\sqrt\phi\,p&-2np
  \end{pmatrix}.
 \end{aligned}
\end{equation}
In particular both coefficients of this linear pencil are real
and independent of the angle. The common factor cancels in \(S\).

To verify \eqref{pencil}, substitute \(ny=-J\zeta,\ nz=p\zeta\)
in \eqref{brackets} and write
\[
 2\LL k=\begin{pmatrix}
 ph&Jh&0\\Jh&2n-ph&-\sqrt\phi\\0&-\sqrt\phi&2H-2n-ph
 \end{pmatrix}.
\]
For \(C_{ab}^c=\langle[e_a,e_b],e_c\rangle\) use
\(2\Gamma_{abc}=C_{ab}^c-C_{bc}^a+C_{ca}^b\). To differentiate
either \(k\) or \(\Gamma\), apply
\[
 \LL^2 e_3 F=(W-hJ)(\zeta\partial_h-h\partial_\zeta)(\LL F)
                      -\tfrac12 J\zeta\,\LL F .
\]
Indeed \(R\partial_x\varpi=-i(W-hJ)\varpi\) and
\(R\partial_x\log\LL=J\zeta/2\). In \eqref{weyl} collect the
terms in \(4\LL^2(\EE+i\BB)\) linear in \(h,\zeta\); they give
\(\varpi\mathsf B\), with the indicated choice of orientation.
Using \(4n(H-n)-\phi=E\) and \(h^2+\zeta^2=1\), the remaining
diagonal terms are
\((h^2-\zeta^2+2ih\zeta)(E-3p^2,E-3J^2,E)\);
the only remaining off-diagonal entry is \(-3pJ\varpi^2\)
in positions \(12,21\).

The third column already gives the direction of the wave momentum.
The following inversion works on every regular slice, even at a
turn or a pole. Use the orthonormal frame of the area normal
fixed in Sec.~\ref{sec:geometry}. By \eqref{pencil},
\[
 (\WW_{13},\WW_{23})=
     \frac{\sqrt\phi}{4\LL^2}\varpi(J,-p).
\]
Choose the phase \(z_0\) of either nonzero entry and put
\(U=\overline{z_0}\WW\). Thus \(z_0=\sigma\varpi\) for a sign
\(\sigma\), and \(U_{13},U_{23}\) are real. Read
\[
 f_*=\sqrt{U_{13}^2+U_{23}^2},\qquad
 (u_1,u_2)=\frac{(-U_{23},U_{13})}{f_*}
          =\frac{\sigma(p,J)}{\sqrt E}.
\]
To find the scale of the motion, set
\[
 \nu=\frac{E}{4\LL^2},\qquad
 (m,b_*,d_*,w_*)=\frac{1}{\sqrt E}(n,H-n,\sqrt\phi,W).
\]
The constraint is \(4mb_*=1+d_*^2\), and \(f_*=\nu d_*\).
In the second column of \(U\), resolve the first two entries
along and across \((u_1,u_2)\). Equation~\eqref{pencil} gives
\[
 \begin{aligned}
 r&=U_{33}=\nu(z_0-2mu_1),\\
 a&=u_2 U_{12}-u_1 U_{22}=\nu(2b_*-u_1 z_0),\\
 b&=u_1 U_{12}+u_2 U_{22}=2\nu(w_*-u_2 z_0).
 \end{aligned}
\]
Eliminating \(m,b_*\) gives
\begin{equation}\label{tidalscale}
 \nu z_0=\frac{ar+u_1 f_*^2}{a-u_1\bar r},\qquad
 2m(a-u_1\bar r)=\nu\big(d_*^2+|2mu_1-z_0|^2\big)>0.
\end{equation}
The twist keeps the denominator positive even where the magnetic
tide vanishes. Taking the modulus yields \(\nu\), hence
\(d_*,b_*,w_*\) and finally \(m=(1+d_*^2)/(4b_*)\).

The area and the angular position now follow by elementary operations.
Put \(h_0=\operatorname{Re}z_0\). By \eqref{hj},
\[
 \begin{aligned}
 \gamma&=\sqrt{w_*^2-u_2^2}=\omega R/\sqrt E,&
 Y&=(w_*-h_0 u_2)/\gamma,\\
 \sigma\cos\theta&=(u_2-h_0 w_*)/(\gamma Y),&
 \sigma\sin\theta&=\operatorname{Im}z_0/Y .
 \end{aligned}
\]
Indeed \(Y=\cosh s-h\sinh s\) and
\(Y\cos\theta=\sinh s-h\cosh s\). In particular the two readings
\begin{equation}\label{tidalcoordinates}
  \frac{4\nu d_*^2}{Y}=\frac{K^2}{R^4},\qquad
  (u_1+i u_2)\,\sigma e^{i\theta}
      =\frac{p+iJ}{\sqrt E}\,e^{i\theta}
\end{equation}
are independent of the sign choice. The first identity uses
\(\LL^2=R^4\phi/(K^2Y)\). The first reading increases from zero
to infinity. The second runs uniformly once around the unit
circle on each slice. The inverse change of coordinates takes
a logarithm followed by a rotation depending smoothly on
the area. These are global coordinates on the quotient by
the Killing fields.

Fix \(K\) and the period. We now know \(R,\sqrt E\) and
\(\sigma\sinh s=u_2/\gamma\). Thus the only ambiguity in
\(s,p,\theta\) is their simultaneous replacement by
\(-s,-p,\theta+\pi\) modulo a full turn. At displacement \(y-x\)
from the reading add \(\omega(y-x)\) to the angle.
The ambiguity cancels throughout \eqref{polar} and
\eqref{reconstruct}. Specifying \(Q_0\) therefore gives the
whole Cauchy record on this slice. Lemma~\ref{lem:virial}
and \eqref{connection} determine the spacetime once the two
initial connections are specified.

\subsection{Calibration at a length maximum}
Taking the quadratic trace of \eqref{pencil} gives
\begin{equation}\label{quadratictrace}
 \begin{aligned}
 8\LL^4\tr\WW^2&=\varpi^2(A_0+A_1\varpi+3E^2\varpi^2),\\
 A_0&=4(H^2+W^2)E-E^2-4nJ(HJ+Wp),\\
 A_1&=-6[(HE-nJ^2)p+WJE].
 \end{aligned}
\end{equation}
At a passage through \(h=0\) we have \(\varpi=i\zeta=\pm i\).
The electric
tide has an exact double eigenvalue:
\begin{align}
 4\LL^2\EE&=3v v^{\rm t}-E\,{\rm Id},\label{electric}\\
 4\zeta\LL^2\BB&=\mathsf B.\label{magnetic}
\end{align}
Here \(\LL k\) has first eigenvalue zero and \(23\) block
\[
 K_*=\begin{pmatrix}n&-\sqrt\phi/2\\-\sqrt\phi/2&H-n\end{pmatrix},
 \qquad \tr K_*=H,\qquad \det K_*=E/4 .
\]
Write its two eigenvalues as
\(\alpha,\beta=(H\pm\sqrt{H^2-E})/2\), with \(\alpha>\beta\).

In particular \(\LL^4|\EE|^2=3E^2/8\). At this maximum the axial
acceleration, intrinsic curvature and electric amplitude obey
\begin{equation}\label{peak}
  \frac{\dd a}{\dd\eta}=\frac{p^2}{2H^2},\qquad
  \CC=\sqrt{\frac23}\,\frac{|\EE|}{\Theta^2}
              =\frac{p^2+J^2}{2H^2}.
\end{equation}

The normal can even read the radial amplitude and its growth rate
from a single pair of tidal tensors. Set
\[
 \nu=-\EE_{33}=\frac{E}{4\LL^2},\qquad
 \mathsf P=\frac{\EE+\nu\,{\rm Id}}{3\nu},\qquad
 \mathsf M=\frac{\BB}{2\nu}.
\]
At \(h=0\) we have the exact relations
\begin{equation}\label{tidalamp}
 \Delta^{-2}=(\mathsf M\mathsf P\mathsf M-\mathsf P)_{22},
 \qquad
 \frac{\dd\log\Delta}{\dd T}=\mathsf P_{11}.
\end{equation}
Indeed \(\mathsf P=vv^{\rm t}/E\) projects onto the simple
electric eigendirection. In \((\mathsf Mv)_2=\zeta W\) the two
terms containing \(H-n\) cancel. The first reading is therefore
\((W^2-J^2)/E\), and the second is \(p^2/E\) by \eqref{amplprime}.
Both are independent of the units of curvature.

With the volume expansion known, the normal can also combine
the tidal strengths with the axial motion. Put \(A_*=\dd a/\dd\eta\).
By \eqref{peak}, \(\mathsf P_{11}=A_*/\CC\), and
\begin{equation}\label{lengthamp}
 \Delta^2=
 \begin{cases}
 (Y^2-1)\CC/(\CC-A_*),&Y\ne1,\\
 4\CC/\big[(3\RR+1)\CC-2\big],&Y=1 .
 \end{cases}
\end{equation}
Here the Killing length is normalized as in \eqref{polar}.
At the maximum \(Y=\cosh s\), so the first line follows from
\(2H^2(\CC-A_*)=J^2\). On the equator \(J=0\), and
\eqref{quadratictrace} gives
\((3\RR+1)\CC-2=2(\omega R/H)^2>0\).

The real part of \eqref{quadratictrace} gives a strict ordering
of the two tides. At \emph{every} point with \(h=0\),
\begin{equation}\label{magneticorder}
 8\LL^4|\BB|^2=A_0>3E^2=8\LL^4|\EE|^2 .
\end{equation}
The difference of the squared norms is \(-\operatorname{Re}\tr\WW^2\).
Thus the ordering persists under arbitrary boosts, even though the
ratio changes.

In fact the gap is larger than \((\phi+3\omega^2 R^2)E\).
Since \(A_0\) is unchanged by reversing \(p,J\) together,
we may take \(p\ge0\) in the following identity.
With \(d=2np-E\) and \(\delta=W-J\), completing squares gives
\begin{equation}\label{magneticgap}
 \begin{aligned}
 A_0-3E^2={}&(\phi+3\omega^2 R^2)E+(d-J\delta)^2+p^2\delta^2\\
            &+\frac{H-n+p}{n}(\phi E+d^2).
 \end{aligned}
\end{equation}
One needs only \(4n(H-n)=E+\phi\), \(E=p^2+J^2\) and
\(W^2-J^2=\omega^2R^2\). The last term is strictly positive.

The same inequality controls the curvature around the entire
spatial circle. Put \(\mathcal D(z)=A_0+A_1z+3E^2z^2\). For real \(u\),
\[
   \mathcal D(u)=\tfrac12\tr\mathsf A(u)^2\ge\phi E>0,
\]
just from the \(13\) and \(23\) entries. For nonreal \(z\) with
\(\mathcal D(z)\) real one has \(A_1=-6E^2\operatorname{Re}z\), hence
\(\mathcal D(z)=A_0-3E^2|z|^2\). By \eqref{magneticorder} this is
positive for \(|z|\le1\), since the coefficients are independent
of angle. Thus \(\mathcal D\) takes the closed unit disk into the plane
cut along the nonpositive real axis.

Consequently \(\tr\WW^2\) never vanishes, and \(S\) is defined
everywhere. On a circuit of the spatial circle \(\varpi\)
runs clockwise once around the unit circle, since
\(\partial_\theta\varpi=-iY\varpi\) and \(\zeta\) has the sign
of \(\sin\theta\). By \eqref{quadratictrace} the change in the
argument of \(\tr\WW^2\) is \(-4\pi\). Between consecutive poles
it is \(-2\pi\), since the principal argument of \(\mathcal D(\varpi)\)
vanishes at both ends. Thus each half of every slice contains
at least two points of equal electric and magnetic strength with a
magnetically dominated point between them. These comparisons
hold in every rest frame.

The real test also gives a quantitative lower bound all around
the circle. Write \(A=A_0,\ B=A_1,\ C=3E^2\) for the coefficients
of \(\mathcal D\). On \(|z|=1\), putting \(x=\operatorname{Re}z\),
\[
 \begin{aligned}
 |\mathcal D(z)|^2
 &=\big[(A+C)x+B\big]^2+(A-C)^2(1-x^2)\\
 &=\frac{(A-C)^2}{A}\,\mathcal D\!\left(\frac{2Ax+B}{A-C}\right).
 \end{aligned}
\]
Since \(d^2/(C+d)\) increases with \(d>0\), we may replace
\(A-C\) in the prefactor by any smaller positive number \(bE\).
Using \eqref{magneticgap} and the real test gives
\begin{equation}\label{invariantlower}
  8\LL^4|\tr\WW^2|
   \ \ge\ bE\sqrt{\frac{\phi}{3E+b}},
   \qquad 0<b\le\phi+3\omega^2R^2.
\end{equation}

Two calibrations now follow. The normal can use the ratio
\eqref{ratio}. An observer passing through the same event can
use a scalar reading that is independent of the frame,
\begin{equation}\label{scalar}
 \AAc=-\frac{\operatorname{Re}\tr\WW^2}{|\operatorname{Im}\tr\WW^2|},
 \qquad
 \mathfrak a(q)=\frac{(q-q^{-1})^2}{3(q+q^{-1})},\qquad
 q_{\rm sc}=\mathfrak a^{-1}(\max\{0,\AAc\}),\quad q\ge1 ,
\end{equation}
with value \(+\infty\) for a vanishing denominator. The imaginary
part of \eqref{quadratictrace} gives
\begin{equation}\label{mixed}
 \LL^4\operatorname{Im}\tr\WW^2
    =-\zeta A_1/8=\frac{3\zeta}{4}\big[(HE-nJ^2)p+JWE\big].
\end{equation}

Put \(\rho=H/\sqrt E\), \(\rho_j=H_j/v_j\),
\(q=1/r_j\) and \(\epsilon_j=e^{-6a_j}\). At the length maximum
for \(\epsilon_j\le1/8\) we have
\begin{align}
 |\RR-\mathfrak r(q)|&\le 28\rho_j^2\epsilon_j,\label{ratiocalc}\\
 |\AAc-\mathfrak a(q)|&\le 20\rho_j\epsilon_j .\label{acal}
\end{align}
Indeed \(J^2\le W^2\le E\epsilon_j\).
Together with \eqref{frozen} this gives
\(|\rho/\rho_j-1|\le3\epsilon_j\). From the two coefficients
in \eqref{quadratictrace},
\[
 \left|\RR-\frac{4\rho^2-1}{3}\right|\le4\rho^2\epsilon_j,\qquad
 \left|b_1-1\right|\le3\epsilon_j,\qquad
 b_1=\frac{|A_1|}{6HE^{3/2}} .
\]
The first estimate gives \(|(3\RR+1)\CC-2|\le6\epsilon_j\).
Since \(0\le1-A_*/\CC=J^2/E\le\epsilon_j\), it follows that
\begin{equation}\label{peakcheck}
 \big|(3\RR+1)A_*-2\big|\le8\epsilon_j .
\end{equation}
For the second estimate use
\(0\le\sqrt E-|p|\le\epsilon_j\sqrt E\) and \(n<H\).
In particular the denominator in \eqref{scalar} is nonzero.
As \(\AAc=(\RR-1)/(2\rho b_1)\), it differs from
\(2(\rho-\rho^{-1})/3\) by at most \(8\rho\epsilon_j\).
Substitute \(2\rho_j=q+q^{-1}\) in these two estimates to obtain
\eqref{ratiocalc} and \eqref{acal}. For bounded \(|s|\) the
same calculation takes \(\epsilon_j=\cosh^2s/\Delta_*^2\).
The twist affects the axes of the tidal tensors but drops out
of the leading readings.

Both inversions remain accurate even for a weak passage. For the
normal reading and the scalar reading respectively put
\[
 \bar\rho=\tfrac12\sqrt{1+3\RR}
 \quad\text{or}\quad
 \bar\rho=\tfrac14\big(3\AAc+\sqrt{9\AAc^2+16}\big),
 \qquad \bar q=\bar\rho+\sqrt{\bar\rho^2-1}.
\]
By \eqref{magneticorder}, \(\bar\rho>1\). These give exactly
\(\widehat q\) and \(q_{\rm sc}\). The functions to invert
are \((4\rho^2-1)/3\) and \(2(\rho-1/\rho)/3\). Factoring
their differences gives
\begin{equation}\label{relativeq}
 |\bar\rho/\rho_j-1|\le30\epsilon_j,\qquad
 |\bar q/q-1|\le68\sqrt{\epsilon_j}.
\end{equation}
For the second bound write
\(\bar q=2\bar\rho\,A(\bar\rho)\), where
\(A(x)=(1+\sqrt{1-x^{-2}})/2\). For \(x,y\ge1\),
\[
 |A(x)-A(y)|^2\le\tfrac12|x^{-1}-y^{-1}|.
\]
Thus \(|A(\bar\rho)-A(\rho_j)|\le4\sqrt{\epsilon_j}\).
Use \(A\le1\) and \(\rho_j\le q\) in the product.

The full tidal matrix gives a sharper estimate at \emph{any}
point of the sweep. From \(m+b_*=\rho\) in Sec.~\ref{sec:snapshot}
we know \(q_{\rm loc}=\rho+\sqrt{\rho^2-1}=\sqrt{\alpha/\beta}\).
Put \(\delta_*=\cosh s/\Delta_*\). For \(\delta_*<1\),
\begin{equation}\label{transverseloss}
 2\left|\log\frac{q_{\rm loc}}q\right|
   \le\left|\log\frac E{v_j^2}\right|
   \le-\log(1-\delta_*^2).
\end{equation}
There is no loss near \(q=1\). Indeed the transverse rates
\(\alpha,\beta\) both decrease. Differentiating their quadratic
equation gives
\[
 (\alpha',\beta')=-\frac{J^2}{2(\alpha-\beta)}
                    (\alpha-n,n-\beta),\qquad \beta<n<\alpha .
\]
Thus \(|\alpha-\alpha_j|+|\beta-\beta_j|=|H-H_j|\).
The same argument for the logarithms gives the first inequality,
since \(4\alpha\beta=E\) and \(q_{\rm loc}=q\) at the zero.
For the second use \eqref{frozen} and \(J^2\le\delta_*^2 E\)
to bound \(p^2+J^2\) between
\((1-\delta_*^2)v_j^2\) and \(v_j^2+\delta_*^2 E\).

\subsection{The ends of the passage}\label{sec:ends}

The two windows admit a common calibration even when the
incoming Kasner parameter is arbitrarily large. The useful
curvature scale in this limit is \(H\sqrt E/\LL^2\). Put
\[
 m=\bar\rho^{-1},\qquad A=A(\bar\rho),\qquad B=1-A,\qquad
 \tau=\sigma_j\varpi,\qquad y=m\operatorname{Re}\tau/2 ,
\]
where \(\bar\rho\) is either peak reading or \(\rho_j\) itself.
Throughout the passage, in the principal directions of \(K_*\),
\begin{align}
 \LL k/H&=\diag(y,A-y,B-y)+O(e^{-3a_j}),\notag\\
 \mathsf T:=\frac{4\LL^2\WW}{H\sqrt E}
   &=\tau\diag\big(2(1-m\tau),m\tau-2B,m\tau-2A\big)
                          +O(e^{-3a_j}).\label{pairspectrum}
\end{align}
Both errors are uniform even at the poles.

Indeed, in these units \eqref{matrix} and \eqref{pencil} are
polynomials in the bounded entries of \(K_*/H\), the phase and
\[
  \sqrt E/H,\qquad p/\sqrt E,\qquad J/\sqrt E,\qquad W/H .
\]
By \eqref{frozen} and \eqref{relativeq} these four numbers may be
replaced by \(m,\sigma_j,0,0\) to the stated accuracy.
The eigenvalues of \(K_*/H\) are \(A(\rho),1-A(\rho)\).
Since \(|\rho^{-1}-m|\le66\epsilon_j\), changing them to \(A,B\)
costs at most \(6\sqrt{\epsilon_j}\) in operator norm.
The transverse block of \(\mathsf T\) then reads
\(\tau[m\tau\,{\rm Id}+2(K_*/H-{\rm Id})]\) with the new
eigenvalues. This proves \eqref{pairspectrum} without estimating
a change of eigenvectors.

At the two window centers \(\tau=\mp1+O_\delta(e^{-a_j})\)
for \(|\sin\theta|\ge\delta>0\), by \eqref{hj}.
The trace of \(\LL k/H\) is bounded below by \(1/2\).
Dividing by it gives the three Kasner exponents, up to
\(O_\delta(e^{-a_j})\), by normalizing each row to sum one:
\[
  \begin{array}{c|rrr}
    &1&2&3\\ \hline
    -&-\bar q&\bar q^2+\bar q&1+\bar q\\
    +& \bar q&\bar q^2-\bar q&1-\bar q .
  \end{array}
\]
The eigenvalues here and below are matched with multiplicity.
Indeed, if \(MU=U\diag(\mu_j)\) with \(U\) real orthogonal and
\(D=\diag(b_i)\), then
\[
 \|M-D\|_F^2=\|(M-D)U\|_F^2
             =\sum_{i,j}U_{ij}^2(\mu_j-b_i)^2.
\]
The squares form a doubly stochastic matrix. Some permutation
in its convex decomposition costs at most this average.

For the tide set \(\tau=\sigma=\mp1\) in the diagonal model.
With \(d=1-\sigma m\) the traces of its square and cube are
\(4d(1+d)\) and \(-12md^2\), respectively. The model is real.
Write \(q_-=\bar q,\ q_+=\bar q-1\). The quadratic curvature
in expansion units remains regular even as the model becomes
flat. Indeed \(\LL\Theta/H=(1+d)/2+O_\delta(e^{-a_j})\), so
\begin{equation}\label{windowpower}
 \frac{I_{2,\pm}}{\Theta_\pm^4}
   =\frac{4m^2d}{(1+d)^3}+O_\delta(e^{-a_j})
   =\frac8{27}\sk(q_\pm)+O_\delta(e^{-a_j}).
\end{equation}

The speciality index divides by a vanishing trace at the flat
limit. Let \(\varepsilon=O_\delta(e^{-a_j})\) bound the Frobenius
error of \(\mathsf T\) from the diagonal model at either center.
If \(\varepsilon\le\sqrt d/3\), then
\begin{equation}\label{windowread}
    S_\pm=\sk(q_\pm)+O(\varepsilon+\varepsilon^2/d),\qquad
    \RR_\pm=O(\varepsilon^2/d).
\end{equation}
To see this, put \(b^2=4d(1+d)\), the squared Frobenius norm
of the real model. The errors in the quadratic and cubic traces
are at most \(3b\varepsilon\) and \(7b^2\varepsilon\) by expanding the two
powers. Thus the real part of the quadratic trace stays above
\(b^2/2\), while the squared magnetic norm is at most \(\varepsilon^2\).
For \(S\), the key gain is that the model cubic trace has
modulus at most \(b^4\). Changing the square of this trace
in the numerator costs \(O(b^6\varepsilon+b^4\varepsilon^2)\) before division.
Changing the denominator costs a relative \(O(\varepsilon/b)\)
on a model value of size \(O(b^2)\). This gives \eqref{windowread}.

On arrival \(d\ge1\) for \emph{all} \(\bar q>1\). On departure
\(d=(\bar q-1)^2/(1+\bar q^2)\), so any fixed lower bound
\(\bar q\ge1+\nu\), \(\nu>0\), gives the same orders
\(O_\delta(e^{-a_j})\) and \(O_\delta(e^{-2a_j})\), with
constants also depending on \(\nu\).

Put \(q=1/r_j\) and \(\kappa=v_j/(2H_j)=q/(1+q^2)\).
At the same time \eqref{matrix} gives
\[
 \CC=\frac{E \zeta^2}{2(H-ph/2)^2},\qquad
 \dd\eta=(H-ph/2)\,\frac{\dd s}{p}.
\]
Write \(\ell(\theta)=\log|\tan(\theta/2)|\). On a causal
curve with \(|\sin\theta|\ge\delta>0\) the angular displacement
is at most \(\int\omega R\,\dd\lambda\). Since
\(\omega R\le 2e^{-3a_j}|p|\) by \eqref{frozen} and
\(\ell'=1/\sin\theta\), any two points in the window satisfy
\[
  |\ell(\theta_2)-\ell(\theta_1)|
       \le 2e^{-3a_j}|s_2-s_1|/\delta .
\]
Thus \(\sigma_j\xi=\sigma_j(s+\ell)\) increases strictly from
a negative to a positive value for large \(j\).
Every such curve crosses the surface \(a=0\) exactly once.
This is a maximum of \(|X|\) along the normal through the
event. On the moving curve one can use the scalar reading there.

To compute the integral first take a normal. Set
\(x_*=\sigma_j h\), so \(x_*'=|p|\zeta^2\). Its endpoint
values differ from \(-1,1\) by at most \(2e^{-a_j}/\delta\)
by \eqref{hj}. Now \eqref{frozen} gives
\(\big|E/|p|-v_j\big|\le2\epsilon_jv_j\) and
\(|(2H-ph)-(2H_j-v_jx_*)|\le2\epsilon_j H_j\). Hence
\[
 \CC\,\dd\eta=\left(\frac{v_j}{2H_j-v_jx_*}
                    +O(\epsilon_j)\right)\dd x_* .
\]
Integrating and using \(2H_j/v_j=q+1/q\) gives
\begin{equation}\label{integral}
 \int_-^+\CC\,\dd\eta
   =\log\frac{q^2+q+1}{q^2-q+1}+O_\delta(e^{-a_j}).
\end{equation}

Motion has a particularly simple effect on the integral.
In the angular displacement coordinate the density is
\[
  \CC\,\frac{\dd\eta}{\dd\lambda}
   =\frac{4E}{(2H-p)e^{2\xi}+4H+(2H+p)e^{-2\xi}} .
\]
All three coefficients in the denominator are positive.
Changing \(\ell\) by at most \(d\) throughout the window
therefore multiplies the integral by a factor between
\(e^{-2d}\) and \(e^{2d}\). For a causal curve compare with
the normal at entry, taking \(d=4a_j e^{-3a_j}/\delta\).
This proves \eqref{integral} with the same error on the curve,
even at corners. More generally the error is \(o(1)\) for
any continuous path whose angle tends to a nonpolar limit,
irrespective of its total variation.

Equation~\eqref{integral} also holds with \(\bar q\) from either reading,
including a reading on another curve in this passage. Indeed the
logarithm is \(\log(2+\rho_j^{-1})-\log(2-\rho_j^{-1})\).
The change is at most \(2|\bar\rho^{-1}-\rho_j^{-1}|\le60\epsilon_j\).

\subsection{A local metric through the entire passage}

One can see both Kasner ends and the transition between them in a
single family of metrics. The twist turns the transverse frame.
Following this rotation gives a direct comparison, even for
nearly equal transverse expansion rates.

Choose a center \(c\) and set \(\Omega=H_c/\LL_c\), so
\(\Theta_c/\Omega\in[1/2,3/2]\), with equality to one at the
maximum. On the cover add the primitives of \(A^a(\lambda_c,x)\)
to the orbit coordinates, removing the connection on that slice.
Translate the center to the origin and put
\begin{equation}\label{boxes}
 \begin{aligned}
 u&=H_c(\lambda-\lambda_c),& X_3&=H_c(x-x_c)/R_c,\\
 X_1&=\Omega\sqrt{Y_c}(\xi^1+Q_c\xi^2),&
 X_2&=\Omega R_c\,\xi^2/\sqrt{Y_c}.
 \end{aligned}
\end{equation}
Every fixed box is available at sufficiently late times.
In fact \((\lambda_c-\lambda_0)H_c\to\infty\) at arbitrary
centers. From the incoming window to the zero \(s=0\) one has
\(|p|\le v_j\), so \((\lambda_j-\lambda_0)v_j\ge a_j\)
at its time \(\lambda_j\). Until the next zero \(H_c\ge H_{j+1}\ge H_j/3\) by
\eqref{returnH} and \(v_i<H_i\). Here \(\lambda_0\) can be
any fixed earlier slice.

The box also embeds in the period quotient. Indeed \(R_c/H_c\to0\) by \eqref{amplitude}; points
identified by a period must first have the same \(x\). Then the
primitives cancel. Since \(\LL=R^2\sqrt\phi/(K\sqrt Y)\),
\(\sqrt\phi\le H\) and \(R/Y\le 2W/\omega=O(H)\) at late times,
\[
 (\Omega\sqrt{Y_c})^{-1}=O(R_c H_c),\qquad
 \sqrt{Y_c}/(\Omega R_c)=O(R_c).
\]
The shear \(Q_c\) is bounded. Thus the orbit displacement tends
uniformly to zero, which suffices for any fixed period lattice.

Take any \(h_0^2+z_0^2=1\) and let \(P_*\) have magnitude
\(\sqrt{E_c}/H_c\) and the sign of \(p_c\) (either sign at zero).
Write
\[
 B_0=\frac1{H_c}
 \begin{pmatrix} n_c&-\sqrt{\phi_c}/2\\
             -\sqrt{\phi_c}/2&H_c-n_c\end{pmatrix},\quad
 F_*=\cosh(P_*u)+h_0\sinh(P_*u),\quad
 \dd X=\binom{\dd X_2}{\dd X_3}.
\]
On every fixed box, for each fixed \(m\), we claim
\begin{align}
 \Omega^2g&=g_*+O_{C^m}(\epsilon),\qquad
 \epsilon=W_c/H_c+|h_c-h_0|+|\zeta_c-z_0|, \label{comparison}\\
 g_*&=-e^{-2u}F_*\,\dd u^2+
 \frac{(\dd X_1+P_*z_0 X_3\,\dd X_2)^2}{F_*}
 +F_*\,\dd X^{\rm t}e^{-2uB_0}\dd X .\notag
\end{align}
The bound holds for late centers and sufficiently small \(\epsilon\),
with constants depending only on the box and \(m\).

Here is a derivation. In this calculation divide
\(n,H,p,J,W,\sqrt\phi\) by \(H_c\), writing \(D_*\) for the last
quotient. With dots denoting \(\partial_u\), the equations are
\[
 \begin{aligned}
 \dot n&=-D_*^2/2,& \dot H&=-J^2/2,&
 \dot D_*&=(2n-H)D_*,\\
 \dot p&=-JW,& \dot J&=pW-nJ,& \dot W&=pJ-nW,\\
 \dot h&=p\zeta^2,&\dot\zeta&=-p\zeta h .
 \end{aligned}
\]
Of these fields only \(h,\zeta\) depend on \(X_3\), with
\(\partial_3(h,\zeta)=\varrho(W-hJ)(\zeta,-h)\), where \(\varrho=R_c/R\).
Let \(e\) be the orthonormal coframe of \(\Omega^2g\) from
\eqref{metric}, taking the time form positive on \(\partial_u\).
Set \(y=ph/2,\ a_*=J\zeta/2\). Differentiating the coefficients gives
\[
 \begin{aligned}
 \dot e&=\big((y-H)e^0,\ -ye^1-Jh e^2,\
            (y-n)e^2+D_* e^3,\ (y+n-H)e^3\big),\\
 \partial_3 e&=\varrho\big(a_*e^0,\ -a_*e^1+p\zeta e^2-b_*\zeta e^3,\
                                  a_*e^2,\ a_*e^3\big),\\
 \dot\varrho&=n\varrho,\qquad
 \dot b_*=pD_*-(2n-H)b_*,\qquad (\varrho,b_*)|_{u=0}=(1,0).
 \end{aligned}
\]
Indeed \(A^2\) after the slice change is independent of \(x\).
The cosine coefficient of \(A^1\) is
\(\int_{\lambda_c}^\lambda p\phi\,\dd\lambda/(K\omega)\) in
original units; its derivative in \(x\) gives the term in \(b_*\),
where \(b_*=\int_0^u pD_*^2\,\dd u/D_*(u)\) in scaled units.

At the origin change \(J,W\) to zero, \(p\) to \(P_*\) and
\((h,\zeta)\) to \((h_0,z_0)\). This costs \(O(\epsilon)\), since
\(|P_*-p|\le |J|\), and preserves \(4n(H-n)=p^2+J^2+D_*^2\).
In this solution \(H=1,\ p=P_*\), \(2y=\dot F_*/F_*\) and
\(\zeta=z_0/F_*\). The coframe starts as the identity at the
origin. Along \(u=0\) only \(e^1\) changes, to
\(\dd X_1+P_*z_0 X_3\,\dd X_2\). For the transverse pair write
\((e^2,e^3)^{\rm t}=\sqrt{F_*}L\,\dd X\). Then
\[
 \dot L=(A-B)L,\quad L(0)={\rm Id},\qquad
 B=\begin{pmatrix}n&-D_*/2\\-D_*/2&1-n\end{pmatrix},
 \qquad A=\begin{pmatrix}0&D_*/2\\-D_*/2&0\end{pmatrix}.
\]
The key identity is \(\dot B=[A,B]\). If
\(\dot O=AO,\ O(0)={\rm Id}\), then \(B=OB_0O^{\rm t}\) and
\(L=O e^{-uB_0}\). The rotation drops out of \(L^{\rm t}L\).
This gives exactly \(g_*\). The spatial equation holds throughout:
\(L\) is upper triangular, \(\varrho L_{11}=1\) and
\(b_*=P_* L_{12}/L_{22}\) by differentiation.

The model fields are uniformly bounded on any given box:
\(0\le B\le{\rm Id}\), \(|P_*|\le1\), and \(F_*\) lies between
\(e^{-|u|}\) and \(e^{|u|}\). Both derivative systems are
polynomial. Apply Gronwall first along \(u=0\), then in time at
fixed \(X_3\), up to a first discrepancy of one. For small enough
\(\epsilon\) the discrepancy stays \(O(\epsilon)\), preventing
such an exit. Every mixed derivative is again a polynomial of the same
fields. This proves \eqref{comparison}.

\subsection{The spacetime at a passage}\label{sec:passagemetric}

One measurement fixes the rates for \emph{all} the boxes
between the two windows. At any center in this range, keep the
principal directions of \(B_0\) and use
\begin{equation}\label{onepeak}
 \bar P=\sigma_j/\bar\rho,\qquad
 \bar\alpha=A(\bar\rho),\qquad \bar\beta=1-\bar\alpha
\end{equation}
as speed and transverse eigenvalues in \eqref{comparison}.
Here \(\bar\rho\) may come from either reading or equal \(\rho_j\).
With \(h_0=h_c,\ z_0=\zeta_c\) the resulting error on each
fixed box is \(O_{C^m}(e^{-3a_j})\), uniformly over this
growing range of centers.

Indeed \(P_*=\sigma_j/\rho_c\), and the eigenvalues of \(B_0\)
are \(A(\rho_c),1-A(\rho_c)\). We have
\[
 |\bar P-P_*|\le66\epsilon_j,\qquad
 |\bar\alpha-A(\rho_c)|\le6\sqrt{\epsilon_j}
\]
by \eqref{relativeq} and \(|\rho_c/\rho_j-1|\le3\epsilon_j\).
In the same principal directions the change of the matrix has
operator norm \(|\bar\alpha-A(\rho_c)|\), regardless of the
separation of its eigenvalues. The new data still satisfy the
constraint. The preceding polynomial comparison gives the claim.
At the two ends replace \(h_0,z_0\) by \(\sgn s_c,0\). This
costs \(O_{\delta,C^m}(e^{-a_j})\) since
\(|\sin\theta|\,|\zeta|\le4e^{-|s|}\) by \eqref{polar}.

To recognize the geometries, use \(\bar\rho=\rho_j\), so
\(\bar P=2\sigma_j\kappa\),
\(\bar\alpha=\alpha_0=q^2/(1+q^2)\) and
\(\bar\beta=\beta_0=1/(1+q^2)\).
Diagonalize by a constant rotation in the \(23\) plane. It
changes \(X_3\,\dd X_2\) by an exact form, absorbed by a
quadratic shift in \(X_1\). At the windows \(F_*=e^{h_0\bar P u}\);
the result is Kasner with the indicated exponents. At the
maximum \(h_0=0,\ z_0=\pm1\). Reflect \(X_1\) if necessary.
The spatial bracket is \([e_2,e_3]=2\kappa e_1\) at \(u=0\).
Thus with
\(\sigma^1=\dd X_1+2\kappa X_3\,\dd X_2\),
\(\sigma^2=\dd X_2,\ \sigma^3=\dd X_3\), the comparison metric
there is the Taub vacuum metric of Bianchi type II
\cite{Taub,Bini}:
\begin{equation}\label{taub}
 \begin{gathered}
  g_q=-V^2\,\dd u^2+\sum_i a_i^2(\sigma^i)^2,\qquad V=a_1a_2a_3,\\
  a_1=(\cosh 2\kappa u)^{-1/2},\quad
  a_2=e^{-\alpha_0 u}/a_1,\qquad a_3=e^{-\beta_0 u}/a_1 .
 \end{gathered}
\end{equation}
Here \(u\) increases to the past, with the maximum at zero.
For a direct check put \(b_i=\log a_i\). In the orthonormal frame
the spatial Ricci tensor times \(V^2\) is
\(2\kappa^2 a_1^4\diag(1,-1,-1)\). The vacuum evolution equations
are \(b_i''=-V^2\,{}^{(3)}\!\Ric_{ii}\), with primes in \(u\);
the Hamiltonian constraint follows from
\(\alpha_0\beta_0=\kappa^2\), and the momentum constraint from
diagonality. The two limits of the normalized logarithmic slopes
as \(u\to\mp\infty\) are precisely the two triples found above.

The three boxes have the same incoming parameter, even when
their centers become widely separated in expansion units.

\subsection{A curvature test for inhomogeneity}
The radial equations also give a local estimate of how much
time is left on a normal. Put \(B_*=\LL/H\). Then
\begin{equation}\label{properbracket}
  \tfrac23 B_*\le\Delta\tau\le\tfrac83 B_* .
\end{equation}
Indeed \(\LL=R^2\sqrt{\phi/Y}/K\), \(\sqrt\phi\le H\)
and \(\omega R/Y\le 2W\le2(\omega R+H)\), so \(B_*\to0\)
uniformly. By \eqref{energy} and \eqref{reconstruct},
\[
 -B_*'/\LL=1-\frac{ph}{2H}-\frac{J^2}{2H^2}
 \in[3/8,3/2].
\]
For the lower bound use \(J^2\le H^2-p^2\) and complete the
square in \(|p|/H\). Integration gives \eqref{properbracket}.
Even on a moving causal curve the time left is at most \(\sqrt2\)
times the upper bound at the equator, since
\(Y^{-1}\le2\cosh s\).

The two Kasner windows give a direct test of the alternative
\eqref{phasegap}. Put \(I_\pm=I_{2,\pm}/\Theta_\pm^4\), and read
\(\RR\) at the intervening maximum. The three labels can be
chosen independently on any closed arc away from the poles.
If \(r_j\to g\), then
\[
 (I_-,I_+,\RR)\longrightarrow(1/4,1/4,4/3).
\]
Otherwise there is a common subsequence along which
\begin{equation}\label{centergap}
 (I_-,I_+,\RR)\longrightarrow (a,b,c),\qquad
 a\ge\frac{76+12\sqrt2}{343},\quad
 b\le\frac{76-12\sqrt2}{343},\quad c\le\frac76 .
\end{equation}
Even the flat departure \(b=0\) can be included, since
\eqref{windowpower} involves no division by a Weyl invariant.

Indeed, take \(r_j\) approaching its upper limit. Then
\(q=1/r_j\to q_*\), with \(q_*=1/g\) in the first case and
\(1\le q_*\le\sqrt2\) in the second. By \eqref{windowpower}
and \eqref{ratiocalc} the three limits are
\[
 \frac8{27}\sk(q_*),\qquad \frac8{27}\sk(q_*-1),
 \qquad \mathfrak r(q_*).
\]
On \([1,\sqrt2]\) the first decreases and the other two increase.
Evaluation at the upper endpoint gives \eqref{centergap}.
The incoming windows on this sequence thus stay away from flatness.
By \eqref{windowread}, \(\RR_-\to0\) on the full record.
At the maxima \(\RR>1\) by \eqref{magneticorder}, and along
the chosen sequence \eqref{mixed} gives
\[
 \frac{|\operatorname{Im}\tr\WW^2|}{\Theta^4}
 \longrightarrow \frac{6}{(q_*+q_*^{-1})^3}\ge\frac{6}{5\sqrt5},
\]
with lower bound \(4\sqrt2/9\) in the second case.
Here \(\Theta B_*=1\). By \eqref{properbracket}, for every
\(c<32/(135\sqrt5)\), arbitrarily late maxima have
\(
 |\operatorname{Im}\tr\WW^2|>c\,\Delta\tau^{-4}.
\)

Write \(U_0+iV_0=\tr\WW^2\). There are two exceptional labels,
\(\theta=0,\pi\). At either one \(\zeta=0,\ h=\mp1\) for all
time. These normals are geodesics since
\(\partial_x\log N=-f_x/2=0\). Both spatial brackets and the
spatial derivatives of the components of \(k\) vanish there:
in \eqref{reconstruct} one has \(h_x=0\). Thus
\(\BB=0\) by \eqref{weyl}. In particular \(V_0=0\), and \(S\)
lies in \([0,1]\). Neither cut is ever crossed.

The two real curvature scalars can vanish in turn as we move
round a slice. How small can they be together?
First take \(b=\phi\) in \eqref{invariantlower}.
Since \((\omega R/Y)^2\le4W^2\le4(1+\Delta^{-2})E\),
\begin{equation}\label{uniformtrace}
 |\tr\WW^2|\ \ge\
 \frac{K^4\omega^2}
 {32R^6(1+\Delta^{-2})\sqrt{\phi(3E+\phi)}}
 \ \ge\ \frac{K^4\omega^2}{64R^6 H^2}
 \qquad(\Delta^2\ge3).
\end{equation}
We used \(\sqrt{\phi(3E+\phi)}\le(3E+2\phi)/2\le3H^2/2\).
By Lemma~\ref{lem:virial} the lower bound grows at least as
\(T^2/R^6\). It applies also to \(|\EE|^2+|\BB|^2\) in every
rest frame. At either pole the total power on the normal is
\(U_0>0\), so \(U_0\to\infty\) there.

The same test controls the rate measured by the observer's
own clock. For \(r=\omega R\) take the full \(b=\phi+3r^2\)
in \eqref{invariantlower}. Since \(E=r^2\Delta^2\), we have
\(3E+b\le b(1+\Delta^2)\). Thus
\[
 (1+\Delta^2)\big(8\LL^4|\tr\WW^2|\big)^2\ge bE^2\phi .
\]
Now \(b^2\ge12r^2\phi\), so \(b^{3/2}\ge6r^2\sqrt\phi\).
Raising the last display to the power \(3/2\) leaves exactly
the factor \(\phi^2\) needed to cancel the twist energy in
\(\LL^4=R^8\phi^2/(K^4Y^2)\). By \eqref{properbracket} and
\(Y^{-1}\le 2\sqrt{1+\Delta^2}\), on every slice
\begin{equation}\label{propergrowth}
 \frac{(H\Delta\tau)^8|\tr\WW^2|^3}{K^4\omega^8}
 \ \ge\ \frac{\Delta^6}{4\cdot3^7(1+\Delta^2)^{5/2}} .
\end{equation}
The right hand side grows linearly in \(\Delta\). Together with
\eqref{amplitude} this gives \eqref{uniformblowup}, including
uniformity in the initial data.

We next ask where the two real scalars distinguish the time
and space directions. Fix any slice and write \(z=\varpi\),
\(\rho=(8\LL^4)^{-1}\) and \(r=\omega R\). Both derivatives in
\eqref{quadratictrace} reduce to cubics in \(z\) with
real coefficients. With \(\mathcal D=A+Bz+Cz^2\) as before,
\[
 \partial_\lambda(U_0+iV_0)=\rho z^2 L(z),\qquad
 r\,\partial_\theta(U_0+iV_0)=-i\rho z^2 M(z),
\]
where
\[
\begin{aligned}
 L(z)&=(4H-2pz)\mathcal D+
     \tfrac p2(1-z^2)\mathcal D_z+\dot{\mathcal D},\\
 M(z)&=2(W-Jz)\mathcal D+
          [Wz-\tfrac J2(1+z^2)]\mathcal D_z .
\end{aligned}
\]
Here the dot differentiates only the coefficients. Indeed
\(z'=p(1-z^2)/2\), \(r\partial_\theta z=-i(W-Jh)z\),
\((\log\LL)'=-H+ph/2\) and \(r\partial_\theta\log\LL=J\zeta/2\).
In particular
\begin{equation}\label{polarwedge}
 r\,\frac{\partial(U_0,V_0)}{\partial(\lambda,\theta)}
   =-\rho^2\operatorname{Re}\big(L(z)\overline{M(z)}\big).
\end{equation}
After multiplication by \(2z^3\) the real part on the right is
\(z^3[L(z)M(1/z)+L(1/z)M(z)]\), a polynomial of degree at most
six. Since \(z\) runs once round the circle, it suffices to
find one point of full rank on the given slice.

We can always use a pole. By symmetry under
\((p,J,z)\mapsto(-p,-J,-z)\) take \(p\ge0\) and test \(z=-1\).
Put \(b=H-n>0\) and \(k=HE-nJ^2=bE+np^2\).
Then \(M(-1)=(W+J)(2A-3B+4C)\). For \(J\ge0\) we have
\(B\le0\). For \(J<0\) use \(4Hk\ge E^2\) to obtain
\[
\begin{aligned}
 2A-3B+4C
   &=(8H+18p)k+8EW^2+10E^2+(18E-8np)JW\\
   &\ge E(12E+8W^2+18JW)\ge \tfrac{15}{8} E^2 .
\end{aligned}
\]
Thus \(M(-1)>0\). For the time derivative use
\[
 \dot A=6(EJpW-kJ^2-2EnW^2),\qquad
 \dot B=6W[(k+4En)J-EpW],
\]
and \(\dot C=-12nEJ^2\). Substitution and completion of one square give
\[
\begin{aligned}
 L(-1)={}&E[16b^2(H+n)+4n\phi]\\
 &+n\big\{4W^2p^2+[2WJ-(4H+\tfrac72p)p]^2
                  +p^2(4Hp+\tfrac{23}4p^2+6E)\big\}\\
 &+E\big\{b(32Hp+18p^2)+9(b+p)(W+J)^2\\
 &\hspace{37mm}+(7b+5p)(W^2-J^2)+(2b+4p)p^2\big\}>0 .
\end{aligned}
\]
This proves the six-point bound. At a turn both poles give
full rank. The set of full rank is open by continuity and
dense by the slice bound.

Even the \emph{shape} along a pole keeps changing. Take any zero
of \(s\) with \(p>0\) and write \(I=\tr\mathsf A^2/2,\ D_3=\det\mathsf A\) at
\(\theta=0\), so \(S=27D_3^2/(4I^3)\).
Here \(S<1\): equality for a real symmetric trace-free matrix
would give a repeated root, hence \(\mathsf A^2\) in the span
of \(\mathsf A\) and the identity. But \(\mathsf A_{13}=0\)
while \((\mathsf A^2)_{13}=-2W\sqrt\phi\,p^2\ne0\).
At this zero \eqref{pencil} gives
\[
 \begin{aligned}
 I/p^2&=4H^2+6Hp+2p^2+4W^2,& I'/p^2&=6W^2(p-2n),\\
 D_3/p^3&=4[p(H+p)^2+W^2(2n+p)],&
 D_3'/p^3&=12W^2(p^2-2Hn).
 \end{aligned}
\]
Thus \(S'=0\) would imply, by \(2D_3'I=3D_3 I'\),
\[
 (H^2-p^2)[(8H+6p)n-p^2]=W^2(12n^2+p^2-8Hn).
\]
The bracket on the left is positive and exceeds the factor
multiplying \(W^2\) on the right, since \(p^2<4n(H-n)\).
Hence \(H^2\le p^2+W^2\), giving \(I/p^2\le12(p^2+W^2)\)
and \(D_3/p^3\ge16p^3\). At every such stationary reading,
\[
   S\ge(1+W^2/p^2)^{-3}\ge1-3/\Delta^2.
\]
Constancy on any tail would force this same reading to be one
by \eqref{amplitude}, a contradiction. Reflection \(s\mapsto-s\)
gives the other pole. This proves the parameter-free part of
Theorem~\ref{thm:returns}.

\section{From transverse flux to a law in proper time}\label{sec:statistics}

Two transverse sections control the statistics of returns.
The first hit of a small density bounds the velocities over an
entire time band. At the origin in the dual plane a second flux
bounds the measure of exceptional crossings. We then vary one
scalar at fixed spatial geometry to obtain an absolutely
continuous distribution of the continued fraction phase.

\subsection{Two fluxes}
Use \((T,s,p,\log n,\log\phi)\) in the extended system
\eqref{motion}--\eqref{energy}. Its \(\lambda\)-field has zero
divergence: the last two diagonal terms are \(\phi/(2n)\) and
\(-\phi/(2n)\). Label a point by elapsed \(\lambda\) and the initial
\((s,p,n,\log\phi)\) at \(T_0\). This change of variables has
Jacobian one. Indeed the time column is the field itself, and
at launch its first component \(n\) cancels the factor \(1/n\)
from \(\log n\).

On any transverse section, adjoining the field to the four tangent
columns therefore gives the Jacobian back to the initial data:
in the new labels one expands along the first unit vector.
On \(T=\mathrm{const}\) this proves invariance of
\(\dd\mu=\dd s\,\dd p\,\dd n\,\dd\log\phi\).
On a section with repeated crossings, partition into countably
many one-to-one pieces and sum, counting every preimage.
\begin{lemma}\label{lem:flux}
For almost every initial value, eventually
\begin{equation}\label{rough}
 \frac{c_0}{T(\log T)^3}\le n\le H\le\frac{C_0}{T},\qquad
 |\log\phi|\le C_0 T(\log T)^3,\qquad
 v_j\ge\frac{c_0}{T_j(\log T_j)^3}.
\end{equation}
One may exhaust this full-measure set by countably many bounded
measurable sets with common constants and starting times. On each,
for sufficiently large \(b\), and any measurable \(B\subset[0,1]\),
\begin{equation}\label{countflux}
  \int\#\{j:2^b\le T_j<2^{b+1},\ r_j\in B\}\,\dd\mu
       \le C(1+b)^3\int_B r\,\dd r .
\end{equation}
\end{lemma}

\begin{proof}
Start in a compact parameter box with \(n,\phi>0\). At the first
hit of \(n=z_0\) below its initial range the flux is
\(\dd T\,\dd s\,\dd p\,\dd\phi/(2z_0)\). By \eqref{virial}, with
\(t=1+T-T_0\), one has
\[
       |s|\le C t,\qquad p^2+\phi\le C z_0/t .
\]
The volume reaching this density by \(t=t_1\) is at most
\(C\sqrt{z_0}\int_1^{t_1}t^{-1/2}\,\dd t\).
At \(t_1=2^{b+1}\) take \(z_0=2^{-b}b^{-3}\). These bounds are
summable over \(b\). Monotonicity of \(n\) and Borel--Cantelli give
the lower bound. Integrate \((\log\phi)_T=4-2H/n\) to obtain the next
estimate.

At \(s=0\) put \(u=p/r\), so \(|u|=H+\sqrt{H^2-v^2}=2\alpha\).
The apparent singularity of the flux in the phase \(r\) disappears
when we use the larger root as a coordinate:
\begin{equation}\label{crossflux}
 \frac{v}{n}\,\dd T\,\dd n\,\dd p\,\dd\log\phi
    =|u|r\,\dd T\,\dd u\,\dd r\,\dd\Lambda ,
 \qquad
 \Lambda=\log\frac{\alpha-n}{n-\beta}.
\end{equation}
Indeed for \(0<r<1\), \(u\ne0\) and \(z=e^\Lambda\),
\[
 p=ur,\qquad 2n=|u|\frac{1+r^2 z}{1+z},\qquad
 \phi=u^2(1-r^2)^2\frac{z}{(1+z)^2}.
\]
These follow from \(\beta=\alpha r^2\) and
\(\phi=4(\alpha-n)(n-\beta)\). The Jacobian of
\((p,\log n,\log\phi)\) in \((u,r,\Lambda)\) is \(-1\).
Equivalently at fixed \(p\), the Jacobian of
\((\log n,\log\phi)\) in \((\log r,\Lambda)\) is \(-1\):
use \(\partial_{\log r}H=\beta-\alpha\),
\(\partial_n\Lambda|_H=-4(\alpha-\beta)/\phi\) and
\(\partial_H\log\phi|_n=4n/\phi\).

Restrict to common constants in the bounds already proved.
On \(N=2^b\le T<2N\), we have
\[
 |u|\le 2H\le C/N,\qquad |\Lambda|\le-\log\phi\le CN(1+b)^3
\]
for large \(b\). In fact \(2(\alpha-n)\) and \(2(n-\beta)\)
are then both below one and their product is \(\phi\).
Integration on the right of \eqref{crossflux} gives
\eqref{countflux} directly. To bound \(v\) from below, the integral
of the number of crossings with \(v<1/(Nb^3)\) is
\(O(b^{-3}\log(2+b))\) by the left side of \eqref{crossflux}.
Indeed the ranges in \(T,\log n,\log\phi\) have lengths at most
\(N,C\log(2+b),CNb^3\), respectively.
Summability gives the last bound in \eqref{rough}.
\end{proof}

Two consequences hold almost surely. First, take any prescribed
sequence of measurable targets \(B_b\subset[0,1]\). If
\(\sum b^3\int_{B_b}r\,\dd r<\infty\), then all sufficiently
late bands miss their targets. For radius \(\delta_b\) about zero
the cost is quadratic in \(\delta_b\). For any fixed finite list
of levels \(r_*\) we can exclude \(|r_j-r_*|<b^{-5}\)
eventually. We use \(1,1/2,1/\sqrt2\) for the root gap and the
two physical thresholds.

Second, the density at a crossing lies exponentially close to
one of the roots. In fact, with \(\Xi(T)=T/(\log T)^2\),
\[
 \frac{-\log\phi_j}{\Xi(T_j)}\longrightarrow\infty,\qquad
 \frac{|\Lambda_j|}{\Xi(T_j)}\longrightarrow\infty .
\]
For each integer \(M>0\), the strip
\(|\Lambda|\le M\Xi(T)\) has width at most \(CMN/b^2\).
Integrating \eqref{crossflux} over it costs \(O(M/b^2)\).
Summability and \(-\log\phi\ge|\Lambda|\) give both limits.

For later use we record bounds in area time. Set
\(P=p/n,\ l=\log n,\ d=\log D\), and put
\(a=\omega R e^{-l}\sinh s,\ b_*=\omega R e^{-l}\cosh s\).
Then
\begin{equation}\label{varflow}
 \begin{aligned}
 s_T&=P,& P_T&=-a b_*+\tfrac12 D^2P,\\
 l_T&=-D^2/2,& d_T&=1+(D^2-P^2-a^2)/4 .
 \end{aligned}
\end{equation}
On any late interval \([A,B]\) where \eqref{rough} holds,
\begin{align}
 |P|+|a|+b_*+D&\le C(\log B)^{3/2},\notag\\
 \int_A^B [a^2+b_*^2+D^2(1+|P|)]\,\dd T
     &\le C(\log B)^3(1+\log(B/A)).\label{varint}
\end{align}
Indeed put \(K=\sup TH\), \(M=\sup 1/(Tn)\) on the interval.
Then \(K\le C\), \(M\le C(\log B)^3\).
The first bound follows from \(P^2+a^2+D^2=4(H/n-1)\)
and \(b_*^2-a^2=(\omega R/n)^2\le C e^{-T}\).
For the integral use \(1+|P|\le 2H/n\). Two integrations by
parts give
\[
 \begin{aligned}
 \int_A^B a^2\,\dd T
   &\le -2M\int_A^B T H_T\,\dd T
     \le 2KM(1+\log(B/A)),\\
 \int_A^B D^2(1+|P|)\,\dd T
   &\le 4K\int_A^B\frac{(1/n)_T}{T}\,\dd T
     \le 4KM(1+\log(B/A)).
 \end{aligned}
\]

\subsection{A continued fraction and an energy clock}
A turn after \(T_j\) reaches \(|\sinh s|\ge\Delta_j\), with
\(\log\Delta_j=T_j+O(\log T_j)\). Since
\(|s_T|\le H/n\le C(\log T)^3\), the gaps \(T_{j+1}-T_j\) tend
to infinity. On each closed arc away from the poles
both peak measurements have the same exponential precision.
With \(\bar q=\widehat q\) or \(q_{\rm sc}\) at \(h=0\), we have
\begin{equation}\label{offset}
 |T-T_j|\le C(1+\log T_j)^3,\qquad
 |\bar q-1/r_j|\le e^{-2T_j+o(T_j)} .
\end{equation}
Indeed \(|s|\) is bounded there and \(p/p(T_j)\to1\) throughout
the segment to the zero by \eqref{frozen}. Integrating
\(|\dd T/\dd s|=n/|p|\) first in \(T_j/2\le T\le2T_j\)
gives the time bound by \eqref{rough} and keeps the segment
inside this range. Hence \(\log\Delta_*=T_j+o(T_j)\).
The bounded-offset estimate following \eqref{acal} now gives
\(|\bar\rho-\rho_j|\le e^{-2T_j+o(T_j)}\) by \eqref{relativeq}.
The square root in the inversion costs only a power of
\(\log T_j\). In fact, putting \(q=1/r_j\) gives
\[
 2|\bar\rho-\rho_j|
 =|\bar q-q|\left(1-\frac1{\bar q q}\right)
 \ge (1-r_j)|\bar q-q| ,
\]
and the first exclusion after Lemma~\ref{lem:flux} applies.

For \(y=\mathcal F(r_j)\) we have \(1-r_{j+1}y\ge1-r_{j+1}\).
Since \(H_j<2H_j-v_j\le 2H_{j+1}+v_{j+1}<3H_{j+1}\)
by \eqref{returnH}, the bounds \eqref{rough} give
\(T_{j+1}\le CT_j(\log T_j)^3\). On any family with
\eqref{rough} and \(1-r_j\ge c_0(\log T_j)^{-9}\), put
\[
 B(T)=T^3(\log T)^{15}e^{-2T}.
\]
In \eqref{returnr}, \(K=O(T_j)\) and
\(d_*^{-1}=\omega^2 e^{-2T_j}/v_j^2\). Division by
\(1-r_{j+1}y\) therefore gives an error \(O(B(T_j))\).
The same bound holds for the whole tail sum, since eventually
\(T_{j+1}\ge T_j+1\) and \((\log B)'\le-1\).
Pull a point back through the actual
inverse branches
\[
       y\mapsto y/(1+y),\qquad y\mapsto1/(1+y)
\]
selected according as \(r_j\le1/2\) or \(r_j>1/2\). Both are
nonexpanding on \([0,1]\). In fact both reduce a distance
\(d=|x-y|\) to \(d/[(1+x)(1+y)]\le d/(1+d)\).
After \(k\) inverse steps the whole interval has length at most
\(1/(k+1)\), even within a single long era. The nested intervals
thus select one phase \(x_j\) for each tail. Pulling back the
measured values and summing the one-step errors gives
\begin{equation}\label{shadow}
       x_{j+1}=\mathcal F(x_j),\qquad |x_j-r_j|\le C B(T_j).
\end{equation}
Here \(x_j\) is a phase, distinct from the spatial label \(x\).
A rational orbit would end at zero by the Euclidean algorithm,
contrary to \(r_j\ge c_0/(\log T_j)^3\). Thus the phases are
irrational and follow the observed branches exactly.

Start a new era at the crossing after each right branch. Write
\(i_a\) for the first index of era \(a\), \(z_a=x_{i_a}\) and
\(d_a=i_{a+1}-i_a\). The right branch occurs infinitely often since
repeated left steps subtract one from \(1/x_j\). We obtain
\begin{equation}\label{digits}
 z_{a+1}=Gz_a,\qquad d_a=\lfloor 1/z_a\rfloor,\qquad
 \frac1{x_j}=d_a+z_{a+1},\ldots,1+z_{a+1}
 \quad (i_a\le j<i_{a+1}).
\end{equation}
Any fixed finite initial ambiguity in the enumeration is harmless.
The energy has a simple transformation law on both branches.
Put \(\mathcal H_j=H_j/(1+x_j^2)\). Substitution of either inverse in
\eqref{oneenergy}, using \eqref{shadow}, gives
\[
   \mathcal H_{j+1}/\mathcal H_j=(1+x_{j+1})^{-2}\exp(e_j),\qquad
   \sum_{i\ge j}|e_i|\le C B(T_j).
\]
The product of \(1+x_{j+1}\) over one era telescopes to \(1/z_a\):
each left step contributes \(x_{j+1}/x_j\) and the final step
contributes \(1/x_j\). Writing \(t_a=T_{i_a}\), \(h_a=H_{i_a}\), we get
\begin{equation}\label{clock}
 \frac{h_{a+1}}{h_a}
   =z_a^2\frac{1+z_{a+1}^2}{1+z_a^2}
      (1+O(B(t_a))).
\end{equation}
The same relative error holds for the product over any number of
successive eras.

\emph{Resolution of rational thresholds.}
The energy also controls the precision with which a rational can
approximate a phase. At every late crossing, simultaneously for
all positive integers \(m,n\),
\begin{equation}\label{fareygap}
 \left|1/x_j-m/n\right|\ge
 \frac{c}{mn(1+\log T_j+\log m)^3}.
\end{equation}
To see this, write \(x=x_j,\ y=x_{j+1}\) and \(D=|mx-n|\).
While \(m>n\) and \(4(2m-1)D<1\), replace \((m,n)\) by
\((l,k)=(m-n,n)\) on the left branch or \((n,m-n)\) on the right.
Then
\[
   D'=|ly-k|=(1+y)D,\qquad (2l-1)(1+y)\le 2m-1 .
\]
Indeed, \((2l+1)D'<1\) gives \(2D'<y\) since \(ly\ge1-D'\);
now \(l(1+y)\le m+D'\).

The descent stops as the first integer strictly decreases.
The weighted error \((2m-1)D\) never increases. At the stop it
is at least \(1/4\), or \(m\le n\) and \(D\ge1-x\ge y/2\).
Thus the initial weighted error is at least \(x_i/4\) for the
stopping index or the next index \(i\). Up to \(i\) the product of
the factors \(1+y\) is at most \(2(2m-1)\) in the original notation.
Consequently \(H_i\ge c H_j/m^2\). By \eqref{rough},
\(\log T_i\le C(1+\log T_j+\log m)\) and
\(x_i\ge c/(\log T_i)^3\). Division by \(nx_j\) proves
\eqref{fareygap}.

\subsection{One free phase at fixed spatial geometry}\label{sec:free}

There is a way of turning the small errors in \eqref{shadow} into
control of sets of measure zero. The useful direction on \(s=0\)
is \(l=\log n\), with \(T,p,\phi\) fixed. On this section
\(Y=1,\ b=R\sqrt\phi/K\), and we may keep
\(Q=Q_c-p\cos\theta/\omega\) fixed by choosing the additive
constant in \eqref{reconstruct}. Thus the whole induced metric
can be held fixed. At the first crossing
\begin{equation}\label{trans}
 \left.\partial_l r\right|_{T,p,\phi}
      =r\,\frac{H-2n}{\sqrt{H^2-p^2}}=r\tanh(\Lambda/2).
\end{equation}
The flux estimate keeps this derivative away from zero on the
scale of the error. We must show that the infinite sequence of
turns does not cancel the derivative.

Fix common constants in \eqref{rough} and the two consequences of
Lemma~\ref{lem:flux}. At \(T=A,\ s=0\) take the set of data satisfying
these bounds for the entire tail, including this zero. More explicitly
we require \eqref{rough}, \(|\Lambda_j|\ge\Xi(T_j)\), and distance at least
\(c_0(\log T_j)^{-9}\) of \(r_j\) from \(1,1/2,1/\sqrt2\) at each
crossing. Call this set \(E_A\). The conditions are jointly
measurable in \(A,p,l,\log\phi\). Indeed a failed weak bound is
an open condition, restricted at a crossing to the closed surface
\(s=0\). In data and positive time the resulting sets are countable
unions of compact sets, as are their projections to the data.
The same argument for hits before a given time gives measurable
successive return times. Thus the phase, a limit of finite
pullbacks, is measurable too.

In the next proposition renumber the crossings
from \(T_0=A\) and write \(x_0\) for the phase there, whether or
not this is the start of an era.

\begin{proposition}[Transverse regularity]\label{prop:ac}
Fix \(1\le\nu<2\). For all sufficiently large \(A\) and each
fixed \(p,\phi\), on the subset of the \(l\)-line in \(E_A\),
\begin{equation}\label{lip}
       \operatorname{Lip}_l(x_0-r_0)\le e^{-\nu A}.
\end{equation}
On either side of \(2n=H\) a logarithmic change of expansion
passes to the phase with asymptotically unit gain. Put
\(\sigma=\operatorname{sgn}(2n-H)\),
\(B_A=(4C_0/c_0)(\log A)^3\) and \(\eta=e^{-\Xi(A)}\). Then
\[
 \left|\log x_0+\sigma\log(2n/v)\right|\le 2B_A\eta,\qquad
 \operatorname{Lip}_l(\log x_0+\sigma l)\le 3\eta .
\]
Thus \(\log x_0\) changes lengths of arbitrary subsets by factors
between \(1-3\eta\) and \(1+3\eta\). On each side \(x_0\) is
bi-Lipschitz and the image of restricted \(\dd l\) under \(x_0\)
has density at most \(2B_A\). The lower bound on \(A\) depends
only on \(\nu,\omega\) and the common constants.
\end{proposition}

\begin{proof}
We compare two orbits in \(E_A\) at the same \(\lambda\), starting
at \(\lambda=0\). Use a tilde for the second orbit, \(\delta\) for
differences and \(d=|\delta l|\) for their initial separation.
The useful choice of velocities includes the energy itself:
\[
 U=(T,s,\log\phi),\qquad V=(n,p,H),\qquad U'=(n,p,4n-2H).
\]
Put \(\rho=\omega R,\ S=H+n+\rho\). Then
\[
 K=-S'=(J^2+\phi)/2+n\rho,\qquad \rho\le n .
\]
All three forces in \(V'\) are linear combinations of
\(\rho^2 e^{\pm2s},\rho^2,\phi\). The first two exponentials
sum to \(2\rho^2+4J^2\le8K\). Since
\(|e^x-e^y|\le(e^x+e^y)|x-y|\), each component of \(\delta V'\)
is bounded by \(4(K+\widetilde K)|\delta U|_1\).

For a constant \(L>0\) use \(w_*=(S+\widetilde S)/L\) and
\(\mathcal D=|\delta V|^2+w_*^2|\delta U|^2\). Differentiating,
using \(w_*'\le0\) and
\(2w_*|\delta U|_1|\delta V|_1\le3\mathcal D\), gives
\begin{align*}
 \mathcal D'&\le12\left(w_*+\frac{K+\widetilde K}{w_*}\right)
             \mathcal D\le12\mathcal G'\mathcal D,\\
 \mathcal G&=\frac{4(T+\widetilde T)-\tfrac12\log(\phi\widetilde\phi)}{L}
              -L\log(S+\widetilde S).
\end{align*}
Indeed \(4T'-(\log\phi)'/2=2n+H\ge S\). Initially
\(\mathcal D\le8d^2\) by \eqref{radialvars}, since only \(n,H\)
vary and \(H,\widetilde H\le1\).

Fix a step \(i\), choosing the first orbit so that
\(t=T_i\le\widetilde T_i\). Take \(B=t^{5/4},\ L=\sqrt B\).
While both area times are at most \(B\), the increase of
\(\mathcal G\) is \(O(\sqrt B\log^3 B)\) by \eqref{rough}, and
\(1/w_*\) grows at most polynomially in \(B\). Thus with
\(M=\exp(Ct^{3/4})\) we have
\begin{equation}\label{varcost}
                  |\delta U|+|\delta V|\le Md .
\end{equation}
Suppose first \(d\le M^{-30}\). The estimate holds through
the first orbit's \((i+1)\)-st zero: its area time is at most
\(Ct(\log t)^3<B-2\), so the second orbit cannot reach \(B\)
before then.

To match the zeros, suppose the preceding two were within
one unit of \(\lambda\). The gaps exceed one on both orbits.
At the earlier of the next two zeros, the other orbit has
\(|s|\le Md\) and its momentum has the sign of the arriving
momentum and magnitude at least \(1/(2M)\), by \eqref{rough}
and \eqref{varcost}. This sign is the same at equal indices
by reversal. Its magnitude can only increase until the zero,
since \(p'\) has sign opposite to \(s\). Hence the zeros differ
in \(\lambda\) by at most \(2M^2d<1\). Starting with the common
zero proves this through \(i+1\).

Write \(e_i=r_{i+1}-\mathcal F(r_i)\). We claim
\begin{equation}\label{driftlip}
        |\delta e_i|\le e^{-2t+O(t^{3/4})}d .
\end{equation}
The gain comes from the same two scalars as the return law.
On the common part of the two excursions,
\[
  4g_*'=\rho^2(1-e^{-2\sigma s}),\qquad
  \mathcal I'=4(E-2nP)g_*'.
\]
Both rates are \(O(e^{-2t})\) throughout their respective
excursions. On the overlap their differences are
\(O(e^{-2t}Md)\) by \eqref{varcost}, \(\sigma s\ge0\) and
\(E=4n(H-n)-\phi\). The lengths are polynomial in \(B\) by
\eqref{rough}; the two end discrepancies cost \(O(M^2d)\) in
length. Consequently \(\ell\) and
\(I_*=\mathcal I_{i+1}-\mathcal I_i\) are bounded by
\(e^{-2t+O(t^{3/4})}\), and their differences by this times \(d\).

With the notation of Proposition~\ref{prop:turn}, put
\(a_*=w-u,\ x=r_{i+1},\ y=\mathcal F(r_i)\). Factoring first
the cubic and then \(f(x)-f(y)\) gives exactly
\begin{align*}
 a_*&=\frac{I_*-2\ell w^2}{G(w+u)+w^2+wu+u^2},\\
 e_i&=\frac{(1+x^2)(1+y^2)}{2(1-xy)H_{i+1}}
        \left[a_*-(\ell-a_*/2)f(y)\right].
\end{align*}
The first denominator is at least \(w^2\), and \(1-xy\ge1-x\).
All reciprocal factors thus cost at most powers of \(B\).
The endpoint \(H,v\) differ by \(O(M^3d)\) by the zero comparison
and bounded forces. The same differences for \(r\) cost at most
an additional polynomial by \eqref{speed} and the root gap.
In particular the branches at \(i\) agree by the exclusion at
\(1/2\). Taking differences in the two fractions proves
\eqref{driftlip}.

Finally put \(c_i=x_i-r_i\). With \(g_i\) the chosen inverse
branch, \(c_i=g_i(x_{i+1})-g_i(y)\). The absolute secant slope
of either branch at \(a,b\) is \(1/[(1+a)(1+b)]\). Subtracting
the two secant formulas, pairing \(x_{i+1}\) with
\(\widetilde x_{i+1}\) and \(y\) with \(\widetilde y\), gives
\[
 |\delta c_i|\le |\delta c_{i+1}|+|\delta e_i|+
 \bigl(|x_{i+1}-y|+|\widetilde x_{i+1}-\widetilde y|\bigr)|\delta y|.
\]
The last two terms together are at most \(e^{-\nu t}d/2\) by
\eqref{shadow}, \eqref{returnr} and \eqref{driftlip}.
If \(d>M^{-30}\), the two value bounds \eqref{shadow} alone
give \(|\delta c_i|\le e^{-\nu t}d\). Since the smaller area
time increases by at least one each step and \(c_i\to0\), these
two alternatives imply \eqref{lip}.

It remains to read off the gain. At the initial zero write
\(g=\sqrt{H^2-v^2}\), \(D_*=H-2n\). By \eqref{trans},
\[
  \partial_l\log r=D_*/g,\qquad
  g^2=D_*^2+\phi,\qquad \partial_l D_*=-H .
\]
The logarithmic slope decreases on the entire line. At both
endpoints on the same side it is within \(2\eta\) of \(-\sigma\)
by the bound on \(\Lambda\), hence so it is throughout the
intervening interval, even in gaps of \(E_A\).
Now \(r\ge v/(2H)\ge2/B_A,\ x_0\ge1/B_A\).
Since \(|\partial_l r|\le1\), \eqref{lip} and \eqref{shadow} give
\[
 |\delta\log(x_0/r)|
 \le B_A^2|\widetilde x_0 r-x_0\widetilde r|
 \le 2 B_A^2 e^{-A}d\le\eta d .
\]
This proves the slope estimate. For the value, \(H+\sigma g=v r^{-\sigma}\)
differs from \(2n\) by at most \(2g\eta\), with \(g/n\le B_A/4\).
Taking logarithms gives the stated bound.

The length comparison follows by covering with intervals in
either direction. Finally \(x_0\) has Lipschitz constant at most
\(1+e^{-\nu A}\) and
\((1-3\eta)d\le|\delta\log x_0|\le B_A|\delta x_0|\).
Applying the inverse bound to preimages of intervals proves the
density estimate.
\end{proof}

\subsection{The era law}
A prescribed Lebesgue null set of phases pulls back under \(x_0\)
to a null set in \(l\) on each such fiber. The crossing flux is
\(|p|\,\dd A\,\dd p\,\dd l\,\dd\log\phi\).
By Fubini and \eqref{crossflux} almost every orbit from a regular
slice misses these exceptional crossings. All sufficiently late
zeros belong to the indicated sets for one of countably many
choices of constants, by Lemma~\ref{lem:flux} and its consequences.
Thus the late era entrances avoid any prescribed null exception
for the Gauss map.

A cylinder is the interval with given first \(k\) digits.
Composing \(y\mapsto1/(d+y)\) gives the absolute derivative
of its inverse branch of \(G^k\),
\begin{equation}\label{cylinder}
            (Q_k+Q_{k-1}y)^{-2},\qquad 0<y<1 ,
\end{equation}
where \(Q_k=d_kQ_{k-1}+Q_{k-2}\), \(Q_0=1,\ Q_{-1}=0\).
The integral \(1/[Q_k(Q_k+Q_{k-1})]\) tends uniformly to zero
by Fibonacci growth. The conditional Lebesgue density of the
tail, \eqref{cylinder} divided by this integral, lies in
\([1/2,2]\). Summing \(1/[(d+y)(d+y+1)]\) over \(d\ge1\)
gives invariance of \(\gamma\) in \eqref{gausslaw}.
An invariant set of positive length has conditional proportion in
every cylinder at least half that length. Differentiation
on nested cylinders excludes a complement of positive length, so
\(G\) is ergodic for \(\gamma\).

Apply the ergodic theorem to all finite digit words and to
\(-\log z\). The preceding flux argument transfers the conclusions
to the actual eras, in particular
\begin{equation}\label{meanlog}
 \lim_{k\to\infty}\frac1k\sum_{a=1}^k-\log z_a
 =\frac1{\log2}\int_0^1\frac{-\log z}{1+z}\,\dd z
 =\frac{\pi^2}{12\log2}.
\end{equation}
The last equality follows by expansion and the alternating sum of
inverse squares. For a bounded block test, enclose each phase
in its depth \(r\) cylinder enlarged by \(4^{-\lfloor r/2\rfloor}\)
on each side. The upper and lower values over these boxes have
the predicted averages by word frequencies and truncation to
finitely many words. As \(r\to\infty\) their means coalesce by
dominated convergence if the test is continuous almost everywhere.
This includes readings with vanishing errors.
Taking logarithms in \eqref{clock} and using
\(-\log h_a=\log t_a+O(\log\log t_a)\) now gives
\begin{equation}\label{actualclock}
    \lim_{a\to\infty}\frac{\log t_a}{a}
        =\frac{\pi^2}{6\log2}.
\end{equation}

\emph{One bit of fluctuation.}
The loss of energy measures the information in a word of era
lengths with a sharp, universal spread. Write \(C_k(z_a)\)
for the cylinder of the first \(k\) digits starting at \(z_a\).
For almost every orbit and every sufficiently late fixed \(a\),
the discrepancy
\begin{equation}\label{wordenergy}
   I_{a,k}=-\log\gamma(C_k(z_a))-\log\frac{h_a}{h_{a+k}}=O(1)
\end{equation}
has as its set of subsequential limits, as \(k\to\infty\),
the entire interval
\begin{equation}\label{onebit}
 [c_a,c_a+\log 2],\qquad
 c_a=\log\frac{(1+z_a)\log 2}{1+z_a^2}+O(B(t_a)).
\end{equation}
For every \(k\) the distance to this interval is at most
\(C B(t_{a+k})\). Thus the width of the fluctuations is
independent of the orbit and the starting era.

To see this, let \(f\) be the inverse branch in \eqref{cylinder}
and put \(y=z_{a+k}\), so \(f(y)=z_a\). The Gauss density
introduces a second affine factor alongside the denominator,
\[
 D(t)=Q_k+Q_{k-1}t,\qquad E(t)=D(t)(1+f(t)).
\]
Both have the form \(q+pt\) with \(0\le p\le q\), \(q>0\).
Indeed they start at \(1,1+t\), and appending a digit \(d\)
takes \((q,p)\) to \((dq+p,q)\). Put
\(U(t)=D(t)/D(y)\), \(V(t)=E(t)/E(y)\). Then
\[
 M=\gamma(C_k(z_a))\,(\log 2)(1+z_a)D(y)^2
   =\int_0^1\frac{\dd t}{U(t)V(t)},\qquad
 \frac{1+y^2}2\le M\le 1+y^2 .
\]
For the bounds, each of \(U,V,(U+V)/2\) has the form
\(L(t)=(1+st)/(1+sy)\), \(0\le s\le1\). Hence
\[
 \frac{1+y^2}2\le\int_0^1 L(t)^{-2}\,\dd t
   =\frac{(1+sy)^2}{1+s}\le 1+y^2 .
\]
The lower bound uses \((1+sy)^2\ge1+sy^2\), the upper one
Cauchy--Schwarz. Now use
\(4/(U+V)^2\le1/(UV)\le(U^{-2}+V^{-2})/2\).

The product of the phases over the word is \(1/D(y)\) by
\eqref{cylinder}. Summing the energy law gives
\[
 I_{a,k}=\log\frac{(1+z_a)\log 2}{1+z_a^2}
    +\sum_{j=i_a}^{i_{a+k}-1} e_j+\log\frac{1+y^2}{M}.
\]
The first two terms converge to \(c_a\) in
\eqref{onebit}, with error \(O(B(t_{a+k}))\). The last term
lies in \([0,\log 2]\). When the final digit is \(d\),
both slopes relative to the intercept are at most \(1/d\),
so \(|\log M|\le 2\log(1+1/d)\). Every finite word recurs.
We can therefore let \(d\to\infty\) while sending the following
phase to any point of \([0,1]\), proving \eqref{onebit}.

The information also differs from
\(\sum_{i=a}^{a+k-1}(-2\log z_i)\) by at most \(2\log2\),
since both the inverse derivative divided by cylinder length
and the Gauss density lie in \([1/2,2]\). Averaging under
\(\gamma\) bounds the difference of block entropy from
\(k\pi^2/(6\log2)\) by the same constant.

The longest waits for a given word are logarithmic in the era
index. In fact, prescribe a word \(w_a\) of length \(k_a>0\)
and cylinder length \(L_a\) at each \(a\). Test disjoint
\(k_a\)-blocks starting at \(a\). Given any prefix, success
under Lebesgue measure has probability at least \(L_a/2\).
Thus the probability of \(m\) failures is at most
\(\exp(-mL_a/2)\). Taking \(m=\lfloor4\log a/L_a\rfloor+1\)
and transferring the summable exceptions shows that almost surely,
for every late \(a\), the wait is at most \(4k_a\log a/L_a\).

For a fixed nonempty word there are also arbitrarily late \(a\)
with wait at least \(\tfrac14\log a\). Choose \(d=1\) or \(2\)
different from its first digit. Apply the preceding estimate at
era \(n\) to \(n\) copies of \(d\). Their cylinder has length
at least \(1/(2\cdot 9^n)\) since \(Q_n\le3^n\). The run starts at
some \(a\) between \(n\) and \(n+8n\,9^n\log n\), hence
\(\log a\le4n\) eventually. The word cannot start during the run.

\subsection{Counting what is measured}
At the maximum the two readings \(\widehat q,q_{\rm sc}\)
both differ from \(1/x_j\) by at most \(e^{-2T_j+o(T_j)}\)
by \eqref{offset}, \eqref{rough} and \eqref{shadow}.
Thus, for any fixed \(\gamma<1\), both eventually agree with
\(1/x_j\) on all comparisons with positive rationals whose
numerator and denominator are at most \(e^{\gamma T_j}\),
by \eqref{fareygap}.
The threshold exclusion after Lemma~\ref{lem:flux} shows that, from
some era on, the test \(\RR<\mathfrak r(2)=7/4\) retains exactly the
last entry in \eqref{digits}. Its value of \(\widehat q\) is
\(1+z_{a+1}+o(1)\). The same exclusion at
\(\mathfrak r(\sqrt2)=7/6\) makes the test against the median exact
eventually as well. This proves \eqref{gausslaw}.

Each era contributes at most one entry \(q=m+y\) to \((m,m+1)\),
where \(y=Gz\) and \(d=\lfloor1/z\rfloor\). It does so just when
\(d\ge m\). For \(0<t\le1\),
\[
 \gamma\{d\ge m,\ y<t\}=\log_2[(m+t)/m].
\]
Indeed \(m=1\) is invariance. For the step to \(m+1\)
subtract the mass of \(1/(m+t)<z<1/m\).
Differentiating in \(t\) gives the expected count per era
\begin{equation}\label{extend}
             \frac{\dd q}{q\log2},\qquad 1<q<\infty .
\end{equation}
Boundaries carry zero limiting mass. Approximation by rational
endpoints gives all bounded intervals at once, including for the
measured \(\widehat q\). A partially counted era changes the count
by a bounded amount, and at any slice the list of maxima and the
list of zeros differ in truncation by at most one late passage.
Inverting \eqref{actualclock} proves the first limit of \eqref{rate}.
Equations~\eqref{integral} and \eqref{KS} give \eqref{curve}.

On a normal there is a short conversion to proper time. Choose
the additive constant in \(\eta\) so that \(\LL=e^{-\eta}\)
in \eqref{expansion}. Then \eqref{properbracket} gives
\begin{equation}\label{proper}
  \log(\tau_0/\Delta\tau)=\eta+\log H+O(1)
        =\eta-\log\eta+O(\log\log T).
\end{equation}
Indeed \(H/2\le nL\le3H/2\), so \eqref{rough} gives
\(c T\le\eta\le C T(\log T)^3\) at late times and bounds
\(|\log(H\eta)|\) by \(O(\log\log T)\). In particular
\(\log\log(\tau_0/\Delta\tau)/\log T\to1\). This accounts
for the very slow rate on a proper clock.

\subsection{Starting on the three-dimensional section}\label{sec:thicken}
Fix \(T_0\) and start at \(s=0\). For almost every
\((p,n,\log\phi)\) the conclusions hold simultaneously under
every common rescaling of \(R,p,n,\sqrt\phi\).

Indeed almost every point of the full crossing section has the
tail estimates and a typical continued fraction. Flowing a small
positive time from the section gives five-dimensional volume
with the nonzero transverse factor \(|p|/n\) of \eqref{crossflux}.
The tail assertions are unaffected by this advance. Now parametrize
the section itself by
\[
 (u,p,n,\log\phi)\longmapsto
 (T_0+u,e^{-u}p,e^{-u}n,\log\phi-2u).
\]
The Jacobian is \(e^{-2u}\). By Fubini, almost every triple gives
a typical point for almost every \(u\). One such \(u\) suffices
for all of them. The transformation is a symmetry of
\eqref{motion}--\eqref{energy} with \(s\) unchanged and elapsed
\(\lambda\) multiplied by \(e^u\). It preserves the entire list
of \(r_j\), hence the exact phase, and translates each \(T_j\)
by \(u\). The bounds \eqref{rough} and the exclusions following
them persist with adjusted constants since
\(\Xi(T+u)/\Xi(T)\to1\) for fixed \(u\).
This proves the assertions of Theorem~\ref{thm:returns} for the
normals using length maxima.

\section{Tidal clocks in free fall}\label{sec:observers}

The statistics so far use a preferred slicing and a preferred
Killing field. We now recover the record from curvature alone.
The observer may move nearly at light speed relative to the
slices. This motion affects the time between events but leaves
their order and asymptotic readings intact.

\subsection{The spacelike surfaces selected by curvature}\label{sec:align}

We now prove the assertions of Theorem~\ref{thm:returns} for
the curvature record \eqref{alignment}. Keep the
bounds of Lemma~\ref{lem:flux} and the two exclusions following
it. Work on a closed arc away from the poles. For a whole excursion
\([T_i,T_{i+1}]\) write \(t=T_i\). The two times differ by at
most a factor \(C(\log t)^3\), as in the proof of
Proposition~\ref{prop:ac}. Below, a small error is \(O(e^{-c_1 t})\)
for some \(c_1>0\); it absorbs any fixed powers of \(t\).
Lower bounds by inverse powers of \(\log t\) will suffice even
for nearly flat Kasner states.

\emph{Away from a crossing.}
Let \(J_2=\tr(\mathsf A^2)/2\) and \(J_3=\det\mathsf A\)
in \eqref{pencil}. The characteristic polynomial is
\(X^3-J_2 X-J_3\), so \(S=27J_3^2/(4J_2^3)\).
For \(|s|\ge t/4\), put \(\sigma=\sgn s\). On the arc,
\(\varpi=\sigma\) and \(W=\sigma J\) to small errors.
At these values \(\LL k\) is \(-\mathsf M_J\) of
\eqref{outermatrix} up to reflection of the first basis vector.
The pencil gives exactly
\[
 J_2=2g_*\mathcal I,\qquad J_3=-\sigma\mathcal I^2 .
\]
These identities follow by expansion using
\(\phi=4n(H-n)-E\), \(g_*=H-\sigma p/2\) and
\(\mathcal I=2(H-\sigma p)E-2nJ^2\).
Thus the two quantities transported by \eqref{drift}
and \eqref{scalartransport} control the Weyl invariants
even during a twist transition. Evaluating them at departure
gives, to small error, the Kasner value
\[
 S_K=\frac{27\mathcal I}{32g_*^3}
     =\frac{27r^2(1-r)^2}{4(1-r+r^2)^3},
         \qquad r=r_i .
\]
The last fraction is separated from zero and one by inverse
powers of \(\log t\), since subtracting it from one replaces its
numerator by \((1+r)^2(2-r)^2(1-2r)^2\). In particular
\(J_2/g_*^4\) and \(|J_3|/g_*^6\) have the same kind of lower
bound. As \(g_*\ge H/2\), the small errors in the pencil
remain small in \(S\). Its real part lies strictly between
the cuts. The normalized roots are bounded by the coefficients
of the cubic and bounded away from zero by their product.

\emph{The spectrum on a sweep.}
On either piece \(|s|\le t/4\) use its adjacent zero, say \(T_j\).
As in \eqref{taub} take \(p_j=p(T_j)\), \(q=1/r_j\),
\(\alpha_0=q^2/(1+q^2)\), \(\beta_0=1/(1+q^2)\). Define
\[
   Z_*=\frac{p_j}{2H_j}(h+i\zeta)=y_*+i z_*,
   \qquad |Z_*|=\kappa=\frac q{1+q^2}.
\]
In a suitable orthonormal frame the scaled Weyl matrix is diagonal
to small error, with entries
\begin{equation}\label{circle}
 \frac{\LL^2}{H_j^2}\WW=
 \diag\big(Z_*(1-2Z_*),\ Z_*(Z_*-\beta_0),\
                  Z_*(Z_*-\alpha_0)\big)+O(e^{-c_1t}).
\end{equation}
The curve of the spectrum thus has a particularly simple
parametrization by a semicircle.

A quantitative form holds on every solution, even at the poles.
Diagonalize \(K_*\) at the event, using the same rotation for
all angles on its slice. For \(\delta_*=\cosh s/\Delta_*\le1\)
the error in \eqref{circle} is \(O(\delta_*^2)\) along the first
axis and within the transverse plane, and \(O(\delta_*)\)
between them. The same bounds hold for
\[
 \LL k/H_j=\diag(b_i)+\text{error},\qquad
 (b_1,b_2,b_3)=(y_*,\alpha_0-y_*,\beta_0-y_*).
\]
Indeed \eqref{frozen} and the monotonicity in the proof of
\eqref{transverseloss} let us replace \(p,H,\alpha,\beta\) by
their values at the zero at cost \(O(\delta_*^2 H_j)\).
In \eqref{matrix} and \eqref{pencil}, \(J,W\) are
\(O(\delta_* H_j)\) and appear only quadratically in
the two diagonal blocks. Setting them to zero with
the principal directions of \(K_*\) kept fixed gives the two
diagonals above.

In particular \(\delta_*\le e^{-b}\) throughout
\(|s|\le\log\Delta_i-b\), \(b\ge0\), on either part of the
excursion. Under \eqref{rough}, \(\Delta_i\ge e^t/t^2\)
eventually, so \(|s|\le t/4\) gives
\(\delta_*\le t^2e^{-3t/4}\).

There is a growing interval on which even the rotation is
unnecessary. Put \(X_j=\Xi(T_j)=T_j/(\log T_j)^2\). We claim that
on sweep \(j\), at every angle,
\begin{equation}\label{corewidth}
 |s|\le\frac{v_j X_j}{512H_j}
 \quad\Longrightarrow\quad
 |T-T_j|\le X_j/16,\qquad \phi\le e^{-3X_j/4}.
\end{equation}
Follow the sweep from its zero in either direction, stopping
if \(T\) falls to \(3T_j/4\). Up to this stop, the energy on
the incoming side is at least \(v_j^2\), and on the outgoing
side \(\Delta\ge\Delta_j\). Hence
\(\Delta_*\ge v_j e^{3T_j/4}/\omega\), so \(\delta_*\) is
exponentially small in \(T_j\) by \eqref{rough}.
In particular \(H\le2H_j\) and \(|p|\ge v_j/2\).
Thus
\[
    H_j|\lambda-\lambda_j|\le 2H_j |s|/v_j\le X_j/256 .
\]
Since \(T'=n\le H\), the stop cannot occur. At the zero
\(\phi_j\le 4H_j^2 e^{-|\Lambda_j|}\) with
\(|\Lambda_j|\ge X_j\) by the exclusion from \eqref{crossflux}.
Integrating \(|(\log\phi)'|\le2H\) proves \eqref{corewidth}.

Put \(a=\alpha_0\) or \(\beta_0\), whichever is nearer \(n/H\),
and set
\[
  u=n/H-a,\quad v=p/H-p_j/H_j,\quad
  \varepsilon_*=\max\{|u|,|v|,|J|/H,\sqrt\phi/H\}.
\]
Then \(\varepsilon_*\le e^{-c X_j}\) for some \(c>0\) since
\(4n(H-n)=p^2+J^2+\phi\) and the two roots are separated
by an inverse power of \(\log T_j\).
With the transverse entries of \(D\) in this order the
squared error is
\[
       2u^2+\tfrac34 h^2v^2+\frac{h^2J^2+\phi}{2H^2}
                  \le\tfrac{15}{4}\varepsilon_*^2.
\]
Each matched error is thus at most \(2\varepsilon_*\).

The distinction between a transition and its Taub limit can
be seen already at two angles on one slice. Try fitting
\(\LL k\) by \(v h,a-v h,b-v h\) with \(ab=v^2\), allowing
a common change of scale. At two different values of
\(\cos\theta\) the traces force \(a+b=H,\ v=p/2\). But
\[
 \tr((\LL k)^2)=H^2-p^2/2-Hph+3(ph/2)^2-(J\zeta)^2/2 .
\]
The last term is missing from the fit. It is nonzero off
the poles between successive zeros of \(s\).

For the characteristic coefficients we need no rotation.
With \(V=2H_jp_j(Z_*-\beta_0)\) and
\(U=2H_jp_j(Z_*-\alpha_0)\), the model coefficients are
\[
 J_2=V^2+VU+U^2,\qquad J_3=-(V+U)VU .
\]
This also controls the unordered spectrum even at a double root.
For two monic cubics with bounded roots and zero quadratic
term, suppose each polynomial is at most \(d^3\) in modulus
at every root of the other. By factorization each root then
has a partner within \(d\). Two disjoint pairs can be chosen:
if the first two roots share their only partner, pair another
root on the opposite side first. The remaining pair is within
\(2d\) by the zero sums. Thus exponentially small coefficient
errors give exponentially small matching errors.

The same substitution gives small errors after one derivative
along any causal direction. In fact \(|x'|\le R\) and
\[
 \varpi'=-i\big[p\zeta+(W-hJ)x'/R\big]\varpi .
\]
Both \(J,W\) and their derivatives are small, as are \(p',H'\).
The cancellation of \(n,\phi\) uses only \(4n(H-n)-\phi=E\),
which holds also upon differentiation. In particular there is
no loss when \(K_*\) is turning rapidly. Even a coordinate
derivative in \(x\) costs at most \(O(e^{t/4})\) against
\(O(e^{-3t/4})\) times polynomial factors, by
\(\partial_\theta\varpi=-iY\varpi\).

\emph{Counting intersections.}
Write \(W_1,W_2,W_3\) for the three diagonal entries displayed
in \eqref{circle}. For the limiting transition let
\[
 \mu=\frac{W_3}{W_2}=\frac{Z_*-\alpha_0}{Z_*-\beta_0}.
\]
Since \(|Z_*|^2=\alpha_0\beta_0\),
\begin{equation}\label{semicircle}
  |\mu|=q,\qquad
  \operatorname{Re}\mu=\frac{2\kappa^2-y_*}{\beta_0(1-2y_*)},
  \qquad
  \frac{\dd\operatorname{Re}\mu}{\dd y_*}
      =-\frac{(\alpha_0-\beta_0)^2}{\beta_0(1-2y_*)^2}.
\end{equation}
Thus \(\mu\) traces the semicircle in Figure~\ref{fig:align}
as \(y_*\) runs from \(-\kappa\) to \(\kappa\).
The ratio \(|1+\mu|=|W_1/W_2|\) decreases strictly from
\(q+1\) to \(q-1\). It passes \(q\) once and then passes one
if and only if \(q<2\). These are precisely the two events of
\eqref{alignment}. At either event, define
\begin{equation}\label{position}
   a=\begin{cases}\alpha_0 & S<0,\\ \beta_0 & S>1,\end{cases}
   \qquad
   y_{\rm c}=\frac{1+4\kappa^2-a}{4-2a}.
\end{equation}
Indeed \(|1-2Z_*|^2=1+4\kappa^2-4y_*\), while
\(|Z_*-a|^2=a(1-2y_*)\), giving \(y_*=y_{\rm c}\).
Both events occur after the length maximum \(y_*=0\).
The unpaired root, \(W_2\) at the passage and \(W_3\) at the
era crossing, corresponds to the axis with \(b_i=a-y_*\).

We verify that the small errors preserve these counts and
transversality, including as \(q\) approaches one or two. Write
\(L_0=\log t\); below a gap means a lower bound \(c L_0^{-C}\).
The quantities \(\kappa,q-1,|q-2|,1-2\kappa,\alpha_0-\beta_0\)
have gaps, and \(q\le C L_0^3\). Each \(|W_i|\) has a gap by
\eqref{circle}, as does \(|\sum W_i^2|\) by
\(|\mu|=q\) and the unit roots of \(1+\mu+\mu^2\).
All three root separations have gaps on the \emph{entire}
circle. Indeed \(W_1+W_2+W_3=0\) and \(|W_3|=q|W_2|\) give
\begin{equation}\label{circlegaps}
 \frac{|W_1-W_2|}{|W_2|}\ge|q-2|,\qquad
 \frac{|W_1-W_3|}{|W_2|}\ge2q-1,\qquad
 \frac{|W_2-W_3|}{|W_2|}\ge q-1 .
\end{equation}
The two characteristic coefficients now give \(S\)
and its first derivatives in causal directions to small
errors by \eqref{speciality}.

Write \(Y_*=|1+\mu|^2\), \(X_*=q^2\). By \eqref{cutfactor},
\[
 \operatorname{Im}S_{\rm model}
  =c_*z_*(y_*-y_{\rm p})(y_{\rm e}-y_*),
 \qquad c_*>0 ,
\]
where \(y_{\rm p},y_{\rm e}\) are given by \eqref{position}.
Indeed \(\operatorname{Im}\mu/z_*=(\alpha_0-\beta_0)/
[\beta_0(1-2y_*)]\), and \(X_*-Y_*,Y_*-1\) are the
two linear factors shown, multiplied respectively by
\((4-2a)/[\beta_0(1-2y_*)]\). Thus \(c_*\) has a gap.
At the ends \(z_*=0\) the real part lies strictly between
zero and one with gaps by \eqref{speciality}, since
\(\mu=\pm q\). All the rational functions here and their
first two derivatives on the circle are bounded by powers
of \(L_0\). Hence only small neighborhoods of the two centers
can give events. The centers are separated from each other
and the endpoints by gaps; \(y_{\rm e}>\kappa\) for \(q>2\).

To count the intersections, divide the sweep between successive
turns of \(s\) at the levels
\[
     0,\qquad m=\tfrac12\big(y_{\rm p}+\min(y_{\rm e},\kappa)\big),
     \qquad u=\tfrac12(y_{\rm e}+\kappa)
\]
of \(y_*\), using the last level only when \(q<2\).
At the turns \(y_*\) is exponentially close to \(-\kappa,\kappa\),
respectively. Throughout either indicated strip \([0,m]\) or
\([m,u]\), \(|z_*|\) has a gap. Thus we are in the central region
and along every causal direction
\[
   \frac{\dd y_*}{\dd T}
       =\frac{p_j^2}{2H_j n}(1-h^2)+O(e^{-c_1t})>0 .
\]
Each level is crossed just once. The signal
\(z_*\operatorname{Im}S\) has signs \(-,+,-\) at the three
levels, omitting the last sign when \(q>2\). At every zero
in the first strip it has strictly
positive derivative, and in the second strictly negative
derivative, by the factorization above. Hence each strip
contains exactly one crossing. On a first sweep starting at \(s=0\) the direction test still
gives uniqueness for each cut, even for a start inside a strip.

There is a short way to include all causal curves. In optical
time \(\dd u=R\,\dd\lambda\), write a crossing on the normals
as \(u=f(x)\). The implicit function theorem gives a smooth
graph with \(|f'|<1\), by the equal derivative signs along the
two null directions. In fact \(|f(x)-f(y)|<|x-y|\) for any
distinct lifted labels on the arc. Otherwise the straight chord
has \(|\dd x/\dd u|\le1\) and meets the same cut twice. The
line extends through the sweep within a slightly enlarged arc
by the travel bound, contradicting uniqueness. Along a causal
curve \(u-f(x)\) therefore increases strictly with \(u\).
Its signs at opposite turns give one intersection even when
the curve has no tangent there.

\emph{Accuracy of the readings.}
At either crossing, \(|z_*|\) has a gap. Since
\(|\zeta|\le C e^{-|s|}\) on the arc,
\(|s|=O(1+\log\log T_j)\). On the segment back to the zero the first freezing
estimate gives \(|p|\ge |p_j|/2\), \(n\le H\le 2H_j\).
Only the ratio \(2H_j/|p_j|=r_j+1/r_j\) enters the time
estimate. Writing \(\lambda_j\) for the zero in flow time gives
\[
 |T-T_j|\le 2H_j|\lambda-\lambda_j|
   \le 2(r_j+1/r_j)|s|=O((\log T_j)^5).
\]
For an era crossing and its preceding passage \(r_j>1/2\),
so the sharper bound \(|T-T_j|\le5|s|\) holds at both.
For any crossing put \(T_-=\min(T_j,T)\). Along the segment,
area time is at least \(T_-\) and the displacement from zero
never exceeds \(|s|\). Thus \(|J|+W\le e^{-T_-+O(\log T_j)}\).
Since \(p'=-JW,\ H'=-J^2/2\) and the interval in \(\lambda\)
has at most polynomial length, freezing \(p,H\) costs at most
\(\epsilon_j=e^{-2T_-+O(\log T_j)}\). We allow the constant
in this exponent to increase to absorb any fixed power of
\(1/H_j\).
There is a useful parity in \eqref{pencil}:
reversing \(J,W\) conjugates \(\mathsf A\) by
\(\diag(1,-1,-1)\). Its characteristic coefficients
are therefore even in \(R\) at fixed \(s,p,n,\phi,\theta\).
After eliminating \(\phi=4n(H-n)-p^2-J^2\), the terms of
degree zero in \(J,W\) are independent of \(n\). Thus the
coefficient errors at a crossing are \(O(\epsilon_j)\).

At these two cuts the equal lengths cost no accuracy. Indeed,
in units of \(2H_jp_j\) the model roots are
\[
    1-2Z_*,\qquad Z_*-\beta_0,\qquad Z_*-\alpha_0 .
\]
They are separated by \eqref{circlegaps}.
Evaluate the true monic cubic at each model root. Two of the
three factors retain their gaps by the preceding matching
estimate, so the third is \(O(\epsilon_j)\).
The last two model radii have ratio \(q>1\) with a gap.
The corresponding true radii therefore remain distinct.
By the triangle rule for \eqref{alignment} the first must equal
one of them. The last two thus give \(q_{\rm W}\) exactly.
For this pair of equal radii the difference of the model squares
is \((4-2a)(y_*-y_{\rm c})\), up to sign. We obtain on either graph
\begin{equation}\label{twoslopes}
 |q_{\rm W}-1/r_j|+|y_*-y_{\rm c}|
                     \le e^{-2T_-+O(\log T_j)} .
\end{equation}
By \eqref{shadow} one may replace \(r_j\) by \(x_j\) here.
At the two crossings of an era-ending sweep we can also
replace \(T_-\) by either observation time.

\emph{The interval between the cuts.}
Let \(T_{\rm e}\) be the area time of a late era crossing.
From the preceding passage through that crossing, inclusive,
\begin{equation}\label{betweencuts}
     |q_{\rm W}-1/x_j|\le e^{-2T_{\rm e}+O(\log T_{\rm e})}.
\end{equation}
Both strips have a gap in \(|z_*|\), so the freezing and
root estimates hold throughout with \(T_{\rm e}\) in place
of \(T_-\). Match the true roots \(\lambda_i\) to the three
entries in \eqref{circle}, in the displayed order. For
\(\mu=\lambda_3/\lambda_2\) we have \(X>1\) and
\(z_*\operatorname{Im}\mu>0\), with gaps inherited from the
model. But \(z_*\operatorname{Im} S\ge0\) from one cut to the
other. Equation~\eqref{cutfactor} gives \(1\le Y\le X\), hence
\[
          |\lambda_2|\le|\lambda_1|\le|\lambda_3|.
\]
The two roots used in \eqref{semicircle} thus give the extreme
moduli of the true pencil, including both ties. This proves
\eqref{betweencuts} by \eqref{shadow}.
The complex index alone suffices. For \(\sigma\ne0\) let
\(\mathfrak q(\sigma)\) be the largest root modulus divided
by the smallest for
\begin{equation}\label{normalize}
       X^3-dX-d=0,\qquad d=27/(4\sigma).
\end{equation}
Multiplying the roots of the pencil by \(J_2/J_3\)
gives this cubic for \(\sigma=S\), so
\(\mathfrak q(S)=q_{\rm W}\). Conjugation has no effect.
The inversion has a sharp loss at zero. Throughout the
sampling interval, for some fixed \(B\) and all \(\sigma\ne0\),
\[
  \min\{1,\sqrt{2|\sigma|}\}\,
  |\mathfrak q(\sigma)-1/x_j|\le
     T_{\rm e}^{B}(e^{-2T_{\rm e}}+|\sigma-S|).
\]
Here \(T_{\rm e}\) can be taken anywhere in the corresponding
interval on another causal curve in the arc, since both area
times differ from \(T_j\) by \(O(\log T_j)\).
For \(|\sigma-S|\le T_{\rm e}^{-1}\), work in units of
\(2H_jp_j\). Both coefficients and their inverses cost at
most powers of \(\log T_{\rm e}\). Multiplying both
coefficients by \(S/\sigma\) changes the index to \(\sigma\).
Evaluating the new cubic at each old root places a new root
within \(T_{\rm e}^{-1/3}\) times such powers. These three
neighborhoods are disjoint. The other two factors retain
their gaps, giving an error linear in \(|\sigma-S|\) up to
the same kind of loss.

For larger errors use the global estimate
\[
             |\mathfrak q(\sigma)-\sqrt{|d|}|\le3 .
\]
Indeed let \(l\le m\le r\) be the three moduli in
\eqref{normalize} and \(D=|d|=lmr\le3r^2\).
The smallest root gives \(D|l-1|\le l^3\), hence
\(|r/l-r|\le l/m\le1\). The largest gives
\(r|r^2-D|\le D\), so \(|r-\sqrt D|\le\sqrt D/r\le\sqrt3\).
Thus the weighted ratio is bounded, with
\(\sqrt{|\sigma|}\,\mathfrak q(\sigma)\to\sqrt{27/4}\)
as \(\sigma\to0\).

It follows that \(q_{\rm W},1/r_j,1/x_j\) eventually lie on
the same strict side of every positive rational \(m/n\) with
\[
             mn\le e^{2T_-} T_j^{-B_0}
\]
for one sufficiently large \(B_0\), uniformly on the arc.
Indeed \(\log m\le2T_j\), so \eqref{fareygap} gives a gap
of at least \(c T_j^{B_0-3}e^{-2T_-}\). This includes all
\(1\le m,n\le e^{\gamma T_j}\) for any fixed \(\gamma<1\),
since \(T_-/T_j\to1\). In particular
the era crossings correspond exactly to the late passages with
\(q_{\rm W}<2\). On the last sweep of era \(a\),
\eqref{betweencuts} gives \(q_{\rm W}-1=z_{a+1}+o(1)\)
throughout the closed sampling interval. Either reading at
the length maximum works as well. Uniform continuity near
the unit cube now gives \eqref{gausslaw} for every choice
of sampling times.

The measurements can even be separated in space. Take the
triple on another causal curve in the arc on the same sweeps.
The near-flat departures require some care. With
\(\bar q=1/r_j\), the outgoing gap in \eqref{windowread} is
\[
    d=\frac{(1-r_j)^2}{1+r_j^2}\ge\frac1{2T_j^2}
\]
eventually by the exclusions following Lemma~\ref{lem:flux}.
Either peak estimate changes \(d\) by at most \(30\epsilon_j\)
by \eqref{relativeq}. Since \(T_j\le T_{j-1}^3\) and
\(a_j\ge T_{j-1}/8\) eventually, \(\varepsilon=o(d)\). Hence the
error in \(S_+\) is still \(O_\delta(e^{-a_j})\) on the
\emph{entire} sequence.

Equations~\eqref{windowread} and \eqref{integral} now give
\eqref{curve} to vanishing error for any of the three readings.
Indeed they differ from \(1/r_j\) by \(o(1)\), and the curve
is unchanged by replacing \(q\) by \(1/q\). This follows from
\(\sk(q-1)=\sk(-q)\) and reciprocal symmetry. Continuity on
\([0,1]\) therefore covers unbounded parameters as well.
On restriction to \(1\le u<q<v\), each bin from \(a\) to \(b\)
has limiting share \(\log(b/a)/\log(v/u)\) by \eqref{extend},
regardless of endpoints. Refining the partition gives the
image law for every continuous test of the triple.
In the example \(5/2<q<3\), the two lower bounds in the limit from
\eqref{windowpower} are \(288/2197\) and \(72/343\),
respectively.

\emph{Reading the negative axis alone.}
Between consecutive passages there is one era crossing if
the first passage has \(S<-4\), and none otherwise.
The announced value exceeds \(27/2\) if and only if \(S<-27\) at
the passage. Indeed \(S_{\rm p}\) is increasing,
\[
    S_{\rm p}(2)=-4,\qquad S_{\rm p}(\sqrt2)=-27,\qquad
    S_{\rm e}(\sqrt2)=27/2 .
\]
The gaps at \(r_j=1/2,1/\sqrt2\) keep the observed values on
the prescribed sides by \eqref{twoslopes}.

Each observer can choose either crossing afresh for each bit.
In fact let \(t_i\) be \emph{any} time from the announcement
through the corresponding era crossing. Count passages in
\((t_i,t_{i+1}]\). This set of passages is independent of both
choices: after an announcement there is no further passage
through the time of the announced event. Thus even a mixed
record gives the same era lengths.
The rule holds from launch if we start at a sufficiently late
zero with \(1/r_0>2\):
even if there is a passage on the partial sweep, neither an
announcement nor an era crossing can occur there.

\emph{Stability of a finite record.}
With this start one may prescribe any finite number of bits
and intervening lengths. There is a \emph{common area slice}
before which all of them are recorded, with either choice
of mark at each step, throughout a neighborhood of the
initial radial data on the section. One neighborhood works
for all launches on the protected arc.

Indeed take the terminal slice strictly between the turn
following the last required bit and the next turn. The turns
and zeros of \(s\) persist by simplicity. On these finitely
many closed sweeps \(J_2\) stays away from zero, and real
readings avoid
\[
                      -27,\quad -4,\quad 0,\quad 1,\quad 27/2
\]
by the strict gaps above. The signs at the dividing levels
and the derivative tests at cut crossings are strict on
compact sets, including the closed velocity interval
\(|x'|/R\le1\). They persist by continuity. An extra crossing
would have to accumulate at a cut endpoint or at a transverse
zero, both excluded. On the initial partial sweep the
possible negative crossing still announces nothing.
The final partial sweep cannot alter the prescribed prefix.

On the two plateaus continuity of the travel integral up to
the terminal slice keeps each accessible region within its
margin for sufficiently small changes of either sign.
The geodesic equation continues every timelike launch
across this finite strip (Sec.~\ref{sec:fall}); proper time
is strictly increasing there. Thus the assertion applies to
the actual records without any condition on subsequent
returns.

There is also a local curvature scale throughout the intervals
between events. Define the inverse length
\(\mathcal K=\max_l|\lambda_l|^{1/2}\). Both estimates above
gave inverse logarithmic power lower bounds on the normalized
roots at \emph{every} time. Since \(H/2\le nL\le3H/2\), they
imply, uniformly on the arc,
\begin{equation}\label{cutoff}
  c(\log T)^{-C}\le\mathcal K/\Theta\le C,\qquad
  \log(\tau_0\mathcal K)=\eta-\log T+O(\log\log T).
\end{equation}
Here \(\eta\) is evaluated on the normal through the point and
the second estimate uses \eqref{proper} and \eqref{rough}. In
particular the spectral radius diverges uniformly there. At
the first crossing of any sufficiently large level
\(\mathcal K_{\rm cut}\), one has
\(\log T\sim\log\log(\tau_0\mathcal K_{\rm cut})\) by the bounds
on \(\eta\). Curvature need not increase monotonically for this
conclusion. Thus \eqref{rate} also counts passages up to a
curvature cutoff with this last double logarithm as denominator.

\emph{Two observers at one cutoff.}
In the same radial solution there is a stronger conclusion.
Start both records at a common sufficiently late zero and stop each
when its curvature scale first reaches a prescribed level. At any
common level the two passage counts differ by at most two. Set
\[
  B=-\tfrac12\log(R^4\phi),\qquad
  B'=H\ge |s'|,\qquad
  \log\mathcal K=B+\tfrac12\log Y+O(\log T).
\]
The last estimate follows from \eqref{cutoff} and
\(K\LL\sqrt Y=R^2\sqrt\phi\). On the arc \(Y\) is bounded above.
Through the turn after \(T_i\), the largest log curvature
scale therefore does not exceed \(B\) at the turn by more
than \(O(\log T_i)\). At the turn all radial energy is
potential, hence
\[
         \sinh |s|=\Delta\ge\Delta_i,
         \qquad |s|\ge T_i-O(\log T_i).
\]
At the next negative crossing \(|s|=O(1+\log\log T_i)\).
Indeed the model value \(y_{\rm p}\) in \eqref{position}
satisfies, for \(r=r_{i+1}\),
\[
  1-y_{\rm p}/\kappa=
       \frac{(1-r)^2(2-r)}{2(1+2r^2)}\ge (1-r)^2/6 .
\]
Use the gap at \(r=1\), the small error at the crossing and
\(|\sin\theta|(1-|h|)\le2e^{-|s|}\).
Thus \(|\log Y|=O(1+\log\log T_i)\) there. Since \(B'\ge|s'|\),
both the gain in \(B\) since the turn and the excess in
\(\log\mathcal K\) over \emph{every} reading through the
turn on either trajectory are at least
\(T_i-O(\log T_i)\). The running maxima at passages interlace.
This allows a difference of one, plus one for the initial partial sweep.

\subsection{Comparing the two cuts}\label{sec:agreement}
One can test the agreement of the two readings without
reconstructing an incoming parameter. Put \(P(q)=-S_{\rm p}(q)\),
\(E(q)=S_{\rm e}(q)\) for \(1<q<2\). The curve of pairs satisfies
\[
       F(P,E):=P-E-3(PE/4)^{1/3}=0 .
\]
Even along its unbounded end, the absolute residual measures
distance to this curve. Indeed, writing \(v=1/(q^2-1)>1/3\)
gives \(4(P,E)/27=(v(v+1)^2,v^2(v+1))\), so
\[
 1\le\frac{\dd P}{\dd E}
  =\frac{3v^2+4v+1}{3v^2+2v}\le\frac83,\qquad
 \left|\frac{\dd P}{\dd q}\right|
  =\frac{27}2 qv^2(3v^2+4v+1)\ge8 .
\]
For arbitrary \(P\ge0,E>1\) take the point \((P_*,E)\) on
the curve. Write \(D=3(PE/4)^{1/3}\), \(B=P_*-E\).
Factoring \(D^3-B^3\) gives
\[
 F=(P-P_*)\left(1-\frac{27E}{4(D^2+DB+B^2)}\right),\qquad
 \frac14|P-P_*|\le |F|\le |P-P_*|,
\]
since \(27E/(4B^2)=B/P_*<3/4\). The distance in the maximum
norm is therefore between \(3|F|/11\) and \(4|F|\):
moving each coordinate by at most \(\delta\) to reach the curve
requires \(|P-P_*|\le(1+8/3)\delta\).

Take \(E\) at the \(a\)-th era crossing and \(P\) at the last
passage before it, allowing different observers on the same
sweep. Both coordinates differ from the pair at \(1/x_j\) by
at most \(e^{-2T_j+O(\log T_j)}\), by \eqref{twoslopes} and the
logarithmic gap from the pole in \eqref{alignment}. By
\eqref{actualclock}, for every \(0<b<\pi^2/(6\log 2)\),
\[
            |F_a|\le\exp[-\exp(ba)]
\]
for all sufficiently late pairs. In particular \(F_a=o(10^{-a})\).

What if the two observers sample different radial motions?
Write \(\mu=\gamma\times\gamma\) for the product of the measures
in \eqref{gausslaw} and set, on the open unit square,
\[
   f(z,z')=F(P(1+z),E(1+z')),\qquad
   A_t=\{|f|\le t\},\qquad \Phi(t)=\mu(A_t).
\]
Thus \(\Phi\) describes the residual for two independent draws.
Pair a passage on one orbit with a crossing on the other,
then proceed in order. The regular slices at which the two
records begin can be different.

\begin{proposition}[Accidental agreement]\label{prop:agreement}
For any prescribed sequence \(0\le w_a\le1\) let
\(C_N=\#\{1\le a\le N: |F_a|\le w_a\}\). For almost every pair
of phases, \(C_N\) stays bounded if \(\sum w_a<\infty\).
Otherwise
\[
    C_N\sim\sum_{a\le N}\Phi(w_a)
    \ \sim\ c_*\sum_{a\le N}w_a,\qquad
    c_*=\frac{15+54\log 3-106\log 2}{36\log^2 2}
        =0.04922798\ldots ,
\]
where the second equivalence requires \(w_a\to0\).
In particular the tolerance \(1/a\) admits
\(c_*\log N+o(\log N)\) matches. Almost surely the number
is infinite for precisely the powers \(a^{-\alpha}\)
with \(0\le\alpha\le1\).

Even after inspecting the readings and deleting \(o(N)\) of
the first \(N\) from each record, pair the survivors in order.
The fraction passing a common tolerance \(t\) tends to
\(\Phi(t)\), uniformly in \(t\ge0\).

For any prescribed countable family of tolerance sequences
all these conclusions hold on the same set of full measure.
One may inspect the records before choosing the sequence,
which observer supplies the passages, and the starting era
of each record.
\end{proposition}

\begin{proof}
\emph{The acceptance region.}
Since \(-E'(q)\ge3\), we have \(\partial_{z'}f\ge3\).
Thus vertical sections of \(A_t\) are intervals and
\[
  \mu\{\,\big||f|-t\big|\le\delta\,\}\le8\delta
\]
by the bounded Gauss density. Horizontal sections for \(t\le1\)
are intervals too. Indeed for \(p\ge1,\ e>1\), put
\(D=3(pe/4)^{1/3}>1\). If \(|F(p,e)|\le1\), then
\(e\le p\le8e\) by \(p-e\ge D-1\) and
\(|p-P_*|\le4,\ P_*\le4e\) at height \(e\).
Throughout \(p\ge e\), \(D^4\ge D^3\ge27e^2/4\), so
\(D^2>9e/4\) and \(\partial_p F=1-9e/(4D^2)>0\).

This also controls errors in a pair that passes. If
\(p',e'\) differ from \(p,e\) by at most \(\delta\le1\),
then \(|pe-p'e'|\le10e\delta\). Factoring the difference of
cubes again gives \(|D-D'|\le30\delta\), hence
\(|F(p,e)-F(p',e')|\le32\delta\). Start with whichever pair
passes. With \(\delta=10^{-a}\) the band estimate, invariance
and Borel--Cantelli show that replacing the observed heights by
the ideal ones changes only finitely many decisions. This uses
the absolute accuracy above, uniformly over the observing arcs.

\emph{Volume near the diagonal.}
For \(q=1+z\), on the diagonal we have \(D=(q^2-1)E(q)\) and
\[
     d(q):=\partial_{z'} f(z,z)
          =\frac{9q(q^2+2)(2q^2+1)}{2(q^2-1)^4}.
\]
At fixed \(z\) the vertical section has Gauss mass
asymptotic to \(2t/[q\,d(q)\log 2]\) as \(t\downarrow0\).
It is bounded by \(4t\), so
\[
    \lim_{t\downarrow0}\frac{\Phi(t)}t
      =\frac{2}{\log^2 2}\int_1^2\frac{\dd q}{q^2d(q)}
      =c_* .
\]
Indeed with \(r=q^2\) a primitive including the prefactor is
\[
    \frac{2r+27\log(2r+1)-27\log(r+2)-13\log r-2/r}{18\log^2 2}.
\]
In particular \(\Phi(t)\asymp t\) on \([0,1]\).

\emph{Counting visits.}
Philipp \cite{Philipp} counts visits of a single continued
fraction to prescribed intervals. For our two orbits it
suffices to use the interval property in each coordinate.
By change of variables the adjoint of composition with \(G\)
in Gauss measure is
\[
    \LL g(x)=\sum_{j\ge1}p_j(x)g(1/(j+x)),\qquad
    p_j=T_j-T_{j+1},\qquad T_j(x)=\frac{1+x}{j+x}.
\]
It contracts Lipschitz constants by a factor at most \(7/8\).
For \(x<y\), first move the arguments at weights \(p_j(x)\).
The cost in units of \((y-x)\operatorname{Lip}(g)\) is at
most \(5/8\), since \(p_1\le1/2\) and all later branches
have slope at most \(1/4\) in modulus. To change the weights,
subtract \(g(1/(2+y))\) from each value. All arguments are
within \(1/2\) of this second argument. Now \(p_1\) decreases
and \(p_j\) increases for \(j\ge3\), by the sign of
\(j(j-1)-(1+x)^2\). The sum of absolute changes excluding
\(j=2\) is the increment of \(T_2+T_3\), at most \((y-x)/2\).
This costs at most another \(1/4\).

For an interval \(I\) majorize its indicator by a function
falling linearly to zero over distance \(\eps=(15/16)^k\).
It costs at most \(4\eps\) in mass and its \(k\)-th iterate
under \(\LL\) has oscillation at most \((7/8)^k/\eps\le\eps\).
Thus for bounded measurable \(g\ge0\),
\[
     \int_I g(G^k z)\,\dd\gamma(z)
       \le(\gamma(I)+5\eps)\int g\,\dd\gamma .
\]
For \(\mathcal G=G\times G\) and any measurable \(B\) this gives
\[
     \mu(A_t\cap\mathcal G^{-k} B)
        \le(\mu(A_t)+10\eps)\mu(B),\qquad 0\le t\le1 .
\]
Indeed apply the interval estimate on vertical sections first.
The remaining weight is the vertical mass of \(B\) at \(G^k z\).
Integrate the vertical mass of \(A_t\) against it by taking
horizontal sections and applying the estimate again.

Consequently the variance of the ideal count is at most
\(321 W_N\), where \(W_N=\sum_{a\le N}\Phi(w_a)\), by summing
the geometric series over lags. For \(W_N\to\infty\), apply
Chebyshev and Borel--Cantelli when \(W_N\) first exceeds each
successive square. Monotonicity interpolates, giving
\(C_N/W_N\to1\). Bounded \(W_N\) gives finitely many visits.
For the simultaneous assertion on powers use \(1/a\) and a
countable sequence of exponents decreasing to one from above.

\emph{Concentration for a whole record.}
The same inverse branches control statistics chosen by optimizing
over possible pairings. Regard a digit and its bit as one letter.
Let \(H_N(x,y)\) count distinct positions at which two strings
of \(N\) letters differ. Suppose a score \(0\le V\le1\) on two
records changes by at most \(s\) times the total number of changed
letters. With expectation in \(\mu\), we claim
\[
   \int e^{t(V-\mathbb E V)}\dd\mu
       \le \exp\{2+2N(10st)^2\},\qquad 10s|t|\le1 .
\]
Concentration for separately Lipschitz functions of dynamical
orbits is studied in \cite{CG}. Here the bit has a jump at
\(\alpha=\sqrt2-1\), which is fixed by the second inverse branch.

Freeze one record. Write \(J(x,y)=1\) if the closed interval
with endpoints \(x,y\) contains \(\alpha\) and zero otherwise.
If
\[
   |g(x)-g(y)|\le s\big[8|x-y|+J(x,y)+H_n(x,y)\big],
\]
then \(\LL g\) satisfies the same inequality with \(n-1\) for
\(n\ge1\). Indeed moving the arguments as above costs
\(5s|x-y|\) for the continuous term. Only branch two can
straddle the cut. Its weight is at most \(1/2\), paying for
both the new bit and the jump term. The remaining letters
cost \(sH_{n-1}\). When changing the weights, the values
at a common tail differ from the second value by at most
\((8/2+1+1)s=6s\), costing \(3s|x-y|\).

At a common tail the oscillation over all branches is at most
\(10s\). Subtract the conditional mean and use
\(e^v\le1+v+v^2\) for \(|v|\le1\). This gives
\(\LL(e^{tg})\le e^{t\LL g+(10st)^2}\).
After \(N\) steps the remaining oscillation is at most \(9s\).
Integrate by invariance and repeat for the conditional mean
as a function of the other record. This proves the claim.
For \(s=1/N\), taking \(t=\pm\delta N/400\) bounds the
Lebesgue area of \(|V-\mathbb E V|\ge\delta\) by
\(8\exp(2-\delta^2 N/800)\) for \(0<\delta\le1\).

\emph{Missing readings.}
Here is a stronger form for the discrete readings. Fix a length
\(k\) and an accuracy \(\delta>0\). Except on a set of phase
pairs of area \(O(e^{-cN})\), the distribution of complete
\(k\)-blocks in the paired list of surviving lengths and bits
differs from the product block law by less than \(\delta\)
in the sum of absolute differences, simultaneously for every
matching deleting at most \(\eta N\) on each side. Here
\(c,\eta>0\) depend only on \(k,\delta\). Thus even the test
of the two histories may be chosen after inspecting them.

It suffices to control a single word to any fixed tolerance.
Indeed for probabilities \(p,q\) on a countable alphabet,
\(\sum|p-q|=2-2\sum\min(p,q)\). Retain finitely many words
carrying all but \(\delta/4\) of the product mass and control their
frequencies to total error below \(\delta/4\).

For a fixed matching of \(M\) pairs count this word at the
retained starts, first reading the next \(k\) letters on each
original string, including the start itself. Invariance gives
expected count \(M\) times the product probability.
Each letter can affect at most \(k\) starts. Divide the count
by \(2Nk\) and apply the estimate just proved to the first
\(2N\) letters on each side. Thus an error of any fixed
positive fraction of \(N\) costs exponentially small area,
uniformly in the matching. Reading on the matched list instead
changes at most \(2k\eta N+k\) starts, including incomplete
ends. Finally there are at most
\[
    \left(\sum_{i\le\eta N}\binom Ni\right)^2
       \le [t^{-\eta}(1+t)]^{2N},\qquad 0<t<1,
\]
matchings. Taking \(t\) small and then \(\eta\) small proves
the assertion.

By summability take every \(k\) and every rational tolerance.
The surviving phase pairs then have limiting law \(\mu\):
at fixed depth only \(o(N)\) digit windows meet a deletion, and
the cylinders shrink uniformly with depth. Inverting the measured
heights gives the same law by \eqref{twoslopes}. Since \(|f|\)
is continuous in the open square and its distribution has no
atoms, a finite grid of quantiles gives uniform convergence.

Finally \(G^i\times G^j\) and interchange of the two coordinates
preserve \(\mu\). Intersect the full measure sets for both orders,
all \(i,j\ge0\) and the prescribed sequences. The replacement
of ideal by observed heights uses only eventual accuracy on
each record, so their starting slices and error bounds can
be chosen independently.
\end{proof}

These conclusions transfer to the expansion parameters on
the sections of \eqref{lip} by the bi-Lipschitz change of phase
and the countably many smooth inverse branches leading to
any specified era.

In particular the second expansion can itself serve as the first
in another comparison. On a section of positive length, remove a
measurable null set \(N\) containing the exceptions to Fubini's
conclusion and to the density theorem. From each remaining \(l\)
one can take \(l+\epsilon\) in the same set for a fraction tending
to one of the positive steps from zero. Indeed, deleting
\(N-l\) costs no length. This works simultaneously for any
prescribed countable list of tolerance sequences.

\subsection{A geodesic and its Jacobi field}\label{sec:fall}

A freely falling observer can see the length maximum in the
separation of neighboring trajectories. Translate a geodesic by
the isometry generated by \(X\). The variation field is the
Jacobi field \(X\), and for unit tangent \(u\) the squared
separation in the rest space is
\[
                 |X|^2+g(u,X)^2 .
\]
The second term is a conserved momentum squared. Thus both
lengths have precisely the same extrema, at any boost. We must
still determine whether motion across the wave creates or erases
maxima.

\begin{corollary}\label{cor:fall}
Suppose a radial solution satisfies the late bounds of
Lemma~\ref{lem:flux} and its two consequences. Fix a closed arc
away from the poles. Every timelike geodesic starting over this
arc on a sufficiently late slice has a limiting label on a slightly
larger arc. On each complete late sweep \(|X|\) has a unique
maximum in free fall, strictly before the passage. Its time
differs from that of the maximum on the limiting normal by at
most \(e^{-\beta T_j}\), in either \(T\) or \(\lambda\), for
any fixed \(\beta<1\) and all sufficiently large \(j\). At the
moving maximum,
\begin{equation}\label{movingreading}
  |\AAc-\mathfrak a(1/x_j)|+|q_{\rm sc}-1/x_j|
                    \le e^{-\beta T_j}.
\end{equation}
The tests
\begin{equation}\label{twotests}
        \AAc<3/10,\qquad \AAc<1/(9\sqrt2)
\end{equation}
give respectively the same decisions as \(\RR<7/4,\ \RR<7/6\)
on the normal. The bounds for these statements are uniform in
initial velocity. The conclusions \eqref{rate}--\eqref{gausslaw}
hold for these geodesics whenever they hold for the normals,
using each geodesic's own remaining proper time. One can use
either \(q_{\rm sc}\) at its maxima with the first test in
\eqref{twotests} for retention, or the crossings of the speciality
index with the rule \eqref{alignment}. The integral
of intrinsic curvature still uses the area slices and
\(\dd\eta=L\,\dd T\), the expansion times the normal time separation.
\end{corollary}

\begin{proof}
Write the past unit tangent as \(\Gamma V^a e_a\), where
\(V=(1,v)\), \(|v|<1\) and \(\Gamma=(1-|v|^2)^{-1/2}\).
Put \(b_3=v^3\), so \(x'=Rb_3\). By \eqref{rough}
\[
 |x(T)-x_\infty|\le\int_T^\infty c(t)\,\dd t
                   \le C T(\log T)^3 e^{-T}.
\]
The same integral controls the total proper acceleration of the
area normal. Indeed \(\partial_x\log N=-f_x/2\), so its magnitude
times \(\dd\tau\) is \(|J\zeta|\,\dd\lambda/2\), and
\(J\zeta\sin\theta=\omega R(h+\cos\theta)\).

The frame brackets at \eqref{brackets}, multiplied by \(\LL=nN\),
are bounded by \eqref{reconstruct} and \eqref{radialvars}.
Hence so are the scaled connection coefficients
\(\LL\Gamma^c_{ab}\) by the Koszul formula. Since
\(\dd\lambda/\dd\tau=\Gamma/\LL\), the geodesic equation reads
\[
   (\log\Gamma)'=-\LL\Gamma^0_{ab}V^aV^b,\qquad
   (v^i)'=-\LL\Gamma^i_{ab}V^aV^b-v^i(\log\Gamma)' .
\]
This gives continuation across finite regular strips and a
uniform bound on \(|b_3'|\).

In fact the following argument works for any \(x'=Rb_3\)
with \(|b_3|\le1\) and a fixed bound on \(|b_3'|\).
Write \(D_\theta=W-hJ=\omega RY\). Along the observer
\((h,\zeta)'=(\zeta,-h)(p\zeta+D_\theta b_3)\).
Thus the logarithmic slope of the length satisfies
\begin{equation}\label{movingslope}
 \begin{aligned}
 G&=-2(\log |X|)'=ph+J\zeta b_3,\\
 G'&=(p\zeta+D_\theta b_3)^2-W^2
       +WD_\theta(1-b_3^2)+J\zeta(b_3'-nb_3).
 \end{aligned}
\end{equation}
Here we used \(p'=-JW\) and \(J'=pW-nJ\). Since
\(D_\theta,J\zeta=O(R)\) on the larger arc, at every zero
of \(G\) we have
\[
          ph=O(R),\qquad G'=p^2-J^2+O(R).
\]
On the sweep \(E\ge v_{j+1}^2\) dominates \(R\) by
\eqref{rough} and the bound on successive \(T_j\).
In the central interval \(|s|\le T_{j-1}/4\), \(J^2\) is
exponentially small, so every zero crosses upwards. Outside
it \(|h|\) is close to one, hence \(p^2=O(R^2)\) at a zero
and the crossing is downwards. This includes any stationary
turn. Both turns lie outside the central interval since \(p=0\)
there. At the turns \(|X|<1\), whereas \(|X|=1\) at the zero
of \(s\). An interior maximum therefore exists. It is unique
since all zeros in the central interval have the same crossing
direction.

At the maximum \(|p|\) has an inverse power lower bound, so
\(h\) is small and \(s\) bounded. As in \eqref{offset} this
places the maximum at \(T=T_j+O((\log T_j)^3)\). Now
\[
       |h|+|\theta-\theta_\infty|\le e^{-T_j+o(T_j)}.
\]
The same bound holds for the difference in \(s\) from the peak
on the limiting normal, since \(h=\tanh\xi\) and the angular
part of \(\xi\) has derivative \(1/\sin\theta\).
Dividing by the minimum of \(|p|\) on this segment gives the
claimed time estimate. In the notation of
Section~\ref{sec:align}, \(y_*\) is exponentially small here.
The sign of \(z_*\operatorname{Im}S\) is still negative by the
gap at zero. Thus the passage lies strictly ahead.

For the scalar reading use \eqref{quadratictrace} directly.
Replacing \(p,H\) by \(p_j,H_j\), \(W,J,h\) by zero and
\(\zeta\) by its sign costs at most \(e^{-T_j+o(T_j)}\)
in the polynomial, by \eqref{frozen} and boundedness of \(s\)
back to the zero. The absolute imaginary part of the resulting
polynomial is \(6H_j v_j^3\), and the quotient is
\(\mathfrak a(1/r_j)\). Division costs only a power of \(T_j\).
So does inversion, by the factored difference following
\eqref{offset}. This proves \eqref{movingreading} by
\eqref{shadow}. The separations following Lemma~\ref{lem:flux}
give \eqref{twotests} upon evaluating at \(2,\sqrt2\).
By \eqref{fareygap}, comparisons of \(q_{\rm sc}\) with all
positive rationals \(m/n\) satisfying \(mn\le e^{\eta T_j}\)
are simultaneously correct for any fixed \(\eta<1\).

At the passage the same two tests read \(q_{\rm W}<2\) and
\(q_{\rm W}<\sqrt2\). The first announces an era crossing
before the next maximum. The second gives \(S>27/2\) at
that crossing. The integral between the windows uses
\(\dd\eta=L\,\dd T=\Gamma\Theta\,\dd\tau_{\rm geo}\).

For the clock, the useful momentum is \(b\Gamma\). It is bounded
by \(C\Gamma(A)\) on the whole circle by the mass shell and the
momentum estimate below. The latter uses only the radial bounds.
Now \(RY\) and \(R/Y\) are at most \(R+2|J|/\omega\), and
\(b=R\sqrt{\phi/Y}/K\le C H\sqrt R\le n\) at late times.
Two decreasing functions bracket the remaining proper time:
\begin{equation}\label{properpair}
 \frac{R^4\phi}{C\Gamma(A)}\le\Delta\tau_{\rm geo}\le R .
\end{equation}
Indeed \(\dd\tau_{\rm geo}/\dd\lambda=Rb/\Gamma\le -R'\).
For the other direction \eqref{energy} gives the cancellation
\[
 -(R^4\phi)'=2H R^4\phi
 =2H K^2 RY\,(b\Gamma)\,\frac{\dd\tau_{\rm geo}}{\dd\lambda}.
\]
Integration to zero area proves \eqref{properpair}.
Thus by \eqref{rough}
\[
   c_4 T\le \log(\tau_0/\Delta\tau_{\rm geo})
          \le C T(\log T)^3+\log\Gamma(A)
\]
at late times. Taking one more logarithm proves the clock law for
each geodesic. The curvature cutoff law following \eqref{cutoff}
also holds if the inverse length is measured by the rest-frame
quantity \((|\EE|^2+|\BB|^2)^{1/4}\). It dominates \(\mathcal K\)
by the spectral radius bound. It is at most \(C\Gamma\Theta\)
by the transformation on self-dual two-forms in
Section~\ref{sec:instant}. Here \(\log(1/b)\le C T(\log T)^3\)
by the same bounds, giving the same double logarithm.
\end{proof}

\emph{Accelerated clocks.}
How much can acceleration change the frequency of curvature
passages? Compare the traveller with a fixed normal at a nonpolar
angle \(\theta_*\). At equal \(T\) we have
\[
 N(T,x)\le\frac{2}{|\sin\theta_*|}N(T,x_*).
\]
Indeed \(N^2\) is proportional to \(Y^{-1}\), which by
\eqref{polar} is at most \(2\cosh s\) everywhere and at least
\(\tfrac12\sin^2\theta_*\,\cosh s\) at the reference point.
Integrating \(\dd\tau\le N\,\dd T\) gives the same inequality for
remaining proper times. This comparison needs only an absolutely
continuous causal path with strictly increasing proper time.
By \eqref{rate} the normal frequency bounds the upper limit on
the traveller's clock. If the rate converges on one
interval of positive length, division by \(N_B/\log T\) shows that
\(\log T/\log\log(\tau_0/\Delta\tau)\) converges. This gives
the common factor on all intervals, independently of \(\tau_0\).

Every factor in \([0,1]\) occurs even with the entire sequence
of area dates and scalar readings fixed. Keep \(x=x_*\) and move
along \(X\).
Write \(y\) for the remaining time on the normal in fixed units,
\(z=\log(-\log y)\), and prescribe remaining time on board by
\[
 \Phi(y)=\exp[-\exp P(z)],\qquad P(z)=\alpha z+\beta z^2,\quad \alpha\ge1,\quad \beta\ge0 .
\]
For \(z\ge2\), put \(d_*=P(z)-z\). Then \(1\le P'(z)\le1+d_*\) and
\[
 0<\Phi'(y)=P'(z)\exp\{d_*-e^z(e^{d_*}-1)\}\le1 .
\]
It suffices to take \(\dd\xi^1/\dd T=N\sqrt{1-\Phi'(y)^2}/\sqrt Y\)
and \(\xi^2\) constant. The rate factor is the limit of \(z/P(z)\),
equal to \(1/\alpha\) for \(\beta=0\) and zero for \(\beta>0\).

\subsection{Free fall from a fixed regular slice}\label{sec:liouville}

In Kasner, particles with nonzero momentum in a contracting
direction approach light speed near the singularity
\cite[Eq.~(13)]{CMR}. Here the principal directions can keep
changing. We will see that almost every geodesic from a fixed
regular slice approaches one of just two velocity directions
relative to the area normals. The distribution of the final
transverse momentum is the same on every radial background.
At zero Killing momenta the exceptional trajectories approach
rest. Their final positions distinguish them all.

\begin{proposition}[Geodesic data at zero area]\label{prop:liouville}
Fix the two Killing momenta \(\mu_1,\mu_2\) of a past unit
timelike geodesic and use transverse position and covariant
momentum \((x,\pi)\) on any one regular slice \(T_0\).
On every radial solution the mechanical momentum
\(\rho=\pi-\mu_a A^a(T,x)\) has a limit \(r=\rho_\infty\).
Put \(d_\mu=\mu_2-Q_0\mu_1\). Then
\[
   K\big|\pi-\mu_a A^a_\infty(x)-\rho_\infty\big|
       \le \sqrt{1+4\mu_1^2}\,RH .
\]
Here the limiting connection is evaluated at the \emph{current}
position of the particle. The error is independent of both the
transverse boost and the second Killing momentum.
The current mechanical momentum and radial fields also give
an estimate without the limiting connection. With \(M=4n^2+\phi\),
\[
 \left|K(\rho-r)-2n d_\mu+\frac{\mu_1 M}{\omega}\right|
 \le \sqrt{1+4\mu_1^2}\,RH
      +\frac{|\mu_1\cos\theta|}{\omega}\,n\sqrt{4n^2+2\phi}.
\]
The limit is jointly continuous in the radial data
\(R,s,p,n,\phi\) on the launch slice, \(\omega,K,\mu_1,d_\mu\),
the spatial angle \(\theta\) at launch and the initial mechanical
momentum. At each fixed \(x\)
and \(\mu\) it takes every real value as the launch momentum
\(\pi\) varies. For each \(\mu\), on one spatial period,
\begin{equation}\label{momentumlaw}
              r_*(\dd x\,\dd\pi)=P_0\,\dd r .
\end{equation}
Thus \(r\ne0\) for almost every launch, both at fixed \(\mu\)
and for canonical volume. On this set the velocity approaches
the transverse axis. We have \(b\Gamma\to|r|\),
\(v^3\to\operatorname{sgn} r\) and
\begin{equation}\label{axialrate}
 \frac{K}{\sqrt\phi}(v^1,v^2)\longrightarrow
       \left(0,\frac{d_\mu}{|r|}\right),\qquad
 \frac{K^2}{\phi}(1-|v^3|)\longrightarrow
       \frac{d_\mu^2}{2r^2}.
\end{equation}

At \(\mu=0\) the launches with \(r=0\) form a simple closed
curve on the cylinder. Along them \(v\to0\). Every final
transverse position occurs exactly once on the curve. A particle
ending at either pole stays there throughout. Including the two
cyclic coordinates gives an embedded torus of initial states
\(\iota:\T^3\to T^*\T^3\) parametrized by final position.
For the canonical flow \(\Phi_T\) from \(T_0\) we have
\[
 \Phi_T(\iota(y))\longrightarrow(y,0),\qquad
 \Phi_T^{-1}(y,0)\longrightarrow\iota(y)
\]
uniformly in \(y\in\T^3\).

The remaining transverse light travel
\(\ell=\int_{T_0}^\infty c\,\dd T\) is finite if and only if
one launch with \(r\ne0\) has a limiting transverse position
on the circle. If \(\ell=\infty\), every such launch crosses
every meridian arbitrarily late.

Suppose \(\ell<\infty\), as holds under \eqref{rough}. Then
\[
       \frac{K(\rho-r)}{2n}\longrightarrow d_\mu .
\]
The map \((x,\pi)\mapsto(x_\infty,\pi_\infty)\) is an
area preserving homeomorphism. Including both orbit
coordinates and their momenta gives a volume preserving
homeomorphism \(\Phi_\infty\) of \(T^*\T^3\).
In both directions the finite time maps converge uniformly
on compact sets, including at \(r=0\).
On a strip \(|\mu_1|\le M\), \(M\ge0\), the canonical maps
\(\Phi_T\) converge uniformly if and only if \(A^2(T_0,x)\)
is constant in \(x\). Otherwise \(|\pi(T)-\pi_\infty|\) is
unbounded even on \(\mu_1=0\) for every sufficiently late \(T\).

Over the open set \(\pi_\infty\ne\mu_a A^a_\infty(x_\infty)\)
this is a smooth symplectic diffeomorphism. The convergence is
smooth on compact subsets of its preimage.
The action is minus the remaining proper time on \(T_0\),
\[
  \dd\Delta\tau=\vartheta-\Phi_\infty^*\vartheta,\qquad
  \vartheta=\pi\,\dd x+\mu_a\,\dd\xi^a .
\]
Light rays give the corresponding homeomorphism on the
punctured cotangent bundle. It preserves \(\vartheta\)
itself on the smooth part. For compact sets of nonzero
covectors, the limits of zero mass and zero area commute
uniformly for both the maps and their inverses.

In almost every radial solution, and on every background
selected on the section in Sec.~\ref{sec:precision},
Corollary~\ref{cor:fall} applies at late times for almost
every launch. This holds both for canonical volume and for
\(\dd x\,\dd\pi\) at \emph{each} fixed pair of Killing
momenta, including zero. Along these geodesics
\(v^3\to 1\) or \(-1\). At the length maxima and the crossings
of either cut we eventually have
\begin{equation}\label{equipartition}
       \left|\frac{|\BB_{\rm geo}|^2}{|\EE_{\rm geo}|^2}-1\right|
           \le R^4 e^{-\Xi(T)/8}.
\end{equation}
For every fixed fast geodesic (\(\mu\ne0\) or \(r\ne0\)),
\eqref{equipartition} holds throughout the interval
\eqref{corewidth} on each late sweep, even at the poles.
By \eqref{rough} this includes
\(|s|\le c T_j/(\log T_j)^5\) for some \(c>0\).
On the closed arcs it covers the entire interval
from each announcing passage through its era crossing.
Thus the two powers approach equality in the moving frame
even as the scalar \(\AAc\) distinguishes the passages.
\end{proposition}

\begin{proof}
For a general metric \eqref{metric}, put
\(\rho=\pi-\mu_a A^a\), with summation over the orbit directions.
The mass shell equation gives the Hamiltonian for evolution in
\(T\) as a Euclidean norm,
\begin{equation}\label{hamilton}
   -\pi_{(T)}=\mathsf H=
   \left|\left(N,\ \frac{N\mu_1}{\sqrt Y},\
       \frac{RD}{K}(\mu_2-Q\mu_1),\ c\rho\right)\right|.
\end{equation}
Here \(\pi_{(T)}\) denotes the covariant time component of the geodesic
momentum. Hamilton's equations in \(x,\pi\) preserve area on the
cylinder at finite times. The two orbit coordinates are cyclic.
Write \(\Lambda=(N,\Lambda_1,\Lambda_2)\) for the first three
entries in \eqref{hamilton}. Projection on the orthonormal frame gives
\[
   \mathsf H=N\Gamma,\qquad
   \mathsf H v=(\Lambda_1,\Lambda_2,c\rho),\qquad
   \frac{\dd\tau_{\rm geo}}{\dd T}=\frac{N^2}{\mathsf H}.
\]
Since \(x_T=\partial_\rho\mathsf H=cv^3\), differentiation of
\(\rho\) cancels the spatial derivative of the connection.
A second cancellation occurs in \(c\rho\). The term
\(c_x x_T\rho\) cancels the contribution of \(c_x\) to the force,
leaving
\[
 \begin{aligned}
   \frac{\dd\rho}{\dd T}
      &=-\left.\partial_x\mathsf H\right|_\rho-\mu_a A^a_T,\\
   \frac{\dd(c\rho)}{\dd T}
      &=\left(\frac{D^2}{2}-1\right)c\rho
        -\frac{c}{2\mathsf H}\partial_x|\Lambda|^2-D\Lambda_2 .
 \end{aligned}
\]
Here \(c\mu_a A^a_T=D\Lambda_2\) by \eqref{connection}.
In particular the connection itself drops out of the equations for
\(x,c\rho\) and the clock. At fixed \(\rho\) the derivative
of \(\mathsf H\) is the projection of
\((\partial_x\Lambda,c_x\rho)\) onto the unit vector in the
direction of the mass shell vector in \eqref{hamilton}. Thus
\begin{equation}\label{geobound}
 \left|\frac{\dd\rho}{\dd T}\right|
 \le \sqrt{|\partial_x\Lambda|^2+c_x^2\rho^2}
         +\frac{nD^2}{K}|\mu_2-Q\mu_1| .
\end{equation}

\emph{A uniform momentum estimate.}
On a radial solution \(\phi=-2n'\), and \(Q\) is bounded with
all spatial derivatives. By \eqref{connection} the connection
converges in \(C^\infty\). Set
\(\widehat\pi=\pi-\mu_a A^a_\infty(x)\).
At fixed \(\mu\) this translation is canonical and independent of time.
Integrating \eqref{connection} at fixed \(x\) gives
\[
 K(\rho-\widehat\pi)=2n d_\mu-\frac{\mu_1}{\omega}(M-P\cos\theta),
 \qquad P=\int_\lambda^\infty p\phi\,\dd\lambda ,
\]
where the angular mean of the impulse is
\begin{equation}\label{impulsemean}
 M=\int_\lambda^\infty 2H\phi\,\dd\lambda=4n^2+\phi=4nH-E .
\end{equation}
Indeed \((4n^2+\phi)'=-2H\phi\) and \(4n^2+\phi\to0\).

We need a joint bound on \(P\) and the instantaneous wave energy.
For every real \(a\) the constraint gives
\[
 -\big[(4+a^2)n^2+2\phi\big]'
   =\big[a^2 n+4(H-n)\big]\phi\ge 2a p\phi.
\]
Thus \(2aP\le(4+a^2)n^2+2\phi\). Taking \(a=P/n^2\) gives
\[
 P^2\le n^2(4n^2+2\phi)=\tfrac14(M^2-\phi^2),\qquad
 \phi E+P^2\le4n^2H^2 .
\]
For the last inequality use
\(4n^2H^2-\phi E-n^2(4n^2+2\phi)=(E-\phi)^2/4+2n^2 E\).

Put \(Z=R/Y\) and \(W=b\Gamma=\mathsf H/c\). Its four components in
\eqref{hamilton}, after division by \(c\), are
\[
 \frac{\sqrt{\phi}}K
 \left(\sqrt{RZ},\ \mu_1 Z,\ \mu_2-Q\mu_1,\ 0\right)
 +\left(0,0,0,\widehat\pi+\mu_a(A^a_\infty-A^a)\right).
\]
Differentiate at fixed \(\widehat\pi\).
Since \(Z_x=J\sin\theta,\ Q_x=p\sin\theta\) and
\(R|\sin\theta|\le Z\) by \eqref{hj}, the squared length of the
derivative of the first vector is at most
\((1/4+\mu_1^2)\phi E/K^2\).
The two derivatives are orthogonal and the second has length
\(|\mu_1 P\sin\theta|/K\). Thus the squared norm of the full derivative,
multiplied by \(K^2\), is at most
\(\phi E/4+\mu_1^2(\phi E+P^2)\le (1+4\mu_1^2)n^2H^2\).
Hamilton's equation gives
\[
  K|\widehat\pi_T|=Kc\,|\partial_x W|_{\widehat\pi}
       \le\sqrt{1+4\mu_1^2}\, RH .
\]
This bound gives continuation in either direction on every
compact regular interval. Integration to infinity gives the
same bound for the entire remaining change since \(H\)
decreases and \(R=e^{-T}\). The limit is
also that of \(\rho\), even if the position has no limit.
Dividing by \(\sqrt{1+4\mu_1^2}\) gives uniform convergence
over the entire phase space. On the launch slice \(r\) differs
from \(\pi-\mu_a A^a_\infty(x)\) by a bounded amount at fixed
\(\mu\). Continuity therefore gives surjectivity at each position.

For joint continuity use the bound on \(P\) to eliminate
\(\widehat\pi\), obtaining the estimate in the statement.
Since \(|P|\le M/2\) and \(M\le4nH\), this gives
\[
 K|\rho-r|\le\big(\sqrt{1+4\mu_1^2}\,R+2|d_\mu|
                     +6|\mu_1|H/\omega\big)H .
\]
The right hand side decreases to zero and is continuous in
the parameters at each finite time. The convergence is therefore
locally uniform. At finite times the equations for \(\theta,\rho\)
are smooth and involve the second momentum and \(Q_0\) only through
\(d_\mu\), by \eqref{reconstruct}. Use \(\lambda\) measured from
the launch slice when varying the initial area.

To obtain \eqref{momentumlaw}, take \(a\le b\) and
\(\epsilon>0\). At a sufficiently late finite time
\(|\widehat\pi-r|\le\epsilon\) for all launches at this \(\mu\).
Hence
\[
 \{a+\epsilon\le\widehat\pi\le b-\epsilon\}
 \subset\{a\le r\le b\}\subset
 \{a-\epsilon\le\widehat\pi\le b+\epsilon\}.
\]
The two outer sets have areas \(P_0(b-a\mp2\epsilon)_+\)
by finite-time area preservation and the momentum translation
at the current position. Letting \(\epsilon\downarrow0\) gives
the identity on intervals and hence on all Borel sets.
In particular \(r=0\) has zero area. Integration in the
remaining variables gives the assertion for canonical volume.

For the first correction put \(I_*=M-P\cos\theta\).
Then \(2n^2\le M/2\le I_*\le3M/2\le6nH\).
For finite travel,
\(R/n\le\int_T^\infty c\,\dd t\) since \(n\) decreases.
With \(H\to0\) this proves the stated limit.

Put \(D_\mu=RZ+(\mu_1 Z)^2+(\mu_2-Q\mu_1)^2\). Since
\(R\cosh s=\sqrt{R^2+J^2/\omega^2}\) and
\(Z=R\cosh s-(J/\omega)\cos\theta\), we have \(Z\to0\)
and \(D_\mu\to d_\mu^2\) uniformly in \(x\). Now
\[
 W^2=\rho^2+\phi D_\mu/K^2,\qquad
 W(v^1,v^2,v^3)=
 \left(\sqrt\phi\,\mu_1 Z/K,\ \sqrt\phi\,(\mu_2-Q\mu_1)/K,\ \rho\right).
\]
Thus \(W\to |r|\) even for infinite travel. For \(r\ne0\),
\eqref{axialrate} follows by writing
\(1-|v^3|=(W^2-\rho^2)/(W(W+|\rho|))\).
The leading terms in both limits vanish on the same line
\(d_\mu=0\) that cancels the order \(n\) correction to the momentum.
For \(r\ne0\), \(x_T=cv^3\) eventually has fixed sign and
magnitude at least \(c/2\). Infinite travel therefore forces
infinitely many turns around the circle. This tests the
necessity of finite travel at any given launch position
and pair of Killing momenta, since there we can prescribe \(r\).

The momentum estimate above gives
\(|\pi(T)-\pi(T_0)|\le C_\mu\) uniformly on compact sets
of radial data, with no horizon bound. It also gives
\(W\le C\Gamma(T_0)\) for launches at \(s=0\) with bounded
initial \(R,H,Q\), since there
\(|\mu|+|\rho(T_0)|\le C\Gamma(T_0)\).

\emph{Particles approaching rest.}
Suppose \(\mu=0\), so \(\rho=\pi\). For particles with \(r=0\) we can
bound the entire remaining displacement by a multiple of the
reciprocal excursion amplitude. Write
\[
 L=\omega R,\qquad d=\Delta^{-1}=L/\sqrt E,\qquad
 f=np^2/E,\qquad d'=-fd .
\]
By \eqref{amplitude}, \(L/H\le d\to0\).
Set
\[
 a_0=R\sqrt{\phi\cosh s}/K,\qquad u_0=\pi/a_0,\qquad
 G_0=(u_0^2+1-\cos\theta\tanh s)^{1/2}.
\]
Since \(W=a_0 G_0\), Hamilton's equations read
\[
 \theta'=L u_0/G_0,\qquad
 u_0'=-L\partial_\theta G_0-g u_0,\qquad
 g=(\log a_0)'=n-H+\tfrac12 p\tanh s .
\]
We have \(|\partial_\theta G_0|\le1\) since
\(\sin^2\theta\tanh^2 s\le2(1-\cos\theta\tanh s)\).
Also
\[
 (\log(La_0/H))'=-H+\tfrac12 p\tanh s+J^2/(2H)\le-H/4
\]
by \(p^2+J^2\le H^2\). Thus \(-(La_0/H)'\ge La_0/4\).
Since \(|\pi'|\le La_0\), we obtain
\begin{equation}\label{slowmomentum}
                 |u_0|\le4L/H
\end{equation}
both for \(r=0\) and up to any finite endpoint at which
\(\pi=0\). We will use the same estimates for both problems.

Even at a pole \(G_0\ge1/(2\cosh s)\).
When \(d\le1\), \(L\cosh s=\sqrt{L^2+J^2}\le2\sqrt E\).
It follows that
\[
 |\theta'|\le16 d E/H .
\]
To integrate this rate set \(b_0=p\tanh s/H\),
\(A_0=d(7+b_0)\). By \eqref{motion} and \eqref{energy},
\[
 (p\tanh s)'=p^2/\cosh^2s-J^2,\qquad
 b_0'\le(p^2-J^2/2)/H .
\]
As \(|b_0|\le1\) and \(p^2/H\le4f\), this gives
\[
     -A_0'\ge dE/(2H),\qquad
     \int_\lambda^{\lambda_*}|\theta'|\,\dd\lambda
                    \le32A_0\le256d .
\]
Here \(\lambda_*\) is the finite or infinite endpoint.
The two cyclic coordinates have the same variation bound up to
a constant since \(\dd\xi^a=-A^a\dd x\) and the connection is
bounded. Thus all positions converge when \(r=0\).

\emph{Uniqueness at rest.}
Take the common limiting angle \(z\) in a lift. Write
\[
 B_0=3A_0+L/H,\qquad
 q_0=dE/H+nL/H .
\]
Then \(0<B_0\le25d\) and \(-B_0'\ge q_0\), since
\((L/H)'\le -nL/H+dE/(2H)\).
Two inequalities will control the comparison,
\begin{align*}
   2g+H-n &\le f,\\
   2L|XU| &\le (H-n)U^2+q_0(X^2+U^2) .
\end{align*}
The first follows from
\(|p|\le E/(4n)+f\le H-n+f\).
For the second split \(L=(H-n)L/H+nL/H\). Complete the
square in \(U,(L/H)X\) for the first term and use
\(L^2/H\le dE/H\) when \(d\le1\).

If \(\sin z\ne0\), \(G_0\) is bounded below near the endpoint.
Let \(Y_0,U\) be the differences in \(\theta,u_0\) and
\(D=Y_0^2+U^2\). The bounded derivatives of \(1/G_0\) and
\(\partial_\theta G_0\), together with \eqref{slowmomentum}, give
\[
 |Y_0'|\le C L|U|+C(L^2/H)\sqrt D,\qquad
 |U'+g U|\le C L\sqrt D .
\]
Apply the two inequalities with \(X=C_1\sqrt D\) to obtain
\begin{equation}\label{slowcomparison}
                  D'\ge-(f+C_2 q_0)D .
\end{equation}
At a pole compare with the stationary solution \((z,0)\).
Use \(y=\theta-z,\ U=u_0,\ D=1-\cos y+U^2\).
With \(\beta=\cos z\tanh s\) we get the cancellation
\[
 D'=L\,\frac{1-\beta}{G_0}\sin y\,U-2gU^2 .
\]
When \(\cos y\ge0\), \((1-\beta)^2\le4(1-\beta\cos y)\le4G_0^2\).
Taking \(X=\sin y\) and using \(X^2+U^2\le2D\) gives
\eqref{slowcomparison} again.
In both cases \(D=O(d^2)\) by the variation and momentum bounds.
Thus \(e^{-C_2 B_0}D/d\) is nonnegative, nondecreasing on a tail
and tends to zero. This proves uniqueness, including at the poles.
There the particle is stationary throughout. Elsewhere
\(v^3=u_0/G_0\to0\), and the other two velocity components vanish
identically.

\emph{Prescribing the final position.}
Start backwards with zero covector at successively later times
and positions tending to a prescribed point. The initial states
have a convergent subsequence by the uniform momentum bound and
compactness of the torus. At every fixed intermediate time the
estimates just proved pass to the limit by continuous dependence.
Since \(a_0\to0\), they force \(r=0\) and the prescribed
limiting position.
The transverse state is unique by the comparison, and the cyclic
coordinates by translation. The same argument for a sequence of
infinite endpoints gives continuity of the initial state in the
final position. Compactness now gives uniform convergence of the
finite inverses on the zero section. In the forward direction
the estimates were uniform from the start. The two constructions
commute with all period translations. They give the claimed
embedded circle and torus.

When \(R/n\to0\) we also have \((L\cosh s)^2\le4nH\)
eventually by \eqref{radialvars}. Then
\[
 |\theta_T|\le8L^2\cosh s/(nH)\le C\sqrt{L/H} .
\]
By \eqref{amplitude} we have \(H\ge e^{-T/8}\) eventually,
so \(|u_0|+|\theta-z|=O(e^{-7T/16})\).
Under \eqref{rough}, \(|u_0|=O(T(\log T)^3e^{-T})\).

\emph{Finite travel and volume.}
Suppose now that \(\ell<\infty\).
Work on the cover and put
\(\ell_T=\int_T^\infty c\,\dd t\). The bound \(|x_T|\le c\)
gives \(|x-x_\infty|\le \ell_T\). The two cyclic speeds
\(\partial_{\mu_a}\mathsf H\) at fixed \(\pi\) are bounded by
\(C c\), by differentiating the vector in \eqref{hamilton}.
This bound is independent of all three momenta. Finally
\[
 |\pi-\pi_\infty|
 \le \ell_T\sum_{a=1}^2|\mu_a|\,\|\partial_x A^a_\infty\|_\infty
        +K^{-1}\sqrt{1+4\mu_1^2}\,RH .
\]
This gives local uniform convergence in every gauge and hence
continuity of the limit. The maps commute with lattice translations.
By \eqref{connection}, \(\partial_x A^2_\infty=\partial_x A^2(T_0,x)\).
If this vanishes, the estimate is uniform on the entire strip.
A periodic translation of \(\xi^2\) always realizes such a gauge.

Test finite-time area preservation with a continuous function
of compact support on the cylinder. The momentum bound confines
all pullbacks to one bounded momentum interval. Dominated
convergence gives the area identity at infinity. Integrating
also in the conserved momenta and using translation invariance
in the cyclic coordinates gives the full volume identity.
For each terminal point the finite-time preimages have a
convergent subsequence by the same momentum bound and compactness
of the position torus. Its limit is a preimage under \(\Phi_\infty\).
On any open set of unique preimages the same compactness
gives continuity of the inverse. On a compact subset of this
open set, \(\Phi_\infty(\Phi_T^{-1}w)\to w\) uniformly since
both Killing momenta are conserved. Apply the inverse, uniformly
continuous on a compact neighborhood of that subset.

To see why the second connection matters, fix \(x_*\) with
\(|\partial_x A^2_\infty|\ge d>0\) in a neighborhood of \(x_*\).
For every \(m>0\), surjectivity lets us prescribe
\[
   x_\infty=x_*,\qquad (\mu_1,\mu_2)=(0,m),\qquad
   Kr=m+2/\omega .
\]
Then \(K\rho\ge Kr+2nm-RH\). Uniformly in \(m\), at late times
\(K\rho\ge m+1/\omega\) and
\(K^2(W^2-\rho^2)=\phi(RZ+m^2)\le3/\omega^2+m^2\).
Thus \(v^3=\rho/W\ge1/2\) and
\(\ell_T/2\le x_*-x(T)\le\ell_T\) in a common lift.
The current-position bound now gives
\[
       |\pi(T)-\pi_\infty|\ge md\,\ell_T/2-RH/K .
\]
The remaining travel is positive at every finite time, so the
second Killing momentum amplifies even this shrinking displacement
without bound.

\emph{The regular part of the zero-area slice.}
Use the fraction \(u=1-\ell_T/\ell\) of transverse light travel
as time. The new Hamiltonian is \(\ell W\).
All coefficients in \(W^2\) extend continuously to \(u=1\)
with every spatial derivative. At a point with \(r\ne0\)
the radicand remains strictly positive on a tube around the
trajectory including both endpoints. The Hamiltonian vector field
\(F(u,z)\) there is continuous in time and smooth in the
canonical variables \(z\), with continuous phase derivatives.
Solving backwards from \(u=1\) gives uniqueness.

For smooth dependence right up to the endpoint, consider
the integral equation on continuous paths on \([0,1]\),
\[
 \mathcal F(X)(u)=X(u)-\int_0^u F(v,X(v))\,\dd v=z_0 .
\]
On paths in the tube this map is smooth in the uniform norm.
Indeed the ordinary Taylor remainders are uniform on smaller
closed tubes by compactness. Its derivative is the identity
minus the integral operator with kernel \(F_z(v,X(v))\).
If the kernel is bounded by \(B\), the integral operator has
norm at most \(B/(1+B)\) in the equivalent norm
\(\sup_u e^{-(1+B)u}|X(u)|\). The derivative is therefore
invertible by the geometric series. The inverse function
theorem gives smooth dependence of the entire path on \(z_0\).
Every phase derivative is now jointly continuous in \(u,z_0\)
up to \(u=1\), giving the asserted smooth convergence.

The same argument applies to the integral of
\(\ell W-\vartheta(F)\), which in the original time has density
\(\mathsf H-\vartheta(\dot\Phi_T)=N/\Gamma\) by the mass shell
equation. Varying this integral, Hamilton's equations cancel
the interior terms and leave
\(\vartheta-\Phi_\infty^*\vartheta\) at the ends. Exterior
differentiation gives symplecticity, hence a nonsingular
derivative and a smooth inverse.

\emph{Reconstruction at zero mechanical momentum.}
At \(r=0\) the Hamiltonian can vanish at the endpoint.
It remains to treat \(\mu\ne0\). The mean impulse
\eqref{impulsemean} supplies the momentum scale for comparing
two trajectories. It also controls the integrated force.
For \(B=M+\sqrt{\phi E}\) we have
\begin{equation}\label{memorytail}
     RB\le-\tfrac98(\ell_T M)',\qquad
     \int_\lambda^\infty R B\,\dd\lambda\le\tfrac98\ell_T M .
\end{equation}
Indeed
\[
 R\sqrt{\phi E}\le 2R\sqrt{nH\phi}
    \le R(n^2/2+2H\phi/n)\le RM/8-\ell_T M'
\]
by \(R\le n\ell_T\) and \(M\ge4n^2\). Now use
\(\ell_T'=-R\).

Allow a rest mass \(a\ge0\) by multiplying the first entry
of \eqref{hamilton} by \(a\). Put \(L=\mu_2-Q\mu_1\) and
\[
 V=(\rho,\sqrt\phi\,\mu_1 Z/K,\sqrt\phi\,L/K),\qquad
 W^2=|V|^2+a^2R\phi Z/K^2 .
\]
At fixed \(\widehat\pi\) the vector \(V\) is affine in
\(\cos\theta\), with coefficient
\[
 b_*=\frac{\mu_1}{K\omega}
       (P,-\sqrt\phi\,J,\sqrt\phi\,p).
\]
In \(\lambda\)-time Hamilton's equations become
\[
 x'=R\rho/W,\qquad \widehat\pi'=R\omega\sin\theta\,S/W,\qquad
 S=b_*\cdot V-A,\quad A=\frac{a^2 R\phi J}{2K^2\omega}.
\]
At all late times \(H\le C|L|\), uniformly in \(x\).
Indeed \(L\to d_\mu\), and on the line \(d_\mu=0\) we have
\(\omega|L|=|\mu_1|(2H-p\cos\theta)\ge|\mu_1|H\).
Consequently \(\sqrt{\phi E}\le H\sqrt\phi\le C W\).
Also \(R\le H\) eventually, so \(|A|\le C W\sqrt{\phi E}\).
Since \(|b_*|\le C B\), we have \(|S|\le C B W\).
Integrating from the endpoint now gives
\[
   |\widehat\pi-r|\le C\ell_T M .
\]
For \(r=0\) this leaves a definite impulse even at exact
resonance. If \(d_\mu\ne0\), the term \(2nd_\mu\) dominates
since \(M=o(n)\). Otherwise \(I_*\ge M/2\) and
\(\mu_1\ne0\). In either case
\begin{equation}\label{momentumlower}
        |\rho|\ge c_3 M\ge c_3 n^2,\qquad B\le C W .
\end{equation}

Compare two trajectories with the same terminal data in a
common lift. The bounds
\[
       |\delta x|\le U,\qquad |\delta\widehat\pi|\le M U
\]
hold on a tail for some constant \(U\). Then
\(|\delta V|\le C B U\) by the affine formula.
Taking the difference of the two squares \(W^2\) and dividing
by \(W_1+W_2\) gives
\[
 |\delta W|\le |\delta V|+
     \frac{2|A|}{W_1+W_2}|\delta\cos\theta|\le C B U,\qquad
 |\delta S|\le |b_*|\,|\delta V|\le C B^2 U .
\]
Using \(W_1\delta(S/W)=\delta S-(S_2/W_2)\delta W\)
and the same identity for \(\rho/W\) gives
\[
       |\delta x'|\le C R U,\qquad
       |\delta\widehat\pi'|\le C R B U .
\]
Integration by \eqref{memorytail} replaces \(U\) by
\(\tfrac98 C\ell_T U\). Choose the tail once so that the factor
is at most \(1/2\). Iteration proves equality.

\emph{Light rays and the limit of zero mass.}
Retain the mass \(a\) in the first entry of \eqref{hamilton}.
For \(a=0\) discard the zero covectors. The momentum estimate
now reads
\[
 K|\widehat\pi-r|\le\sqrt{a^2+4\mu_1^2}\,RH ,
\]
by the same differentiation. In particular
\(|\pi(T)-\pi(T_0)|\le C(|a|+|\mu|)\) in either direction.
For a light ray with \(\mu=0\), \(\pi\) is a nonzero constant
and \(x_T=\pm c\). If \(\mu\ne0\), conservation keeps the
covector nonzero. These bounds give continuation on every
finite interval and keep preimages of compact sets in the
punctured bundle uniformly away from zero, even as \(a\to0\).

As \(a\to0\) the limiting ray solves the spacetime geodesic
equation. In the orthonormal frame the momentum \(U\) has
\(U^0=\mathsf H/N\).
With affine parameter \(\sigma\) the equations are
\[
 \frac{\dd\sigma}{\dd T}=\frac N{U^0},\qquad
 \frac{\dd U^i}{\dd T}=-\frac N{U^0}\Gamma^i_{jk}U^j U^k
 \quad (i=0,1,2,3).
\]
For positive mass these follow by rescaling a unit tangent.
On every compact regular interval \(U^0\) stays positive in
the limit, so one can pass to the limit in the integrated
equations. Smoothness for \(U^0>0\) gives uniqueness.

The position bounds are independent of \(a\), so for
\(\ell<\infty\) the maps extend continuously in the travel
fraction, mass and launch. Every limiting point has a preimage
by compactness. At \(r=0\) a light ray must have \(\mu\ne0\),
so the proof using \eqref{memorytail} gives uniqueness there
as well. The same compactness now gives joint continuity of the
inverses. Thus the two limits of zero mass and zero area commute
in both directions, uniformly on compact subsets of the
punctured bundle. The volume argument applies unchanged.
On the regular part the integral equation is smooth also in
\(a\), and homogeneity at \(a=0\) gives
\(\mathsf H=\vartheta(\dot\Phi_T)\).
Consequently the action vanishes and the limiting map
preserves \(\vartheta\).

\emph{The tidal record.}
The area identity at fixed \(\mu\) excludes a polar limiting
label almost surely. This argument works on each individual
background satisfying the bounds; no restriction of a
volume statement to the slice \(s=0\) is involved. On
any other orbit one can apply
Corollary~\ref{cor:fall} sufficiently late whenever the radial
bounds there hold.

In fact on \emph{every} radial solution the number of length
extrema on a compact regular interval is finite, as is the
number of encounters with any prescribed length. This holds
for every launch. In the variables \(x,\rho\) the projected
motion is analytic, since the spatial derivative of the initial
connection cancels from the equation for \(\rho\).
To see analyticity directly, write the joint system with
\eqref{motion} as \(z'=F(z)\). The path over an increment \(a\)
satisfies
\[
 u(v)=z_0+a\int_0^v F(u(w))\,\dd w,\qquad 0\le v\le1 .
\]
The power series of \(F\) at \(z_0\) converges also in the
uniform norm near the constant path. At \(a=0\) the derivative
of the equation in \(u\) is the identity, so the analytic
implicit function theorem gives analytic dependence of
\(u\), hence of \(u(1)\), on \(a\).

Constancy of \(|X|\) would force \(G=G'=0\) in
\eqref{movingslope} at each zero of \(s\). There \(J=0\),
so \(h=0\), \(\zeta^2=1\) and
\(G'=p^2+2p\zeta\omega R b_3>0\) as soon as
\(\Delta>2\), a contradiction. This argument works on any
causal path whose angle is analytic in area time all the way
to zero area, including the normals. By the nonvanishing
quadratic trace, \(\operatorname{Im}S\) in a fixed orientation
is analytic as well. Its transverse
zeros are locally finite. A single transverse crossing ensures
that even the full set of real readings is locally finite.

By \eqref{momentumlaw}, almost every launch obeys
\eqref{axialrate} on every radial solution, irrespective of
light travel. In particular \(v=\pm e_3+O(H)\) since
\(\sqrt\phi\le H\), and \(b=O(H\sqrt R)\).

To obtain \eqref{equipartition} the two leading tides in the
plane orthogonal to the limiting velocity must be distinct.
Equation~\eqref{circlegaps} supplies this separation on the
whole circle. We compute the boost in Section~\ref{sec:instant}.
\end{proof}

\subsection{Counting eras and individual transitions}\label{sec:watch}

An observer who counts all passages between successive retained
ones can also estimate the remaining time from the integers alone.
This gives more information than the limiting mean in
\eqref{actualclock}, since long eras advance the clock irregularly.

\begin{corollary}\label{cor:watch}
For almost every radial solution, start at a sufficiently late
retained passage on a normal or on a geodesic as in
Corollary~\ref{cor:fall}. Use either the length maxima or the
crossings of \(S\). Let \(D_a\) count the passages between
retained passages \(a\) and \(a+1\), including the latter only.
Equivalently count negative crossings strictly between two
consecutive era crossings of \(S\).
Form
\[
  Q_{-1}=0,\qquad Q_0=1,\qquad Q_a=D_a Q_{a-1}+Q_{a-2}.
\]
Throughout the sweep containing retained passage \(a+1\),
the remaining time satisfies
\begin{equation}\label{watch}
  \log\log(\tau_0/\Delta\tau)=2\log Q_a+O(\log(2+a)).
\end{equation}
A single constant \(C\) suffices for all \(a,j\ge0\):
\[
  0\le\log(Q_{a+j}/Q_a)\le C\bigl(j+\log(2+a)\bigr).
\]

Conversely, let \(N\) count era crossings strictly before
\(\tau_0\mathcal K\) first reaches \(L\), or before the
remaining proper time falls to \(\tau_0/L\). Put
\(h=\pi^2/(6\log2)\). For every \(\delta>0\), uniformly in
the reference era \(a\ge0\) and all sufficiently large \(L\),
\begin{equation}\label{inversewatch}
 \log\log L-2\log Q_a
   =\xi(N-a)+O_\delta(\log(2+a)),\qquad |\xi-h|\le\delta .
\end{equation}
Here \(\xi\) may depend on \(a,L\). The level
\(\log L=Q_a^2\) falls within \(O(\log(2+a))\) eras of \(a\),
even if the curvature falls and rises repeatedly. Whenever
\(|N-a|/\log(2+a)\to\infty\), the clock difference per era
tends to \(h\), in either direction.

One sample also predicts a string of \emph{future} readings.
At each era crossing assign the bit \(1\) if \(S>27/2\)
and \(0\) otherwise. Measure either \(S\) at crossing \(a\)
or \(-S\) at the preceding passage with relative error at
most \(e^{-m}\). Write \(T^{(a)}\) for the area time anywhere
in this closed interval, even in the corresponding interval
on another causal path in the arc. For some fixed \(K>0\)
it suffices that
\[
  \frac{m}{\log a}\longrightarrow\infty,\qquad
  m\le 2T^{(a)}-K\log T^{(a)} .
\]
Infer \(q-1\) by \eqref{alignment}, rounding an era height
below one up to one. One may also report \(q_{\rm W}-1\)
with absolute error at most \(e^{-m}\) at any instant from
the passage through the era crossing. In particular one
complex sample via \eqref{normalize} suffices.
For every irrational \(y\in(0,1)\) within \(2e^{-m}\) of
the resulting estimate, predict the next bits by
\(\ind_{\{G^j y<\sqrt2-1\}}\), \(j=1,2,\ldots\).
The longest prefix common to all these predictions agrees with
the actual record and has length asymptotic to
\[
         m/h .
\]
The same holds for the prediction of the next era lengths by
the continued fraction digits of \(y\). With an exact reading
one may take \(m=2T^{(a)}-K\log T^{(a)}\), giving a prediction
length asymptotic to \(2T^{(a)}/h\).

The binary forecast never lasts longer. Write \(B,D\) for the
numbers of bits and era lengths predicted at crossing \(a+1\).
If \(D-B=k+1\),
the last \(k\) predicted lengths are all two. For all large \(a\),
\[
                0\le D-B\le1+\log_2(a+B+3).
\]
This bound holds simultaneously for every closed interval of
positive width containing the true irrational phase.
\end{corollary}

\begin{proof}
The integers \(D_a\) are the era digits, starting with the first
complete era after the chosen passage. Its first \(a\) digits
specify a cylinder of length \(1/[Q_a(Q_a+Q_{a-1})]\) by
\eqref{cylinder}. Equation~\eqref{wordenergy} therefore gives
\(2\log Q_a+O(1)\) for the decrease in \(\log H\) over those eras.
Each single step costs at most \(\log 3\) by \eqref{returnH}.
Every point of the retained sweep lies between the preceding
and the following radial zeros. Monotonicity of \(H\) thus
extends the estimate to the entire sweep, including both turns.
By \eqref{rough}, \(-\log H=\log T+O(\log\log T)\).
The same error suffices to replace \(\log T\) by the left side of
\eqref{watch}, by the two proper time estimates above.
Since \(\log T\sim\pi^2 a/(6\log2)\), this proves the formula.

\emph{Digits in a moving interval.}
Put \(u(z)=-2\log z\). For every \(\delta>0\) we claim that
\[
 \Pr\left\{\left|\sum_{i=0}^{j-1}u(G^i z)-hj\right|>\delta j\right\}
      \le C_\delta e^{-c_\delta j}
\]
for Lebesgue measure. First consider a bounded continuous test on
\([0,1]\), centered at its Gauss mean. Split the record into
blocks of large fixed length \(k\). Mark a block of digits if
\emph{any} continuation gives an absolute average above \(\delta/2\).
The marked probability tends to zero: the ergodic theorem controls
the actual average, and cylinder shrinkage makes the choice of
continuation immaterial outside a fixed number of final positions.
By \eqref{cylinder}, conditional on any prefix the probability is
at most twice as large. A deviation needs a positive fraction
\(\rho\) of marked blocks. Among \(b\) complete blocks this costs
at most \(2^b\alpha^{\rho b}\) if the conditional bound is \(\alpha\),
by summing over subsets. Choose \(k\) so \(2\alpha^\rho<1\).

Apply this argument to \(\min(u,M)\), whose mean tends to \(h\).
Writing \(d=\lfloor1/z\rfloor\), the remainder is bounded by
\[
 v_M(d)=2\log(d+1)\,\ind_{\{2\log(d+1)>M\}} .
\]
Given any prefix the conditional mean of \(e^{v_M/4}-1\)
tends uniformly to zero, by the density bound and integrability
of \(\sqrt{d+1}\). Hence the exponential moment at \(1/4\) of
the sum of \(j\) remainders is at most \((1+o_M(1))^j\), by
successive conditioning on digits. Markov's inequality proves
the claim for large fixed \(M\).

By invariance and bounded Gauss density we may sum this bound
over all starts \(a\le e^{c_\delta j/2}\), then over \(j\).
The resulting estimate can be made uniform on countably many
measurable sets covering almost every phase. Indeed, at tolerance
\(1/l\) take the starting length \(j_l\) so large that the sum
for \(j\ge j_l\) is below \(2^{-l}\). By Borel--Cantelli almost
every phase satisfies all the bounds from some \(l_0\) on.
Group phases by \(l_0\).

Write \(t_i=2\log Q_i\). The sum on a block starting at \(a\)
differs from \(t_{a+j}-t_a\) by at most \(4\log2\), by
\eqref{cylinder} applied to both prefixes and to the block.
For \(j\ge C_\delta\log(2+a)\) the sum differs from \(hj\)
by at most \(\delta j\). For a shorter block, increase \(j\)
to the next integer above this threshold and use monotonicity.
Thus on each set, for all \(i,a\),
\[
  |t_i-t_a-h(i-a)|\le \delta|i-a|+C'_\delta\log(2+a).
\]
For \(i<a\) we used the smaller starting index \(i\) in the
forward estimate. This proves the asserted growth bound.
Section~\ref{sec:statistics} transfers these conclusions to
the actual digits.

\emph{Locating a cutoff.}
Put \(s=\log\log L\). For curvature use the running maximum
up to each event. Its double logarithm satisfies the same
estimate \eqref{watch} as the proper time clock, since
\eqref{cutoff} bounds it below at the event and above throughout
the preceding history by \(\log T+O(\log\log T)\). Hence
\[
 t_{N-1}-K\log(N+1)\le s\le t_N+K\log(N+2).
\]
The one-step bound just proved gives
\(|s-t_N|\le K'\log(N+2)\). For any \(\epsilon>0\),
\[
 \log(N+2)\le \log(a+2)+\epsilon|N-a|+O_\epsilon(1)
\]
by sublinear growth of \(\log(1+|N-a|)\). Combining this
with the block estimate at tolerance \(\delta/2\), we get
\[
 |s-t_a-h(N-a)|\le\delta|N-a|+O_\delta(\log(2+a)).
\]
This is \eqref{inversewatch}. Taking \(\delta<h/2\) gives the
claim about the level \(Q_a^2\).

\emph{Reading ahead.}
Write \(z=z_{a+1}\) for the exact tail and \(U=T^{(a)}\).
Throughout the interval, \eqref{betweencuts} bounds the error
in \(q_{\rm W}-1\) by \(U^B e^{-2U}\) for some fixed \(B\),
since the two dates differ by \(O(\log U)\). On the cuts
the gap from the pole gives the same bound, increasing \(B\)
if necessary, for the difference between the true height
and \(H(z)\), with \(H(x)=P(1+x)\) or \(E(1+x)\).
Take \(K=B+1\). Both errors are then at most \(e^{-m}/U\).
The inversion is well conditioned even for very large heights.
Indeed \(xH(x)\) decreases for \(x>0\): with
\(v=1/[(1+x)^2-1]\) it equals \(27/[4(2+x)]\) times
\((1+v)^2\) or \(v(1+v)\), respectively. Hence
\[
      |x-z|H(x)\le z|H(x)-H(z)|.
\]
For the estimate \(x\) inferred from the noisy height this
gives \(|x-z|\le (1+o(1))z e^{-m}\), since rounding up to
one can only help. Thus \(z\) is among the allowed inputs,
and its tests and digits give the actual future by
\eqref{digits} and the threshold exclusions.

\emph{The price of a prediction.}
Let \(w\) be the phase tested at the first chosen era crossing,
so the test at crossing \(a+1\) uses \(Z_a=G^a w\).
On each set above there is a \(K\)
such that, for any \(0\le a\le g\),
\[
    |y-Z_a|\le e^{t_a-t_g}(g+2)^{-K}
\]
guarantees all bits and integers from crossing \(a+1\) through
\(g+1\), even for rational \(y\). Conversely, if
the estimate is within \(3e^{-m}/2\) of \(Z_a\) and
\(e^{-m}\ge16e^{t_a-t_g}\), neither common prefix at \(a+1\)
can exceed \(g-a\).

To see this, put \(L_k(z)=-2\sum_{i<k}\log G^i z\).
Two extra digits protect both ends of a cylinder:
\[
    4|y-z|<e^{-L_{k+2}(z)}\quad\Longrightarrow\quad y\in C_k(z).
\]
Indeed, with \(u=G^kz,\ v=Gu\), we have \(uv\le\min(u,1-u)\)
and \(e^{-L_{k+2}}=e^{-L_k}(uv)^2\). The inverse branch
has slope in modulus at least \(e^{-L_k}/4\) throughout by
\eqref{cylinder}.

Take \(z=Z_a\), \(k=g-a+j\) with
\(j=\lceil A\log(g+2)\rceil\). Then
\(L_{k+2}(z)\le t_g-t_a+O_A(\log(g+2))\).
Thus a large enough \(K\) secures all \(k\) digits.
If a binary test differs, the two tails bracket
\(c=\sqrt2-1\). Since \(1/c=2+c\), a shared digit there
must be two and the next tails again bracket \(c\), allowing
equality. A wrong bit through crossing \(g+1\) would force
the final \(j\) digits all to be two. Their average cost is
at most \(2\log3<h\), excluded for large fixed \(A\) by the
moving block estimate.

Conversely the \((g-a)\)-cylinder has length at most
\(8e^{t_a-t_g}\) by \eqref{cylinder}. When \(e^{-m}\ge
16e^{t_a-t_g}\), this cylinder fits inside the candidate
interval. The next digit is arbitrary and the next iterate ranges
over all irrational tails. Taking \(g-a=\lfloor(1\pm\eta)m/h\rfloor\), \(0<\eta<1\),
gives both asymptotics, since \(t_g-t_a=(1\pm\eta)m+o(m)\)
and \(\log(g+2)=o(m)\).

\emph{Why the binary forecast ends.}
On an interval of candidates sharing \(D\) digits, \(G^D\)
is monotone. The reciprocal of its image straddles an integer,
since digit \(D+1\) varies. Thus \(G^{D+1}\) takes values
arbitrarily close to both zero and one. This proves \(B\le D\).

Suppose \(B<D\). The disputed test at step \(B+1\)
forces digits \(B+2,\ldots,D\) to be two by the same
bracketing argument. The inverse step \(t\mapsto1/(2+t)\)
fixes \(c\) and contracts by at least a factor four.
By invariance and Borel--Cantelli the true tail at position
\(i\) stays at least \((i+2)^{-2}\) from \(c\) for all
large \(i\). Thus at crossing \(a+1\), simultaneously for
all candidate intervals containing \(Z_a\),
\[
   (a+B+3)^{-2}\le |G^{B+1}Z_a-c|\le4^{-(D-B-1)} .
\]
This proves the bound.

In fact at most two binary tests suffice once the common
digits are known. Number the digits from one and let \(J\) be the
last position with digit other than two, taking \(J=1\) if
there is none. A first disputed bit before or at \(D\) can
only be \(J\) or \(J+1\): two successive inverse steps with
digit two preserve the strict test against \(c\). The second
possibility requires \(c\) to be the least candidate tail at
step \(J\), since one such step reverses the two strict sides.
\end{proof}

\begin{corollary}[Counting every transition]\label{cor:trim}
For a fixed bounded range of incoming shapes we have
\eqref{rate}. A single era can contain more passages than the
whole preceding history by an arbitrarily large factor.
Deleting just the longest era restores an asymptotic
law. More precisely, count up to a slice \(T\), the first crossing
of a curvature level, or a prescribed remaining proper time.
Use respectively
\[
   A=\log T,\qquad \log\log(\tau_0\mathcal K_{\rm cut}),\qquad
                         \log\log(\tau_0/\Delta\tau).
\]
Let \(P\) be the number of negative crossings of \(S\) and \(M\)
the largest number in a single era, counting only what has been
seen, including any partial era. For almost every radial solution,
on the same observers as in Corollary~\ref{cor:watch},
\begin{equation}\label{trim}
  \frac{P-M}{A\log A}\ \longrightarrow\ \frac6{\pi^2},
  \qquad
  \liminf\frac{P}{A\log A}=\frac6{\pi^2},
  \qquad \limsup\frac{P}{A\log A}=\infty .
\end{equation}
Removing a different era of visible length \(m\) gives the
same limit precisely when \(M-m=o(A\log A)\).
\end{corollary}

\begin{proof}
The arithmetic input is the trimmed sum law of Diamond and
Vaaler~\cite[Cor.~1]{DV}. We give a short proof for the digits
needed here. With Lebesgue measure on a starting phase, write
\(\mathbb E_i,\Pr_i\) for conditioning on the first \(i-1\)
digits. Integrating \eqref{cylinder} gives
\[
  \Pr_i(d_i\ge k)=\frac{1+b_i}{k+b_i},\qquad
                   b_i=Q_{i-2}/Q_{i-1}.
\]
For \(X_i=\min(d_i,B)\), summing with weights 1 and \(2k-1\)
gives \(\mathbb E_i X_i=(1+b_i)\log(B+1)+O(1)\) and
\(\mathbb E_i X_i^2\le4B\). Thus \(Z=\sum_{i\le n}(X_i-\mathbb E_i X_i)\)
has second moment at most \(4nB\) by orthogonality.

Take \(n=n_j=\lceil\exp(j^{9/10})\rceil\). For fixed \(B\),
\(Z/n\to0\) almost surely by Chebyshev and Borel--Cantelli.
The digit law gives \(X_i\) mean \(\sum_{k=1}^B\log_2(1+1/k)=\log_2(B+1)\).
Divide by \(\log(B+1)\) and let \(B\to\infty\): the average
of \(1+b_i\) tends to \(1/\log2\) along the \(n_j\).
Now take \(B=\lceil n j^{3/5}\rceil\). Two errors balance:
\[
 \Pr\{|Z|>\epsilon n\log n\}
   \le \frac{4B}{\epsilon^2 n\log^2 n},
 \qquad
 \Pr\{\text{two digits exceed }B\}\le 4n^2/B^2 ,
\]
the second by successive conditioning. Both are \(O_\epsilon(j^{-6/5})\).
Eventually the capped and trimmed sums differ by at most \(B=o(n\log n)\).
Since \(\log B\sim\log n\), monotonicity and \(n_{j+1}/n_j\to1\) give
\[
    \sum_{i=1}^n d_i-\max_{i\le n}d_i\sim n\log n/\log 2
\]
almost surely along all integers. The second bound also covers
a hit in each of two independent records. Their smaller maximum
is therefore \(o(n\log n)\).

Conversely \(d_i>C i\log i\) infinitely often for each \(C>0\).
If avoidance from some index onward had probability \(p>0\),
first hits from that index would have probabilities at least
\(p/(1+C i\log i)\), an impossible sum. A digit exceeding the
trimmed sum is the maximum and dominates the entire past.
Transfer by Proposition~\ref{prop:ac} and the flux argument.
The number \(n(A)\) of complete eras is asymptotic to \(A/h\).
Adding \(b\) passages from an incomplete era increases the
trimmed count by \(\min(b,M_{\rm old})\). Hence the trimmed
count lies between those for \(n(A)\) and \(n(A)+1\) complete
eras, up to a fixed initial fragment. This gives the first limit
and the criterion for a different deletion.

The lower limit follows from the same record. Just before
each new record digit \(d_i\), the raw sum of the preceding
digits equals the trimmed sum through \(i\). Fix \(\rho>1/h\)
and take \(A=i/\rho\). Eventually \(n(A)+1<i\), so even
including the last partial era the raw count is bounded above
by that trimmed sum plus a constant. The lower limit is thus
at most \(\rho/\log2\). Let \(\rho\downarrow1/h\) and use
the first limit for the reverse inequality. At \(A=2hi\)
the count already includes \(d_i\), giving the infinite upper
limit. For two independent phases the smaller raw count has
the trimmed asymptotic as well, by the bound above on the
smaller maximum applied at one beyond the larger complete index.
\end{proof}

\subsection{Time left from a single curvature measurement}\label{sec:instant}

The interval to the next crossing of the same cut is observable
without reaching the singularity. We will predict this interval
and the entire remaining time from the same measurement.

At either crossing let \(\lambda_*\) be the eigenvalue of
\emph{unpaired} modulus. In the observer's frame define
\begin{equation}\label{weights}
 \begin{gathered}
 P_l=\prod_{r\ne l}\frac{\WW-\lambda_r{\rm Id}}{\lambda_l-\lambda_r},
 \qquad m_l=\sqrt{\tr(P_l^\dagger P_l)},\qquad
 G_*=\frac{1+\sum_l m_l}{4},\\
 w_0=1/G_*,\qquad w_b=(m_*-1)/(2G_*),\qquad
 w_a=1-w_0-w_b .
 \end{gathered}
\end{equation}
Here \(\dagger\) denotes Hermitian transpose. The projectors measure
motion relative to the principal observer, in whose frame the
electric and magnetic tides are simultaneously diagonal \cite{WCN}.
The squared Lorentz factor is \(G_*\). Resolving the relative
velocity in the principal frame along the unpaired axis and
perpendicular to it gives squared speeds \(w_a,w_b\), respectively.

Use \(q=q_{\rm W}\), \(\kappa=q/(1+q^2)\),
\(\alpha_0=\kappa q,\ \beta_0=\kappa/q\) in \eqref{position}
to compute \(a,y_{\rm c}\). Put
\begin{equation}\label{curvscale}
  \ell_c=\left[\frac{\kappa\sqrt{(1-a)(1-2y_{\rm c})}}
                              {|\lambda_*|}\right]^{1/2},
  \qquad
  C(u)=\cosh(2\kappa u)+\frac{y_{\rm c}}{\kappa}\sinh(2\kappa u).
\end{equation}

\begin{corollary}[Instantaneous clock]\label{cor:instant}
Under the assumptions of Corollary~\ref{cor:fall}, consider
a normal or a fixed timelike geodesic. At either crossing put
\begin{equation}\label{instant}
  \mathcal T=\frac{\ell_c}{\sqrt{G_*}}
  \begin{cases}
     \displaystyle\int_0^\infty e^{-u}\sqrt{C(u)}\,\dd u & G_*<2,\\[4pt]
     F_\nu & G_*\ge2,
  \end{cases}
\end{equation}
where
\begin{equation}\label{fastclock}
  F_\nu=\frac{1+\nu+2y_{\rm c}}{(1+\nu)^2-4\kappa^2},\qquad
  \nu=\begin{cases}
        a & m_*<G_*,\\
        1-a & m_*\ge G_* .
      \end{cases}
\end{equation}
For some \(c_1>0\), at an event with area time \(T_c\)
\[
  \mathcal T/\Delta\tau=1+O(e^{-c_1\Xi(T_c)}),\qquad
                  \Xi(T)=T/(\log T)^2 .
\]
The same estimate holds for the interval to the next crossing
of the same cut. In fact for every endpoint at or beyond the
next turn we have both
\[
 \left|\frac{\mathcal T}{\Delta\tau-\Delta\tau_{\rm end}}-1\right|
       \le e^{-c_1\Xi(T_c)},\qquad
 \frac{\Delta\tau_{\rm end}}{\Delta\tau}\le2e^{-c_1\Xi(T_c)},
\]
where \(\Delta\tau_{\rm end}\) is the time left at that endpoint.

The two branches separate exponentially. To this accuracy
\(1/G_*\) equals zero if any of \(\mu_1,\mu_2,\rho_\infty\)
is nonzero and one otherwise, including on the normals.
Thus any fixed threshold above one can replace two.
In almost every radial solution the rational factor
\eqref{fastclock} applies to almost every geodesic from any
fixed regular slice at fixed Killing momenta.
\end{corollary}

\begin{proof}
Throughout the proof a negligible error is \(O(e^{-c_2\Xi(T_c)})\)
for some \(c_2>0\), allowed to decrease. Polynomial factors do not
matter at this accuracy.

\emph{Motion across the orbits.}
If at least one of \(\mu_1,\mu_2,\rho_\infty\) is nonzero
we have \eqref{momentumlower} at all late times. This is
immediate for \(\rho_\infty\ne0\); for \(\mu\ne0\) and
\(\rho_\infty=0\) it was proved in reconstructing the geodesic.

If \(\mu_1=\mu_2=\rho_\infty=0\), the preceding bound on the
rescaled momentum \(u_0\) in Proposition~\ref{prop:liouville} gives
\[
 \frac{|\rho|}{b}=\frac{|u_0|}{\sqrt{1-\cos\theta\tanh s}}
       \le C T(\log T)^3 e^{-T}
\]
off the poles. These geodesics approach rest in the normal frame.

\emph{Expansion axes and the boost.}
Use the rescaled time \(u=H_c(\lambda-\lambda_c)\) starting
at the event, and consider \(0\le u\le\delta\Xi(T_c)\) for
a small fixed \(\delta>0\). We have \(|s_c|=O(1+\log\log T_c)\),
\(|s-s_c|\le u\), and \(T_c\le T\le T_c+u\).
Thus \(J\) is exponentially small and \(H,p\) keep their event
values to negligible relative error. At the event
\(\phi_c\le e^{-3\Xi(T_j)/4}\) by \eqref{corewidth} at the
adjacent zero \(T_j\). Since \(\Xi(T_c)\sim\Xi(T_j)\) and
\(|(\log\phi)'|\le2H\), the change in \(\log\phi\) is at most
\(2u\). Thus \(\sqrt\phi/H_c\) is negligible.
By \eqref{energy} and the root gap, \(n/H_c\) stays negligibly
close to one of \(\alpha_0,\beta_0\). Write \(1-\nu_0\) for
this fraction.

It follows from \eqref{circle} that at the event the spectral
projectors in the area frame are the ordinary real coordinate
projectors to negligible error. Indeed the \(23\) rotation just
permutes axes up to signs and negligible errors, and the gaps
cost only powers of \(\log T_c\). In the third direction the
scaled expansion is \(\nu_0-y_{\rm c}\) to this accuracy.
The unpaired root is in that direction if and only if
\(\nu_0=a\). Its modulus in the model is
\(\kappa\sqrt{(1-a)(1-2y_{\rm c})}\) in the units of
\eqref{circle}. Thus \(\ell_c=\LL_c/H_c\) to negligible
relative error.

In the case \eqref{momentumlower}, \(\rho/\rho_c=1\) to negligible
error on the whole interval, by the formula for \(\rho_T\) and
the bound on \(\sqrt\phi\). The frame momentum identities in
Proposition~\ref{prop:liouville} show that
\(b\Gamma/|\rho|=1\) and \(v=\pm e_3\) to negligible error there;
\(\Gamma\) grows at least exponentially in \(T_c\).

\emph{Velocity from the projectors.}
Represent \(p\wedge q\) by
\(D(p,q)=q^0\mathbf p-p^0\mathbf q+i\mathbf p\times\mathbf q\).
The bilinear product is
\[
 D(p,q)\cdot D(r,s)
 =g(p,s)g(q,r)-g(p,r)g(q,s)+i\det(s,p,q,r).
\]
Thus in a new orthonormal tetrad the rows \(D(e'_j,e'_0)\)
form a complex orthogonal matrix. The complementary bivectors
give the same rows times \(i\) for preserved orientation, \(-i\)
otherwise. For the boost to \((\gamma,\mathbf u)\),
\(\gamma^2=1+|\mathbf u|^2\), the matrix is
\[
 O(\mathbf u)=\gamma\,{\rm Id}
       -\frac{\mathbf u\mathbf u^{\rm t}}{1+\gamma}
       +i[\mathbf u]_\times ,
 \qquad [\mathbf u]_\times\mathbf x=\mathbf u\times\mathbf x .
\]
Accordingly \(\WW\) transforms to \(O\WW O^{\rm t}\), up to real
rotation and conjugation for a change of orientation.

At a crossing the three eigenvalues are distinct. Their
eigenvectors are bilinearly orthogonal and span, so we can
normalize them to form a complex orthogonal matrix \(E_*\) of
determinant one. Then \(P_l=e_le_l^{\rm t}\) and the diagonal of
\(B=E_*^\dagger E_*\) is \(m_l\). Write \(\gamma=\sqrt{G_*}\)
and define \(\mathbf u\) by
\(B-B^{\rm t}=4i\gamma[\mathbf u]_\times\).
Since \(B^{-1}=B^{\rm t}\) and \(\det B=1\), the cofactor formula
\(B^{\rm t}=B^2-(\tr B)(B-{\rm Id})\) and its transpose give
\[
 (B-B^{\rm t})^2=(1+\tr B)(B+B^{\rm t}-2\,{\rm Id}).
\]
Taking the trace gives \(|\mathbf u|^2=\gamma^2-1\). The same
identity now reads
\(B={\rm Id}-2[\mathbf u]_\times^2+2i\gamma[\mathbf u]_\times
=O(\mathbf u)^2\).
Thus \(E_*O(\mathbf u)^{\rm t}\) is both unitary and orthogonal,
hence real. In the principal axes the measuring observer has
velocity \(\mathbf u/\gamma\). Applying the factorization to
\(E_*^{\rm t}\) recovers the inverse boost in the measuring axes;
both signs and permutations of the eigenvectors cancel from
\(\overline{E_*}E_*^{\rm t}\).
This proves uniqueness. Reading off the diagonal of \(B\) gives
a useful formula near axial motion. For cyclic \((l,j,k)\),
\[
 V_l^2=\left(\frac{\operatorname{Im}(e_j^\dagger e_k)}{2G_*}\right)^2
      =u_l^2/\gamma^2,\qquad
 w_a=V_*^2,\qquad w_b=\sum_{l\ne *}V_l^2 .
\]

\emph{Application to the area frame.}
Now take \(O=O(\Gamma v)\) for the actual motion in that frame.
A projector \(ee^{\rm t}\) for a real unit vector
\(e\) transforms to \((Oe)(Oe)^{\rm t}\), with Frobenius norm
\[
       |Oe|^2=1+2\Gamma^2(|v|^2-(v\cdot e)^2).
\]
Since \(\|O\|\le2\Gamma\), the errors in the transformed
projectors divided by \(\Gamma^2\) are negligible. Hence
\(G_*/\Gamma_c^2=1\) to negligible error in both cases.
In the fast case \(m_*/G_*\) is negligibly close to zero for
\(\nu_0=a\) and to two otherwise. This gives exactly
\(\nu=\nu_0\) in \eqref{fastclock}. Since \(\Gamma_c\)
grows exponentially in this case and approaches one in the
rest case, the stated dichotomy follows.

\emph{Electric and magnetic powers.}
The fourth power of area in \eqref{equipartition} comes from
the boost. On the interval \eqref{corewidth} put \(W=b\Gamma\).
For a fast geodesic \(W\ge|\rho|\ge c_3 n^2\) by
\eqref{momentumlower}. Since \(1/Y\le e^{|s|}\), we have
\[
   \Gamma^{-4}=\frac{R^4}{K^4 W^4}\frac{\phi^2}{Y^2},
   \qquad \frac{\phi^2}{Y^2}\le e^{-5X_j/4}.
\]
The frame momentum identities again give \(v=\pm e_3\) to
negligible error, uniformly in angle. In the units of
\eqref{circle}, the \(11\) entry of \(O\WW O^{\rm t}/\Gamma^2\)
is the difference of the two diagonal entries perpendicular to
the third axis, up to negligible errors. By \eqref{circlegaps}
this difference has a gap for either assignment of axes, even at
the poles. The sum of the two powers is therefore bounded below
by \(\Gamma^4\) times an inverse logarithmic power in these units.
Their difference is \(\operatorname{Re}\tr\WW^2\), unchanged
by the boost and bounded in the same units. Dividing by the
electric power gives \eqref{equipartition}, since
\(\Xi(T)\sim X_j\) and \(n^{-1}\) costs at most a power of
\(T_j\). On a closed arc off the poles the moving maximum and
both crossings lie in this interval by the localization in
Corollary~\ref{cor:fall} and Section~\ref{sec:align}.

\emph{Two decaying terms.}
For \(\sigma=\pm1\) put
\[
 X_\sigma=R^3\phi e^{\sigma s}/K^2,\quad
 F_\sigma=(1-\sigma\cos\theta)/2,\quad
 d_\sigma=2H-n-\sigma p .
\]
Then
\[
 \frac{\LL}{\Gamma}=\frac{\sum_\sigma F_\sigma X_\sigma}{W},
 \qquad X_\sigma'=-d_\sigma X_\sigma .
\]
Both terms decay even through subsequent turns. Indeed the
constraint gives the identity
\begin{equation}\label{decayidentity}
 H d_\sigma-\tfrac12 J^2
 =\tfrac38 H^2+2(n-\tfrac34 H)^2
    +\tfrac12(H-\sigma p)^2+\tfrac12\phi .
\end{equation}
Hence \(d_\sigma\ge3H/8\) and
\(-(X_\sigma/H)'\ge3X_\sigma/8\). Since \(T'=n<H\),
for \(T\ge32\) we have
\[
  B=4T^4\sum_\sigma X_\sigma/H,\qquad
  -B'\ge T^4\sum_\sigma X_\sigma .
\]
In the fast case \(1/W\le C T^4\) by \eqref{momentumlower}
and \eqref{rough}, so the remaining time is at most \(CB\).

There is also a bound at any speed, at any time. Set
\(D^2=R\sum_\sigma X_\sigma\), so that
\(\LL^2=R\sum_\sigma F_\sigma X_\sigma\le D^2\). Now
\((R X_\sigma)'=-(2H-\sigma p)R X_\sigma\), and
\[
 H(2H-\sigma p)-J^2
   =\tfrac34 H^2+(p-\sigma H/2)^2+(H-2n)^2+\phi .
\]
Multiplication by \(R X_\sigma\) and summation give
\[
 -\left(\frac{8D}{3H}\right)'\ge D\ge\LL .
\]
Thus \(8D/(3H)\) bounds the proper time left even for an
accelerated traveller.

At \(u=\delta\Xi(T_c)\) each \(X_\sigma\) has lost at least
a factor \(e^{3u/16}\), since \(H\ge H_c/2\) up to this point.
At the event \(X_{\sigma,c}\le C\LL_c b_c\) off the poles.
Thus the tail is negligible in units of \(\LL_c/(H_c\Gamma_c)\),
using the first bound for fast observers and the second at rest.
The next turn lies in this tail since \(p\) has kept its
sign. So does the next crossing of the same cut. The tail
bound works for every later endpoint. If the same reading
approximates two positive durations \(A\ge B\) to relative
error \(\epsilon\), then \(A-B\le\epsilon(A+B)\le2\epsilon A\).
This gives the stated bound on the residual time.

In the fast case freeze \(F_\sigma,W,d_\sigma\) at the event
on the initial interval. Their relative changes are negligible
by the travel bound and the estimates above. Integrating
\(-X_\sigma'\) gives the remaining time, to negligible relative
error, as
\[
 \sum_\sigma\frac{F_{\sigma,c}X_{\sigma,c}}{W_c d_{\sigma,c}}
 =\frac{\LL_c}{\Gamma_c}
    \frac{2H_c-n_c+p_c h_c}{(2H_c-n_c)^2-p_c^2}.
\]
Here \(\sum\sigma F_\sigma X_\sigma=h\LL b\). Substitution
of \(p_c h_c/(2H_c)=y_{\rm c}\) and \(n_c/H_c=1-\nu\)
to the same accuracy gives \eqref{fastclock}.

At rest use the same two terms without \(W\). Their initial
fractions \(F_{\sigma,c}R_c X_{\sigma,c}/\LL_c^2\) are
\((1+\sigma h_c)/2\). The logarithmic derivatives of
\(R X_\sigma\) in \(u\) are \(-2+\sigma p_c/H_c\) up to
negligible errors. Integrating and adding gives
\[
 \frac{\LL^2}{\LL_c^2}
    = e^{-2u}\left[\cosh(2\kappa u)
         +\frac{y_{\rm c}}{\kappa}\sinh(2\kappa u)\right]
\]
to the same accuracy, since \(p_ch_c/(2H_c)=y_{\rm c}\)
and \(|p_c|/(2H_c)=\kappa\) up to negligible errors.
Both exponents are negative, so the error stays negligible
even after taking a square root. Here \(\Gamma=1\) to this
accuracy. Finally \(0<y_{\rm c}<\kappa<1/2\) gives
\[
  e^{-u}\le e^{-u}\sqrt{C(u)}\le e^{-u/2}.
\]
The integral in \eqref{instant} lies between one and two,
and truncating at \(u\) costs at most \(2e^{-u/2}\).
\end{proof}

\subsection{Precision in free fall}\label{sec:precision}

The boost that shortens the clock interval also makes the
invariant hard to measure. For a tidal matrix \(M\) put
\[
   P=\|M\|_F^2,\qquad Q(M)=\tr M^2,\qquad
   \chi=|Q(M)|/P,\qquad
   d=\frac{\chi}{\sqrt{2(1+\sqrt{1-\chi^2})}} .
\]
We measure the relative error of a reported matrix \(N\)
by \(\|N-M\|_F/\sqrt P\), with both matrices taken at the
same event.

\begin{proposition}\label{prop:precision}
From each sufficiently late announcing passage through
its era crossing, \(d\) is the relative distance to \(Q=0\).
The index is bounded on every closed ball of smaller radius.
It is already unbounded in the \emph{open} ball of radius \(d\),
along the segment from \(M\) to the nearest point \(V\).
The pole has order three throughout the interval. For
\(N_s=(1-s)V+sM\),
\[
   \lim_{s\downarrow0}s^3 S(N_s)
          =\frac{6(\tr V^3)^2}{Q(M)^3}\ne0 .
\]

On a fixed fast geodesic as in Corollary~\ref{cor:instant},
at either crossing,
\begin{equation}\label{precision}
 d=\frac{|2a-1|}{4L G_*^2}\bigl(1+O(e^{-c_1\Xi(T)})\bigr),\qquad
 L=\begin{cases}
      5a-1 & m_*<G_*,\\
      2-a & m_*\ge G_* .
    \end{cases}
\end{equation}
In particular \(d=G_*^{-2+o(1)}\). While the relative tolerance
vanishes, the absolute tolerance \(D_M=d\|M\|_F\) grows. In fixed
curvature units it gives the area time. Together the two
distances give
\[
    \tfrac12\log D_M=T+O(\log T),\qquad
    \log D_M+\tfrac12\log d=\log\phi+O(\log T).
\]
These readings work also at every instant from an announcing
passage through its era crossing. They retain their accuracy for
\(\|N-M\|_F\le(1-T^{-a_0})D_M\) with any fixed \(a_0>0\).

For any fixed \(\eta>0\)
a relative error at most \(d^{1+\eta}\) gives
\(|S(N)-S(M)|=O(e^{-c_2\Xi(T)})\) for some \(c_2>0\).
At each era take either the bit or its preceding negative
crossing. With the indexing of \eqref{watch}, almost surely
\[
   \log\log(1/d_{j+1})=2\log Q_j+O(\log(2+j)),\qquad
   \frac{\log\log(1/d_j)}{j}\longrightarrow h .
\]
On any regular slice at any point off the poles there is
a direction with \(\mu_1=\mu_2=\rho_\infty=0\). Every such
geodesic has precision clock rate zero. Throughout the same
intervals
\[
 |\log d|=O(\log\log T),\qquad
 \log D_M=4T-\log\phi+O(\log T)>3T
\]
eventually. In particular \(\log\log(1/d_j)/j\to0\).

For \emph{every} fixed timelike launch direction, one guard
digit suffices throughout the interval between these events,
including its endpoints. For all sufficiently late eras and all
\(0\le u\le 10^{-2}\),
\begin{equation}\label{guard}
 \frac{\|N-M\|_F}{\|M\|_F}\le \frac{ud}{10}
 \quad\Longrightarrow\quad
 Q(N)\ne0,\qquad |S(N)-S(M)|\le u |S(M)|.
\end{equation}
Thus at either crossing we may use \(|S(N)|\) as the
height in Corollary~\ref{cor:watch}, with \(u=e^{-m}\).

\emph{A forecast from one matrix.}
On the fast branch take one sample anywhere in this interval,
with bounded absolute error in fixed units. From the reported
matrix \(N\) alone form
\[
    \widehat z=\mathfrak q(S(N))-1,\qquad
    Y_N=\tfrac12\log D_N,\qquad m=2Y_N-(\log Y_N)^2 .
\]
Use \(\widehat z\) as the center in Corollary~\ref{cor:watch}.
The common prefixes of bits and of era lengths are both
correct and both have length asymptotic to \(2T/h\).
The rule tolerates any polynomial growth of the absolute
error. For errors up to \(\exp[k(\log T)^p]\) with fixed
\(k\) and integer \(p\ge1\), replace the square by the power
\(p+1\).

With a quoted error bound \(e^L\), \(L\ge0\), put
\[
 B=\log(D_N/e^L)=2Y_N-L,\qquad J_N=\log\max\{2,Y_N\}.
\]
If \(D_N=0\) the test fails. For some fixed \(K>0\), it suffices that \(m\le B-KJ_N\)
and \(m/\log a\to\infty\), with \(a\) the era number.
One can also dispense with \(K\). Whenever \(B/J_N\to\infty\),
take
\begin{equation}\label{remainingdigits}
     m=B-\sqrt{B J_N}.
\end{equation}
The two forecast lengths are then asymptotic to
\[
       \frac{B}{h}\sim\frac{2T-L}{h} .
\]
This test is equivalent to \((2T-L)/\log T\to\infty\),
even for a varying tolerance. In particular if \(L/T\to d_0<2\),
the forecast gives \((2-d_0)/h\) future readings per unit
area time. Neither the true area time nor the observer's
velocity enters the rule.
\end{proposition}

\begin{proof}
Throughout the interval \(|S|>1\), as shown below in proving
\eqref{guard}. Thus \(0<\chi<1\). Equality at one in Cauchy--Schwarz
would make \(M\) Hermitian up to phase. After removing that
phase the three real eigenvalues give the nonnegative
discriminant \(Q^3/2-3(\tr M^3)^2\) of the trace-free cubic,
hence \(S\in[0,1]\).
Put
\[
 t=\frac{Q(M)}{P+\sqrt{P^2-|Q(M)|^2}},\qquad
 V=\frac{M-tM^\dagger}{1-|t|^2}.
\]
Then \(Q(V)=0,\ M=V+tV^\dagger\) and
\(\|M-V\|_F^2=Pd^2\). Expanding about \(V\) gives
\[
 \|M-N\|_F^2-Pd^2+\operatorname{Re}(\bar t Q(N))
 \ \ge\ (1-|t|)\|N-V\|_F^2 .
\]
Indeed the cross term left after cancellation uses just
\(|Q(N-V)|\le\|N-V\|_F^2\). Thus \(V\) is the unique nearest
point, and compactness gives the bound in smaller balls.

Along the segment \(N_s=V+stV^\dagger\) both pointwise
tidal symmetries persist and \(Q(N_s)=sQ(M)\).
Write \(F(X)=\tr X^3\), \(A=F(V)\), \(B=\tr(V^2V^\dagger)\).
By cyclicity,
\[
 F(V+zV^\dagger)=A+3zB+3z^2\bar B+z^3\bar A .
\]
Substitution of \(z=st\) gives the displayed limit. For a
general symmetric trace-free matrix with \(S(M)\notin[0,1]\)
the limit can vanish. In that case \(tB\ne0\) since
\(F(M)\ne0\), and the pole is simple. We exclude this
degeneracy for the late observations in
Proposition~\ref{prop:peaks} below.

For the asymptotics work in the units of \eqref{circle}.
Write \(r=\kappa^2(1-2y_{\rm c})\). The model roots have
squared moduli \(ra,ra,r(1-a)\). Hence \(|Q|=2r|2a-1|\):
rotate the equal pair to complex conjugates and use zero trace.
For the two roots \(\lambda_i,\lambda_j\) transverse to the
motion, with third root \(\lambda_l\),
\[
 |\lambda_i-\lambda_j|^2
    =2|\lambda_i|^2+2|\lambda_j|^2-|\lambda_l|^2=rL ,
\]
since \(l=*\) precisely in the first case of \eqref{precision}.
By the boost formula above, after division by \(\Gamma^2\)
only the transverse block remains to negligible error, namely
\[
  (\lambda_i-\lambda_j)
    \begin{pmatrix}1&\pm i\\ \pm i&-1\end{pmatrix}.
\]
Thus \(P=4G_*^2rL\) to negligible relative error. All gaps
cost only powers of \(\log T\); using \(d=\chi/2+O(\chi^3)\)
proves \eqref{precision}.

Transform the measurement error back to the area frame.
The inverse boost costs at most \(4\Gamma^2\) in matrix norm,
so the absolute error there is \(O(G_*^2d^{1+\eta})\),
negligible since \(\Gamma\) grows at least exponentially in \(T\).
The matrix in this frame is bounded and \(|Q|\) has a gap,
giving the stated estimate for \(S\).
To read the area clock, restore the curvature units. Between
the paired crossings the transverse roots still have a gap,
as do \(|Q|\) and the individual radii in the units of
\eqref{circle}. The same boost calculation gives
\(\log d=-4\log\Gamma+O(\log\log T)\) throughout. Since
\(D_M^2=d|Q|/(2\sqrt{1-d^2})\), we get
\[
    2\log D_M = 4\log(H/\LL)-4\log\Gamma+O(\log\log T)
              = 4T+O(\log T).
\]
Here \(\LL=Rb\) and \(b\Gamma\sim|\rho|\) lies between inverse
polynomial and constant bounds by \eqref{momentumlower}.
This cancels the twist dependence in \(\log D_M\).
Substituting \(b=R\sqrt{\phi/Y}/K\) and
\(|\log Y|\le |s|=O(1+\log\log T)\) gives
\(\log d=-4T+2\log\phi+O(\log T)\).
Thus \(\log\log(1/d)=\log T+O(\log\log T)\) by \eqref{rough},
and the argument of \eqref{watch} applies.

For the slow branch set both Killing momenta to zero.
By Proposition~\ref{prop:liouville} we can prescribe
\(\rho_\infty=0\) at any launch point. A geodesic with these
data ending at a pole stays there throughout, by uniqueness
at zero area. Starting off the poles it therefore ends off
the poles, regardless of the initial travel budget. On the
late sweeps it approaches rest. In the units
of \eqref{circle} the matrix norm and \(|Q|\) are bounded
above and below by powers of \(\log T\) throughout the
interval. Thus \(|\log d|=O(\log\log T)\), and restoring
the units gives
\[
       \log D_M=2\log(H/\LL)+O(\log\log T)
               =4T-\log\phi+O(\log T).
\]
Use \(0<\phi\le H^2\) and \(d\le1/\sqrt2\) to obtain
the claims. For launches on a protected arc of the two-plateau
solution the travel margin keeps this choice independent of
changes on the other arc.

The same distance formula applies to every reported matrix
\(N\). Put \(P_N=\|N\|_F^2\). The projection works for
\(|Q(N)|<P_N\). At equality
choose a nonzero real symmetric matrix \(A\) with zero diagonal
and \(\tr(AN)=0\). The latter imposes at most two real conditions
on three entries. Choose \(c^2=-Q(N)/\tr A^2\). Then
\((N-cA)/2\) lies on the cone at distance \(\sqrt{P_N/2}\) from
\(N\). For the lower bound, \(D_M\) vanishes on the cone and
is 1-Lipschitz on all matrices. Indeed
\[
 \sqrt8\, D_M=\max_{|z|=1}
 \big|\,\|M+zM^\dagger\|_F-\|M-zM^\dagger\|_F\,\big| .
\]
Squaring gives the maximum when \(\bar z Q\) is real, and the
parallelogram law gives the Lipschitz bound. Hence both \(D_M\)
and \(\|M\|_F\) change by factors between \(T^{-a_0}\) and 2
on the stated ball. Its limiting radius is sharp since
\(D_V=0\).

For \eqref{guard} we need just two inequalities, with
\(x=\|M\|_F\), \(F=\tr M^3\):
\[
   |Q|^3\le 6|F|^2,\qquad
   |Q|\,\|M^2\|_F\le 2|F|x.
\]
The first is \(|S|\ge1\). Order the squared radii as
\(A\le B\le C\). Throughout the interval \(A<C<4A\)
with relative gaps, by \eqref{betweencuts}. Zero trace gives
\[
    |Q|^2/4=(C-A)^2-(C-B)(B-A).
\]
Hence \(|Q|<6A\) and
\[
    |S|=\frac{54ABC}{|Q|^3}\ge
       \frac{27A^2C}{4(C-A)^3}>1 ,
\]
since \(27A^2C-4(C-A)^3=(4A-C)(2C+A)^2\).
For a fast observer, boost \(M^2\) as a single tensor.
Its transverse coefficient is
\(\lambda_i^2-\lambda_j^2=-\lambda_l(\lambda_i-\lambda_j)\).
Thus the ratio of the left side of the second inequality to
\(|F|x\) is \(|Q|/(3|\lambda_i\lambda_j|)\) to negligible
relative error. For the remaining observers the leading matrix
is diagonal in an orthonormal triad. Use
\(A|\lambda_i|\le|\lambda_1\lambda_2\lambda_3|=|F|/3\)
in each entry to get the same bound.

The two trace errors partly cancel. Put
\(b_0=\sqrt{1-\chi^2}\), \(E=M-N\), \(y=\|E\|_F\).
In \(M^2/F-M/Q\) the orthogonal projections onto the complex
line spanned by \(M^\dagger\) cancel. Removing the projection
reduces the norm of \(M\) to \(b_0x\), so
\[
  \left|\frac{\tr(M^2E)}F-\frac{\tr(ME)}Q\right|
    \le(2+b_0)\frac{xy}{|Q|}\le 0.15u .
\]
Here \((2+b_0)/\sqrt{2(1+b_0)}\le3/2\).
Write \(v=\Delta F/F,\ w=\Delta Q/Q\). Since
\(xy\le0.075u|Q|\) and \(|Q|^2\le3x|F|\), the nonlinear
remainders are bounded by
\((3xy^2+y^3)/|F|\) and \(y^2/|Q|\), both at most \(0.001u\).
Thus \(|2v-3w|\le0.95u,\ |w|\le u/5\), and \(|v|\le u\).
The relative error is at most
\[
   \frac{0.95u+u^2+3(u/5)^2+(u/5)^3}{(1-u/5)^3}\le u .
\]

Finally put \(\Delta=\|N-M\|_F\). For \(\Delta\le D_M/1000\)
we have \(|S(N)|>1/2\) by \eqref{guard}, and the bound
following \eqref{normalize} gives
\[
    |\widehat z-z_{a+1}|
      \le e^{-2T+O(\log T)}(1+\Delta).
\]
Indeed \(|S(M)|\) costs only powers of \(\log T\),
\(D_M=e^{2T+O(\log T)}\), and the area time differs from
the time of the bit by \(O(\log T)\). In the first rule
\(\exp[k(\log T)^p]=o(D_M)\), so \(Y_N=T+O(\log T)\)
and \(2T-m\sim(\log T)^{p+1}\).
For the quoted tolerance, \(B\to\infty\) implies \(e^L=o(D_N)\).
Since \(|D_M-D_N|\le e^L\), this gives \(Y_N=T+O(\log T)\).
The same conclusion follows starting with
\((2T-L)/\log T\to\infty\), since then \(e^L=o(D_M)\).
Thus \(J_N\sim\log T\) and \(B=2T-L+O(\log T)\), proving
the equivalence. Choosing \(K\) large enough makes the
phase error \(o(e^{-m})\) for \(m\le B-KJ_N\).
In \eqref{remainingdigits} the amount set aside exceeds
every fixed multiple of \(J_N\) but is \(o(B)\).
Since \(\log a=O(\log T)\), Corollary~\ref{cor:watch}
now gives both lengths.
\end{proof}

\begin{proposition}[Critical amplification of tidal errors]\label{prop:peaks}
Fix a launch as above and let \(0<r<1\). From each sufficiently
late announcement through its bit, put
\[
    A_r(M)=\max_{\|N-M\|_F\le rD_M}
           \frac{|S(N)-S(M)|}{|S(M)|},\qquad
    G(r)=(1-r)^{-3}-1 .
\]
Uniformly in \(r\), as \(|S(M)|\to\infty\),
\begin{equation}\label{amplify}
                A_r(M)=G(r)\big(1+O(|S(M)|^{-1/3})\big).
\end{equation}
The maximum may be restricted to any closed class containing
the symmetric trace-free matrices.

There is also an exact limit at fixed \(M\). For every
symmetric trace-free \(M\) with \(S(M)\notin[0,1]\),
\begin{equation}\label{fixedpole}
 \lim_{r\uparrow1}(1-r)^3 A_r(M)
       =\Lambda(M),\qquad
 \Lambda(M)=\left|\frac{\tr V^3}{\tr M^3}\right|^2 .
\end{equation}
All maximizing reports tend to the nearest point \(V\)
of Proposition~\ref{prop:precision}, even if the allowed
class varies with \(r\). For every fixed launch, throughout
each sufficiently late sampling interval,
\[
                  1/16<\Lambda(M)<16 .
\]
Thus even far from a peak, approaching the critical error
radius produces cubic amplification.

For a general matrix as in \eqref{fixedpole} there is a
second possibility. If \(\tr V^3=0\), the index has a simple
pole on the segment, yet the worst error has a double pole.
With \(t\) as in the projection formula and
\(W=V^2-V\tr(V^2V^\dagger)/\|V\|_F^2\),
\begin{equation}\label{doublepole}
 \lim_{r\uparrow1}(1-r)^2 A_r(M)
   =\frac{8\|W\|_F^2D_M^2}{3(1-|t|^2)|\tr M^3|^2}>0 .
\end{equation}

In the two-plateau comparison count bits at which the allowed
reports can give an absolute error greater than \(sG(r)\)
on both sides. The budgets \(r\) and report classes can
vary independently at every mark. Write \(V_N(s)\) for the fraction among
the first \(N\) pairs and \(c=(27/32)^{1/3}/\log 2\).
Then
\[
     V_N(s)\sim
     \begin{cases}
       c\,s^{-1/3} &\text{at equal expansions},\\
       c^2s^{-2/3} &\text{at each fixed usual positive step}.
     \end{cases}
\]
For any relative tolerance take \(s\) sufficiently large
and then \(N\) sufficiently large depending on \(s\).
The estimate is uniform in budgets, report classes and triads.
\end{proposition}

\begin{proof}
The maximum exists by compactness: the ball avoids
\(Q=0\), and the allowed set contains \(M\).
To prove \eqref{fixedpole}, take a maximizing report \(N\).
The segment \(N_{1-r}\) above gives \(|S(N)|\to\infty\).
The cubic trace stays bounded, so \(Q(N)\to0\).
The projection inequality and \(2D_M^2=|tQ(M)|\) give
\[
  (1-|t|)\|N-V\|_F^2+(1-r^2)D_M^2\le |t Q(N)| .
\]
Thus \(N\to V\) and
\(|Q(N)|\ge (1-r^2)|Q(M)|/2\).
On the segment the corresponding ratio is exactly \(1-r\).
Since \((1-r^2)/2\sim1-r\), the two bounds give
\eqref{fixedpole}, including a zero limit.

To see why a zero coefficient changes the maximizing
direction, suppose \(\tr V^3=0\). Then \(V^3=0\) by
Cayley--Hamilton. Since \(\tr M^3\ne0\), the mixed term
\(\tr(V^2V^\dagger)\) is nonzero. Hence \(V^2\) is nonzero
and cannot be proportional to \(V\). Thus \(\alpha=\|W\|_F^2>0\),
and \(Q(W)=\tr(WV)=\tr(WV^\dagger)=0\).

Put \(s=1-r,\ D=D_M,\ \rho=|t|,\ E=N-V,\ y=|Q(N)|\)
and \(a=s(1-s/2)|Q(M)|\). Keeping the full quadratic
remainder in the projection gives, throughout the ball,
\[
 \begin{aligned}
 g(E)&=\|E\|_F^2+\operatorname{Re}(\bar t Q(E))\\
     &=\|M-N\|_F^2-D^2+\operatorname{Re}(\bar t Q(N))
       \le \rho(y-a),\\
 (1-\rho^2)|\tr(WE)|^2&\le\alpha g(E).
 \end{aligned}
\]
The last line follows by expanding
\(g(E-zW^\dagger+t\bar zW)\ge0\) at \(z=\tr(WE)/\alpha\).
Since \(g(E)\ge(1-\rho)\|E\|_F^2\), both \(\|E\|_F^2\)
and \(\tr(VE)\) are \(O(y)\). Thus
\(\tr N^3=3\tr(WE)+O(y)\).
Along maximizing reports \(y\to0\). Using
\(27a^2(y-a)\le4y^3\), with equality at \(y=3a/2\), gives
\[
 s^2|S(N)-S(M)|=\frac{54s^2|\tr(WE)|^2}{y^3}+o(1)
 \le\frac{8\alpha\rho}{(1-\rho^2)|Q(M)|^2}+o(1).
\]
To attain this bound, take
\[
 \begin{aligned}
 H&=\frac{D(W^\dagger-tW)}{\sqrt{(1-\rho^2)\alpha}},
 & b&=\frac32+\frac{\rho^2}{1-\rho^2},\\
 N&=V+bs(M-V)+\sqrt{s(1-(b+1)s/2)}\,H .
 \end{aligned}
\]
Here \(\|H\|_F^2=2(b-1)D^2\) and
\(Q(H)=(3/2-b)Q(M)\). Orthogonality to \(V,V^\dagger\)
gives \(\|M-N\|_F=rD\) exactly and
\(Q(N)/s\to3Q(M)/2\). Substitution gives equality in the
limit within the symmetric trace-free class. Division by
\(|S(M)|\) proves \eqref{doublepole}.

This distinction persists at arbitrarily large heights for
general matrices. Take
\[
 V=\begin{pmatrix}1&i&1\\ i&-1&i\\ 1&i&0\end{pmatrix},
 \qquad M=V-uV^\dagger,\quad 0<u<1 .
\]
Here \(Q(V)=\tr V^3=0\) and
\(S(M)=-27(1-u)^2/(128u)\). As \(u\downarrow0\) the
height diverges, yet for each \(u\) the ratio \(A_r/G(r)\)
tends to zero as \(r\uparrow1\).

We now compute the coefficient on the two branches. Work in
the units of \eqref{circle} and denote the model roots by
\(X,Y,Z\), their ordered squared moduli by \(A\le B\le C\).
Put \(p_0=A+B+C,\ Q_0=X^2+Y^2+Z^2,\ F_0=3XYZ\).
We can sort at a tie since sorting preserves the error bound.
As in \eqref{guard}, \(A<C<4A\) with gaps. Below
\(\simeq\) allows errors \(O(e^{-c_1\Xi(T_{\rm e})})\)
for some \(c_1>0\).

On the slow branch the nearest point is diagonal to this
accuracy. Indeed with \(Q=Q(M)\), put
\(b=(P+\sqrt{P^2-|Q|^2})/2\). Then
\(\|V\|_F^2=b,\ 1-|t|^2=\sqrt{P^2-|Q|^2}/b\).
The projection is regular even near the end of a long era,
since
\[
 p_0^2-|Q_0|^2=3[4AC-(A+C-B)^2]\ge 3C(4A-C)
\]
has a gap. For the projected model the three diagonal
entries sum to zero, as do their squares. They are therefore
equal in modulus, each with squared modulus \(b/3\) to
negligible error. Hence
\(\Lambda(M)\simeq (b/3)^3/(ABC)\).

On the fast branch let \(Z\) be the root along the motion.
Even though \(t\) is small, the mixed term in the cubic
trace survives. The transverse blocks of \(M^2\) and \(M\),
divided by \(\Gamma^2\), differ by the factor \(-Z\) since
\(X^2-Y^2=-Z(X-Y)\). Consequently
\[
 \frac{\tr(M^2M^\dagger)}P\simeq-Z,\qquad
 \frac{\|M^2\|_F^2}P\simeq |Z|^2,\qquad tP\simeq Q_0/2 .
\]
Expand the cubic of \(M-tM^\dagger\) as in
Proposition~\ref{prop:precision}. The terms of degrees two
and three in \(t\) are negligible, giving
\[
 \tr V^3\simeq F_0+\tfrac32 Q_0 Z=3Z^3,\qquad
 \Lambda(M)\simeq \frac{|Z|^6}{ABC}.
\]
In both cases the upper bound follows from
\(C^3/(ABC)<16\). For the lower bound use \(A^3/(ABC)>1/16\)
on the fast branch and \(b\ge P/2\simeq p_0/2\) with
\(p_0^3\ge27ABC\) on the slow branch. The gaps absorb the
errors. This also proves the nonvanishing in
Proposition~\ref{prop:precision}.

For uniformity in \(r\) as the peak grows, put
\(x=\|M\|_F,\ p=\|M^2\|_F,\ F=\tr M^3\).
At rest \(p^2/x^2\) is a convex combination of squared
root moduli to negligible error. On the fast branch it
gives \(|Z|^2\). Thus \(C^3<16ABC=(16/9)|F_0|^2\)
gives \(p^6\le 2x^6|F|^2\) throughout the interval.

Choose \(0<\xi\le 1/100\) with \(6\le \xi^3|S(M)|\)
for large peaks; for a bound at all heights take \(\xi=3\).
Then \(|Q|^3\le\min(\xi^3,\xi^2)|F|^2\).
Using \(|Q|\le x^2,\ |F|\le x^3\) and the sixth power
bound gives
\[
      |Q|\le \xi x^2,\qquad
      p|Q|\le 2\xi x|F|,\qquad |Q|^2\le \xi x|F| .
\]
Write \(D=D_M\). The distance formula gives
\(2D(x-D)\le |Q|\le 2Dx,\ Dx\le |Q|,\ D\le3x/4\).
For \(y=\|N-M\|_F\le rD\), put
\[
    u=\tr N^3/F,\qquad v=Q(N)/Q,\qquad b=10\xi .
\]
Expanding the traces gives
\[
   |u-1|\le (3py+3xy^2+y^3)/|F|\le rb,\qquad
   |v-1|\le (2x+y)y/|Q|\le r(1+b).
\]
Here \(D\le \xi x\) and \((2x+D)D\le |Q|+3D^2\).
To retain the factor \(1-r\), use \(D_N\ge(1-r)D\) and
\[
 \|N\|_F-D_N\ge\max\{x-3D,\ \|N\|_F/4\}
             \ge x\max\{1-b,1/16\}.
\]
Thus \(|v|\ge c_r=(1-r)\max\{1-b,1/16\}\). It follows that
\[
 \begin{aligned}
  c_r^3 |u^2/v^3-1|
      &\le |u^2-1|+|v-1|(1+c_r+c_r^2)\\
      &\le [1+(3+b)b]\,[1-(1-r)^3].
 \end{aligned}
\]
This gives \(A_r(M)\le(1+100\xi)G(r)\) for \(b\le1/10\),
and \(A_r(M)\le4096000\,G(r)\) at all heights.

For the lower bound take the nearest point \(V\) on the
cone. Since \(E=M-V=tV^\dagger\) also lies on the cone,
\(N=M-rE\) has \(v=1-r\) exactly. It is symmetric and
trace free. For \(b\le1/10\), \(|u^2-1|\le 3rb\), giving
\(A_r(M)\ge(1-30\xi)G(r)\). Taking
\(\xi=(6/|S(M)|)^{1/3}\) proves \eqref{amplify}.

To pass to frequencies, put \(C=4096000\).
A possible error above \(sG(r)\) requires \(|S(M)|>s/C\).
Take \(\xi=(6C/s)^{1/3}\). For all sufficiently large \(s\)
the event then contains the exceedance of \(s/(1-30\xi)\)
and implies that of \(s/(1+100\xi)\). At either threshold
the single record has the tail \(p_s=\log_2 q_s\) of
\eqref{tail}. The joint
frequencies tend to this tail at equal rates and to its
square at a fixed usual step: the phases are identical in
the first case and generic for the product measure in the
second, and the calibrated errors vanish. Thus \(V_N(s)\)
is asymptotic to \(p_s\) and \(p_s^2\), respectively.
In particular, even inside
\eqref{guard}, every fixed absolute error bound can be
exceeded on a positive lower fraction of the bits.
\end{proof}

The distinction between absolute and relative accuracy can
also be seen without a model of the observer. At any crossing
of either cut the relative error attainable within \(rD_M\)
is at least a positive constant depending only on \(r\).
Indeed along \(M-zE\) the ratio of cubic traces is a polynomial
\(f(z)\) of degree at most three with \(f(0)=1\), and the
ratio of indices is \(f(z)^2/(1-z)^3\). If the relative error
could tend uniformly to zero, the values of \(f\) at any four
distinct points of \([0,r]\) would be bounded. By interpolation
a subsequence would converge to a polynomial whose square is
\((1-z)^3\), impossible.

\begin{corollary}[The sampling interval]\label{cor:wait}
Fix a geodesic as in Corollary~\ref{cor:fall}. At an announcing
passage read \(q=q_{\rm W}\) and the clock \(\mathcal T_{\rm p}\)
of \eqref{instant}. Wait a proper time
\begin{equation}\label{delay}
           d=\tfrac14(q-1)\mathcal T_{\rm p}.
\end{equation}
For every sufficiently late announcement, even a wait anywhere
in \([3d/4,5d/4]\) puts the sample between \(10\%\) and \(80\%\)
of the way to the era crossing.

Write \(F\) for the fraction of the remaining lifetime spent
between these two events. With \(q\) read at either one,
\begin{equation}\label{width}
 \begin{gathered}
   B=\frac{\Delta\tau_{\rm p}}{\Delta\tau_{\rm e}}=\frac1{1-F},
   \qquad A(q)=\frac{(2+q)(2q-1)}{(2-q)(2q+1)},\\
   B^3<A(q)^2,\qquad A(q)<B^5,\qquad
   \frac25(q-1)<F<\frac{16}9(q-1).
 \end{gathered}
\end{equation}
A zero allows more than a sixth of the remaining lifetime;
a one arrives before half has elapsed. For almost every radial
solution the lower frequencies of \(F<\eta\) and \(F>1-\eta\)
are at least
\[
     \log_2(1+9\eta/16),\qquad 1-\log_2(2-\eta^5),
          \qquad 0<\eta<1 ,
\]
respectively. In particular \(\liminf F=0\) and \(\limsup F=1\).

\emph{Five real numbers.}
For every fixed launch direction a single noisy sample anywhere
in the closed interval gives a clock and two forecasts.
Retain \(P_N=\|N\|_F^2,\ V_N=\|N^2\|_F^2\) and
the three squared root moduli \(r_-\le r_0\le r_+\) of
\[
    z^3-\tfrac12(\tr N^2)z-\tfrac13\tr N^3=0 .
\]
Use this cubic even if the report is not trace free. Put
\[
 \begin{gathered}
    q=\sqrt{r_+/r_-},\quad \kappa=\frac{q}{1+q^2},\quad
    s_r=r_-+r_+,\quad j=r_0/s_r,\\
    y=\frac{1+4\kappa^2-j}{4-2j},\qquad
    \nu=1-\frac{V_N}{P_N s_r}.
 \end{gathered}
\]
The time left and the time from the sample to the
\emph{following} bit (bit \(a+1\) for a sample up to bit \(a\))
have a common estimate. Write
\(I(y),F_\nu(y)\) for the integral and rational factor in
\eqref{instant}--\eqref{fastclock}, replacing \(y_{\rm c}\) by \(y\).
Use
\begin{equation}\label{five}
   \widehat{\mathcal T}=
   \begin{cases}
    \displaystyle
    \left[\frac{\kappa^2(1-2y)}{s_r}\right]^{1/4} I(y)
          & P_N<2s_r,\\[7pt]
    \displaystyle
    \left[\frac{4\kappa^2(1-2y)(2j+3\nu-1)}{P_N}\right]^{1/4} F_\nu(y)
          & P_N\ge2s_r .
   \end{cases}
\end{equation}
For any \(D>0\) there is a \(K>0\) such that both relative errors
are at most \(T^{-D}\) and \eqref{width} holds with this \(q\)
whenever
\[
     \|N-M\|_F\le T^{-K}\max\{e^{2T},D_M\}
\]
in a sufficiently late era.
Here \(T=T_{\rm e}\). The second case identifies the fast branch.
The report at the announcement used to set \eqref{delay} and the
subsequent sample may each have arbitrary bounded absolute error.

For the forecasts use \(q-1\) and
\[
    D_N^2=\frac{C_N}{P_N+\sqrt{P_N^2-2C_N}},\qquad
    C_N=\sum_{i<k}(r_i-r_k)^2 ,\qquad Y_N=\tfrac12\log D_N.
\]
The formula for \(D_N\) holds also for zero or repeated roots,
with \(D_0=0\).

The same readings predict critical amplification. Only the
ratios of the three squared moduli and two comparisons
are needed. Put \(p_r=s_r+r_0\) and
\begin{equation}\label{polereading}
 \widehat\Lambda=\frac{w^3}{r_-r_0r_+},\qquad
 w=\begin{cases}
 (p_r+\sqrt{p_r^2-2C_N})/6 & P_N<2s_r,\\
 r_+ & P_N\ge2s_r,\ 2V_N/P_N>s_r,\\
 r_- & \text{otherwise}.
 \end{cases}
\end{equation}
With exact readings the relative error is
\(O(e^{-c_1\Xi(T)})\) for some \(c_1>0\). Under the clock
accuracy condition above, increasing \(K\) if necessary,
\[
 \left|\frac{\widehat\Lambda}{\Lambda(M)}-1\right|
 +\left|\frac{\Lambda(N)}{\Lambda(M)}-1\right|\le T^{-D}.
\]
Here \(\Lambda(N)\) uses the nearest point formula in
\eqref{fixedpole} even for a report lacking the tidal symmetries.

The available sampling time also measures sensitivity to error.
Under the same clock accuracy condition put \(d_N=D_N/\sqrt{P_N}\).
Then
\begin{equation}\label{tolerancewindow}
   \frac9{32} F < \frac{P_N}{s_r}\,d_N < 5F .
\end{equation}
On the slow branch \(9F/64<d_N<5F\), and almost surely
\(d_N(\log T)^2>3h^2/1024\) eventually.

Take \(m=m_0=Y_N/(\log Y_N)^4\)
in Corollary~\ref{cor:watch}.
Even with absolute error up to \(e^{(2-\eta)T}\) for any fixed
\(\eta>0\), the two common prefixes are correct and have lengths
\[
        B_{\rm bits}\sim B_{\rm lengths}\sim m/h,\qquad \frac{\log m}{a}\longrightarrow h .
\]
In the second case of \eqref{five} with bounded absolute error,
one can instead use \(m=2Y_N-(\log Y_N)^2\) as in
Proposition~\ref{prop:precision} to reach \(2T/h\) eras.

The same five numbers suffice when the instrument quotes an
error bound \(e^L\), \(L\ge0\), at each sample. Put
\(B_N=\log(D_N/e^L)\), \(J_N=\log\max\{2,Y_N\}\) and
\(m_1=B_N-\sqrt{B_NJ_N}\). Whenever \(B_N/J_N\to\infty\),
both clocks have the accuracy above for every \(D>0\).
Set \(m=\min(m_0,m_1)\) in the first case of \eqref{five}
and \(m=m_1\) in the second. Both forecasts are correct and
their lengths are asymptotic to
\[
   \frac1h
   \begin{cases}
       \min(m_0,B_N) & P_N<2s_r,\\
       B_N & P_N\ge2s_r .
   \end{cases}
\]
\end{corollary}

\begin{proof}
Use \(y=y_*\) from \eqref{circle} and take the parameters of
the model at the zero. Along the geodesic put
\(V=(\kappa+y)/(\kappa-y)\).
To the accuracy of Corollary~\ref{cor:instant},
\[
  y'=2H_j(\kappa^2-y^2),\qquad
  (\log V)'=4\kappa H_j,\qquad
  V_{\rm e}/V_{\rm p}=A(q).
\]
The first identity follows from the formula for \(\varpi'\)
above. For the last, insert \eqref{position}: the common factor
\((1+2\kappa)/(1-2\kappa)\) cancels. All divisors have gaps,
so either measured \(q\) gives the same accuracy.

Compare \(\log V\) with \(-\log\Delta\tau\). Their derivative
ratio is \(4\kappa H_j\Delta\tau/\tau'\) to negligible error.
The integration of the two decaying terms in
Corollary~\ref{cor:instant} applies starting anywhere in this
interval: the same bounds on \(s,\phi\) hold throughout and
\(0<y<\kappa\). Thus \(H_j\Delta\tau/\tau'\) equals the integral
in \eqref{instant} or the rational factor \eqref{fastclock},
with \(y\) in place of \(y_{\rm c}\), to negligible error.
Here \(\nu\) on the fast branch is the expansion parameter
\(\nu_0\) in the third direction.

The integral lies in \([1,2]\). For the fast branch put
\(u=1+\nu,\ w=2\kappa\). We have \(4/5<w<1,\ u<9/5\) and
\(2y\ge 7/10\) to the same accuracy, since
\(2y_{\rm p}=(\beta_0+4\kappa^2)/(1+\beta_0)\).
Consequently the model slope satisfies
\[
 \frac{20}{13}\le\frac{2w(u+2y)}{u^2-w^2}
      <\frac{2w}{u-w}\le\frac2{\sqrt2-1}.
\]
For the last inequality use
\((1+\beta_0)^2-8\kappa^2=(1-3\beta_0)^2\).
Both slopes lie strictly between \(3/2\) and \(5\) with fixed
margins. Integration gives the first two bounds in \eqref{width},
since \(\log A(q)\) has a gap even as \(q\) approaches one.

For \(z=q-1\), \(1+7z/5<(1-z)A(q)<1+5z/3\). Hence
\[
    \frac{3B^{3/2}-3}{3B^{3/2}+5}<z<
    \frac{5B^5-5}{5B^5+7}.
\]
The left side exceeds \(9F/16\): after clearing denominators
the sign is that of
\((v-1)^2(7v^3+14v^2+30v+15)\), \(v=\sqrt B\).
The right side is less than \(5F/2\), since for \(t=B-1>0\)
\[
   3B^5-2(B^4+B^3+B^2+B)+7
    =2-5t+10t^2+20t^3+13t^4+3t^5>0 .
\]
This proves \eqref{width} and gives the timing margins in
\eqref{delay} as soon as the clock has relative error at most
\(2\%\). At the era crossing use
\((6/5)^5<A(\sqrt2)<\sqrt8\) and monotonicity.
Finally \(F<16z/9\) and \((1-F)^5<1-z\); the frequencies
follow from the uniform distribution of \(\log_2 q\).

For \eqref{five} work in curvature units \(U=(H_j/\LL)^2\).
First take \(\|N-M\|_F\le e^{2T}T^{-K}\).
The inverse boost has squared Frobenius norm
\(4\Gamma^2-1\), so in these units the error is at most
\[
   \frac{4\Gamma^2}{U}\|N-M\|_F
     =\frac{4R^2(b\Gamma)^2}{H_j^2}\|N-M\|_F
     \le T^{-K+O(1)}
\]
by \eqref{rough} and the bounds on \(b\Gamma\) above.
The same estimate holds with \(D_M\) replacing \(e^{2T}\).
On the fast branch this follows from \(D_M=e^{2T+O(\log T)}\).
On the slow branch the boost tends to the identity, so
\(D_M\le\|M\|_F=O(U)\). Thus we may use \eqref{circle} with
the same accuracy, also for the square of the matrix. The traces are invariant under the
boost. The root estimate following \eqref{normalize} costs only
powers of \(\log T\), and sorting the moduli preserves the bound.

Denote the three entries in \eqref{circle} by \(\lambda_i\).
Write \(r=\kappa^2(1-2y_*)\). Their squared moduli in order of
appearance are
\[
     \kappa^2(1+4\kappa^2-4y_*),\qquad r\beta_0,\qquad r\alpha_0 .
\]
The first is intermediate up to the error in \eqref{betweencuts}.
Hence \(s_r/U^2\) gives \(r\), and the middle fraction \(j\)
recovers \(y_*\) by the displayed formula for \(y\).
The extreme ratio recovers \(\kappa\) via \(q\).

At rest \(P_N/s_r=1+j\) to the same accuracy since the boost
approaches the identity. Here \(j\le\alpha_0\le4/5\) up to
the same error. The first fourth root in \eqref{five} therefore
gives \(\LL/H_j\). The integral is Lipschitz in \(\kappa,y/\kappa\):
on \(0\le y/\kappa\le1\), \(0<\kappa\le1/2\), the derivatives
of the integrand are bounded by \(2(1+u)e^{-u/2}\).

On the fast branch let \(l\) mark the direction of motion in
the model and \(i,k\) the transverse pair. Then \(|\lambda_l|^2=r(1-\nu_0)\).
The transverse block calculation for \eqref{precision} applies
to both powers of the matrix. Since
\(\lambda_i^2-\lambda_k^2=-\lambda_l(\lambda_i-\lambda_k)\),
\[
  \frac{P_N}{4\Gamma^4 U^2}\simeq|\lambda_i-\lambda_k|^2
        \simeq r(2j+3\nu_0-1),\qquad
  \frac{V_N}{U^2P_N}\simeq|\lambda_l|^2 .
\]
Here the errors are \(T^{-K+O(1)}\): the forward boost divided
by \(\Gamma^2\) is bounded on each matrix. Thus \(P_N/s_r\)
diverges and the norm ratio identifies \(\nu_0\) without
finding the axis. The second fourth root in \eqref{five} gives
\(\LL/(H_j\Gamma)\).
In both cases the two decaying terms now give both times as
above. All divisors and positive radicands in the scaled
calculations have gaps. Taking \(K\) large proves the clock
estimates, including \eqref{width} by the fixed margins in the
slope bounds.

Finally, the roots of the reported cubic sum to zero.
The triangle identity in the proof of \eqref{guard} gives
\(|Q(N)|^2=2C_N\), proving the formula for \(D_N\).
This uses no division by an individual root. When \(q>1\),
rescaling the roots as in \eqref{normalize} gives
\(q=\mathfrak q(S(N))\) exactly.

For \eqref{polereading}, the product of the three squared
moduli is \(|\tr N^3|^2/9\). On the slow branch \(p_r\)
recovers the diagonal power. On the fast branch \(V_N/P_N\)
locates the axial root at one of the two extremes. The gap
\(r_+-r_-\) makes the midpoint test stable even when the
middle root ties an extreme. This gives \(\widehat\Lambda\)
from the two calculations in Proposition~\ref{prop:peaks}.
They apply also to the perturbed matrix itself. In the area
frame the perturbation costs \(T^{-K+O(1)}\) in the scaled
entries. After the boost, dividing both powers by
\(\Gamma^2\) retains this accuracy, hence so does the mixed
trace divided by the power. The denominators of the nearest
point formula stay separated from zero in these calculations.
The resulting loss in either coefficient is absorbed by
increasing \(K\).

To see \eqref{tolerancewindow}, put \(\delta=r_+-r_-\).
The triangle identity gives
\(\sqrt3\,\delta\le |Q(N)|\le 2\delta\).
Since \(1<q<2\),
\[
   \frac35(q-1)\le\frac{\delta}{s_r}
    =\frac{q^2-1}{q^2+1}\le q-1,\qquad
   \frac{|Q(N)|}{2}\le P_Nd_N\le |Q(N)|.
\]
Thus \(P_Nd_N/s_r\) lies between \((q-1)/2\) and \(2(q-1)\).
Apply \eqref{width}. On the slow branch \(P_N<2s_r\), and
in either branch \(P_N\ge(q+1)r_-\) since
\[
  P_N^3\ge|\tr N^3|^2=9r_-r_0r_+
        \ge 9q^2r_-^3\ge (q+1)^3r_-^3.
\]
Hence \(d_N\le2(q-1)<5F\).
At the exact era crossing \(q-1\sim z_{a+1}\) by
\eqref{betweencuts}, so \(F>z_{a+1}/3\) eventually.
By summability \(z_{a+1}\ge(a+2)^{-2}\) almost surely for
all large \(a\), and \(\log T\sim ha\) by the proof of
\eqref{watch}. Using \(\log T>h(a+2)/4\) gives the last bound.

The clock calculation itself bounds the absolute noise
tolerance from below. Throughout the allowed
ball the cubic has nonzero roots and \(q>1\), whereas \(Q(N)=0\)
forces three equal moduli. Hence in every direction
\[
     e^{2T}T^{-K}<D_M\le 2\max_l|\lambda_l(M)| .
\]
For the upper bound use \(D_M^2\le |Q(M)|\). As in the curvature
cutoff estimate, the log of the largest eigenvalue modulus is
\(O(T(\log T)^3)\). Now let \(\|N-M\|_F\le e^{(2-\eta)T}\).
By the Lipschitz bound,
\[
     T-O(\log T)\le Y_N\le O(T(\log T)^3).
\]
Thus \(m=o(T)\) and \(\log m=\log T+O(\log\log T)\). The
guard digit and \eqref{normalize} give a phase error of at most
\(e^{-2T+O(\log T)}(1+\|N-M\|_F)=o(e^{-m})\).
Corollary~\ref{cor:watch} gives both forecasts.

For the quoted bound, \(e^L/D_N=e^{-B_N}\to0\), so that
\(D_M/D_N\to1\). The same bounds on \(Y_N\) follow,
giving \(J_N\sim\log T\). Thus \(e^L/D_M\) beats every
inverse power of \(T\), as needed for the clocks. On the
fast branch apply Proposition~\ref{prop:precision}. On the
slow branch the guard digit gives
\[
   |S(N)-S(M)|=O(e^{-B_N}|S(M)|).
\]
The root estimate and \eqref{betweencuts} therefore bound
the phase error by \(T^{O(1)}(e^{-2T}+e^{-B_N})\).
Here \(m_0=o(T)\) and \(B_N-m_1=\sqrt{B_NJ_N}\) exceeds
every fixed multiple of \(\log T\). Thus for \(m=\min(m_0,m_1)\)
the error is \(o(e^{-m})\) and \(m/\log a\to\infty\).
The result follows as before, since \(m_1\sim B_N\).
\end{proof}

\emph{Intermittent sampling.}
A single reading can supply an exponentially long part of the
record, uniformly in the initial data. Keep a common initial
section \(T=A\), a fixed clearance from the poles and common bounds
and starting times in \eqref{rough} and the level exclusions
following it. Write \(T\) for area time at the sample.
For each \(D>0\) and each fixed block length there is a
\(K>0\) such that, uniformly from some era on,
\[
 \Gamma(A)^2\|N-M\|_F\le e^{2T}T^{-K},\qquad
 |\widehat z-(q(N)-1)|\le T^{-K}
 \quad\Longrightarrow\quad
 |\widehat z-z_{a+1}|\le T^{-D}.
\]
Throughout the block starting with bit \(a\), testing
\(G^k\widehat z<\sqrt2-1\) gives bit \(a+k\), and
\(\lfloor1/G^k\widehat z\rfloor\) gives the number of passages
from that bit to the next. Here \(k\) starts at zero.

In fact, put \(\Delta=\Gamma(A)^2\|N-M\|_F\).
For a common \(K_0>0\), whenever \(\Delta\le e^{2T}T^{-K_0}\),
\[
      |q(N)-1-z_{a+1}|\le T^{K_0}e^{-2T}\max(1,\Delta).
\]
Indeed \(b\Gamma\le C\Gamma(A)\), so the inverse boost estimate
above bounds the error in the scaled pencil by
\(O(T^4e^{-2T}\Delta)\). This bound passes to the two traces
and hence to the roots at the cost of powers of \(\log T\).
Only complex root separation enters: taking the extreme moduli
is Lipschitz even at ties. Now use \eqref{betweencuts}; changing
from \(T_{\rm e}\) to \(T\) costs at most another power of \(T\).

At the zero \(j=j(a)\)
associated with bit \(a\), \eqref{shadow} and the three exclusions
at \(1,1/2,1/\sqrt2\) separate \(z_{a+1}=1/x_j-1\) from
\(0,1,\sqrt2-1\) by at least an inverse power of \(T_j\).
By \eqref{oneenergy} and \eqref{wordenergy},
\(H_{j(a+1)}/H_j\asymp z_{a+1}^2\), whence
\(T_{j(a+1)}\le C T_j^2/z_{a+1}^2\) by \eqref{rough}.
All the separations needed for a fixed block thus cost only
powers of \(T\). Taking a reciprocal also costs only a power.
Its fractional part is the next phase, separated from both
endpoints, so the integer part is exact. Taking \(K\) large
enough for the prescribed block proves the assertion.

To let the length grow, take any one of the sets in the moving
block estimate of Corollary~\ref{cor:watch}. Use its notation
\(Z_a=G^a w\) at bit \(a+1\) and \(t_a=2\log Q_a\).
Allow all launch velocities, writing \(\Gamma_0=\Gamma(A)\).
For fixed \(B\ge0\) and \(\eta>0\) impose
\begin{equation}\label{launchnoise}
       \Gamma_0^2\|N-M\|_F\le B^2 e^{(2-\eta)T}.
\end{equation}
This includes exact measurements at arbitrary boosts and,
for example, bounded absolute noise at bounded launch boosts.
Throughout the sampling interval, for every \(r<h\) and
all sufficiently large \(a\),
\[
      T\ge e^{ra},\qquad
       |q(N)-1-Z_a|\le \exp(-c e^{ra})
\]
with \(c>0\) independent of the launch. Indeed at the preceding marked zero the log of
area time is already \(t_{a-1}+O(\log a)\) by the energy estimate
for \eqref{watch}, and \(t_{a-1}/a\to h\) uniformly.
For \(g=a+\lfloor e^{\beta a}\rfloor\) with \(0<\beta<r<h\),
\[
      t_g-t_a+K\log(g+2)=O(e^{\beta a}+\log(a+2)).
\]
Thus the finite precision bound in Corollary~\ref{cor:watch}
guarantees the bits and lengths through bit \(g+1\).
Two observers can choose their sampling times independently:
after a common late start each need only sample again by the
first uncovered bit.

\emph{Predicting the first disagreement.}
How early can one foresee the exact bit at which two records
will part? Compare \(l=\log n\) with \(l+\epsilon\)
on a section of Proposition~\ref{prop:ac}. Take a positive
length piece on one side of \(2n=H\) with \(1/4<x_0<1/3\).
Such pieces exist arbitrarily late: almost every orbit visits
the interior of this interval infinitely often by the era law.
Use the crossing flux and Fubini, fixing the bounds by countable
exhaustion. The phase at the first bit is \(x=Gx_0(l)\).
Write \(y=Gx_0(l+\epsilon)\), \(m=\log(1/\epsilon)\). Since
\(x_0=1/(3+x)\), the same proposition gives
\[
 \left|\log\frac{3+y}{3+x}-\sigma\epsilon\right|
    \le \eta_A\epsilon,\qquad
 \eta_A=3e^{-A/(\log A)^2}\le 10^{-5} .
\]
In particular \(3\epsilon/2\le|x-y|\le6\epsilon\).
For almost every \(l\) the following holds on a set of positive
steps of right density one at zero. We use the two plateaus
of Sec.~\ref{sec:motion}. A number attached to an era length
always denotes its \emph{starting} mark.

\begin{theorem}[Two readings]\label{thm:forecast}
Let \(g,n\) count the common initial bits and common initial
era lengths, respectively. Both are asymptotic to \(m/h\).
At mark \(a+1\) take one sample on each side, independently
anywhere from announcement through positive crossing.
Use \eqref{launchnoise} and retain only \(q(N)-1\), rounded
within \(e^{-b}\). For \(a=\lceil J\log m\rceil\) with
\(J\) sufficiently large, \(b=m\) suffices to predict both
first disagreements exactly, uniformly in positions, launch
velocities and frames.

Specifically, iterate the two numbers by \(G\), starting at
step zero. Test each iterate \(v\) for \(v<\sqrt2-1\) and
read \(\lfloor1/v\rfloor\). If the two tests first differ
at steps \(j\) and \(j'\), respectively, then
\[
         g+1=a+j+1,\qquad n+1=a+j'+1 .
\]
Both offsets are positive. The predictions are unchanged
throughout the closed intervals of radius \(4\epsilon\)
about the rounded values. With exact tides at the positive
crossing the input before rounding is simply
\(S_{\rm e}^{-1}(S)-1\).

If \(a/(m/h)\to\theta\in(0,1)\) and \(b=p m\), the same
rule works for \(\theta+p>1\). For \(\theta+p<1\) one and
the same pair of rounded numbers is possible at equal
expansion rates and at the two distinct rates.
\end{theorem}

To locate the separation scale, let \(k\) count consecutive
marks from the start agreeing in both bit and following length.
Every fixed list is locally constant at the base phase, so
\(k\to\infty\) as \(\epsilon\downarrow0\). Infinite agreement
of lengths would force \(x=y\).

The cuts in a single test are \(\sqrt2-1\) and \(1/d\),
\(d=1,2,\ldots\). Their \(C r^2\)-neighborhood has length
\(O_C(r)\) for \(0<r\le1\): at most \(1/r\) cuts of the
second kind lie above \(r\). Thus for any prescribed
summable sequence \(0<r_n\le1\), invariance and Borel--Cantelli
keep \(G^n x\) out of these neighborhoods eventually for
almost every base, simultaneously for all integer \(C>0\).
If the first \(n\) lengths agree but the next bit or length
differs, \(G^n x,G^n y\) straddle a cut. By \eqref{cylinder},
\[
    C r_n^2<|G^n x-G^n y|\le 4Q_n^2|x-y| .
\]
Taking \(n=k\), \(s_k=k+2\), \(r_k=s_k^{-2}\) and \(C\)
large, the common cylinder gives
\[
    c\epsilon\le |C_k(x)|\le Q_k^{-2}<\epsilon s_k^4,
    \qquad t_k=m+O(\log m),\qquad k\sim m/h
\]
with \(c>0\), since \(t_k/k\to h\).

Write \(n\) for the number of equal initial lengths. Thus
\(k\le n\), and \(n-k=O(\log m)\) since
\(Q_n^{-2}\ge|x-y|\) and \(Q_{k+2j}\ge2^jQ_k\).
There is a uniform estimate on \emph{both} sides:
\[
       \epsilon Q_n^2\le 2/3,\qquad
       \epsilon Q_{n+3}^2\ge1/8,\qquad
       |C_{n+3}(x)|+|C_{n+3}(y)|\le\tfrac23|x-y|.
\]
Indeed the endpoints of \(C_i\) have denominators \(Q_i\)
and \(W_i=Q_i+Q_{i-1}\). Two levels deeper both endpoints
are strictly interior: the last two inverse branches send
\([0,1]\) inside \((0,1)\). Thus each is at distance at least
\[
      \frac{1}{W_i W_{i+2}}\ge\frac32|C_{i+2}|
\]
from either old endpoint, since
\(Q_{i+2}\ge Q_i+W_i\ge3W_i/2\).
At \(i=n+1\) the two cylinders are disjoint, so the two
margins add. Now use
\(1/(2Q_i^2)\le|C_i|\le1/Q_i^2\).

\emph{Dating the split from one record.}
If the change in log expansion is known, either observer
can tell when the two counts first differ to within a
single era. Stop at
\[
      b=\min\{i:20\epsilon Q_i W_i\ge 7\}.
\]
The first unequal count, numbered from one, is among the
last three. Indeed, for every pair on the section,
\[
     \frac{\epsilon}{|C_n|}\le\frac{32}{93}
        <\frac7{20}<\frac4{11}\le\frac{\epsilon}{|C_{n+3}|}.
\]
Use the preceding margins and
\(93\epsilon/32\le|x-y|\le33\epsilon/8\) from the logarithmic
bound. Thus \(1\le b-n\le3\). The observer needs only
successive pairs of integers \(Q_i,Q_{i-1}\). The gap
on both sides of \(7/20\) allows a relative error of
\(1/64\) in \(\epsilon\), chosen afresh at each test.
The width of the reporting interval is optimal
(Sec.~\ref{sec:streak}).

\emph{Measuring the change by counting.}
After the first unequal count, take just two more on each
side. This determines \(\epsilon\) to within half its value,
even if all bits agree. More precisely, let \(X,Y\) be the
midpoints of the cylinders read from the first \(n+3+k\)
counts on each side, \(k\ge0\). Then
\[
    \widehat\epsilon=\left|\log\frac{3+Y}{3+X}\right|,
    \qquad
    \left|\frac{\widehat\epsilon}{\epsilon}-1\right|
    \le \eta_A+\frac{4(1+\eta_A)}{9\cdot2^k}.
\]
Each additional digit at least halves the length of its
cylinder. Taking midpoints therefore changes the log ratio by
at most \(2^{-k}|x-y|/9\), since the derivative of
\(\log(3+x)\) lies between \(1/4\) and \(1/3\).
Use \(|x-y|\le4(1+\eta_A)\epsilon\).

\emph{Predicting one bit backwards.}
For the invariant law \(\gamma\), let \(\alpha=\sqrt2-1\).
Given the whole future phase
\(v\), the preceding bit differs from the bit at \(v\) with
probability
\[
    f(v)=\begin{cases}
      2/(3+v), & v<\alpha,\\
      (1+v)/(2+v), & v>\alpha .
    \end{cases}
\]
Indeed the inverse branch \(d\) has conditional weight
\((1+v)/[(d+v)(d+v+1)]\). Digit one gives zero, three and
higher give one, and two reverses the bit.
The equality case has zero probability.

A little less information gives us better bounds. Given
the bit at \(v\) and \(x=Gv\), the probability of a change
lies in \([3/5,13/20]\). This also holds given just the
future bits. To see it, put \(v_d=1/(d+x)\). Average \(f(v_d)\)
with weights proportional to \(v_d-v_{d+1}\) over the allowed
digits. For bit zero there is only digit one if \(x>\alpha\).
For \(x<\alpha\) use digits one and two. The respective averages
are
\[
  \frac{2+x}{3+2x},\qquad
  \frac{3+x}{2}\left(\frac1{3+2x}+
               \frac{1+x}{(2+x)(5+2x)}\right),
\]
both within the claimed bounds by clearing denominators,
using \(2/5<\alpha<1/2\).

For bit one the digits start at \(r=2\) or \(3\). Put
\(v=v_d,\ w=v_{d+1}=v/(1+v)\). The conditional mean of
\(v+w\) is exactly \(v_r\), since the squares telescope.
Now \(1/4\le v_r\le1/2\), and
\[
   \frac23-\frac{v+w}{8}\le\frac{2}{3+v}
       \le\frac23-\frac{v+w}{12}.
\]
This proves the bounds.

\emph{From one record to the other.}
Fix \(x\). For each \(y\) stop at depth \(j=n+3\). The
distinct cylinders so obtained are disjoint: the word
determines the first different digit. Each has length
at most \(2|x-y|/3\). Those met by \(0<\epsilon<r\) are
therefore contained in
\[
         |v-x|\le (5/3)(33/8)r .
\]
In each cylinder make a test on \(G^j y\), depending on
\(n\) and on the whole first record. If the exceptional
tails have length at most \(u\), they cost at most
\((19/2)ur\) in steps. Indeed the fraction in the cylinder
is at most \(2u\) by \eqref{cylinder}, and the inverse
Lipschitz constant is \(32/93\). The cost is independent of the
number of possible stopping depths.

In particular a prescribed string of \(L\) bits has
\(\gamma\)-probability at most \((13/20)^L\) by the
backward estimate, hence length at most twice this.
Consequently at \emph{every} base, for \(L\ge0\),
\begin{equation}\label{eq:lag}
 \big|\{0<\epsilon<r:g\ge n+3+L\}\big|
             \le 19r(13/20)^L .
\end{equation}
Here and below count only steps with partner on the
section, and use outer length when needed. Thus for
any \(b(\epsilon)\to\infty\), \(g\le n+o(b(\epsilon))\)
on a set of steps of right density one at almost every
base: discard \(g\ge n+3+\lceil\sqrt{b(\epsilon)}\rceil\),
using the infimum of this threshold on \((0,r)\) in
\eqref{eq:lag}. Take \(b=\log m\). Since \(k=\min(g,n)\)
and \(n-k=O(\log m)\), the moving block estimate gives
\(t_i=m+O(\log m)\) for \(i=g,n\) on both sides. In particular
\(g\) is within \(O(\log m)\) of the stopping count in
the \(7/20\) test, even with its allowed errors.

\emph{Proof of Theorem~\ref{thm:forecast}.}
In fact we can use the entire interval \(2\log m\le a\le n\).
Since \(h>1\), \eqref{launchnoise} and the estimate for
intermittent sampling give errors at most \(\epsilon^2\)
before rounding. The two exact phases separate by
\[
 |G^ax-G^ay|=|x-y|\exp\bigl((L_a(x)+L_a(y))/2\bigr)
            \asymp\epsilon Q_a^2 .
\]
Indeed each reciprocal step divides the distance by the
product of the two inputs, and the first \(a\) digits agree.
This estimate persists for the two unrounded readings.
Subtracting the log of their distance from \(t_a\) gives
\(m\) to bounded error.

For some common \(K\) let
\(r_a=\epsilon Q_a^2 m^{-K}\). The entire interval of
radius \(4r_a\) about either true phase gives both tests
correctly from mark \(a+1\) through \(\max(g,n)+1\).
Indeed the precision estimate of Corollary~\ref{cor:watch}
costs \(t_{\max(g,n)}-t_a+O(\log m)\) in negative log
radius. The first term is \(m-t_a+O(\log m)\) on both
sides. This argument protects even rational reports, since
all required iterates avoid the branch endpoints. As
\(\epsilon^2\le r_a\), rounding within \(r_a\) leaves a
certified radius \(2r_a\) about either report. For
\(a\le\min(g,n)\) this gives both indices, allowing a zero
offset at the endpoint.

Equivalently, increasing \(K\) if necessary,
\[
 \begin{array}{ll}
   b+t_a\ge m+K\log m &: \text{both tests are secure},\\
   b+t_a\le m-K &: \text{both values can be reported as }G^ax .
 \end{array}
\]
In the first line use the radius \(4\max(e^{-b},\epsilon^2)\)
about the reports. The second follows from the upper bound
on the separation, also for two samples at \(l\). Finally
\(t_a/a\to h\) gives both assertions. At a positive crossing
the two shorter root moduli coincide, so the ratio of the
extreme moduli inverts \(S_{\rm e}\) exactly by
\eqref{normalize}. \hfill\(\square\)

\emph{The price of changing frames.}
The index is independent of velocity. The cost of obtaining it
from a matrix is not. We first keep the curvature event fixed.
Choose the arcs of Sec.~\ref{sec:motion} with \(d_0<\pi/4\).

\begin{proposition}\label{prop:boostcost}
At any specified bit on either plateau take the crossing
at its central angle, \(\pi/2\) or \(3\pi/2\). Fix a complex
\(z\) different from the true index there. Among geodesics
through this event launched in the corresponding arc with
\(\Gamma_0\le L\), the infimum of \(\|N-M\|_F\) needed to
report \(S(N)=z\) is
\[
                        \asymp L^{-2}\qquad(L\to\infty).
\]
The upper bound holds even for symmetric trace-free reports
preserving \(Q(M)\), with \(\|N-M\|_F=o(D_M)\).
The comparison constants may depend on the event and \(z\).
\end{proposition}

\begin{proof}
On the finite strip from launch to the event,
\(\Gamma\asymp\Gamma_0\) by the equation for \(\log\Gamma\)
in Sec.~\ref{sec:fall}. Every velocity at the event can be
continued back to the initial slice in the arc: the angular
travel is at most \(B(A)<1/4\). The bit surface is spacelike,
so it gives the specified mark on every such trajectory.
Inverting the boost costs at most \(4\Gamma^2-1\) in matrix
norm. Continuity of \(S\) at the fixed normal matrix, where
\(Q\ne0\), gives the lower bound.

Write \(I=\tr M^2/2,\ J=\tr M^3/3\).
To change the cubic trace while holding the quadratic
trace fixed use
\[
 V(J)=\begin{pmatrix}
       d&-i d&a+b\\
       -i d&-d&i(a-b)\\
       a+b&i(a-b)&0
      \end{pmatrix},
 \qquad a=1/s,\quad b=Is/4,\quad d=Js^2/4 .
\]
The two invariants are \(4ab=I,\ 4da^2=J\). As \(s\downarrow0\),
\(\|V(J)\|_F=O(1/s)\), yet replacing \(J\) by any fixed
\(J'\) with \(27(J')^2=4zI^3\) costs only \(O(s^2)\).

It remains to pay for the boost. The spectrum is simple since
the true index exceeds one. For the normal matrix and \(V(J)\)
choose complex orthogonal eigenbases \(E,F\) in the same order
with determinant one. By the factorization in the proof of
Corollary~\ref{cor:instant}, \(FE^{\rm t}\) is a boost followed
by a real rotation, with
\[
     4\Gamma^2=1+\|FE^{\rm t}\|_F^2 .
\]
The squared norm of each column of \(F\) equals the norm of
its spectral projector, a fixed quadratic polynomial in
\(V(J)\). Thus \(\Gamma_0=O(1/s)\). Take \(s=c/L\) with
\(c\) large and undo the real rotation on both matrices.
Since \(2D_M\|M\|_F\ge |Q(M)|>0\), the relative cost
\(\|N-M\|_F/D_M\) tends to zero as well.
\end{proof}

In particular, with any continuous weight \(p\ge0\) satisfying
\(p(v)=o(v^2)\), the errors \(\|N-M\|_F\) and
\(p(\Gamma_0)\|N-M\|_F\) can both be made smaller than
any prescribed positive budget. Indeed \(p(v)\le C_\alpha+
\alpha v^2\) for every \(\alpha>0\). This applies anew at
any chosen mark, even when the budget depends on that mark.
It explains the order of quantifiers in \eqref{guard}.
It also gives an obstruction to \emph{any} prediction rule
using the two scalars, proved in Sec.~\ref{sec:streak}.

\subsection{How late to sample}\label{sec:budget}

Waiting lets the observers spend fewer digits per reading.
The clock for this trade is already in the record,
\(t_a=2\log Q_a\). Its fastest advances will set the price
of a joint prediction.

Use the setting of Theorem~\ref{thm:forecast}. Index a round
by the number \(a\) of completed lengths, so the sample is
taken at mark \(a+1\). Call a round calibrated if
\(a\ge 2\log m\). Count the earlier of the two splits by
\(k=\min(g,n)\). Neither observer needs the other's counts
to schedule a measurement.

For a rounding error at most \(e^{-b}\), center a closed
interval of radius \(4e^{-b}\) at each reported number.
On each side iterate the two endpoints as long as both
are in \((0,1)\) and agree in both tests of
Theorem~\ref{thm:forecast}. Keep just these certified entries.
They are common to the entire interval: on a branch of
constant digit the Gauss map is monotone, as is the bit
test. The procedure terminates, even for rational reports,
since the cylinders shrink. In fact a certified offset is
less than \(2\lceil b\rceil\) by \(Q_{a+2j}\ge 2^jQ_a\)
applied to the interval's own digits. Report both indices
as soon as both discrepancies appear in the certified lists
from the same round.

\begin{proposition}[Lead time]\label{prop:lead}
Let \(j(t)=\min\{a:t_a\ge t\}\). There is a constant
\(K\ge1\) such that for all sufficiently small admissible
steps and simultaneously for \(32K\log m\le b\le m\), put
\[
   a_-=j(m-b-K),\qquad a_+=j(m-b+5K\log m),\qquad
   a_0=\max\{\lceil2\log m\rceil,j(m-b)\}.
\]
The indices agree on the two sides and
\(a_-\le a_0\le a_+<k\). Before \(a_-\) every calibrated
round admits identical reports and cannot certify either
split. At \(a_+\) one pair always certifies both.
Sampling at each round from \(a_0\) to the first success
therefore works without knowing \(K\), in at most
\(1+16K\log m\) rounds.

Throughout \([a_-,a_+]\), for \(u=g,n\),
\[
    \frac{b}{2K}\le u-a\le4b,\qquad
    |t_u-t_a-b|\le10K\log m .
\]
If \(b/\log m\to\infty\), both leads are asymptotic to
\(b/h\), even for \(b=o(m)\).
\end{proposition}

\begin{proof}
Take \(K\) large enough for the precision estimates above,
\(|t_u-m|\le K\log m\) and
\(t_{a+j}-t_a\le K(j+\log(a+2))\). For \(a\le\max(g,n)\)
we have \(\log(a+2)\le 2\log m\). Thus the upper threshold
exceeds the clock at all \(a<2\log m\) and is reached by
\(k\), with overshoot at most \(3K\log m\). For
\(a_-\le a\le a_+\) this gives the claimed bound on
\(t_u-t_a-b\), hence \(a_+<k\). All three stopping rules
therefore use common digits. The increment bound and
\[
   t_u-t_a\ge(u-a-1)\log2
\]
give both bounds on \(u-a\). If \(a_-<a_+\), apply the last inequality between
\(a_-\) and \(a_+-1\), where the gain is less than
\(K+5K\log m\). This gives the bound on the number of rounds.

Through \(a_+\) the intervals contain the true phases since
the error before rounding is at most \(\epsilon^2\). Thus
every success is correct. Before \(a_-\) both instruments
can report \(G^ax\), so even with other choices of rounding
the intervals overlap. At \(a_+\) the first precision
inequality in the proof of Theorem~\ref{thm:forecast}
applies. Finally for \(b/\log m\to\infty\)
the moving block estimate gives
\(t_u-t_a=(h+o(1))(u-a)\).
\end{proof}

This also resolves the equality case in the power law.
For \(b=pm\), \(0<p<1\), the two choices \(a_--1,a_+\)
both give \(a/(m/h)\to1-p\). On the same trial one admits
identical reports and the other guarantees an exact forecast.

\emph{A sharp precision exponent.}
First give the observers the amplitude
\(\epsilon\), the bits through mark \(a+1\), the first \(a\)
lengths, and scalar readings in calibrated rounds. There are no
timestamps. Write \(U=\log m\). Precision \(b\) means an absolute
rounding error at most \(e^{-b}\) in \(q(N)-1\), after the
matrix measurement \eqref{launchnoise}. Velocities, frames and
sampling times may change at every measurement. Fix the noise constants in
\eqref{launchnoise}. In this section let \(B\ge2\) denote
the integer radix. Use
\(\lceil b/\log B\rceil\) places after the point, truncating or
rounding to nearest. The lower bounds allow both codes together
at every resolution down to zero places. A negative budget
buys zero places.

\emph{The same digits at any speed.}
Fix \(0<\beta<h\). At almost every base, for zero
change and a set of changes of right density one, take
any sample in each window, subject to \eqref{launchnoise}.
From a common round on, both displays of \(q(N)-1\)
are exactly those of the local phase \(G^a x\) or \(G^a y\),
to \(\lceil e^{\beta a}/\log B\rceil\) places and coarser.
Thus at either site even the last displayed digit is
independent of the launch and of the time of sampling.

Here is the grid estimate we shall use also at lower
precisions. For \(U_a\ge0\), all boundaries up to
\(\lceil U_a/\log B\rceil\) places, including midpoints,
lie on the grid of mesh \(1/(2B^{\lceil U_a/\log B\rceil})\).
For \(0<r_a\le1\) the Gauss probability that \(G^a x\)
is within \(r_a\) of this grid is \(O_B(e^{U_a}r_a)\).
If the sum converges, almost every base avoids all these
neighborhoods from some round on, by invariance,
Borel--Cantelli and Proposition~\ref{prop:ac}.

Take \(U_a=e^{\beta a}\), \(r_a=e^{-2U_a}\).
On the sets of the moving block estimate, the error
before rounding is at most \(\exp(-c e^{va})\) for
\(\beta<v<h\), by Sec.~\ref{sec:precision}. This is
eventually below \(r_a\). Group the bases by the round
from which they avoid the grids. These are measurable
sets. At almost every base the perturbed rate belongs
to the same set for steps of right density one. Intersect
with the steps on which both phases obey the common
moving block estimate. This proves the assertion.

\begin{theorem}\label{thm:power}
For almost every base, on a common set of steps of right
density one, every fixed \(p>2\) permits both predictions
with precision \(b=pU\). There is \(c_p>0\) such that the rounds
\[
   a_0,\quad a_0+r,\quad a_0+2r,\quad\ldots,
       \qquad r=\lceil c_p U\rceil
\]
succeed in at most \(1+\lceil(2p+4)/c_p\rceil\) pairs of
samples. Both splits are then at least \(r\) marks ahead.

At accuracy \(C/(m\log m)^2\), for any \(C>0\), no rule
can guarantee even bounded error in either date before
that split. This holds with exact tides and fixed digital
displays, on every subset of base rates of positive length,
even allowing a separate restriction to steps of right
density one at each base.
\end{theorem}

Since \(g\sim m/h\), the early pair in Theorem~\ref{thm:forecast}
uses \((h/\log B+o(1))g\) places per reading. Waiting reduces
this to \(2\log_B g\) at leading order. The next term sets
the warning in eras.

\emph{Warning and reliability.}
Fix an integer lead \(w\ge0\). The instruments have precision
\begin{equation}\label{eq:warning}
             b=2U+c\log U+b_0 .
\end{equation}
Use the digital displays of the exact positive crossing
values \(S_{\rm e}^{-1}(S)-1\). A rule sees only the data
specified above. In each round it can wait or announce
\((g,n)\). The first answer stands. It must be correct by
round \(k-w\). This convention includes \(w=0\): the first
unequal length is not yet complete at round \(n\).
Count silence, delay or error for \emph{any} choice of launches
as failure. At each base use the upper density
\[
   \limsup_{r\downarrow0}
       \frac{|\{0<\epsilon<r:\text{failure}\}|^*}{r},
\]
where the star denotes outer length. Steps for which the two
splits exist have right density one. Fix the radix. Call
\((c,\alpha)\) attainable if one deterministic rule and
one constant \(b_0\) keep this density at most \(\alpha\)
at almost every base. We study the two infima
\[
 C_\alpha(w)=\inf\{c:(c,\alpha)\text{ attainable}\},\qquad
 E_w(c)=\inf\{\alpha>0:(c,\alpha)\text{ attainable}\}.
\]

One observer can measure the thresholds for this two-site
experiment. Write \([v]\) for the set of phases spelling a
finite bit string \(v\), and \(P(v)=|[v]|\) for its length
in \((0,1)\). Put
\begin{equation}\label{eq:critical}
 A_j=1(01)^{j-1},\qquad
 \alpha_0=\tfrac12,\qquad
 \alpha_j=P(1A_j)+P(1A_j0)\quad(j\ge1).
\end{equation}
At either site select eras of length at least an integer
\(H\ge1\). Starting at the bit that ends each such era,
score one for \(1A_j\) and one more if a zero follows.
All other scores are zero. Average over the selected eras,
first letting the record grow, then letting \(H\) grow.

\begin{theorem}[The exact price of predicting both dates]\label{thm:dates}
The mean score tends to \(\alpha_j\). These thresholds decrease
strictly to zero. For \(0<\alpha<1/2\) and \(w\ge0\), let
\(j_\alpha=\min\{j\ge1:\alpha_j\le\alpha\}\). Then
\begin{equation}\label{eq:prices}
 \{c:(c,\alpha)\text{ attainable}\}
       =\bigl(2(w+j_\alpha),\infty\bigr).
\end{equation}
Equivalently, for \(j\ge1\),
\begin{equation}\label{eq:bandcost}
   2(w+j)<c\le2(w+j+1)
   \quad\Longrightarrow\quad E_w(c)=\alpha_j .
\end{equation}
A deterministic rule attains this minimum, including at the
right endpoint in \(c\). At one percent failure the condition
is \(c>2w+10\).

The same law holds if the instruments count rounds to set
their precision,
\[
        b_a=2\log(a+4)+c\log\log(a+4)+b_0 .
\]
At one extreme, give the rule the change in expansion and
the entire archive from round zero, and require success
only for a prescribed pair of launches. At the other, give it
only the round number and the two current readings. It can
time its first answer exactly to \(k-w\) for all launches,
even allowing new launches at every round. This rule works
with either rounding convention and the matrix errors
\eqref{launchnoise}. For \(w\ge1\), one era less warning at the same precision
more than halves the minimum in \eqref{eq:bandcost}.

On the interval \eqref{eq:bandcost} the optimal rule
with the current displays has upper failure density
\(\alpha_j\) at almost every base. It is still \(\alpha_j\)
if we count only steps on which \emph{every} launch fails
to give a correct answer by the deadline. This lower bound
holds for every calibrated rule and, for each prescribed
launch pair, for every rule using the archive. With the
amplitude supplied, the archive and calibrated observations
give identical attainable sets for every \(\alpha\ge0\).

Of all strings with \(j\) ones, \(A_j\) has the highest
limiting frequency \(F_j\), counting overlaps. In terms of
its exponential rate,
\begin{equation}\label{eq:cost}
 C_\alpha(w)=2(w+j_\alpha)
       =2w+\frac{2}{\kappa_{\rm b}}\log(1/\alpha)+O(1),
 \qquad 0.92735<\kappa_{\rm b}<0.92743 .
\end{equation}
The remainder lies in \([-1.21,1.41]\), uniformly in both
parameters and the radix. For \(j\ge2\) the tolerance
\(\alpha=F_j\) gives \(j_\alpha=j\).

A second rule waits for certainty. It needs no prescribed
lead and cannot give a wrong date through round \(k\).
If \(c=c(a)\to\infty\), it gives diverging warning on a set
of steps of right density one at almost every base.

Keeping all past readings cannot replace this increase
in precision. Suppose \(c(a)\) is bounded above. Give
the rule \(\epsilon,n\) and the entire digital record of
both observers from round zero through \(n\), with the
precision of each round. Let it list \(d\) guesses for \(g\).
For any fixed \(d\) and tolerance \(u\), at almost every
base the steps with \(n<g\) on which \emph{all} guesses
miss by more than \(u\) for \emph{every} launch have
positive upper density.

Let \(J_N\) count the ones in the longest \(A_j\) occurring
entirely in the first \(N\) bits on either side alone. Then
\begin{equation}\label{eq:kappa}
        \kappa_{\rm b}=\lim_{j\to\infty}\frac{-\log F_j}{j}
                      =\lim_{N\to\infty}\frac{\log N}{J_N},
        \qquad |\log N-\kappa_{\rm b}J_N|
        \le 2\log J_N+\kappa_{\rm b}+4\log2
\end{equation}
for all sufficiently large \(N\).

Return to the calibrated observations with \(\epsilon\) supplied.
There are two sharp thresholds.
At almost every base each strict upper range permits exact
answers on a set of steps of right density one.
\begin{itemize}
\item Predict \(n\) by \(n-w\): \(c>2(w+1)\).
At or below the endpoint, even given \(g\) and allowing
any fixed additive error, every rule fails with upper
density at least \(1/2\) at almost every base.
\item Given \(k\), decide the order of the two splits,
including ties, at \(k-w\), \(w\ge1\): \(c>2w\).
At or below the endpoint even for a randomized rule the
steps with at most even odds of identifying the correct
strict order have upper density at least \(1/2\) at
almost every base.
\end{itemize}

For any \(c=c(m)\to\infty\) and fixed \(b_0\), both dates
can be predicted with diverging warning using \(o(U)\)
pairs of readings on a set of steps of right density one,
which may depend on \(c\). With fixed \(c,b_0\), even
given \(n\) and the observations through round \(n\),
no bounded error in \(g\) is guaranteed under the
restrictions of Theorem~\ref{thm:power}.
\end{theorem}

Only the ones can hide large advances of the clock. A zero allows
only lengths one and two. Behind a one the observers can
spend an arbitrarily long era, advancing \(2\log Q\) by
an arbitrarily large amount. A succession of such advances
can hide three different continuations from the same
instrument. We first find the most frequent string at
a given cost in ones. We then show how to divide the
possible readings at the second site to balance the three
errors, and construct indistinguishable histories that
force their sum.

\begin{proof}[Proof of Theorems~\ref{thm:power} and~\ref{thm:dates}]
\emph{What a long era measures.}
Use the finite block law at one site. At fixed \(H\) the
empirical mean converges to the mean under Gauss measure
conditioned on a digit at least \(H\). The density of the
\emph{next} phase \(x\) before normalizing is
\[
 \frac{1}{\log2}\sum_{d\ge H}
 \frac{1}{(d+x)(d+1+x)}=\frac{1}{(H+x)\log2}.
\]
After normalization this converges uniformly to one.
The two terms of the score thus give \eqref{eq:critical}.
Throughout the proof we may discard rational phases and
iterated preimages of the median \(\theta=\sqrt2-1\)
in length estimates. Two consecutive ones require a digit
at least three followed by a one. Hence, writing
\[
  P_f(v)=\int_{[v]} f(x)\,\dd x,\qquad
  D(u)=\sum_{i\ge0}(u+i)^{-2},\qquad K(x)=3D(3+x),
\]
we have
\begin{equation}\label{eq:pool}
  3\alpha_j=P_K(A_j)+P_K(A_j0).
\end{equation}
The factor three normalizes the density after the digit
cut \(d\ge3\) under ordinary length. We shall meet this same
density when the first unequal lengths are very large.

\emph{Why alternating bits?}
Put \(M_j=P(A_j)\). At a fixed cost in ones, the
alternating string maximizes both length and Gauss probability.
Inserting a zero between adjacent ones never lowers the
probability of the full string, whatever its prefix and suffix.

Compare the lengths with density \(h_t(x)=(1+tx)^{-2}\),
\(0\le t\le1\). After digit \(d\) this density becomes
\((d+t)^{-2}h_{1/(d+t)}\). Thus a comparison for all \(t\)
between two strings starting with the same bit persists
after prefixing either bit: the allowed digits depend only
on this pair of bits. Averaging in \(t\) gives the Gauss
density up to normalization. A repeated zero at the start
can be dropped, since only digit one is possible and
\((1+t+x)^{-2}\le h_t(x)\).

We claim that \(11v\) can be replaced by \(101v\) without
loss, for any suffix \(v\). Write \(a=\theta\) for the
moment. At phase \(y<a\) of the
second one the gain in density is
\[
   \sum_{e=1}^2 \frac{D(2+t+1/(e+y))}{(e+y)^2}-D(3+t+y)
    \ \ge\ \frac{5}{31(3+t)}
     \left(\frac{2}{1+y}-\frac{5y(2+y)}{(1+y)^2}\right).
\]
Here the left side uses digits at least three for \(11\),
and digits at least two followed by one or two for \(101\).
To verify the inequality put
\(D_k(u)=2k(2u-1)/[k(2u-1)^2+1]\).
For \(u\ge2\), \(D_3\le D\le D_4\): subtract successive
terms and compare with \(1/u^2\), the sign of
\(1/u^2-D_k(u)+D_k(u+1)\) being that of
\(4k(3-k)u^2+(k+1)^2\). Use \(D_3\) for the two positive
terms and \(D_4\) for the negative one. On clearing
denominators the difference has nonnegative coefficients
in \(y\) and \(r\) after \(t=r/(1+r)\); take \(t=1\) by continuity.

The lower bound can change sign. But the parenthesis times
\(y^2\) is \(R(y)-R(y/(1+y))\), \(R(y)=2y-5y^2\).
Thus at the next phase \(x=Gy\), summing over the possible
digits telescopes to \(R(1/(d+x))\), up to the positive
factor, with \(d=3\) for \(x<a\) and \(d=2\) otherwise.
The only negative part has \(a<x<1/2\). Write
\(x=1/(2+z)\), \(z<a\), and pair with \(1/(1+z)\).
Both have identical bits from here on. The combined
bound after changing variables is nonnegative since
\[
      \frac{1-z}{(1+z)(3+2z)^2}
         \ge \frac{z}{(2+z)(5+2z)^2}.
\]
This proves the claim for every suffix.

Starting from the right, drop trailing zeros, remove extra
zeros and separate adjacent ones. A leading zero can be
dropped by invariance for the Gauss law. For ordinary
length, compare \(1v\) with \(01v\) at phase \(y<a\)
of the one. In favor of \(1v\) we have
\[
    y^2\left(1-\frac1{(1+y)^2}-\frac1{(2+y)^2}\right)
     \ge R_0(y)-R_0(y/(1+y)),\qquad R_0(y)=y^2-y/4 .
\]
The same sum gives \(R_0(1/(d+x))\ge0\) since \(d+x\le4\).
This finishes the maximization. In particular if \(v\)
begins and ends in one and contains \(j\) ones, then
\begin{equation}\label{eq:insert}
   P_f(v)\le P_f(A_j),\qquad P_f(v0)\le P_f(A_j0)
\end{equation}
for any positive mixture of the \(h_t\), including \(K\).
Simply retain the final zero in the second comparison.

Given the subsequent bits, the probability of a change
backwards lies in \([3/5,13/20]\). Since either last bit has
probability \(1/2\) and \(1/2\le\dd\gamma/\dd x\le2\),
\begin{equation}\label{eq:peak}
     \tfrac14(3/5)^{2j}\le M_j\le4(13/20)^{2j}.
\end{equation}

For a word \(v\) of length \(d\) and any measurable
set of tails \(E\) just after \(v\) we have
\[
   P(v)|E|/48 \le
   |\{x:x\text{ spells }v,\ G^d x\in E\}|
     \le384P(v)|E|.
\]
Indeed for \(d>0\) take the union of the \((d-1)\)-cylinders
meeting the word away from endpoints and iterates of the
median. Given the last bit, all earlier bits follow backwards
from the digits. Inside each cylinder force the last bit by
digit one or three according to its value, then require the
tail to lie in \(E\). By \eqref{cylinder} this occupies at
least \(|E|/48\) of the cylinder: use the distortion bound
twice and a last branch of length at least \(1/12\).
The upper fraction is at most \(2|G^{-1}E|\le8|E|\)
by invariance of \(\gamma\). Taking \(E=(0,1)\) bounds the
length of the union between \(P(v)\) and \(48P(v)\).

Conditioning on the first one gives much tighter bounds.
Write \(P_t\) for length with density \(h_t\). Since
\(P_t(1)=a/(1+ta)\), for every \(j\ge1\)
\[
  0.912\,\frac{M_j}{a}
    \le \frac{P_t(A_j)}{P_t(1)}
    \le 1.025\,\frac{M_j}{a}.
\]
For \(j=1\) the middle term is one. Otherwise step back
from the first zero at phase \(y>a\). Summing over digits
at least two gives \(D(2+y+t)\). Put \(L=3/2+y\).
The rational bounds above give
\[
    0.977\le B(L):=L D(L+1/2)\le1
       \quad(L\ge1.9),\qquad B(L)\ge0.9857\quad(L\ge2.4).
\]
In the ratio
\[
 (1+ta)\frac{D(2+y+t)}{D(2+y)}
   =\frac{(1+ta)L}{L+t}\,\frac{B(L+t)}{B(L)}
\]
the first factor increases with \(L\) and is monotone in
\(t\) for fixed \(L\). For the lower bound use \(L\ge1.9\),
splitting at \(t=1/2\); above this cut \(L+t\ge2.4\).
For the upper bound split at \(L=2.4\), using \(L\le2.5\)
on the second piece. This gives the two constants upon
integration over the suffix.

Join two alternating strings at a shared one. For each
compatible string of the preceding \(2i\) digits, the
entire interval \((0,a)\) is allowed at that one and the
density there is proportional to some \(h_t\). Thus for
\(v_i=M_{i+1}/a\),
\[
        0.912 v_i v_j\le v_{i+j}\le1.025 v_i v_j .
\]
Iteration to common multiples shows that the intervals
\[
 i^{-1}[\log(0.912 v_i),\log(1.025 v_i)],\qquad i\ge1,
\]
meet pairwise. Their lengths tend to zero.
Write \(-\kappa_{\rm b}\) for their common point. Since
the Gauss density is bounded above and below this also
proves the frequency limit in \eqref{eq:kappa}, with
\begin{equation}\label{eq:expword}
  \frac{a}{1.025}\le M_{i+1}e^{\kappa_{\rm b}i}\le\frac{a}{0.912}.
\end{equation}
By \eqref{eq:peak}, \(2\log(20/13)\le\kappa_{\rm b}\le2\log(5/3)\).

\emph{Evaluating the rate.}
Two steps back along the alternating string act on phase
densities by
\[
   (\mathcal T f)(x)=\sum_{e=1}^2\sum_{d\ge2}
    \frac{f((e+x)/(1+d(e+x)))}{[1+d(e+x)]^2},
    \qquad 0<x<a .
\]
For \(f_s=[(1+sx)(1+(1+s)x)]^{-1}\) the inner sum
telescopes to \(1/[(e+x)(1+(2+s)(e+x))]\). Take
\(f=248f_{1/3}-18 f_0-57 f_{2/3}\). Then
\[
 80\le (1+x)f\le248,\qquad
  0.39557 f\le\mathcal T f\le0.39560 f .
\]
Indeed \(9/14\le(1+x)f_{1/3}\le1\) on \([0,1]\);
for the last two inequalities substitute \(x=u/(1+2u)\)
and clear denominators to obtain polynomials in \(u\)
with nonnegative coefficients. Integrating over \(A_j\)
turns \(\mathcal T f\) into the integral of \(f\) over
\(A_{j+1}\), for \(j\ge1\). Thus \(e^{-\kappa_{\rm b}}\)
lies between these two rationals. In particular
\[
     0.92735<\kappa_{\rm b}<0.92743,\qquad
     4.9655<2\log 10/\kappa_{\rm b}<4.9660 .
\]
With \(\lambda=e^{-\kappa_{\rm b}}\), \eqref{eq:expword} gives
\begin{equation}\label{eq:altmass}
   1.02\lambda^j\le M_j\le1.15\lambda^j
      \quad(j\ge1),\qquad M_0=1 .
\end{equation}
We will also use
\[
      M_2\le1/6,\qquad M_{j+1}\le a M_j,\qquad
      M_j\le2.95M_{j+1}\quad(j\ge0).
\]
Indeed the last two bits of \(101\) require a phase in
\([a,1/2]\cup[1/(1+a),1]\). On each interval \([s,t]\)
integrate \(D(2+y)\) by bounding the convex summands by
their chords. The two bounds
\((t-s)[D_4(2+s)+D_4(2+t)]/2\) sum to less than \(1/6\)
even with left endpoints \(0.41421,0.7071\).
Now join at a shared one using \(1.025 M_2/a<a\).
The reverse bound follows from \eqref{eq:altmass}.

\emph{From length to observed frequency.}
One more use of the first zero gives
\begin{equation}\label{eq:freqmass}
       1.16 M_j\le F_j\le1.22 M_j,\qquad
       F_{j+1}<0.498 M_j\quad(j\ge1).
\end{equation}
By the finite block law \(F_j=\gamma(A_j)\), so \(F_1=1/2\). For a string starting with \(10\),
step back as above with density \(1/[(1+x)\log2]\)
instead of the uniform density. At the zero, putting
\(u=2+y\), the sum telescopes to \(1/(u\log2)\).
On \(2.4\le u\le3\),
\[
     1.61D(u)\le2/u\le1.69D(u),
\]
by comparison with \(D_4,D_3\), respectively. Integration
gives the first pair of inequalities. For the last one,
\[
    (1+x)(\mathcal T f_0)(x)\le 3/5-(1+x)/6,\qquad 0<x<a .
\]
On clearing positive factors this is
\(x(41-43x-68x^2-20x^3)\ge0\).
Integrating against \(\gamma\) over \(A_j\) gives
\(F_{j+1}\le 3F_j/5-M_j/(6\log2)<0.498M_j\).

\emph{Reading the rate in one pass.}
Consider \(r\) consecutive disjoint blocks of length \(2j-1\).
The chance of missing \(A_j\) in all \(r\) is at most
\((1-M_j/192)^r\) under \(\gamma\). Indeed for any measurable
set of tails just after the first block the joint probability
with \(A_j\) is at least \(M_j/192\) times its Gauss probability,
by the product bound above. Use invariance and induct on \(r\).
With \(r=\lceil j e^{\kappa_{\rm b}j}\rceil\) this gives at most
\(\exp(-j/275)\). The chance of seeing
\(A_j\) at any of the first \(\lfloor e^{\kappa_{\rm b}j}/j^2\rfloor\)
starts is at most \(3/j^2\), by addition.

Both bounds are summable. Impose the resulting full measure
condition on each phase in the choice of the rate section.
Then \(J_N\to\infty\) and eventually, writing \(k=J_N\),
\[
     e^{\kappa_{\rm b}k}/k^2<N<
        4e^{\kappa_{\rm b}(k+1)}(k+1)^2 .
\]
Indeed the string for \(k\) has appeared and that for \(k+1\)
has not. Taking logs proves \eqref{eq:kappa} and the error bound.

\emph{An estimate that leaves twos free.}
A wrong bit can propagate through any number of consecutive
twos. We need to bound the expansion all the way to the end
of such a run, whatever its length. Put \(d=\lfloor1/v\rfloor\)
and, for real \(t\ge4\), set \(2s=1-1/t,\ \Phi=\log(48t)\).
Use the two functions of a digit
\[
 H_d=\begin{cases}5/2&d=2,\\ d+1&d\ne2,\end{cases}
 \qquad
 \Phi_d=\begin{cases}0&d=2,\\
        \min\{\Phi,\log(48H_d)\}&d\ne2.\end{cases}
\]
The choice \(5/2\) comes from
\[
       (2+v)/v=2(d+Gv)+1\le H_d(2+Gv).
\]
Thus \(\sum -2\log v\) along a block is at most
\(1+2\sum\log H_d\) by telescoping. With
\(V(v)=2s\log H_d-\Phi_d\) we have uniformly in \(t\)
\[
    2\int_0^1 e^{V(v)}\,\dd v
       \le \frac56+\frac2{48}+\frac{4t}{48t}
       =\frac{23}{24}.
\]
The twos occupy length \(1/6\); otherwise
\(e^V\le1/48+(2/v)^{2s}/(48t)\), since \(H_d^{2s}\le H_d\)
and \(H_d\le2/v\). Conditional on the preceding
digits the tail density under length measure is at most
two. Since \(V\) depends only on the digit, the integral
of \(\exp(\sum_{i<q}V\circ G^i)\) is at most \((23/24)^q\).

Sum over \(q\), using invariance and the bounded Gauss
density to start at any \(a\). For integer \(t\ge4\) and \(A=a+4\) the chance
of ever exceeding \(A(\log A)^2t^2\) is
\(O(1/[A(\log A)^2t^2])\), summable in \(a,t\). Thus for
almost every phase, all sufficiently late \(a\), all \(t\)
and every block starting there,
\begin{equation}\label{eq:weighted}
   \sum -2\log v\le
   1+\frac{\log A+2\log\log A+2\log t+\sum \Phi_d}{s}.
\end{equation}
Exhaust by the first index from which this holds. At
density points in the rate section both phases obey
the same bounds on a set of steps of right density one.

Suppose a calibrated round \(a\le k\) has
\(\sum_{i=a}^{g-1} \Phi_{d_i}\le W\Phi\) on each side, writing
\(d_i=\lfloor1/G^i x\rfloor\) or its counterpart at \(y\).
When \(g<n\), opposite bits and equal lengths force
twos from \(g\) to \(n-1\), and opposite bits again.
On each side continue until the first digit other than
two at or after \(g\), say at \(i\ge\max(g,n)\). Such
a digit must occur by \eqref{eq:weighted} and the growth
of the denominators. Apply \eqref{eq:weighted} through
\(i+2\); the charges total at most \((W+3)\Phi\).

For \(1\le W\le U\) take \(t=4+\lceil U/W\rceil\).
A sufficient precision, uniform in \(W\), is
\begin{equation}\label{eq:uniform}
     b_*(W)=2U+2W\log(U/W)+15\log U+32W .
\end{equation}
Indeed \(A\le 8m\). With \(P\) denoting the numerator
in \eqref{eq:weighted},
\[
   P\le U+2\log U+5\log t+20+(\log t+5)W,
   \qquad P/(t-1)\le6W+12
\]
by \(U\le W(t-1)\) and \(\log t\le t-1\). Hence
\(1+P/s=1+2P+2P/(t-1)\le b_*(W)-\log U+95\)
using \(\log t\le\log(U/W)+3\). For \(b_*(W)\le b\le m\)
the two extra digits estimate of Corollary~\ref{cor:watch}
therefore keeps every phase within any fixed multiple of
\(e^{-b}\) in the same cylinder through \(i\), for large \(m\).
The non-two at \(i\) determines its bit, hence all earlier
bits back to \(a\). Both reported intervals certify both splits.

\emph{Spacing the samples.}
Let \(1\le r\le w\) be the spacing and warning in eras.
Suppose \(g\le n+L\) and take \(W=w+r-1+L\le U\).
Every round \(a\le k\) with \(k<a+w+r\) then has
\(g-a\le W\), as required above. In particular \(k-w\)
is calibrated for small steps since \(k\sim m/h\).
At this round \(t_a\ge m-b\): otherwise the common
prefix of \(a\) digits would give
\(|G^a x-G^a y|\le4Q_a^2|x-y|\le24e^{-b}\).
By the preceding estimate with this fixed multiple, both
splits would lie beyond \(i\). Thus \(a_0\le k-w\).
The last scheduled round \(a_0+jr\le k-w\) certifies both
splits on its own. Any earlier success is correct since
the intervals contain the true phases. Finally
\[
       (n-a_0-1)\log2\le t_n-t_{a_0}\le b+O(1)
\]
bounds the number of pairs by \(1+\lceil(2b+4U)/r\rceil\).

Take \(L=j+2\). By \eqref{eq:lag} the upper density of
failure is at most \(19(13/20)^j\), even for the union over
all such schedules and all \(b\in[b_*(W),m]\) at each step.
For a fixed \(p>2\) choose an integer \(t\ge4\) large enough
that \(2+256(\log t)/t\le p\). Use
\(r=w=L=\lceil U/t\rceil\), since \(g\le n+o(U)\) on
the common set of steps. Indeed with \(W=3r\) and \(4\le t\le U\)
we have \(U/t\le W\le6U/t,\ W\le U\) for large \(U\), and
\(\log U\le\log t+U/t\). Substitution in \eqref{eq:uniform}
gives \(b_*(W)\le(2+256(\log t)/t)U\), proving the first
part of Theorem~\ref{thm:power}.

For \(c(m)\to\infty\) use
\(f=\min\{(c(m)-1)/256,\log U\}\) and \(t=4+\lceil U/f\rceil\).
Now \(U/t\sim f\to\infty\). Take the steps of right
density one with \(g\le n+o(f)\), and use precision
\[
    (2+256(\log t)/t)U\le 2U+(c(m)-1)\log U\le b
\]
for large \(m\). This takes \(O(t)=o(U)\) pairs.

\emph{Reading through the last zero.}
For fixed warning, the loss of even one factor \(\log m\)
in a precision estimate changes the threshold. We now control
each prefix up to the test of its next digit and bit, with
no charge for that digit. We can even see past it if the
following bits are zeros.

Fix \(p>2\). At a starting position \(a\) take
\[
 t=\log(a+4),\quad H=t+(p/2)\log t,\quad
 V_j=\sum_{i<j}V(G^{a+i}x),\qquad
 r=\exp[(V_j-H)/(2s)] .
\]
Use only \(a\) with \(t\ge4\). After these \(j\) digits
consider the tail \(u=G^{a+j}x\). Exclude \(u\le r+r^2\)
and the closed \(r^2\)-neighborhoods of the median and
of \(1/d\) for \(1\le d\le1/r\). These exclusions cost
at most \(8r\) in length when \(r\le1\).

We also want the bit at \(Gu\) and the flag
\(\lfloor1/Gu\rfloor=2\). Their cuts are
\(S_0=\{1/3,\sqrt2-1,1/2\}\). Form \(S_{i+1}\) by applying
\(z\mapsto1/(e+z)\), \(e=1,2\), to \(S_i\). At each
level \(i\ge0\) put \(r_i=4^{-i}r\) and exclude
\[
   |u-1/(d+z)|\le r_i^2,\qquad z\in S_i,\quad 1\le d\le1/r_i.
\]
The extra length is at most
\(\sum_{i\ge0}3\cdot2^i\,4r_i=24r\).
Thus outside the exclusions a displacement of \(u\)
by at most \(r_L^2\) preserves the digit and bit at \(u\)
and the two tests at \(Gu\). From \(Gu\) it preserves
both the bit and the digit at every successive zero, and the
bit at the next one, up to and including \(G^{L+1}u\).
Indeed a zero requires digit one or two, distinguished by
the cut at \(1/2\). The two phases then stay on the same
branch and agree on the cuts one level lower after applying
\(G\).

The excluded length is at most \(32\exp(V_j-H)\):
use \(2s<1\) if \(r\le1\), and the unit bound otherwise.
Given the prefix, \(V_j\) is fixed and the conditional
density is at most two. The contraction \(23/24\) now
bounds the sum over all \(j\ge0\) by \(1536e^{-H}\)
in length at the start of the block, hence by \(3072e^{-H}\)
in invariant measure. This is summable in \(a\).
As for \eqref{eq:weighted}, both phases avoid all these
sets from a common start onwards on a set of steps of
right density one at almost every base.

Let \(P_j=\sum_{i<j}\Phi_{d_{a+i}}\) and
\(Z_j=-2\sum_{i<j}\log G^{a+i}x\).
Every displacement of the \emph{starting} phase by
at most \(8e^{-b}\) preserves all digits and bits
through offset \(j\) and the further tests above if
\[
             H+P_j+2L\log4\le s(b-5).
\]
Indeed \(sZ_j\le s+V_j+P_j\) gives
\(32e^{-b}<e^{-Z_j}r_L^2\). The inverse prefix branch
has derivative of modulus at least \(e^{-Z_j}/4\)
throughout the unit interval by \eqref{cylinder}.
Invert on the interval of radius \(r_L^2\) at the tail.
Apply the same argument to each shorter prefix, since
the charges are nonnegative.

For fixed \(W,L\) we can afford
\begin{equation}\label{eq:spare}
         P_j\le W\Phi+\sqrt{\log t}+O_L(1).
\end{equation}
Indeed on dividing the precision condition by \(s\)
we need at most \(2t+(p+2W)\log t+O_L(\sqrt{\log t}+1)\),
since \(t/(t-1)\) is bounded. For calibrated \(a\le n\)
we have \(t\le U+3\). Thus \(c>2W+2\) suffices in
\eqref{eq:warning}, by taking \(2<p<c-2W\).
This works for every fixed \(b_0\), even after any fixed
decrease of the precision.

\emph{Two exact thresholds.}
At each calibrated round compare the digits at offset \(w\)
of the two displayed phases. Stop at the first inequality
and return \(a+w\). With \(W=w\) the comparisons are correct
through round \(n-w\), when the first inequality occurs.
If told \(k\), at \(k-w\) use \(W=w-1\) to reach
offset \(w-1\) and read the bit and the flag one place
further. Equal bits mean \(n<g\). Unequal bits with both
digits two mean \(g<n\). Otherwise \(g=n\), since only
digit two admits either bit. This gives the upper parts of
both thresholds, including a decision on ties.

\emph{What remains to be guessed.}
Fix \(j\ge1,\ c>2(w+j)\) and put \(W=w+j-1\).
We give the rule for a calibrated pair of readings first.
At each round \(a\) use the interval test with one refinement.
Test the bit at both endpoints \emph{before} asking for
the digit. Keep a common bit even if the digits differ,
stopping there on that side. As before, require the initial
intervals to lie in \((0,1)\). The final bit has offset at
most \(2\lceil b\rceil\), since all earlier digits must agree.
If the lists certify both first differences, announce both
dates if their minimum is \(a+w\), and wait otherwise.
There is one more way to answer. When the lists do not
certify both dates but do certify the first unequal digit
at \(a+w\), give that date for \(n\) and estimate \(g\) as
described below. Otherwise wait. Neither test can produce
an answer before \(k-w\), since the phases are in their
intervals and all entries before the round agree.

Consider the due round \(a=k-w\), assuming \(g\le n+L\)
for some fixed \(L\). If \(g\le n\), all digits from \(g\)
through \(n-1\) are twos. Then \(w\Phi\) covers both
lists through \(n\), certifying both dates.
If \(n<g\), denote the two digits at \(n\) by \(d_x,d_y\).
Set
\begin{equation}\label{eq:quota}
 T(n)=\exp\sqrt{\log\log(n-w+4)},\qquad
 J=\begin{cases}
 j+1& d_x<T(n),\quad d_y<10^4,\\
 j&\text{otherwise}.
 \end{cases}
\end{equation}
The first inequality lets us pay for one more large digit
on the first side. The fixed cutoff on the second side
will let us treat whole intervals of changes together.

If fewer than \(J\) common ones occur at
\(n+1,\ldots,g-1\), let \(i\) be the last such one, or
\(n\) if there is none. To reach \(i\) we pay only for
digits strictly before it. Before \(n\) the charge is at
most \(w\Phi\). If \(i>n\), in the case \(J=j\) we pay
\(\Phi\) at \(n\) and for at most \(j-2\) further ones.
For \(J=j+1\) the charge at \(n\) is at most
\(\sqrt{\log t}+O(1)\) on either side, with at most
\(j-1\) further ones. Each zero costs at most \(\log96\).
Thus \eqref{eq:spare} certifies the digit split and
the further tests read all the zeros after \(i\) up to
the bit at \(g\). Again both dates are certified.

It remains to handle a common word \(v\) starting at \(n+1\)
and ending at its \(J\)th one. The first unequal digit is
always certified, by the charge \(w\Phi\). Take the second
reading forward \(w+1\) iterations to estimate the phase
\(z=G^{n+1}y\), and read \(v\) there. Search at most
\(a+1\) bits. Use \(n+1\) as a default guess if the
search fails, with \(G(0)=0\) for terminating expansions.
The choice for \(g\) will be between
\[
                       p=n+1+|v|\quad\text{and}\quad p+1 .
\]
Here \(|v|\) denotes the number of letters. We first give
the decision with \(z\) known exactly.

\emph{Three continuations, two possible answers.}
Start with a word \(v\) beginning and ending in one.
Fix a density \(f\) which is a positive mixture of the
\(h_t\). Write \(T\) for the total mass and \(Z\) for the mass with a following zero,
\[
              T=P_f(v),\qquad Z=P_f(v0).
\]
The prediction uses no letters after \(v\) at the first site.
If we always predict \(p\), the mass at risk is \(T-Z\)
for a following one and \(Z\) for a following zero.
We can balance these by sometimes predicting \(p+1\).

In each of \([v00]\), \([v01]\) cut out a portion
\(D_0,D_1\), respectively, of mass
\(\Delta=(2Z-T)/3\). Use the test \(G^{|v|}z<q_b\)
in \([v0b]\), with the least cut \(q_b\in[0,1]\)
giving this mass. Predict \(p+1\) on \(D_0\cup D_1\)
and \(p\) elsewhere. The following sets contain all
errors for the respective continuations.
\begin{equation}\label{eq:vote}
\begin{array}{c|c|c}
 \text{continuation at the first site}&
 \text{possible errors at the second}&\text{mass}\\ \hline
 1 &[v1]\cup D_0\cup D_1 & T-Z+2\Delta\\
 00 &[v0]\setminus D_1 & Z-\Delta\\
 01 &[v0]\setminus D_0 & Z-\Delta
\end{array}
\end{equation}
All three masses equal \((T+Z)/3\).
For example, against \(00\), a following one at the
second site gives the split at \(p\), and \(D_1\) gives
it at \(p+1\). Against all three continuations together,
every phase in \([v]\) costs at least one error and every
phase in \([v0]\) at least two, whenever the observations
are identical across the three trials. The same sum
\(T+Z\) will therefore occur in the obstruction.

To see that the cuts exist, we show
\[
  0.585T\le Z\le0.665T,\qquad
  P_f(v0b)\ge0.11T\quad(b=0,1).
\]
Fix the digits before the final one. Its phase is free in
\((0,\theta)\), since the earlier bits now follow backwards.
It suffices to use density \(h_s\) there, \(0\le s\le1\).
The total is \(1/(2+\theta+s)\). For a following one,
the density at the next phase \(u<\theta\) is \(D(3+s+u)\).
It lies between \(1/(2.9743+s)\) and \(1/(2.5+s)\) by the
rational bounds on \(D\), giving a fraction between
\(0.335\) and \(0.415\). For \(00,01\) use respectively
\(0.51<u<0.69,\ 0.72<u<0.90\), where
\(D(2+s+u)\ge1/(3+s)\). This proves both estimates.
Thus \(0\le\Delta\le0.11T\), and the phase defining the
cut has no atoms, by countability of inverse images.

Use \(f=K\) for \(J=j\), and \(f=1\) for \(J=j+1\).
If \(v=0^r v'\) with \(r\ge1\) and \(v'\) starting in one,
apply the cuts for \(v'\) at \(G^r z\), always using
\(f_e(x)=(e+x)^{-2}\) with \(e\) the digit of the last
leading zero. Use \(e=1\) when the phase
there exceeds \(1/2\) and \(e=2\) otherwise. All preceding
zeros have digit one. This completes the rule. The tests use
only the two readings, the round, and the specified
precision and forecast parameters.

\emph{Reading the cuts at finite precision.}
For fixed \(L\), consider all decisions just described
on words of length at most \(L+1\), including the letters
and both choices of \(J\). As functions of \(z\) these
tests are locally constant off a countable set. The only
boundaries are preimages of rational endpoints, the
median and the finitely many cuts. By compact exhaustion,
outside a measurable set \(R\) of arbitrarily small length
there is a uniform radius \(\rho>0\) of constancy.

At \(a=n-w\) the interval of radius \(8e^{C-b}\)
about either true phase has the same digits through
offset \(w\), for every fixed \(C>0\) and small enough
steps. This follows from \eqref{eq:spare} at precision
\(b-C\). On that cylinder the derivative of \(G^{w+1}\)
has modulus at most four divided by the cylinder length,
by \eqref{cylinder}. Thus the error in the estimate of
\(z\) is \(O(e^{-C})\), uniformly over readings. Choose
\(C\) to make this less than \(\rho\). Where we need
\(v\) it has length at most \(L\), and eventually \(a>L\).
Neither \(L\) nor the accuracy used in this argument is
an input to the rule.

\emph{The cost of an error set.}
For the rest of the upper bound put \(E=\alpha_j\).
Fix the common word and the first site's continuation.
Let \(S\) be any subset of the corresponding error set in
\eqref{eq:vote}, with leading zeros restored as appropriate.
We must estimate its size even if an interval of changes
samples only part of it. We give the full mass estimates
first.

For \(h\ge2.4142\) write
\[
 C(h)=\sum_{i\ge0}\frac{K(1/(h+i))}{(h+i)^2},\qquad
 B(h)=0.62D(h)+0.563/h .
\]
Since \(K(x)\ge0.62+0.563/(1+x)\) on \([0,0.4143]\)
by \(D_3\), summation gives
\begin{equation}\label{eq:density}
 C(h)\ge B(h)\ge 1.073D(h),\qquad
 B(h)\ge1.09D(h)\quad(h\ge3).
\end{equation}
On \(2.4142\le h\le3\) we also have
\begin{equation}\label{eq:edge}
\begin{aligned}
 1.0012D(h)&\le(0.5857+1/h)B(h),\\
 D(h+1)&\le0.66B(h),\qquad
 D(h+1/2)/4\le0.194B(h).
\end{aligned}
\end{equation}
For \eqref{eq:density} use the upper bound \(D_4\) after
collecting \(D(h)\). For \eqref{eq:edge} use \(D_4\)
on the left and \(D_3\) on the right. In these last
three inequalities and the bound for \(K\), substitute
\(x=(a+bu)/(1+u)\) on the respective intervals \([a,b]\).
Clearing positive denominators gives polynomials with
nonnegative coefficients.

Stepping back through an initial one from phase \(x\)
uses first denominator
\[
 h=h(x)=
 \begin{cases}3+x&x<\theta,\\2+x&x>\theta.\end{cases}
\]
The densities \(1,K,f_e\) then give respectively
\(D(h), C(h), D(h+1/e)/e^2\).
By \eqref{eq:pool}, \eqref{eq:vote}, \eqref{eq:density}
and \(K\le3D_4(3)<1.19\),
\begin{equation}\label{eq:level}
             0.56 M_j\le E\le0.661 M_j .
\end{equation}
Indeed \((T+Z)/3\) lies between \(0.528T\) and \(0.555T\).
In particular \(\alpha_{j+1}<\alpha_j/2\) for \(j\ge1\),
since \(M_{j+1}\le\theta M_j\).

For \(J=j\) and a leading one, \eqref{eq:insert} shows
that the \(K\)-mass in each row is at most \(E\).
With one leading zero the parts above and below \(1/2\)
have \emph{lengths} at most \(0.66 E\) and \(0.194 E\).
Indeed apply \eqref{eq:insert} with \(f_e\) after the zero.
Both \(A_j\) and \(A_j0\) have a zero after their first
one, so that \eqref{eq:edge} applies, except for \(A_1\)
itself. There use \(P_{f_e}(1)=\theta/[e(e+\theta)]\)
and \(P_K(1)\ge1.073\theta\).
With at least two leading zeros, one more inverse branch
has derivative at most \(1/(1+\theta)^2=1/2\).
The set now lies in \([1/2,0.708]\) and has length at
most \(0.427 E\).

For \(J=j+1\) the full length is at most \(0.555 M_J\).
For a leading one this follows from \eqref{eq:vote}
and maximization. For a single leading zero the bound
on the branch \(e\) is
\[
    0.555\,\frac{1.025}{e(e+\theta)}M_J
\]
by \eqref{eq:insert} and the estimate conditional on
the first one. The two bounds are at most \(0.405 M_J\)
and \(0.119 M_J\), and further zeros contract by at least
a factor two. In particular a set starting with zero and
lying above \(1/2\) costs at most \(0.405 M_J\).

\emph{Intervals of changes.}
To control upper density we need to know where the errors
lie within a word. The interval of changes can
end inside a digit cylinder. Work first in phase, on an
interval of length \(r\) issuing from \(x\) in either
direction. We claim that for any \(\delta>0\) and all
sufficiently small \(r\), the phases \(y\) at risk in
\eqref{eq:vote} occupy outer length at most
\begin{equation}\label{eq:upper}
                          (E+\delta)r .
\end{equation}
Here we require agreement through the common word,
including at \(n,n+1\), and use the row determined by
\(x\). We will show separately that an exception
\(G^{n+1}y\in R\) with bits matching through \(n+1\)
costs at most \(3|R|r\).

Group the phases by the first unequal digit index \(n\)
and the digit \(d_y\) there. If \(d_x\ge T(n)\) and even
one \(d_y<10^4\) occurs at this depth, combine the entire
depth into one group. Each group has a single \(J\),
so the first site fixes a single word and row. For each
group take the union of all open intervals in our oriented
interval ending at one of its phases and containing no
phase of another group. Write \(L'\) for the length of
the union. Different groups give disjoint open sets,
since for overlapping intervals one end would fall in the
other interval. It suffices to bound the outer length of
each group by \((E+\delta)L'\).

Inside the common \(n\)-cylinder put
\[
 Q=Q_n,\quad P=Q_{n-1}/Q_n,\quad t_v=G^{n+1}v,\quad
 u_v=1/G^nv=d_v+t_v,\quad H_v=Q(u_v+P).
\]
Use \(P=0\) at \(n=0\). Let \(S\) be the set of \(t_y\)
in a group and \(b'\) their common bit. For \(v\) in
the group let \(z\) be \(x\) or any earlier phase of
another group. It lies between \(x\) and \(v\), so its
split from \(x\), if any, is at \(n\) or later. Thus
\(d_z\ne d_v\) but the bits at \(n,n+1\) agree with
those of \(x\). The orientation of the cylinder fixes the
sign of \(u_z-u_v\). In particular
\[
 |v-z|H_vH_z=\Delta'=|u_v-u_z|\ge \ell(t_v),\qquad
 \begin{array}{c|cc}
 \ell(t)&u_z>u_v&u_z<u_v\\ \hline
 b'=1&1-t&1-\theta+t\\
 b'=0&1+\theta-t&t
 \end{array}
\]
by taking the nearest adjacent digit with the prescribed
bit of its fractional part.

\emph{A single unequal digit.}
Suppose \(d_y\) is fixed. We seek \(p'>0\) with
\(p'|S|^*\le E\) such that for each \(y\) we can take
one \(v\) in the group satisfying
\begin{equation}\label{eq:interval}
              H_vH_z\le p'\Delta' H_y^2
\end{equation}
for every such \(z\). Then the interval of length
\(1/(p'H_y^2)\) ending at \(v\) is free of other groups
and lies in our oriented interval. Hence \(1/H_y^2\le p'L'\)
and for any two members of the group
\[
           |y-y'|=\frac{|t_y-t_{y'}|}{H_yH_{y'}}
                       \le p'L'|t_y-t_{y'}| .
\]
This proves the desired bound, including for arbitrary
subsets by the Lipschitz inequality for outer length.

With \(v=y\) it suffices to take
\(p'\ge1/\Delta'\) for \(u_z<u_y\) and
\(p'\ge1/\Delta'+1/(1+t_y)\) otherwise. In particular
\(p'=3\) always works, by the table and convexity between
the endpoints of each bit interval. This proves the claim
for the exceptional set \(R\) by grouping those phases
separately, always by depth and digit.

If \(d_y<10^4\) in a group with fixed digit, \(J=j+1\).
When \(t_y\le1/2\) we may take \(p'=2.415\). Indeed,
the first column with \(b'=1\) gives \(2/(1-t_y^2)\)
as an upper bound, and the other cases follow at once.
If even one such phase occurs, use it for \(v\) for all
\(t_y>1/2\), since \(H_v\le H_y\). This suffices because
\[
  2.415\cdot0.555 M_{j+1}\le0.56 M_j\le E .
\]
When all \(t_y>1/2\), use \(3\cdot0.405 M_{j+1}\le E\).

For \(d_y\ge10^4\) we have \(J=j\). We show below that
in either column some \(t_v\in S\) satisfies
\begin{equation}\label{eq:room}
                  1.001 |S|^*\le\ell(t_v) E .
\end{equation}
Use \(p'=1.001/\ell(t_v)\) for the whole group. Indeed
\(\ell(t_v)\le1,\ u_v\le u_y+1\), so
\[
 \ell(t_v)(u_z+P)\le\Delta'(u_v+P+1),\qquad
 (u_v+P)(u_v+P+1)\le1.001(u_y+P)^2 .
\]
This gives \eqref{eq:interval}.

\emph{How much of a word survives a cut?}
We prove \eqref{eq:room} by showing that if \(\ell(t)<a\)
throughout \(S\), then \(1.0012|S|^*\le aE\). This
suffices by taking \(a=1.001 |S|^*/E\) in case of failure.
For a measurable set \(A\) write
\[
        1A=\{t\in(0,\theta):Gt\in A\}.
\]
Each row of \eqref{eq:vote} for a word starting in one
has the form \(F=1A\) with \(A\cap(0,\theta)=1B'\)
for some measurable \(B'\). Indeed when the word has
only one letter the row takes all or none of the following
ones. In longer words the first two letters are prescribed.
Making the cuts on the phase \emph{after} the word preserves
this property.

Use coordinates \(\xi_p(t)=t/(1+pt)\), \(p=0,1\).
These give, respectively, the phase itself and its
distance from one after an inverse digit one.
Write \(\mu_p\) for length in this coordinate, with
density \(h_p\). At \(x\in A\) the contribution to
\(\mu_p(F\cap\{\xi_p<r\})\), for \(r>0\), is
\[
         D(H+k),\qquad H=h(x)+p,\qquad
         k=\min\{i\ge0:1/(H+i)<r\}.
\]
In particular if \(0<r\le 1/(2+p)\) this is at least
\(r/(1+r)\). For \(k>0\), \(H+k\le1/r+1\). For \(k=0\)
use \(H\le3.415+p\) and
\[
      \frac{1}{u-0.44}\le D(u)\le\frac{1}{u-0.5}
                        \qquad(u\ge2)
\]
from \(D_3,D_4\). Also \(D(H)\le D_4(2.4142)<0.52\).
Consequently
\begin{equation}\label{eq:spread}
 \mu_p(F\cap\{\xi_p<r\})\ge\frac{r}{1+r}|A|
                          \ge r\mu_p(F),\qquad
 \mu_p(F)\le0.52 |A|.
\end{equation}
This argument works for every measurable \(A\).

We need the complementary upper estimate for each of two
orientations. For \(r>0\),
\begin{equation}\label{eq:slice}
 d\,\mu_p(F\cap\{\xi_p<r\})\le(q+r)\int_F f,\qquad
 \begin{array}{c|cccc}
 p&d&q&f&z_0\\ \hline
 0&1.0012&0.5857&K&0.06\\
 1&0.660792&0.4142&f_1&0.025
 \end{array}
\end{equation}
To verify this put \(U(x)=C(h(x))\) or \(D(H)\),
respectively, the density of the right hand integral
at \(x\in A\). In either case \(U\ge m' D(H)\) with
\(m'=1.073\) or \(1\). If \(k>0\),
\[
 d(H-0.44)\le m'[q(H+0.5)+0.85]
      \le m'(q+r)(H+k-0.5),
\]
using \(H\le3.415+p\) for the first inequality and
\(r>1/(H+k)\) for the second. Thus
\(dD(H+k)\le(q+r)U\).
If \(k=0,\ x>\theta\), the same conclusion follows
from \eqref{eq:edge} for \(p=0\), and from
\(r>1/H\ge1/4\) for \(p=1\).

For \(x<\theta\) we have \(H=3+p+x\). By
\eqref{eq:density}, \(K\le1.19\), and the bounds on \(D\),
\[
 dD(H)\le(q+1/(3+p))U,\qquad
 U\le z_0(3+p)^2,\qquad z_0\le d/H^2 .
\]
This settles \(r\ge1/(3+p)\). If \(r<1/(3+p+\theta)\)
then \(k>0\) throughout. In between, put
\(b=1/r-(3+p)\in[0,\theta]\).
The decrease of \(1/(3+p)\) to \(r\) costs at most
\(z_0 b\) in the first inequality, while for \(x<b\)
the missing first term saves at least \(z_0\).
Integrating over \(A\cap(0,\theta)=1B'\) proves
\eqref{eq:slice}, since \eqref{eq:spread} gives
\(|A\cap(0,b)|\ge b|A\cap(0,\theta)|\).

We can now read the table of gaps. For a leading one
and \(\ell=1-t\), \eqref{eq:spread} at \(r=1-a\) bounds
the length by \(a|F|\le aE/1.073\) if \(a<1\).
For \(a\ge1\) use the full length. For
\(\ell=1-\theta+t\) use the first line of
\eqref{eq:slice} with \(r=a-0.5857\).

With a single leading zero the high part has
\(t=1/(1+u)\ge0.707\), the low part \(t\le1/2\).
For \(\ell=1+\theta-t\), a low point forces
\(a>0.914\), enough for both parts. Otherwise apply
the second line of \eqref{eq:slice} at \(r=a-0.4142\)
to the set of \(u\), using \(0.660792=1.0012\cdot0.66\).
For \(\ell=t\), if \(a\le0.707\) only the low part
occurs and \(a>\theta\). If \(0.707<a<1\), apply
\eqref{eq:spread} at \(r=1-a,\ p=1\) on the high branch.
The bound is \((0.66a+0.194)E\), again sufficient.
For \(a\ge1\) take the full bound. With more leading
zeros both gaps are at least \(1/2\) and the cost is
at most \(0.427 E\). This proves \eqref{eq:room}.

\emph{Combining all unequal digits at a depth.}
This is the case that sets the exact coefficient. All earlier
\(z\) from other groups now have the digit of \(x\) at \(n\),
so \(1/(u_z+P)\le1/T(n)\). Distances in the coordinate
\(1/(u+P)\) are \(Q^2\) times phase distances. Write
\[
   \inf_y u_y=m'+r',\qquad m'\text{ integral},\quad
   0\le r'<1,\qquad h=m'+P .
\]
The intervals free of other groups therefore give
\[
       Q^2 L'\ge 1/(h+r')-1/T(n),\qquad h+r'\le10002 ,
\]
the second inequality by the presence of a digit below
\(10^4\). Since \(n\to\infty\) uniformly as \(y\to x\),
we may take \(T(n)\ge3\). The bit at \(n\) is then one.
Hence \(h\ge3\) when the next bit is one and \(h\ge2\)
when it is zero.

Let \(F\supset S\) denote the full error set for the
word, including its leading zeros. In the new coordinate
the outer length of the group is at most
\[
   I(h,r')=\int_F
        \left[D(h+1+t)+\frac{\ind_{t\ge r'}}{(h+t)^2}\right]\dd t .
\]
Indeed this sums the inverse derivatives over every
digit from \(m'\) up, keeping only the allowed part
of the first digit. We claim
\begin{equation}\label{eq:cap}
                     (h+r') I(h,r')\le E .
\end{equation}

Suppose first that the word starts in one. For \(t<\theta\),
\(hD(h+t)\) is decreasing in \(h\ge3\).
Here is an elementary verification. On \(u\ge2\),
\(D-D_3\) is decreasing since its difference at \(u,u+1\)
is the decreasing function
\[
   \frac{16}{u^2[3(2u-1)^2+1][3(2u+1)^2+1]}
\]
and it tends to zero. For \(u\ge3,\ s\ge0\),
\[
   sD_4(u+s)\le(u-0.415)[D_3(u)-D_3(u+s)]
\]
by clearing denominators in \(u-3,s\), with all coefficients
nonnegative. Taking \(u=h+t\) proves the monotonicity.
Thus
\[
      h I(h,0)\le\int_F 3D(3+t)\,\dd t=\int_F K\le E .
\]
For \(r'>\theta\) use the complete sum at \(h+1\).
For \(r'\le\theta\) write \(F=1A\). By \eqref{eq:spread},
\[
 \begin{aligned}
  r'I(h,0)&\le r'D(h)\,0.52|A|,\\
  (h+r')[I(h,0)-I(h,r')]&\ge
           \frac{|F\cap(0,r')|}{h+r'}
      \ge \frac{r'|A|}{(1+r')(h+r')}.
 \end{aligned}
\]
The second bound covers the first since
\(0.52(1+r')(h+r')D_4(h)\le1\), using \(r'\le0.4143\).
This proves \eqref{eq:cap} without any loss on a partial
first digit.

With one leading zero, for \(r'\le1/2\) divide by \(E\)
and use the full lengths of the two parts. The bound is
\[
    (h+0.5)[0.66D(h+0.707)+0.194D(h+0.414)]\le1.
\]
For \(r'>1/2\) the low part misses its first digit.
Put \(H=h+\max(r',0.707)\ge2.707\). The bound becomes
\[
            H[0.66D(H)+0.194D(H+0.414)]\le1 .
\]
Both follow by using \(D_4\) and clearing denominators
in \(h-2\) and \(H-2.707\), respectively. With further
zeros use \(0.427(h+r')D(h+r')<1\). This completes
\eqref{eq:cap}.

For large \(n\), \((E+\delta)10002\le\delta T(n)\).
Thus \(I(h,r')\le(E+\delta)Q^2 L'\). Summing over all
groups proves \eqref{eq:upper}.

\emph{Returning to expansion.}
Write \(x=f(l),\ y=f(l+\epsilon)\), with \(f=Gx_0\)
on the chosen section. For any \(\delta>0\) we may
partition it up to a null set into countably many pieces
such that on each piece all absolute secant slopes of
\(f\) lie between some \(\lambda'\ge1\) and
\((1+\delta)\lambda'\). Indeed extend \(f\) by Lipschitz
continuity across the gaps, using linear interpolation.
At almost every density point it is differentiable and
the modulus of its derivative is at least \(93/32\)
by the bounds in Sec.~\ref{sec:precision}. Group points
by a rational interval of slopes of the required width
and a radius \(1/m'\) within which all absolute secant
slopes from that point lie in the interval. These are
measurable conditions by continuity. Subdivide into
intervals shorter than \(1/m'\).

At almost every base, changes staying in its piece have
right density one. They map into a phase interval of
length at most \((1+\delta)\lambda' r\) for
\(0<\epsilon<r\). The inverse has Lipschitz constant
\(1/\lambda'\) there. By \eqref{eq:upper}, the estimate
for \(R\), and \eqref{eq:lag}, for \(L\ge2\) the upper
failure density is at most
\[
          (1+\delta)(E+\delta+3|R|)
                            +19(13/20)^{L-2}.
\]
Let \(\delta,|R|\) decrease to zero and \(L\) increase to
infinity along sequences. All these bounds hold for the
same rule. This gives the tolerance \(E\) itself, including
all allowed choices of the two readings.

\emph{An alarm without an amplitude.}
The observers now set their precision by the era count.
Apply the same tests with intervals of radius
\[
              4\max\{e^{-b_a},(a+4)^{-3}\}.
\]
Start at a fixed sufficiently late round, independent of
\(w,c,b_0\). Under \eqref{launchnoise} the error before
rounding is then at most \(T^{-6}\le(a+4)^{-3}\) by
Sec.~\ref{sec:precision}. A rule waiting for certainty
simply announces as soon as both dates are certified.
Through the first split it cannot give a false date,
even if one discrepancy never occurs.

At the required round \(a=k-w\), since \(a\sim m/h\),
\[
       b_a-b\longrightarrow -2\log h .
\]
For fixed \(c,b_0\) the effective precision
\(\min\{b_a,3\log(a+4)\}\) is eventually \(b_a\).
The estimates above allow any fixed decrease in the
offset. The interval certificates persist on shrinking
the intervals about the reported values. The argument
for reading the cuts uses only the margin at the coarser
precision. Thus both tests apply unchanged at the due
round, and no earlier answer is possible for the rule
using the prescribed lead.

Conversely, an instrument given the amplitude can simulate
a rule using the current pair alone without the amplitude.
At almost every base it preserves success on each launch
for all sufficiently small admissible steps. Add
\(1-2\log h\) to \(b_0\). Since \(b_a\) is eventually increasing,
this buys every display from calibration through \(k-w\).
The instrument waits in earlier rounds. We show it cannot
miss a correct first answer there.

Write \(x,y\) for the two phases. Before calibration
\(a<2\log m\), whereas \(k\sim m/h\). Thus the bits and
completed lengths agree, and at least \(a\) more digits
agree. The cylinder bound gives
\(\lvert G^a x-G^a y\rvert\le2^{-a}\).
Put \(u=a+4\). From a fixed round on, the errors before
rounding are at most \(u^{-6}\), by taking \(D=12\) in
Sec.~\ref{sec:precision}. Also \(b_a\le3\log u\).
Use the grid estimate with \(U_a=3\log u,\ r_a=u^{-5}\).
The cost \(O_B(u^{-2})\) is summable. For almost every
base there is thus a fixed \(J\) such that throughout \(J\le a<2\log m\)
both displays are those of \(G^a x\), for every launch.

Starting at \(J\), the inputs up to calibration are therefore
a prefix of one fixed sequence. If the rule ever answers on
that sequence, a first answer before calibration can come
no later than this fixed round. Otherwise it must come
before \(J\). In either case only finitely many answers
are possible: in each of finitely many rounds the prefix
is fixed and the displays have finite range. Both dates,
however, diverge. This proves the simulation even
for schedules eventually bounded above by \(b_a\).

Finally let \(c(a)\to\infty\) arbitrarily slowly. Fix
\(p=5/2\) in the exclusion argument. Its set of steps
of right density one works for every fixed integer \(d\).
If \(g\le n+d\), for sufficiently small steps the test
certifies both dates at every \(k-w,\ 0\le w\le d\).
Indeed there are at most \(d\) common ones strictly between
\(n\) and \(g\) when \(n<g\). Use \(W=w+d,\ L=d\)
and the fixed coefficient \(2W+3\), eventually below
\(c(k-w)\).

Take the largest \(d\le\lceil m\rceil\) for which this
implication holds on the given step, taking zero if
necessary. It tends to infinity. The steps with \(g>n+d\)
have upper density zero by \eqref{eq:lag}, first bounding
\(d\) below by any fixed integer. Remove a measurable hull
of these steps. On what remains the first certificate
precedes \(k\) by a number of rounds tending to infinity.

\emph{Two ways to keep a history.}
We now prove the equality of the attainable sets when
the amplitude is supplied. Both simulations below use
only completed counts, bits, and the specified digital
readings. Having both codes at all coarser resolutions
allows a finer display to supply the earlier one directly,
including at a rounding midpoint. Whenever the simulation
starts late, it plays back the earlier rounds and issues the first answer, if
any, immediately. Hence a start before \(k-w\) preserves
every timely first answer. The changes of precision in both
directions affect only the constant offset.

First suppose we keep all displays at precision \(b_a\)
and want the calibrated ones at precision \(b\).
Add \(2\log(20h)+1\) to the offset in \(b_a\).
Wait until round \(\lceil m/(2h)\rceil\), which precedes
\(k-w\). In every round \(a\) from then through the
deadline, we already have all the required places from
\(i\ge m/(20h)\) through \(a\), since
\(\log(i+4)\ge\log m-\log(20h)\) and the double logarithms
differ by \(o(1)\) uniformly.

For \(2\log m\le i<m/(20h)\) the \(a\) completed lengths
suffice. Extend them at either site to an irrational
phase \(z\). Both sites share these digits through the
deadline. Each extra digit at least halves the cylinder
length, so
\[
         |G^i z-G^i x|\le2^{-(a-i)}\le2^{-9i}< e^{-4i}.
\]
The reading at either site also lies within \(e^{-4i}\)
of \(G^i x\), since \(2^{-9i}+\epsilon^2<e^{-4i}\).
Apply the grid estimate with \(U_i=2i,\ r_i=e^{-4i}\),
noting \(b\le 2i\). All the digits agree at almost
every base on every sufficiently small admissible step.

For the reverse simulation prescribe the two launches.
We must recover even their very first displays from
calibrated observations. At a fixed launch every finite
string of displays is a Borel function of log expansion.
Indeed \eqref{motion} and \eqref{hamilton} give continuous
dependence of the trajectory on the parameter and on
finite time, with the two Killing momenta determined
by the initial velocity. The curvature signal is continuous
in both arguments. A crossing of \((1,\infty)\) in a
compact time interval is a countable union of closed
conditions: project
\(\operatorname{Im} S=0,\ \operatorname{Re} S\ge1+1/j\), \(j\ge1\), over the
interval. To locate the next crossing by time \(t\), take
a rational time after the previous one and require a
crossing between it and \(t\). This gives successive
Borel times, hence Borel values and displays.

Use the grid margin \((i+4)^{-5}\) from round \(J\)
on as above. Partition the bases by a sufficient \(J\)
and both initial display strings through \(J-1\) at
zero change. Cover these measurable classes up to null
sets by a single sequence of compact subsets, each within
one class. At round \(a\) choose the first compact set
compatible with the first observer's \(a\) lengths.
Eventually this is the first one containing the base.
Indeed the compatible phases lie in a shrinking cylinder;
the inverse bound of Proposition~\ref{prop:ac} excludes
each of the finitely many earlier compact sets. At almost
every base, for steps of right density one, the second
rate belongs to this same compact set. Thus the two
initial strings are recovered exactly.

Wait until \(\lceil4\log m\rceil\). For each remaining
uncalibrated round \(J\le i<2\log m\), any extension of
the completed lengths already gives the right displays:
there are at least \(i\) common digits after \(i\), and
\(2^{-i}\) fits inside the grid margin. From calibration
on, changing the offset by \(1-2\log h\) again buys every
required place. By the exponential digit agreement above
with \(\beta=1\), these calibrated displays are independent
of the actual launches on a set of steps of right density
one. Thus success on the prescribed pair implies success
on all launches for the simulating rule. Discarding the
complement of a set of right density one does not increase
upper failure density. This proves equality, since a rule
successful for all launches works on any prescribed pair.
No regularity of the rule has been used.

\emph{Rapid expansion away from the display boundaries.}
To prove necessity we have to hide different answers from
the entire past of the instruments. We give one construction
for all the forms of ambiguity below. Write \(V_i=Q_i^{-2}\).
In an \(a\)-cylinder \(G^i\) multiplies distances by a factor
between \(Q_i^2\) and \(4Q_i^2\) for \(i\le a\), and
\[
       V_a Q_i^2\le 2^{1-(a-i)},\qquad
       \sum_{i=0}^a Q_i^2\le4/V_a .
\]
From any part of the cylinder of diameter at most \(D\)
remove points whose \(i\)th iterate lies within \(h' Q_i^2\)
of \(A^{-1}\mathbb Z\), for some \(i\le a,\ a-i\le J\).
For \(0<h'\le D\) this costs at most
\begin{equation}\label{eq:lattice}
         (80 A D/V_a+4(J+1))h'
\end{equation}
in length. Indeed at round \(i\) at most
\(2A(4D+h')Q_i^2+2\) lattice points matter, each costing
at most \(2h'\) in the original interval.

Prescribe a string of \(d+1\) bits ending in one, containing
\(s+1\) ones in all, and prescribe the parity of its starting
index \(a\). Fix an integer \(D_*\ge4\cdot10^8\), which
we can make arbitrarily large. Write \(p=a+d+1\).
For large \(H\) set
\[
 \begin{split}
   N&=H^{4s+6},\qquad X=N(\log H)^{s+1},\qquad T=X\log\log H,\\
   b_H&=2\log X+\log\log\log H,\qquad
   A=2B^{\lceil b_H/\log B\rceil}.
 \end{split}
\]
In particular \(A/T^2\to0\). We claim that for almost every
phase \(x_*\), infinitely many \(H\) admit a start
\(N\le a\le (4s+6)N\) of the specified parity with
\begin{equation}\label{eq:rapid}
 \begin{gathered}
   d_{a-1}=D_*,\quad d_i\ge D_*\ \text{at ones},\quad
       d_i=1\ \text{at zeros}\quad(a\le i<p),\\
   Q_{p-1}^2\le TQ_a^2,\qquad Q_p\ge TQ_a,\\
   \operatorname{dist}(G^i x_*,A^{-1}\mathbb Z)>
        64 V_a Q_i^2/T^2\quad(0\le i\le a).
 \end{gathered}
\end{equation}

First require the last line only for \(a-i\le H\).
In every \(a\)-cylinder allow digits \(D_*,\ldots,H\) at
the first \(s\) ones. Thus \(P=Q_{p-1}/Q_a\le
2^d(H+1)^s\), with \(P^2\le T\) eventually. Let the last
one supply the missing growth. Take the interval
\[
        0<G^{p-1}x<P/(2T).
\]
Its last digit is at least \(T/P\ge D_*\). Its length in the
original phase is between \(D/8\) and \(D\), \(D=V_a/(PT)\),
by \eqref{cylinder}. Use \eqref{eq:lattice} with
\(J=H,\ h'=128V_a/T^2\). The fraction lost is
\(O(A/T^2+(H+1)P/T)=o(1)\), uniformly in the digits.
At least \(D/16\) remains. Every \(p\)-cylinder meeting
this remainder satisfies the requirements for recent rounds:
its diameter is at most \(V_a/T^2\), so the motion at any
round fits within the spare margin.

Sum over the allowed choices of digits. Since
\(Q_{i+1}\le(d_i+1)Q_i\), each free one gives a factor
\(\sum_{j=D_*}^H(j+1)^{-1}\ge(\log H)/2\) and each zero
gives \(1/2\). The preceding digit \(D_*\) takes up at
least \(1/[2D_*(D_*+1)]\) of any \((a-1)\)-cylinder by
\eqref{cylinder}. Thus in every such cylinder at least
the fraction
\[
                     \beta=\frac{(\log H)^s}{32D_*(D_*+1)2^d T}
\]
is covered by complete subcylinders with the required
growth. It is the sum over the possible factorizations
of this growth that supplies the \(s\) logarithms.

Try \(a=2(N+i(d+2))+\nu\), \(0\le i\le\lfloor N/(d+2)\rfloor\),
with \(\nu=0\) or 1 fixing the parity. The depth ranges
\([a-1,p]\) are disjoint and contained in \([N,(4s+6)N]\)
for large \(H\). Suppose a positive set \(E\) misses every
trial from some batch onwards. At each depth cover \(E\)
by the cylinders meeting it. From \(a-1\) to \(p\) this
decreasing cover loses at least \(\beta |E|\) in length.
Taking \(H=2^j\) makes the successive batches disjoint
in depth as well. Their losses add to at least a positive
multiple of
\[
        |E|\sum_j\frac1{\log H\,\log\log H}=\infty ,
\]
a contradiction. For \(a-i>H\) the excluded radius is at
most \(128\cdot2^{-H}\). By the bounded invariant density
the total cost of these exclusions at \(i\le(4s+6)N\)
is \(O_s(NA2^{-H})\), summable in \(H\). This proves
\eqref{eq:rapid}.

We will use steps within fixed factors of \(V_z\) for
\(a\le z\le p\). Since \(2\log Q_z\sim hz\), we have
\(m=O_{d,s}(N)\) and \(U=\log N+O_{d,s}(1)\). Hence
\begin{equation}\label{eq:fits}
 c\le2(s+1)\quad\Longrightarrow\quad
 b\le b_H,\qquad e^b/T^2=o(1).
\end{equation}
This includes equality for every fixed offset in
\eqref{eq:warning}. All display boundaries, including
midpoints and those of coarser displays, lie on the one
lattice \(A^{-1}\mathbb Z\). Any phases in the same
\(a\)-cylinder within \(8V_a/T^2\) of \(x_*\) give
identical displays through round \(a\). Indeed
\(\epsilon^2\le V_a/T^2\) eventually, so at each calibrated
round \(i\le a\) even the errors before rounding, measured
from \(G^i x_*\), are at most
\begin{equation}\label{eq:tape}
     64 V_a Q_i^2/T^2\le128\cdot2^{-(a-i)}/T^2
       \le 2^{-(a-i)}e^{-b}/4 .
\end{equation}
Their sum is at most \(e^{-b}/2\). The same reasoning
applies about any other center with the last margin
in \eqref{eq:rapid}.

\emph{Choosing the bases.}
The secant slopes of \(\sigma f\) lie in \([3/2,6]\).
In any prescribed positive set of bases restrict to
a positive part where at every sufficiently small
scale the missing steps have arbitrarily small prescribed
relative length, uniformly. Include admissibility and the
estimates for calibrated measurements in the restrictions.
We may also require the base and its retained partners
to lie in a common piece with slope bounds
\([\lambda',(1+\delta)\lambda']\) as above, for any
fixed \(\delta>0\).
This is possible by countable exhaustion even when the
allowed steps depend on the base without any measurability
assumption. Use outer lengths and take a typical \(x_*\)
as in \eqref{eq:rapid} in the phase image of that part,
a density point of its measurable hull. Such points exist
by the inverse Lipschitz bound: in every interval the hull
has the same length as the outer length of the image there.
In its \(p\)-cylinder, for all large \(p\), we may prescribe
any of finitely many fixed open intervals for \(G^p f(l)\).
Each occupies at least half its relative length in that
cylinder by \eqref{cylinder}, whereas the missing fraction
there tends to zero.

\emph{Hiding both dates.}
For the converse in Theorem~\ref{thm:power} use just
one large digit, \(d=s=0\), so \(p=a+1\) and
\(b=2U+2\log U-\log C\). Write \(R=V_p\) and \(J=Q_p/Q_a\).
Fix any \(q\ge0\) and take \(0<\delta<1/4096\) small
enough that an interval \([z-33\delta,z+33\delta]\) inside
\((0,1)\) has constant first \(q+1\) digits and bits.
Choose two bases as above, both in the \(p\)-cylinder.
For the first prescribe the tail in \((z-\delta,z+\delta)\);
for the second prescribe \((0,\delta/16)\) if
\((-1)^a\sigma=1\), and \((1-\delta/16,1)\) otherwise.
Choose a common allowed step in \((\delta R/2,\delta R)\),
possible by making the missing fractions less than \(1/4\).

In each trial the initial phase moves by between
\(3\delta R/4\) and \(6\delta R\). In the first trial
the tail at \(p\) moves by at most \(24\delta\) within
the same branch, so both \(g,n\) exceed \(p+q\).
In the second put \(u,v\) equal to the phases at \(a\)
before and after the change. Then
\[
  \tfrac12\le Ju\le2,\qquad
  3\delta/4\le J^2|v-u|\le24\delta,\qquad
  \delta/8\le |1/v-1/u|<1/8 .
\]
Indeed \(J=\lfloor1/u\rfloor+Q_{a-1}/Q_a\).
The distance of \(u\) to either endpoint exceeds \(1/(4J)\);
by \eqref{cylinder} the step stays on this branch for \(J\ge16\).
The derivative bounds give the middle estimate, hence
\(1/4\le Jv\le3\) and the last estimate. The reciprocal
moves with sign \(-(-1)^a\sigma\), across an integer.
Its fractional part changes ends of the unit interval.
Thus \(n=a,\ g=p\): all four records have bit one at
\(a\) and the same preceding digits, which fix every
preceding bit. The base rates are within \(O_q(\epsilon)\).
All four phases are within \(2R\) of \(x_*\), so by
\eqref{eq:tape} the readings agree through round \(a\)
even across the two arms. A common prediction misses by
more than \(q/2\) on at least one trial for each index.

\emph{Hiding the order.}
Take \(w\ge1,\ c\le2w\) and prescribe \(w\) ones,
so \(p=a+w\). We will have \(k=p\) on both trials.
Fix \(0<\theta<1\) and put \(R=V_p/4096\).
For trial zero take \(G^p f(l)\) just before the median
\(\sqrt2-1\), in the direction \((-1)^p\sigma\).
For trial one do the same at \(1/4\). In both cases take
distance less than \(\theta/4096\) from the cut. Every
common allowed step in \((\theta R,R)\) keeps the first
\(p\) digits and moves the tail in this direction through
a distance between \(3\theta/(2\cdot4096)\) and \(24/4096\),
again by \eqref{cylinder}. The first trial changes the bit
within digit two, so \(g=p<n\); the large preceding digit
stops the change from propagating backwards. The second
changes the digit with bit one unchanged, so \(n=p<g\).
All four records agree through round \(a\) by
\eqref{eq:tape} and the large digit there.

For clarity, here is how this ambiguity affects a
\emph{fixed} base, even for randomized predictions. If
\(q+1\) fixed bases share steps in \((0,R]\) of outer
length at least \(\xi R\), and on each such step at least
one of the trials is bad, the bad steps at one of the
bases have outer length at least \(\xi R/(q+1)\) in
\((0,R)\). If we can do this at arbitrarily small scales
in every positive set of bases, the upper density of bad
steps is at least \(\xi/(q+1)\) at almost every base.
Otherwise restrict to a positive set where this inequality
fails at every sufficiently small scale with a uniform
starting scale, by countable exhaustion.

Fix any rule given \(\epsilon,p\) and both histories
through \(p-w\), deciding the order. Call a trial bad
if the probability of choosing the correct strict order
is at most \(1/2\). At least one of our two trials is bad.
By taking \(\theta\) and the missing fractions small, the
common steps have outer length arbitrarily close to \(R\).
Thus the upper density of bad steps is at least \(1/2\)
at almost every base.

\emph{Hiding the length date even given the bit date.}
Take \(w\ge0,\ c\le2(w+1)\) and prescribe \(w+1\)
ones, so \(p=a+w+1\). Fix an integer tolerance \(u\).
Both trials will have \(g=p\), but \(n=p-1\) in one
and \(n>p+2u\) in the other.

Use steps in \((\theta R,R)\) with \(R=rV_p\),
\(0<r<1/4096\). In the early trial put the tail at
depth \(p\) within \(\theta r/16\) of zero if
\((-1)^{p-1}\sigma=1\), and of one otherwise.
The reciprocal at depth \(p-1\) crosses an integer:
apply that calculation with \(\delta\) replaced by
\(\epsilon/V_p\). In the late trial start within
\(\theta r\) of the median, just before it in the
direction of motion. The tail crosses the median.
Since the median is fixed by the branch with digit two,
choose \(r\) so small that within \(25r\) of it the
first \(2u+1\) digits are all two. This gives the
claimed delay. In both trials the preceding large digit
ensures \(g=p\).

The histories through \(a\) still agree. Did the rule
give a first answer at most \(p-1+u\) by this round?
If so it fails in the late trial. Otherwise it fails in
the early one. The same density argument gives the lower
bound \(1/2\) at almost every base. In particular
\(c>2(w+1)\) is necessary for joint prediction with
failure density less than \(1/2\).

\emph{Hiding the bit date.}
Now allow \(w\ge0\) and take any string \(v\) of length
\(z\) containing \(j\) ones, ending in one or empty.
Assume \(c\le2(w+j+1)\). For any \(q\ge0\) we construct
\(q+1\) trials with the same length split \(n\), with
\begin{equation}\label{eq:choices}
       g_i=n+z+1+i,\qquad 0\le i\le q ,
\end{equation}
and with the same pair of histories through round \(n-w\).
For fixed \(c\) choose \(j\) large enough and \(w=0\):
arbitrarily many dates remain possible even as the
first unequal length starts.

In \eqref{eq:rapid} prescribe \(w+1\) ones followed by
\(v\), so \(s=w+j\). Put \(n=a+w,\ p=n+z+1\), choosing
the parity of \(a\) so \((-1)^n\sigma=1\).
Write \(R=V_n\) and put
\[
                 \xi=2^{-30}P(v)(7/20)^{q+1}.
\]
Use bases missing at most \(\xi R/(q+1)\) in \((0,2R)\)
at every small scale \(R\). For \(x_i=f(l_i)\) prescribe
the digits \(3,\ldots,3,1\) starting at depth \(p\),
with \(i\) threes. Their common \(p\)-cylinder has length
at most \(V_a/T^2\).
Thus \(|l_i-l_{i'}|\le 2V_a/(3T^2)\), and the shifted phases
\(y_i=f(l_i+\epsilon)\) have \(|y_i-y_0|\le8V_a/T^2\)
by the two slope bounds.

For \(y_0\) require the same first \(n\) digits as \(x_0\)
and a tail at \(n\) beginning with digit three, followed
by the bits \(v\) and \(q+1\) more ones. The set of such
tails has length at least
\[
        \frac{P(v)}{24\cdot48}\,\frac{(7/20)^{q+1}}{2}
\]
by the branch of digit three and the word bound above.
Retain at least half this length with a common positive
margin: almost every such phase is interior to the finite
tests. The resulting target for \(y_0\) has length at
least \(32768\,\xi R\) by \eqref{cylinder}. The tails at
\(n\) are separated by more than \(1/64\), since \(x_0\)
has digit at least \(4\cdot10^8\) there. Hence
\[
          R/256\le \sigma(y_0-x_0)\le R .
\]
Impose also the last line of \eqref{eq:rapid} on \(y_0\).
The penultimate bound gives \(V_a\le TR\), so
\eqref{eq:lattice} with \(D=R,\ J=a,\ h'=64V_a/T^2\)
costs \(O(R(A/T^2+(a+1)/T))=o(R)\).

Extend \(t\mapsto f(l_0+t)\) from zero and the allowed
steps to a Lipschitz function of constant six. An allowed
step in \((R,2R)\) takes the extension beyond the target.
By continuity it covers the whole target. The image of
the steps missing at any of the bases has outer length
at most \(6\xi R\). Hence the common steps reaching the
remaining target have outer length at least \(\xi R\).
The displacement and slope bounds put them in
\([R/2048,R]\).

All \(y_i\) remain in this \(n\)-cylinder and pass the
same tail tests for large \(H\), since \(V_a/T^2=o(R)\)
and moving the tail by a fixed distance costs a fixed
fraction of \(R\). Thus the lengths first differ at \(n\).
Both bits there are one; all preceding bits agree.
Starting at \(n+1\) both sides spell \(v\). The bits
then stay one on the second side through index \(p+q\),
while on the first the first subsequent zero occurs at
\(p+i\), proving \eqref{eq:choices}. Use \eqref{eq:tape}
about \(x_*\) on the first side and \(y_0\) on the second.
The two observers may see different numbers. It is the
choice among the \(q+1\) trials that their instruments
cannot make. For \(w=0\) even the base rates in log units
differ by at most \(\epsilon e^{-b}\) by \eqref{eq:fits}.

\emph{The cost of fewer errors.}
Give the rule \(\epsilon,n\) as well as both histories
through \(n-w\). Each guess can lie within \(u\) of at
most \(2u+1\) of our consecutive dates. Thus for any
distribution of guesses at least one trial has probability
at most \((2u+1)/(q+1)\) of that accuracy. With
\(q=4u+1\), the upper density of steps on which success
is at most even odds is at least \(\xi/(q+1)\) at almost
every fixed base. This applies even after restricting
the steps separately at each base as above.

\emph{Keeping every reading.}
Take \(w=0\) and choose \(j\) with \(c\le 2(j+1)\).
With the calibrated readings through \(n\), a list of
\(d\) guesses misses on at least one trial if
\(q=d(2u+1)\), by \eqref{eq:choices}. The readings on
that trial are the same for every launch. Thus the
upper density of failure on all launches is at least
\(\xi/(q+1)>0\) at almost every base, even though
\(\epsilon,n\) are known.

Now allow readings from round zero, with \(c(a)\le c\)
eventually. On our trials \(k=n\). The reconstruction
above works through \(n\) if given the initial strings
of length \(J\). There are only finitely many such pairs,
say \(V_J\), including those of every launch.

For each fixed \(J\), try every such initial history.
Supply the remaining digits from the common lengths
and the calibrated readings as above.
This gives at most \(dV_J\) guesses and includes those
made on every actual launch. Apply the preceding list
bound with \(dV_J\) in place of \(d\), simultaneously
for all integers \(J\), then choose \(J\) at the base.
The resulting lower bound is positive but may depend
on the base. It also rules out a correct first answer
at density one, since we can recover that answer by
running the rule through \(n\).

\emph{Three indistinguishable continuations.}
Take \(j\ge1,\ c\le2(w+j+1)\). Use the preceding
construction with \(v=A_j\), so \(s=w+j\) and
\(p=n+1+|A_j|\). Choose the same parity
\((-1)^n\sigma=1\), and again put \(R=V_n\).
The two nested targets at depth \(n\) on the second side are
\[
 Z_1=\{0<t<1/3:Gt\in[A_j]\},\qquad
 Z_2=\{0<t<1/3:Gt\in[A_j0]\}.
\]
Thus \(|Z_1|+|Z_2|=\alpha_j\). In the common
\(p\)-cylinder take three base phases \(x_i=f(l_i)\),
\(i=0,1,2\), whose tails at \(p\) start with bits
\[
                         1,\qquad 00,\qquad 01 .
\]
For instance use digit strings \(3\), \(1,1\), \(1,3\),
respectively. Since the last digit before \(p\) is large,
the bases all spell \(A_j\) from \(n+1\).

We show that the same changes can take all three second
phases into \(Z_1\), with the fraction landing in \(Z_2\)
also counted. Fix a small \(\delta>0\). Retain compact
parts of \(Z_1\) losing length at most \(\delta\), with
a common positive margin at \(0,1/3\) and for every test
through the two bits after \(A_j\). Intersect with \(Z_2\)
for the smaller target. These margins exist since almost
every phase is interior to its finite tests. Now take
\(D_*\) so large that \(1/D_*\) is below half the margin
at zero. At depth \(n\),
\[
  G^n x_i\le1/D_*,\qquad P=Q_{n-1}/Q_n\le 1/D_* .
\]
The second inequality uses the extra preceding digit in
\eqref{eq:rapid} when \(w=0\). The modulus of the inverse
derivative at tail \(t\) is \(R/(1+Pt)^2\). Thus the
targets for \(y_0\) in the original phase, after imposing
the lattice margin as for \eqref{eq:choices}, have lengths
at least
\[
                R\left[\frac{|Z_i|-\delta}{(1+1/D_*)^2}
                                      -o(1)\right],\qquad i=1,2 .
\]
Both lie in the direction \(\sigma\) from \(x_0\), at
distances between a fixed positive multiple of \(R\)
and \(R/3\).

Choose the three bases on one piece with absolute slopes
in \([\lambda',(1+\delta)\lambda']\), with the steps
excluded at any of them costing in total at most
\(\delta R\) in \((0,2R)\). Extend
\(t\mapsto f(l_0+t)\) from zero and the common steps
by linear interpolation. It covers the targets before
a common step in \((R,2R)\). The image of omitted steps
costs at most \(6\delta R\). All common steps reaching
either target lie between a fixed positive multiple of
\(R\) and \(U_0=R/(3\lambda')\). Their nested sets
\(C_1\supset C_2\) thus satisfy
\[
      |C_i|^*\ge
       \frac{R}{(1+\delta)\lambda'}
       \left[\frac{|Z_i|-\delta}{(1+1/D_*)^2}
                          -6\delta-o(1)\right].
\]
The common margin ensures that all \(y_i\) pass the same
tests as \(y_0\), since \(|y_i-y_0|\le8V_a/T^2=o(R)\).
Their digits at \(n\) differ from those of the bases,
while their bits agree there. The digit histories before
\(n\) are common, so the earlier bits agree as well.
All three trials have the same \(n\), the same amplitude
and, by \eqref{eq:tape}, the same pair of digital histories
through \(n-w\), for every launch. In particular
\eqref{eq:fits} allows the endpoint \(c=2(w+j+1)\).

On \(C_1\) at least one trial has \(g=p\) and at least
one has \(g>p\). On \(C_2\) the three dates are distinct,
one each at \(p,\ p+1\), and later. Thus at least one
trial fails on \(C_1\), and at least two on \(C_2\), even
given \(n\). The same count holds for success probabilities
at most \(1/2\) if the answer is randomized. For a
deterministic rule the losing trial fails for every launch.
The sum of the three outer lengths of the failure sets
in \((0,U_0)\) is at least \(|C_1|^*+|C_2|^*\).
Indeed take measurable hulls and count points covered
at least once and at least twice.

Dividing by \(3U_0\), the resulting lower bound for the
largest failure fraction approaches \(|Z_1|+|Z_2|\)
as the margins are refined and \(D_*\) increases.
For each strictly smaller fraction we can carry out
the construction at arbitrarily small scales in any
positive set of bases. As for the order obstruction,
countable exhaustion gives the bound at almost every
base. Including the length obstruction for \(j=0\),
\begin{equation}\label{eq:lowercost}
 c\le2(w+j+1)\quad\Longrightarrow\quad E_w(c)\ge\alpha_j
                       \qquad(j\ge0).
\end{equation}
The simulation of a rule using the current pair alone
preserves success launch by launch, even for early answers.
In particular apply the obstruction to our own rule
using the current pair, taking a countable sequence of
fractions tending to \(\alpha_j\). At almost every base
the upper density of steps defeating every launch is
at least \(\alpha_j\). The larger set on which even one
launch fails to answer correctly at the prescribed round
has upper density at most \(\alpha_j\), giving equality
for both conventions.
For the archive the simulation turns success on a prescribed
pair into success on all launches, outside a set of steps
of density zero.

In fact for the archive only the second launch need be
prescribed in advance. For each fixed \(J\) and each pair
of initial strings, take the calibrated rule that
assumes this beginning. There are countably many such rules.
At almost every base the lower bound holds for all of
them. At that base choose the first launch freely. Its
initial displays never change and those of the second
launch recur at right density one by measurability.
The rule with these two strings gives the bound, also
for schedules eventually below \(b_a\).

\emph{The price of an era.}
The upper bound \eqref{eq:upper} transferred to expansion
and the obstruction \eqref{eq:lowercost} agree on every
interval in \eqref{eq:bandcost}. By \eqref{eq:level}
the thresholds decrease strictly to zero from
\(\alpha_0=1/2\). For \(\alpha_j\le\alpha<\alpha_{j-1}\)
the rule with \(j\) ones succeeds for every \(c>2(w+j)\).
At equality the preceding obstruction still applies.
This proves \eqref{eq:prices}. Reducing \(w\) by one at
fixed \(c\) moves the minimum from \(\alpha_j\) to
\(\alpha_{j+1}<\alpha_j/2\).

For example, \eqref{eq:freqmass} and \eqref{eq:level}
put \(F_j\) in \([\alpha_j,\alpha_{j-1})\) for \(j\ge2\).
At twenty percent the exact condition is \(c>2w+4\),
by \(M_2\le1/6,\ M_1=\sqrt2-1\).
More generally \eqref{eq:altmass} gives
\begin{equation}\label{eq:roundcost}
   0.5712\lambda^j\le\alpha_j\le0.76015\lambda^j
                      \qquad(j\ge1).
\end{equation}
In particular \(\alpha_5<0.01<\alpha_4\).
Substituting these bounds in
\(\alpha_{j_\alpha}\le\alpha<\alpha_{j_\alpha-1}\),
using the upper bound also at zero, puts the remainder
in \eqref{eq:cost} between
\(2\log(0.5712)/\kappa_{\rm b}\) and
\(2+2\log(0.76015)/\kappa_{\rm b}\).
This gives the stated uniform interval.
\end{proof}

\subsection{Realigning two records}\label{sec:realign}

A single missed era displaces every subsequent comparison.
Could a few such slips account for the loss of agreement?
Give the observers both lists of \(N\) bits. Let them strike
out the same number of entries on each side, at positions of
their choice, and compare the rest in order. Write \(D_N^b\)
for the smallest fraction of unequal pairs attainable with
at most \(b\) deletions per side, counting the empty list as
zero. Let \(E_N\) be the least number to delete per side to
obtain identical strings.

In the setting of Sec.~\ref{sec:precision} put
\(n_\epsilon=m/h\) and \(w_N=(1-n_\epsilon/N)_+\), with
\(m=\log(1/\epsilon)\). On the same set of positive steps
of density one, for every budget \(b_N=o(N)\),
\[
 \sup_{N\ge1}\left|D_N^{b_N}-\tfrac12 w_N\right|\longrightarrow0,
 \qquad
 \sup_{N\ge1}\left|E_N/N-\chi w_N\right|\longrightarrow0
 \quad(\epsilon\downarrow0).
\]
The constant \(\chi\) is independent of the base expansion and
of the worldlines. At each fixed positive step in the set,
\(E_N/N\to\chi\). Write \(g+1\) for the first disagreement.
For each \(\delta>0\), eventually for all \(u\ge0\),
\[
    |E_{g+u}-\chi u|\le\delta u+C_\delta\log m,
    \qquad \frac{1}{10}<\chi<\frac{2}{7}.
\]
Every pair left unequal can itself be removed. Thus past the
first disagreement each additional ten eras costs at least one
deletion per side or one surviving disagreement, up to a
single allowance of order \(\log m\).

\emph{Independent phases.}
Write \(L_{i,j}\) for the longest common subsequence length
of the first \(i,j\) bits of two Gauss orbits.
Then \(E_N=N-L_{N,N}\). As in the independent letter problem
of Chv\'atal and Sankoff \cite{CS}, concatenating two
subsequences and using stationarity gives
\[
   \chi=\lim_N \frac{\mathbb E E_N}{N}
       =\inf_{N\ge1}\frac{\mathbb E E_N}{N},
       \qquad \mathbb E\ \text{in }\gamma\times\gamma .
\]
Here successive letters are correlated. For a related model
with a hidden Markov chain see \cite{HK}. A single substitution
changes \(L_{N,N}\) by at most one: drop the affected pair.
Section~\ref{sec:agreement} therefore bounds the area where
\(|E_N/N-\chi|\ge\delta\) by \(O_\delta(e^{-c_\delta N})\).
In particular the limit holds almost surely.

\emph{How much must be lost?}
Use the backward prediction bounds of Sec.~\ref{sec:precision}.
Split \(\mathbb E\,54^{L_{i,j}}\) into the contributions
\(A_{i,j},B_{i,j}\) from equal and unequal first bits
of the two infinite strings. Given the two tails of bits,
two backward steps agree with probability at most
\((13/20)^2+(7/20)^2=109/200\) if the tails start alike,
and at most \(2(3/5)(2/5)=12/25\) otherwise.

Equal first bits can be matched without loss: remove the
first pair of any nonempty common subsequence and the rest
lies in both tails. For unequal bits one first position
must be skipped. Sum the two alternatives, conditioning only
the skipped letter on its tail and the other record. It
differs from the other first bit with probability at most
\(13/20\) when the remaining strings start alike, and at
most \(2/5\) otherwise. Hence for \(i,j\ge1\)
\begin{align*}
 A_{i,j}&\le54\big(\tfrac{109}{200} A_{i-1,j-1}
                     +\tfrac{12}{25}B_{i-1,j-1}\big),\\
 B_{i,j}&\le\tfrac{13}{20}(A_{i-1,j}+A_{i,j-1})
               +\tfrac25(B_{i-1,j}+B_{i,j-1}).
\end{align*}
On the axes the sum is one. Induction gives \(A_{i,j}\le
4\cdot6^{i+j}\) and \(B_{i,j}\le6^{i+j}\). Jensen's
inequality and passage to the limit give
\[
       \chi\ge 1-\frac{\log36}{\log54}
           =\frac{\log(3/2)}{\log54}>\frac1{10}.
\]

\emph{How much can be kept?}
Pair runs of like bits. Number the first run by its bit,
then increment the number at each change. Within a run label
the last bit by zero, the preceding one by one, and so on.
A common run number and label specify a match. All such matches
respect order.

Let \(a_j\) be the probability that a position bears label
\(j\), so the next bit change is \(j+1\) steps away.
The backward bound gives \(a_{j+1}\ge (7/20)a_j\). Since zeros
and ones are equiprobable, the frequency of changes is
\[
    a_0=1-2\Pr(11)
       =1-2\log_2\frac{2+\sqrt2}{3}>0.6268 .
\]
Indeed \(11\) requires an initial digit at least three and
a tail below \(\sqrt2-1\); the first condition has probability
\((1+x)/(3+x)\) given tail \(x\).

For a fixed \(j\), let \(p_i\) be the probability that label
\(j\) of run \(i\) occurs in the first \(N\) places. Use
\(0\le i<M=\lfloor a_0N\rfloor\). By the ergodic theorem
there are \(a_jN+o(N)\) such labels almost surely:
truncating the run number costs \(o(N)\), since the number
of changes is \(a_0N+o(N)\). Thus
\(\sum_{i<M}p_i=a_jN+o(N)\) by bounded convergence.
Independence gives expected overlap \(\sum_{i<M}p_i^2\).
Using \(p_i^2\ge2vp_i-v^2\) at \(v=(7/20)^j\), dividing by
\(N\) and summing first over finitely many labels gives
\[
   1-\chi\ \ge\ \sum_{j\ge0}a_0(7/20)^{2j}
         =\tfrac{400}{351}a_0>\tfrac57.
\]

\emph{The same nearby expansions.}
After \(j=n+3\) marks, apply the exponential bounds both to
\(E_L/L\) and to the block frequencies after up to \(\eta L\)
deletions. At tolerance \(1/i\) include all block sizes through
\(i\), and sum over \(L\ge B_i\log(j+2)\). Take \(B_i\) large
enough that these areas are summable in \(j\).
By invariance and Fubini the exceptional sections at
\(G^jx\) have summable lengths for almost every \(x\).
Let \(i\) increase sufficiently slowly with \(j\), so the
union of the first \(i\) sections still has length tending to
zero. The disjoint cylinders of Sec.~\ref{sec:precision}
transfer all these tests at once. For fixed positive steps
include the almost sure statements by Fubini.

The same tail estimates hold starting after \(k\) marks,
with a larger \(B_i\) and twice the tolerance. Indeed
\(j-k=O(\log m)\). Adding these positions can change the
deletion cost by at most their number. In a matching remove
the first \(j-k\) pairs. The rest lie on the later tails
with unchanged deletion counts, so halving the allowed
fraction of deletions suffices. At most \(j-k\) starting
positions for blocks have been lost.

Since the first \(k\) bits coincide, \(E_N=0\) for \(N\le k\),
and for \(N=k+L\) the cost equals that on the two tails of
length \(L\). Indeed the common prefix can be matched for free;
conversely remove the first \(k\) pairs of any optimal matching.
Hence
\[
  |E_N-\chi(N-k)_+|\le\delta(N-k)_+ + O_\delta(\log m)
\]
uniformly: shorter tails cost at most their length.
Replacing \(k\) by \(g\) costs \(O_\delta(\log m)\).
Dividing by \(N\) for \(N>k\) and using \(k\sim n_\epsilon\)
gives the second uniform limit.

Apply the same removal of the first \(k\) pairs to a matching
with \(d\le b_N\) omissions. Each tail now has exactly \(d\)
omissions when \(L\ge d\). For \(L\ge\delta N\) these cost a
vanishing fraction of the tail. At least
\((\tfrac12-\delta)(L-d)\) unequal pairs remain. The original
pairing attains \(\tfrac12 L+O(\delta N)\) unequal pairs.
For \(0\le L<\delta N\) this last upper bound alone suffices.
This proves the first uniform limit, since the original
prefixes coincide for \(N\le k\).

In fact for any fixed block length and \(N\to\infty\),
\(\epsilon\downarrow0\) jointly, the empirical distribution of
the paired blocks of lengths and bits is
\[
      (1-w_N)\mu_{\rm same}+w_N\mu_{\rm independent}+o(1)
\]
in total variation when the two lists omit the \emph{same}
\(o(N)\) positions. The two laws use respectively one Gauss
record copied twice and two independent Gauss records.
To see this, subtract from any bounded block test its value
on two copies of the first component. Among starts in the
first \(k\) retained pairs this difference vanishes except
within the block length plus \(d\) positions of the boundary.
On the rest use the tail estimate. The copied record itself
has the unperturbed law by ergodicity, since only \(o(N)\)
windows are lost or broken. Truncation to a finite set of words
as in Sec.~\ref{sec:agreement} gives uniformity over tests
bounded by one.

Counting instead from the first unequal pair, every prefix
of length \(u\) with \(u/\log m\to\infty\) has the independent
block law, even with \emph{different} sets of \(o(u)\)
omissions. Simply charge the first \(g-k\) positions of the
two tails as additional omissions.

\emph{Sorting the readings.}
The fraction of shared history can be measured without
calibrating either instrument. Each observer chooses a cut
and uses it for all \(N\) marks. Rank the magnitudes from
largest to smallest on each side, giving ties the last
rank. The cuts need not be the same. Keep the
original pairing. Let \(C_N(s,t)\) be the fraction of
pairs with ranks at most \(sN\) and \(tN\), respectively.
Uniformly for
\(0\le s,t\le1\), as \(N\to\infty,\ \epsilon\downarrow0\),
\[
   C_N(s,t)=(1-w_N)\min(s,t)+w_N st+o(1).
\]
In particular
\[
  4C_N(1/2,1/2)-1
      =4\sup_{s,t}|C_N(s,t)-st|+o(1)=1-w_N+o(1),
\]
since \(\min(s,t)-st\) is nonnegative with maximum \(1/4\).
These statements are uniform in the launches. They allow
independent strictly increasing changes of scale, and
removal of any common \(o(N)\) positions before ranking
with the remaining sample size.

To prove the formula, first use the calibrated ranks
\(\log_2 q\), inverting either \(P\) or \(E\), even afresh
at every mark. These differ from \(\log_2(1+G^i x)\) at
mark \(i+1\) by \(o(1)\) uniformly, by \eqref{twoslopes};
likewise for \(y\). Fix a block length \(k\). Replace the
phase by any representative with the same \(k\) digits.
This moves its rank by at most \(2^{-k}/\log 2\), since
each new digit at least halves the cylinder. The block
law above applies simultaneously to all rectangles for
the representatives. Under the two limiting laws the
true ranks have joint distribution functions \(\min(s,t)\)
and \(st\), since the marginal is uniform. Moving each
threshold by \(O(2^{-k})\) therefore costs only
\(O(2^{-k})\) in probability. Let \(k\) increase.

Both marginal distribution functions now differ uniformly
from the identity by \(o(1)\). Evaluated at a calibrated
rank, the empirical marginal gives exactly its ordinal
rank divided by sample size, since, for a fixed cut
on each side, the magnitude decreases strictly with \(q\).
Thus sorting moves both thresholds by only \(o(1)\).
Removing common positions changes the initial frequencies by
\(o(1)\), so the same argument applies to the retained lists.

\emph{Losing the cut labels.}
Suppose that at each mark the observers may choose either
height, even after inspecting both records, and only the two
rankings survive. The highest peaks still give the shared
fraction. For \(0<s\le1/2\) put
\[
  a=\tfrac23 s\log 2,\qquad
  d(s)=\frac{1}{2\log 2}\log\frac{\cosh(2a)}{\cosh a}.
\]
Then, uniformly in the choices and in \(s\),
\begin{equation}\label{unlabelled}
  \big|C_N(s,s)-(1-w_N)s-w_Ns^2\big|
      \le 2d(s)+o(1),\qquad
  0<d(s)\le\tfrac13(\log 2)s^2 .
\end{equation}
Thus \((C_N(s,s)-s^2)/(s-s^2)\) recovers \(1-w_N\)
to arbitrarily small error by first fixing \(s\) sufficiently
small and then taking the joint limit. Even the median
separates the two extremes: \(C_N(1/2,1/2)\) is eventually
above \(3/8\) if \(w_N\to0\), below it if \(w_N\to1\).

To see why, compare the same raw height at the two cuts:
\[
  E(2^{s-d})=P(2^{s+d}),\qquad d=d(s).
\]
Indeed with \(z=2^{2(s-d)}\) and \(t=e^a\) the equality
reduces to \(t^6-z=t^4(z-1)\), giving the stated \(d\).
The bound follows from
\(\cosh(2a)\le\cosh^4 a\) and \(\cosh a\le e^{a^2/2}\).
In particular both arguments lie in \((1,2)\).

On one side write \(U\) for the calibrated rank at the
chosen cut. The set at or above this common height contains
\(\{U\le s-d\}\) and lies in \(\{U\le s+d\}\). It is nested
with the empirical top fraction \(s\). Hence in comparing
this top fraction with \(\{U\le s\}\), at least one of the
two set differences is confined to a strip of width \(d\).
The two sets each have mass \(s+o(1)\): even a tie in the
mixed list uses at most two values of \(U\), each of mass
\(o(1)\) by uniformity of the marginal. Thus each difference
costs at most \(d+o(1)\). Intersecting the two lists costs
at most twice this, proving \eqref{unlabelled}.

With one fixed list the factor two drops out. The cost
\(d(1/2)\) is attained on the diagonal. On the other side
keep the announcement for a zero and the positive crossing
for a one. At the common height for \(s=1/2\) the retained
ranks are exactly
\([0,s-d]\cup[s,s+d]\), since the bit tests \(U<s\) at
either cut. Their mass is \(1/2+o(1)\), so this set differs
from the empirical top half in only \(o(N)\) positions.
The calibrated law now gives
\[
  C_N(1/2,1/2)=(1-w_N)\big(\tfrac12-d(1/2)\big)+w_N/4+o(1).
\]
Already before the first disagreement this leaves a finite
bias in a measurement based on the median.

\emph{At a physical cutoff.}
For \(\epsilon=(\log L)^{-\rho}\), \(\rho>0\), stop at the
shorter visible count \(N\) of Corollary~\ref{cor:watch}.
With either instrument \(n_\epsilon/N\to\rho\). Thus
\(4C_N(1/2,1/2)-1\to\min(\rho,1)\) for fixed cuts. With
unknown cuts the same limit follows from the upper tails by
\eqref{unlabelled}, taking \(s\downarrow0\) last.
The optimal disagreement fraction with \(b_N=o(N)\)
omissions tends to \((1-\rho)_+/2\) and the least fraction
to delete for agreement tends to \(\chi(1-\rho)_+\).

\emph{When independent records look identical.}
There is a trap in using long blocks to measure shared history.
If no block occurs twice on either side,
each list identifies the position of every block in the other,
whatever their relation.

Take the first \(N+r\) marks on each side. This gives \(N\)
overlapping blocks of \(r\) consecutive era lengths, starting
at marks \(1,\ldots,N\). Compute the entropy
\(-\sum p\log p\) of each list and of the paired list, using
the observed frequencies. The sum of the first two entropies
minus the third is the empirical mutual information \(I_{N,r}\).
With natural logarithms, put
\[
    a=\min(rh,\log N),\qquad
    b=\min(2rh,\log N).
\]
As \(N,r\to\infty\) and \(\epsilon\downarrow0\) jointly,
\[
   \frac{I_{N,r}}{a}
     =1-w_N\frac{b-a}{a}+o(1),\qquad
   \frac{b-a}{a}
     =\min\left\{1,\left(\frac{\log N}{rh}-1\right)_+\right\}.
\]
At equal expansion rates set \(w_N=0\); at each fixed positive
step in our set use \(w_N=1\). Thus for \(2rh\le\log N\)
the empirical information rate is the shared fraction in
nats per unit of the clock in \eqref{actualclock}. For \(rh\ge\log N\) even
independent records give \(I_{N,r}\sim\log N\), the largest
possible leading term.

For the sampling problem on finite alphabets see
\cite{OW,CGab,CM,Deb}. Here the counts are unbounded and
the two records separate within the sample. We first compute
the mean under the Gauss law for one record or two independent
records. In either case let \(p_i\) be the probability of the
block at start \(i\), \(v_i\) its observed multiplicity and
\(s_i=\log(N/v_i)\). The average of the \(s_i\) is the empirical
entropy. Compare \(s_i\) with
\(z_i=\min(-\log p_i,\log N)\). In every sample,
\[
    \sum_i(s_i-z_i)_+\le N\sum_i p_i/v_i\le N,
\]
since each distinct word contributes its probability once.

In the other direction,
\[
     \mathbb E e^{z_i-s_i}
        =\mathbb E\frac{v_i}{\max(1,Np_i)}\le 2r+C .
\]
Indeed at most \(2r-1\) starts overlap the chosen block.
At disjoint starts the chance of repeating a given word
of probability \(p\) at both starts is at most \(Cp^2\). Condition
on the prefix up to the later start and use the bounded
tail density in \eqref{cylinder}, in each coordinate.
Dividing by \(Np\) and summing proves the bound.
Hence \(\mathbb E(z_i-s_i)_+\le\log(1+2r+C)\).
By \eqref{meanlog} and the cylinder estimate, \(-(\log p_i)/r\)
converges in mean to \(h\) or \(2h\): the ergodic averages
are nonnegative, converge almost surely and already have the
limiting mean. Truncation at \(\log N\) can only reduce the
error. Thus the expected empirical entropies are \(a+o(r)\)
and \(b+o(r)\), uniformly in \(N\).

To pass to single histories, consider \(r\le N\).
The sum of the \(s_i\) is \(N\log N-\sum_w v_w\log v_w\),
with \(v_w\) the multiplicity of word \(w\). Replacing one
word changes this sum by at most \(1+\log N\): one count
increases and another decreases. One digit affects at most
\(r\) words. Divide the sum by \(2Nr(1+\log N)\) and apply
Sec.~\ref{sec:agreement} to \(2N\) letters at tolerance
\((1+\log N)^{-2}\). Outside an area
\(O(\exp[-cN/(1+\log N)^4])\) the entropy differs from its
mean by at most \(2r/(1+\log N)\).
Even summed over all \(r\le N\) and all sample sizes
\(u^2\le N<(u+1)^2\), this costs \(O(e^{-u})\).

Consequently the same estimates hold almost surely, with
errors \(o(a)\). Indeed it suffices to consider
\(r\le\lceil\log N\rceil\), where \(r=O(a)\). At the upper
endpoint both entropies are already \(\log N+o(\log N)\).
Increasing \(r\) at fixed starts refines the empirical
partition and its entropy never exceeds \(\log N\).
The same summation over \(u\ge B\log(j+2)\) as above
transfers these estimates to the two tails after \(j=n+3\)
lengths, where \(n\) is the number of common initial lengths.
Thus the tail estimates apply as soon as the number of
tail starts exceeds \(C\log^2(j+2)\).

Split the \(N\) starts after \(A=\min(j,N)\), leaving
\(M=N-A\). For each of the three entropies, label the words
by the part they come from. The labeled entropy equals the
weighted average of the two entropies plus the entropy of
the label. Forgetting the label costs between zero and this
last quantity, at most \(\log 2\).
In a part of size \(P\) one may replace \(\log P\) in the
caps by \(\log N\) at bounded cost, since
\((P/N)\log(N/P)\le1\). Empty parts contribute zero.
A tail too short for the estimates contributes at most
\(O(\log^3(N+2)/N)\). On the first part, for
\(r\le\lceil\log N\rceil\), the two words agree except
possibly at the last \(r+2\) starts. Replacing these words
costs \(O((1+\log N)^2/N)\) after weighting.
Both marginal entropies are therefore \(a+o(a)\), and the
paired entropy is \((Aa+Mb)/N+o(a)\). Longer blocks follow
again by refinement. Since \(j\sim n_\epsilon\), we have
\(M/N=w_N+o(1)\), proving the formula.

At either physical cutoff, with \(N+r\) the shorter mark
count, replace \(w_N\) by \(1-\min(\rho,1)\). Indeed
\(w_{N+r}\) has this limit, and the coefficient of \(w_N\)
vanishes unless \(r<\log N/h\), when changing the sample
size in the weight costs at most \(r/N\). The last length used
ends at mark \(N+r\). Neither record is needed at or after
its stopping time.

\emph{Wrong counts.}
The full curve survives any \(o(N/\log N)\) substitutions
of era lengths per side. The positions and the new counts
may depend on both records. This order is sharp.

Indeed \(c\) substitutions on each side touch at most \(cr\)
windows per side and \(2cr\) paired windows. For
\(r\le\lceil\log N\rceil\) we have \(r\le 2a\) for large \(N\).
By the single word estimate above the change in \(I_{N,r}/a\)
is at most \(8c(1+\log N)/N\). For longer blocks the upper
bound is one and the lower bound follows at
\(\lceil\log N\rceil\) by data processing. To see this
directly, forgetting the last letter on one side decreases
the mutual information by the mean relative entropy between
the laws of the other word given the full and the shortened
word. This is nonnegative by \(\log u\le u-1\).
All laws here are empirical.

Conversely, replace up to \(c\) counts on each side,
at positions \(r,2r,\ldots,cr\) through \(N+r-1\), by
distinct counts larger than any observed. Every window starting at
\(i\le\min(cr,N)\) now identifies \(i\) on its own: the
new symbol gives its position in the record, and its offset
in the word gives the start. Both sides therefore determine
the same label, equal to \(i\) there and zero elsewhere.
Its entropy gives
\[
  I_{N,r}\ge\min(cr/N,1)\log N.
\]
Thus when \(2rh\le\log N\), even for a fixed positive step,
the normalized estimate can be made at least
\(\min\{c\log N/(Nh),2\}\) instead of tending to zero.

\subsection{What an infinite bit record misses}\label{sec:exceptions}

The number of passages between marks distinguishes expansions
that give exactly the same bit at every mark. Keep the initial
spatial metric and the two arcs fixed. We can choose a compact
set \(\Lambda\) of log expansions of positive length with the
following properties.

For \emph{every} two distinct \(l,l'\in\Lambda\), the lists
of era lengths differ. If the first \(n\) lengths
agree and the next differs, then
\[
  m=\log\frac{1}{|l-l'|}=2\log Q_n+O(\log(n+2)),\qquad
  n\sim m/h .
\]
Here \(Q_n\) uses only the common lengths. The estimate is
uniform as the two rates approach each other. On both worldlines
\(\log\log(\tau_0/\Delta\tau)=m+O(\log m)\) at \emph{both}
ends of the first unequal length, uniformly for bounded initial
boost. The bits agree for at least \(n-O(\log(n+2))\) positions.

For almost every \(l\in\Lambda\), take \(l'=l+\epsilon\)
in the same set. For Lebesgue almost every partner \(l'\) the
limiting joint frequencies are products. The following exceptions occur on the same curve
of initial data.
\begin{itemize}
\item For each \(r\ge0\) there are arbitrarily small positive
steps changing a single era length by one passage. Exactly
\(r\) consecutive bits differ, ending at the start of that era
if \(r>0\). The affected era can be arbitrarily late.
\item A continuum of positive steps in every neighborhood of
zero preserve all bits while changing infinitely many lengths,
each by one passage. Given any integer budget \(b(N)\ge0\)
tending to infinity, the steps can be chosen to change at most
\(b(N)\) of the first \(N\) lengths for every \(N\).
\item On a dense \(G_\delta\) set of \(l'\) in \(\Lambda\), the
fraction of unequal bits has every number in
\([0,1-2\Pr(11)]\) as a subsequential limit. The upper endpoint
is \(0.6268\ldots\). Each observer separately still has the
usual limiting frequencies.
\end{itemize}

\emph{Uniform resolution.}
Use the section in Sec.~\ref{sec:precision}. For each rate
\(l=\log n\) on it, fix the entire tidal histories in the two arcs
of the corresponding radial solution. Any history on the first arc at
\(l\) and any on the second at \(l'\) occur together in one vacuum solution.
Indeed, put \(l,l'\) on the two plateaus of Sec.~\ref{sec:motion}.
The initial expansions are \(e^l/\LL,e^{l'}/\LL\). The entire
region causally accessible from each arc towards zero area lies
in its own copy of the radial geometry. With the same launch and triad in
that copy, even the matrices \(W\) agree at every proper time,
measured from the common slice.

Take a positive compact subset
on one piece of the moving block estimate of
Corollary~\ref{cor:watch}, and then the support of length measure
on this subset. We may do this within the full measure set of
bases in Sec.~\ref{sec:precision}. Every nonempty relatively open part of
\(\Lambda\) has positive length. For the phase \(x=x(l)\) at
the first bit, \(l\mapsto x\) is bi-Lipschitz. At mark \(i+1\)
the bit and the length up to the next mark are
\[
    B_i=\ind_{\{G^ix<\sqrt2-1\}},\qquad
    d_i=D_{i+1}=\lfloor 1/G^ix\rfloor,\qquad i\ge0.
\]
These finite tests are locally constant on \(\Lambda\).

Put \(y=x(l')\). Infinite equality of lengths would give
\(x=y\) by shrinking cylinders. At the first different length
the precision bound of Corollary~\ref{cor:watch} and the
common cylinder give
\[
    Q_n^{-2}(n+2)^{-K}<|x-y|\le |C_n(x)|\le Q_n^{-2}.
\]
This proves the estimate for \(m\), and \(2\log Q_n/n\to h\)
uniformly. Use \eqref{watch} and the increment bound there
for the two endpoints. If a bit differs at \(i\le n\), the
same lower bound holds with \(i\) in place of \(n\).
Since \(Q_n/Q_i\ge 2^{\lfloor(n-i)/2\rfloor}\), this costs
at most \(O(\log(n+2))\) positions.

\emph{When to trust the forecast.}
The observers need not know \(\epsilon\) to decide when to
report. For usual steps take both first differences of
Theorem~\ref{thm:forecast}. For arbitrary nearby pairs on
\(\Lambda\), request only the first different length. The
uniform bound on \(2\log Q_n\) just proved replaces the bound
at \(\max(g,n)\). Thus even for identical infinite bit strings
one round at \(a=\lceil J\log m\rceil\) with \(b=m\) suffices
if the amplitude is known.

Without this information fix \(0<\beta<h\) and a sufficiently
late starting round. At each mark \(a+1\) take a sample on
each side under \eqref{launchnoise}. The observers, frames
and times within the sampling intervals can change at every
round. Round \(q(N)-1\) within \(R_a/4\), where
\[
                 R_a=\exp(-e^{\beta a}).
\]
Use the endpoint test of Sec.~\ref{sec:budget} with
radius \(R_a\). Report a requested index as soon as its
first difference is certified. The true phases are within
\(R_a/2\) of the centers by the matrix estimate with
\(\beta<r<h\).

For a fixed large \(K\) put
\[
     A_*=\left\lceil \frac{\log(m+K\log m)}{\beta}\right\rceil .
\]
For all small enough steps, the first successful round \(a\)
is either \(A_*-1\) or \(A_*\). All trials up to \(A_*\) precede
the discrepancy. At \(A_*\) the error intervals fit inside
the precision bound for all entries through the discrepancy
since \(e^{\beta A_*}\ge m+K\log m\).
Conversely a successful test requires disjoint intervals.
By the phase separation formula in Sec.~\ref{sec:precision},
\[
     R_a<|G^a x-G^a y|\asymp |p-p'|\asymp e^{t_a-m}.
\]
Hence \(e^{\beta a}>m-K\log m\), enlarging \(K\) if needed,
since \(t_a=O(\log m)\) throughout these trials. The two
logarithmic bounds on \(a\) before rounding differ by \(o(1)\).
The same reports even recover the size of the initial change:
\(m=2\log Q_a-\log|p-p'|+O(1)\).

For the usual steps, the earlier discrepancy is always
predicted first or in a tie. Each trial certifies \emph{both}
entries at every position it reaches. A trial reaching the
later discrepancy thus resolves the earlier one. The
two predictions come at most one round apart, and the last
pair of readings alone gives both exact indices.

\emph{A single change.}
Since \(1/(\sqrt2-1)=2+(\sqrt2-1)\), an era length of one
gives bit zero, three or more give one, and two reverses the
next bit. Thus changing only \(d_j\) either leaves every bit
alone or flips \(B_j\) and the whole run of twos immediately
preceding it. For \(r>0\), compare the words
\[
        3\,2^{r-1}\,2\,3\qquad\text{and}\qquad 3\,2^{r-1}\,3\,3 ,
\]
where the power denotes repetition. For \(r=0\), change a three
to a four. Use identical digits elsewhere.

Why do these exact substitutions occur on the chosen section?
Write \(F_w\) for the inverse branch with digit word \(w\).
For any two prescribed words \(p,q\) of the same length and
any positive measurable subset of phases, one can find
\[
              F_w F_p z,\qquad F_w F_q z
\]
in that subset, with the same prefix \(w\) and the same tail
\(z\). Indeed take a cylinder of relative density sufficiently
near one. On pulling the missing set back by \(F_w\), its
length is at most twice the missing fraction by
\eqref{cylinder}. Pulling back once more by either fixed
branch costs only a fixed factor. The two allowed sets of
tails therefore intersect.

Fix \(p\ne q\). Almost every \(l\) has a partner of this form
strictly to its right in \(\Lambda\), allowing the two words
to trade places. Otherwise apply the preceding argument to the
image of the set without such a partner and take the smaller
log expansion. This set is measurable: for each prefix and
order the partner map is continuous on its domain, a Borel set
obtained by testing membership in \(x(\Lambda)\).
Apply this simultaneously to all word pairs, including
arbitrarily long common extensions on the left. This puts the
change arbitrarily late and makes the positive step arbitrarily
small. We can require the same property at every partner whose
digits eventually coincide with those of \(x\): saturation of a
null set by changes of finite prefixes is null, by countably
many smooth branch substitutions and the bi-Lipschitz bounds.

\emph{Infinitely many changes.}
Start at such an \(l\). Keep \(l'\ge l\) in \(\Lambda\)
with identical bits, only finitely many lengths changed by
one, and the prescribed bounds \(b(N)\). Include \(l\) itself.
This set has no isolated points: at any member, make one
further silent change to its right, so late that all subsequent
budgets allow it. Intersect with \(l'<l+\delta/2\), then take
the closure. The result is nonempty and perfect, and all finite
tests still hold. It contains a copy of the binary sequence
space by successive disjoint splittings. Only countably many
rates have eventually identical digits. Even after removing
these, a copy remains: in the binary parametrization one can
use the odd positions to exclude the listed points one by one.
All remaining steps lie in \((0,\delta)\).

\emph{How small a step can change one count?}
Measure a step in units of the cylinder set by the first
\(n\) common lengths. The natural scale \(Q_n^{-2}\) can be
beaten by an unbounded factor. Prescribe any sequence
\(0<r_n\le1\). For almost every \(l\in\Lambda\) the following
test is exact.
\begin{itemize}
\item If \(\sum r_n<\infty\), then for each \(C>0\) and all
sufficiently large \(n\),
\[
        |l'-l|Q_n^2>C r_n^2
\]
for every \(l'\in\Lambda\) with these common lengths and
a difference in \(B_n\) or \(d_n\).
\item If \(\sum r_n=\infty\), then for each \(C>0\) there are
arbitrarily large \(n\) and \(l'=l+\epsilon\in\Lambda\) with
\[
        0<\epsilon Q_n^2<C r_n^2 .
\]
The records differ only by one passage in era \(n+1\).
Both lengths there exceed \(1/(C r_n)\).
\end{itemize}

The first assertion is the cut estimate in
Sec.~\ref{sec:precision}. For the converse fix \(D\ge3\).
Almost surely \(d_n>D/r_n\) infinitely often. Indeed, in
every cylinder of depth \(n\) a fraction at least
\(r_n/[2(D+1)]\) satisfies this inequality, by
\eqref{cylinder}. Multiplying the bounds on the surviving
fractions from any fixed index gives zero.

Take a density point \(x\) of any positive measurable phase
set with this property. At such a hit write \(w\) for the
prefix and \(d=d_n\). The adjacent cylinders for \(wd\)
and \(w(d+1)\) together have length comparable to
\(|C_n(x)|/d^2\), as does each separately. Their union
contains \(x\) and shrinks to it. Thus the missing fraction
in each tends to zero, even though \(d\) may grow arbitrarily
fast. Pull both back to the unit interval. By the same
distortion bound they admit a common tail. The two phases
so obtained differ by at most \(Q_n^{-2}/d^2\), since the
two last inverse branches at \(u\) differ by
\(1/[(d+u)(d+1+u)]\). The bits coincide.

As for a single change, apply this to the set lacking a
partner on the right after any given index. The prefix,
the order and \(d\) again range over countable sets.
Taking \(D\) through the integers and using the bi-Lipschitz
bounds proves the claim.

For example, write \(s=n+4\). Over positive steps in
\(\Lambda\) with first unequal length at \(n+1\),
\[
    \limsup_{n\to\infty}
    \frac{m-2\log Q_n-2\log s}{\log\log s}=2
\]
for almost every base, even restricting to the single changes
with identical bits. Indeed take \(r_n=1/[s(\log s)^{p/2}]\)
for rational \(p>2\) and for \(p=2\). At equality the excess
over \(2\log s+2\log\log s\) in \(m-2\log Q_n\) is unbounded.

\emph{Oscillating comparisons.}
For a positive Borel set \(A\) of phases, almost every \(x\)
shares its tail with some point of \(A\), at equal depth.
Indeed \(G^j A\) has Gauss measure at least \(\gamma(A)\)
by invariance. In every cylinder of depth \(j\), a fraction
at least \(\gamma(A)/4\) therefore has its \(j\)th iterate in
\(G^j A\). The union over \(j\) has full measure by the
density theorem.

Take \(A\) from the images of the nonempty sets of a
countable relative basis of \(\Lambda\). For almost every base, partners with the
same tail are dense, as are partners with the tail of
\(G^k x\) for each fixed \(k\). For \(k=0,1\) the respective
limiting disagreement fractions are zero and the frequency
of changes \(1-2\Pr(11)\). For either value, being within
\(1/j\) of it at some length \(N\ge j\) is an open dense
condition on \(l'\). Intersect over both values and all
\(j\ge1\) and use Baire's theorem. Successive fractions differ
by at most \(1/(N+1)\), giving the intervening limits.
The topology here is relative to the very set on which
Lebesgue almost every comparison gives \(1/2\).

\subsection{A burst of opposite bits}\label{sec:streak}

The first unequal bit can start a long string of opposite bits while the observers still count
exactly the same number of passages between bits. Both see
the alternating sequence, one starting with zero and the
other with one. The count in every intervening era is two.

Keep the notation of Sec.~\ref{sec:exceptions}, take
\(l'=l+\epsilon\) with \(\epsilon>0\), and put
\[
 t_i=2\log Q_i(x),\quad
 a=\min\{i:\epsilon Q_i(x)^2\ge1\},\qquad
 \lambda=2\log(1+\sqrt2).
\]
Write \(g\) for the number of bits in common before the first
disagreement, \(n\) for the corresponding number of lengths.
For every pair,
\[
          1\le a-n\le5.
\]
If \(g\le n\), the bits are opposite from \(g\) through \(n\)
and \(m-t_g=\lambda(n-g)+O(1)\).
For almost every base, the longest delay in seeing the
difference in counts satisfies
\begin{equation}\label{burst}
  \limsup_{\epsilon\downarrow0}
   \frac{\lambda(n-g)-\log m}{\log\log m}=1,
       \qquad m=\log(1/\epsilon).
\end{equation}
Take only partners in \(\Lambda\) with a bit disagreement.
The same limit holds with \(a\) or the \(7/20\) stopping
count of Sec.~\ref{sec:precision} in place of \(n\), or with
\(m-t_g\) for \(\lambda(n-g)\). In each case the excess
over \(\log m+\log\log m\) is simultaneously unbounded even
within \emph{any} set of steps of right density one.
Thus the condition \(w/\log m\to\infty\) in Sec.~\ref{sec:realign}
cannot be reduced to \(w=\lceil(\log m)/\lambda\rceil\):
the fraction of unequal bits can still be one.

\emph{Locating the first unequal length.}
The bound at \(n\) in Sec.~\ref{sec:precision} gives \(n<a\).
At \(j=n+3\) use \(|C_j|\le 4\epsilon\) and
\(Q_{j+2}^2\ge(Q_j+W_j)^2\ge4/|C_j|\) to obtain \(a\le n+5\).
As long as lengths
agree, opposite bits require a two and force opposite bits
at the next mark, by the rule in Sec.~\ref{sec:exceptions}.
Each two multiplies \(Q_i+\alpha Q_{i-1}\) by \(1+\sqrt2\),
where \(\alpha=\sqrt2-1\). At \(n\), if the bits still
differ, the tails straddle \(\alpha\) and one is outside
\((1/3,1/2)\). Thus \(\epsilon Q_n^2\asymp1\), giving the
claimed clock difference.

\emph{Which counts carry the information?}
The accessible direction for \(y\) is \(\sigma\), by the
logarithmic bound of Sec.~\ref{sec:precision}. In fact at a
right density point \(l\) of \(\Lambda\), all but \(o(r)\)
of the interval from \(x\) to \(x+\sigma r\) is accessible,
even restricting steps to any set of right density one.
Extend the phase map across the gaps by linear interpolation.
It reaches beyond the target interval at some admissible step
in \((r,2r)\). By continuity it covers the interval, and
the image of the excluded steps has length \(o(r)\) by
the Lipschitz bound.

We can prescribe several alternatives with a common
future. Fix a finite list of digit words \(p\). At depth \(n\),
keep the first \(n\) digits of \(x\), insert \(p\), and follow
it by the tail \(z\in(0,1)\). Put
\(u=G^nx\), \(v=F_p z\) and \(D(t)=Q_n+Q_{n-1}t\), with the
inverse branches of Sec.~\ref{sec:exceptions}. Then
\[
     y-x=\frac{(-1)^n(v-u)}{D(u)D(v)} .
\]
For all but \(o(1)\) in length of \(z\), every alternative
with \((-1)^n\sigma(v-u)>0\) is realized by an admissible
step, as \(n\to\infty\). Indeed, take \(r=|C_n(x)|\) in
the preceding argument. Pulling the missing set back through
the common prefix costs at most \(2/r\) by \eqref{cylinder},
and through any of the fixed words only a constant.
In particular we may demand the same \(z\) for all the
alternatives.

Both ends of \(1\le a-n\le5\) occur on sets of \(n\) of
positive lower density. For the lower end take digit eight
at \(n\) and replace it by one. Then
\(v-u>3/8\), \(Q_{n+1}\ge8Q_n\), and
\(\epsilon Q_{n+1}^2\ge1\).
For the upper end take the block \((1,1,1,1,100)\) and
replace it by \((2,100)\). Now
\[
  .600\le u\le .601,\qquad .496\le v\le .500,\qquad
  Q_{n+4}=5Q_n+3Q_{n-1}\le\min(5D(u),11D(v)/2).
\]
Thus \(|x-y|Q_{n+4}^2\le .105\cdot5\cdot11/2<93/32\),
whereas \(|x-y|\ge3(1-\eta_A)\epsilon\).
In each example require two consecutive copies of the
original block. This has positive frequency and the two
starts give opposite signs, since the block length is odd.
At least half this frequency survives: any chosen start can
come from at most two occurrences.

The two further counts in Sec.~\ref{sec:precision} are
also necessary. In fact, with just the \emph{second} of
these missing from the perturbed record, no finite factor
of accuracy for \(\epsilon\) is guaranteed, even given
\emph{all} the bits and every other count, past and future.
For \(M>1\) take an integer \(B>3200M\). Use the same
parity choice and prescribe at \(n\)
\[
      (4,B,4)\quad\longrightarrow\quad
      (3,1,B)\quad\hbox{or}\quad(3,1,3).
\]
Since \(F_{(3,1)}(t)=1/4+t/(16+12t)\), the first
alternative crosses \(1/4\) from within \(1/B\) on the
left to within \(1/B\) on the right. The second goes
more than \(1/100\) to the right. The two steps therefore
differ by a factor greater than \(M\), using
\(Q_n\le D\le2Q_n\) and \(3\epsilon/2\le|x-y|\le6\epsilon\).
Both alternatives first change the length at \(n\) and
the bit at \(n+1\). They give the very same bit sequence:
the common future starts at \(n+3\) and both blocks read
\(1,0,1\). Only the count at \(n+2\) tells them apart.

\emph{Why one observer needs three places.}
No rule using \(\epsilon\) and local counts can stop with
the first unequal count among the last two for all base
rates. Even the entire local bit sequence and any fixed
lookahead of \(k\) counts do not suffice. We give two
experiments with the same \(\epsilon\), the same local bits
and only one extra passage arbitrarily far ahead. The
first unequal counts are numbers \(n+1\) and \(n+3\).
Any rule guaranteeing three places must therefore stop
at \(n+3\) in both.

At a right density point \(l\) take pairs
\((l+h_s,l+h_s+\epsilon)\), \(s=1,2\), with all four offsets
and \(\epsilon\) in any prescribed set of admissible steps
of right density one. Choose \(n\) with \(G^nx>1/2\) and
\((-1)^n\sigma=-1\). For the first observers insert
\[
    p\,3\,3\qquad\hbox{and}\qquad p\,4\,3,\qquad
    p=(3,1,3,\ldots,3)
\]
with \(j>k+2\) the even length of \(p\).
Both tails at \(n\) exceed \(0.26\). Before applying
\(F_p\) their difference exceeds \(1/20\), uniformly in
the common future. Hence for \(r=|C_n(x)|\),
\(d=h_2-h_1\asymp_j r\) by \eqref{cylinder}. Fix \(j\)
large enough that \(d<r/30000\). At \(n+j\) the counts
differ by one, but the bit is one in both cases,
fixing all earlier bits.

To straddle the boundary between three and four,
include the alternative \((4,B,4)\) with \(B\) fixed
sufficiently large after \(j\). Its step \(h_2<t\le r\)
moves the phase past the pullback of \(1/4\) by less
than \(d/2\). Choose
\[
       t-h_2<\epsilon<t-h_2+d/2
\]
with \(\epsilon,h_1+\epsilon,h_2+\epsilon\) admissible. Each
restriction costs only \(o(r)\) from this interval. Now
\(h_1+\epsilon\) falls between \(t-d\) and \(t-d/2\), and
\(h_2+\epsilon\) between \(t\) and \(t+d/2\). The phase moves
by between \(3/2\) and \(6\) times as much. Thus the phases
straddle the boundary within \(7d\), in the common cylinder
with tails within \(14d/r<0.001\)
of \(1/4\), by \eqref{cylinder}. Just above \(1/4\) the
digits start with \(3,1\) and then at least four. Just
below it they start with four. This gives the two asserted
split positions, while the local counts still agree through
number \(n+3+k\). Such \(n\) have positive lower density by
the same parity argument applied to two consecutive ones.

\emph{The same two readings at the same known amplitude.}
Suppose we replace \(\Gamma_0^2\) in \eqref{launchnoise}
by any of the smaller weights just considered. Even bounded
error in dating either split is then impossible uniformly over
base rates from the amplitude, the sample number and the two
scalar reports. There are two \emph{fixed}, arbitrarily close
base rates with the same initial spatial geometry for which
both split indices can differ by arbitrarily many places at
the same arbitrarily small positive step. The step can lie in
any further set of right density one. At any prescribed bit
number, either experiment can reproduce both exact scalar
readings of the other.

Indeed take two rates on the section of Sec.~\ref{sec:precision}
with phases \(x,y\) obeying the product block law, each
admitting a set of usual steps of right density one. We can
take the second rate at any usual step from the first after
discarding the null set of bad bases. Intersect the two step
sets with the further restriction. Given an integer \(k\ge0\)
put \(b=k+4\) and \(r=2b+1\). Arbitrarily late we see paired
runs of \(r\) ones in the \emph{lengths}, except that in \(x\)
the middle digit is a fixed integer exceeding \(16\cdot2^r\).
At the start of the runs or just after the large digit,
interchanging \(x,y\) if needed, we have a depth \(i\) with
\[
                      4Q_{i+b}(y)\le Q_i(x)
\]
and \(b\) ones ahead on each side. In fact if the inequality
with \(x,y\) interchanged fails at the start, the large
digit forces it in the displayed order, since a one at
most doubles a denominator.

At one of \(j=i,i+1\) the accessible direction of \(G^jx\)
is decreasing. Replace its next digit one by three by the
preceding density argument. This changes both tests at
\(j\), and the common \(j\)-cylinder gives
\(\epsilon Q_j(x)^2\le1\). At the other base the very same
step satisfies \(\epsilon Q_{i+b}(y)^2\le1/16\).
The phase there moves by at most \(6\epsilon\), less than
\(3|C_{i+b}(y)|/2\). The two extra digits of protection in
Sec.~\ref{sec:precision} preserve the first \(i+k+2\) digits.
Their last digit is one, so all the corresponding bits agree:
a bit difference would force twos to the end. Both first
differences are therefore more than \(k\) places later in
this experiment.

Finally apply Proposition~\ref{prop:boostcost} independently
on the two arcs to report the two exact indices of the other
experiment. This also reproduces both \(q-1\) values by
\eqref{normalize}, even before rounding. The budgets can
be arbitrarily small at the chosen mark. Thus an algorithm given just the four stated inputs
must err by more than \(k/2\) in one experiment for each
requested index.

\emph{How long can the opposite bits persist?}
Prescribe any sequence \(0<r_i\le1\), and set
\[
      H_i=\{m-t_i,\ \lambda(n-i),\ \lambda(a-i)\}.
\]
For almost every base and every real \(B\) the following hold.
If \(\sum r_i<\infty\), then eventually, for every step with
a disagreement at \(i\),
\(\max H_i<-\log r_i+B\).
If the sum diverges, every set of steps of right density one
contains arbitrarily small steps with arbitrarily large
\(g=i\le n\) and \(\min H_i>-\log r_i+B\).

For convergence, almost surely \(G^ix\) eventually stays
farther than \(C r_i\) from \(0,\alpha,1\) for every \(C\),
by Borel--Cantelli. The inverse derivative then forces
\(\epsilon Q_i^2/r_i\to\infty\) at a disagreement,
uniformly in the partner. This bounds the other two entries
by the clock estimate if \(i\le n\); otherwise they are
bounded above.

For divergence fix a large integer \(M\). For both signs almost surely there are
infinitely many \(i\ge1\) with
\[
    0<(-1)^i\sigma\big(G^{i-1}x-1/(3+\alpha)\big)<r_i/M^2 .
\]
Indeed the interval estimate of Sec.~\ref{sec:agreement}
bounds the variance of the number of hits by a constant
times its diverging mean. Apply Chebyshev along a subsequence
on which the means exceed successive squares. Thus \(d_{i-1}=3\)
and \(G^ix\) is within \(16r_i/M^2\) of \(\alpha\) on the
side from which it moves towards \(\alpha\). Take
\[
                  r_i/(2M)<\epsilon Q_i^2<r_i/M .
\]
At every sufficiently late hit this interval meets the given
set of steps with \(l+\epsilon\in\Lambda\), by density at
zero and at \(l\). Since \(G^ix\) stays away from 0 and 1,
\eqref{cylinder} keeps \(y\) in the same cylinder of depth
\(i\) for large \(M\). Hence \(G^iy-G^ix\) has sign
\((-1)^i\sigma\) and magnitude comparable to \(r_i/M\).
The tails therefore straddle \(\alpha\). The preceding three
ensures agreement at every earlier bit. Now \(m-t_i>-\log r_i+\log M\), and the two
other entries differ from it by bounded amounts. Let \(M\)
increase.

Finally take \(s=i+4\) and \(r_i=1/[s(\log s)^p]\).
For rational \(p>1\) we may replace \(s\) in the upper bound
by \(m\): if \(s>m\), then \(t_i\sim hi\), \(h>1\), already
puts all entries below a constant. For \(p=1\) on the
steps just constructed we have \(m=O(s)\) by the upper
bound with \(p=2\) in terms of \(s\). This costs only an
additive constant and proves \eqref{burst}.

\emph{Reversing a comparison with one omission.}
Start counting at the first unequal bit. Let \(D\) be the
fraction of disagreements in the next \(w\) pairs, including
this first pair, and \(D^*\) the smallest fraction after
omitting at most one bit on each side. Prescribe \emph{any}
minimum width \(b=b(\epsilon)\to\infty\).
For almost every base there is a set of positive steps of
right density one on which, uniformly for \(w\ge b\),
\begin{equation}\label{slip}
  D=\frac{1+v}{2}+o(1),\qquad D^*=\frac{1-v}{2}+o(1),
  \qquad v=\min\left(1,\frac{(n-g)_+}{w}\right).
\end{equation}
The set may depend on \(b\). The whole interval between
these values is attainable to vanishing error. Even allowing
\(o(w)\) omissions on each side does not enlarge the limiting
range. Starting instead at the first unequal \emph{length},
or at mark \(a+1\), collapses the interval to \(1/2\).
There is an exact finite version. Given any fixed real \(B\),
set \(w=\lceil(\log m+\log\log m+B)/\lambda\rceil\).
By \eqref{burst}, in every set of steps of right density one
there are arbitrarily small usual steps with \(n-g\ge w\).
From the first unequal bit all \(w+1\) pairs are opposite
and all \(w\) intervening counts are two. Drop the first bit
of either run and the last of the other. The remaining \(w\)
pairs in this window agree exactly. Over the infinite record
the disagreement frequency is \(1/2\) after any two fixed
shifts, by the product law.

To see why the choice of origin matters, freeze the first
record. Compare two strings of length \(L\) with \(d\)
omissions per side. The number \(Z\) of differing pairs,
divided by \(L\), has mean \((L-d)/(2L)\) for any fixed
matching, and changing one letter costs at most \(1/L\).
Thus for each \(\delta>0\), except on a set of second
tails of length \(O_\delta(e^{-c_\delta L})\),
\[
             |Z-(L-d)/2|\le\delta L+C_\delta d
\]
simultaneously for every matching. Indeed sum over the
choices with \(d\le\eta L\) for sufficiently small \(\eta\)
as in Sec.~\ref{sec:agreement}, and take \(C_\delta\ge1/\eta\)
for the rest.

Apply this at the stopping depth \(j=n+3\). Take the least
value \(b_n\) of the integer minimum width over
\(0<\epsilon\le C Q_n^{-2}\), rounding up if needed.
It tends to infinity. For \(L\ge\delta b_n\) the exceptional
lengths sum to \(o(1)\); for smaller \(L\) add \(\delta b_n\)
to the error. Let \(\delta\) decrease slowly, retaining all
earlier tests as in Sec.~\ref{sec:realign}, and use the disjoint
cylinders. Returning to \(n\) or \(a\) costs only a bounded number of positions. In particular
\((g-n)_+=o(b)\), since all bits before \(g\) match.
We can therefore start at \(\max(g,n)\), still with error
\(o(w)\) for \(L\le w\), \(d=o(w)\).

The first \(vw\) pairs from \(g\) are opposite. In any
matching, after discarding that many pairs only the
controlled tail remains. Thus no fraction outside the stated
interval is possible up to \(o(1)\), and the original pairing
attains the upper endpoint. To reduce the number of
disagreements by any \(q=1,\ldots,vw\), drop the first bit on
one side and the \(q\)-th on the other. The remaining
\(q-1\) pairs in that stretch agree by alternation, and all
later comparisons are untouched. This proves \eqref{slip}.

\emph{Holding the first disagreement fixed.}
Even if we specify the exact mark at which the two records
first part, the subsequent comparisons can look very
different. Put \(s=g+4\). For any real \(B\), within any
set of steps of right density one, there are arbitrarily
large \(g\) for which \emph{every integer}
\[
       0\le p\le\frac{\log s+\log\log s+B}{\lambda}
\]
occurs as \(n-g\). All these steps can be taken arbitrarily
small. At \(g+p\) the original two becomes a one or a three.

Indeed start with a step for which
\(\lambda(n-g)>\log s+\log\log s+B\), as obtained above.
For \(j=g+p<n\), both \(j\)th tails have digit two and
lie on opposite sides of \(\alpha\). Keeping the first
\(j\) lengths, move the second tail farther in the same
direction, toward \(3/5\) if above \(\alpha\), \(3/10\)
if below. Pull this target back to the initial phase.
It lies on the accessible side of \(x\), within
\(r=|C_j(x)|\). A phase error less than \(r/200\) still
hits the same cylinder and costs less than \(1/100\)
in the tail, by \eqref{cylinder}. Thus the new digit is
one or three and the bit is unchanged from the second
record. The common earlier digits propagate that bit
backwards unchanged, keeping \(g\) fixed.

Consequently all the curves in \eqref{slip} on the scale
\(w\asymp\log g\) are given by
\[
        v_\theta(w)=\min\left(1,\frac{\theta\log s}{\lambda w}\right),
          \qquad 0\le\theta\le1 .
\]
More precisely the replacement \(v\mapsto v_\theta\) can
be made to vanishing error with one \(\theta\) per step,
simultaneously for all \(w\ge b(g)\), for any prescribed
\(b(g)\to\infty\) on a corresponding set of right density
one. Indeed \(g\to\infty\) whenever finite, so this minimum
width is allowed in \eqref{slip}. Clip
\(\lambda(n-g)_+/\log s\) at one. The upper bound with
exponent two above costs \(o(1)\), uniformly in \(w\).
Conversely at the common values of \(g\) just found, take
\(p=\lfloor\theta(\log s)/\lambda\rfloor\). This costs at
most \(1/w\) for every \(\theta\), even after any further
restriction to a set of right density one.

\emph{Choosing the steps first.}
The dependence on the minimum width in \eqref{slip} is
essential. Fix any set of steps of right density one.
There is a width \(b(\epsilon)\) increasing to infinity as
\(\epsilon\downarrow0\) for which, even at \(g=n\), the
disagreement fraction at \(w=b(\epsilon)\) has \emph{every}
limit point in \([0,1]\). We may keep \(b\) eventually
below any prescribed function tending to infinity.

In fact fix \(k\ge1\). At every sufficiently late occurrence
of three consecutive fours in the first list of lengths, one
of the last two positions can serve as \(n\) for \emph{all}
\(2^k\) possible strings of the next \(k\) bits of the second
observer, starting at \(n\). Choose the position with
\((-1)^n\sigma=1\). Specify digit one for a zero, three for a
one. The interior of each of these finitely many cylinders
lies to the right of \(G^nx<1/4\). Pull an interior point
back by the first \(n\) digits. By \eqref{cylinder}, an error
less than a fixed positive fraction of \(|C_n(x)|\) suffices,
so the accessibility argument applies. The preceding four
fixes the preceding bit to one on both sides, hence all
earlier bits agree. More generally a triple of \(A+1\)'s
allows every word of lengths in \(\{1,\ldots,A\}\) for \(A\ge3\).

Such triples have positive limiting frequency. Use \(k+3\)
consecutive fours instead, also of positive frequency, to
make the first observer's \(k\) bits all ones. At the same
\(n\), a second string of \(j\) zeros followed by \(k-j\)
ones gives \(g=n\) and fraction \(j/k\), \(1\le j\le k\).
For successive \(k\) choose all the steps for that \(k\) in
one interval \((r_{k+1},r_k)\): choose them below \(r_k\),
then take \(r_{k+1}\) below their minimum and below \(r_k/2\).
Take each \(r_k\) small enough that the prescribed bound
is at least \(k\) below it. Set \(b=k\) on
\([r_{k+1},r_k)\).

\subsection{The two polar geodesics}\label{sec:poles}

At a pole the magnetic tide vanishes identically, while
arbitrarily nearby normals see infinitely many magnetic pulses.
The spatial profile of the tides explains how the two records
fit together.

\emph{A transition on one slice.}
Take the outgoing window \(s=\sigma_j a_j\) of
Section~\ref{sec:passage}. On any nontrivial radial solution,
consider a subsequence with \(1/r_j\to q\in(1,\infty)\).
Measure the angle \(\vartheta\) from the pole with
\(\cos\theta=\sigma_j\) along either semicircle.
Set \(u=e^{a_j}\tan(\vartheta/2)\). Then
\[
 \sigma_j h=\frac{u^2-1}{u^2+1},\qquad
 |\zeta|=\frac{2u}{u^2+1},\qquad
 Y^{-1}=e^{-a_j}\frac{1+u^2}{1+e^{-2a_j}u^2}.
\]
Thus the phase \(\tau=\sigma_j(h+i\zeta)\) in
\eqref{pairspectrum} runs around the same semicircle as in a
temporal passage. In fact, putting \(F=1-m\tau\), \(D=1-m^2\)
in that equation gives
\[
   S=\frac{27 F^2(F^2-D)^2}{(3F^2+D)^3}+O(e^{-3a_j}).
\]
Indeed the leading traces of \(\mathsf T^2,\mathsf T^3\) are
\(2\tau^2(3F^2+D)\) and \(6\tau^3F(F^2-D)\). The first stays
away from zero uniformly in angle since \(m\to 2q/(1+q^2)<1\)
and \(\operatorname{Re} F\ge1-m\). The pole has the incoming
value \(\sk(q)\), while every fixed nonzero angle has the
outgoing value \(\sk(q-1)\) in the limit. For \(5/2<q<3\)
these limits differ by more than \(0.14\).

For fixed \(0\le u_1<u_2<\infty\), the fraction of the entire
quotient length occupied by this interval on one side is
\[
        \frac{e^{-2a_j}}2\left(
           \int_{u_1}^{u_2}\sqrt{1+u^2}\,\dd u+o(1)\right).
\]
Indeed \(b\) is proportional to \(Y^{-1/2}\). Writing
\(\epsilon=e^{-a_j}\), we have
\[
 Y^{-1/2}\dd\vartheta=
 \frac{2\epsilon^{3/2}\sqrt{1+u^2}}{(1+\epsilon^2u^2)^{3/2}}\,\dd u,
 \qquad
 \sqrt{\epsilon/Y}=
 \sqrt{\sin^2(\vartheta/2)+\epsilon^2\cos^2(\vartheta/2)}.
\]
The second expression integrates to \(4+o(1)\) on the circle.
Yet the interval spans increasingly many local expansion
lengths on every such solution. Indeed \(\int\Theta b\,\dd x\)
is comparable to \(\epsilon H/(\omega R)\), and
\(H/(\omega R)\ge\Delta\ge e^{4a_j}\) by monotonicity.
For the almost sure data of Theorem~\ref{thm:returns},
the angular width also far exceeds the remaining light travel
\(\omega\int_T^\infty c\,\dd T\) by \eqref{rough}, since
\(4a_j\le T+O(1)\).

\emph{Sampling the electric tide.}
At a pole \(\log|X|=s\cos\theta/2\) up to a constant.
An upward crossing of a fixed positive length fixes \(s\)
and requires \(p\cos\theta>0\). Every late sweep therefore
gives one reading, alternately at the two poles. The lengths
chosen at the two sites may differ. At the crossing
\(Z_*=-\kappa\) in \eqref{circle}. The two positive model
roots have ratio
\[
      \frac{\kappa+\alpha_0}{\kappa+\beta_0}=\frac1{r_j}.
\]
For the measured electric eigenvalues the ratio of the larger
to the smaller modulus in the like-sign pair is
\(\sk^{-1}(S)\) by \eqref{speciality}.

The polar record has the same exponential accuracy as the
curvature cuts. Indeed the evenness of the characteristic
coefficients used in \eqref{twoslopes} applies at any bounded
offset in \(s\). By \eqref{offset} the coefficient errors,
in the units of \eqref{circle}, are \(e^{-2T_j+o(T_j)}\).
The model quadratic trace is bounded below by an inverse
power of \(\log T_j\), so the same error estimate holds for
\(S-\sk(1/r_j)\). To invert, put \(A=q(1+q)\). Then
\[
      -\sk'(q)=\frac{27(1+2q)A(A-2)}{4(1+A)^4}.
\]
By \eqref{rough}, \(q=1/r_j\) and \(1/(q-1)\) grow at most
as powers of \(\log T_j\). Thus on the interval of radius
\((q-1)/2\) about \(q\) the derivative has an inverse power
lower bound in modulus. Monotonicity places the measured
inverse inside this interval. The mean value theorem and
\eqref{shadow} give
\[
   \left|\sk^{-1}(S)-q_j\right|\le e^{-2T_j+o(T_j)},
                    \qquad q_j=1/x_j .
\]
In particular the measured and exact values eventually agree
on every comparison with \(m/n\) for
\(1\le m,n\le e^{\xi T_j}\) and any fixed \(\xi<1\),
by \eqref{fareygap}. Successive readings at one pole follow
the square of the Kasner map
\[
      B_{\rm K}(q)=\max\{q-1,1/(q-1)\}
\]
to exponentially small error. This is the spike map
of \cite{HUL}. The two steps cost only powers of
\(\log T_j\) by the same gap estimates at \(j,j+1\).

Ordering both sites together by area gives one reading per
sweep. Its comparison with \(2\) is eventually exact, so the
combined electric record gives \eqref{gausslaw} under the same
selection. Each fixed length is reached between the two window
centers for large \(j\), since it fixes \(s\) while
\(a_j\to\infty\). The argument after \eqref{betweencuts} thus
also gives \eqref{curve} and its image law when the sweeps
are selected at the poles and the triple is read off the poles.

\emph{Alternation between the poles.}
At era entrances the phase and parity evolve by
\[
    F(z,e)=(Gz,e+\lfloor1/z\rfloor\bmod 2).
\]
This map preserves \(\gamma\) times the uniform law on the
two signs. An invariant set of positive measure has positive
length in both fibers, since a branch with odd digit maps
onto the opposite fiber. In every cylinder in either fiber
the ending sign is fixed. By \eqref{cylinder} the conditional
Lebesgue proportion of the set there is at least half the
smaller of the two lengths. Differentiation proves ergodicity.

In fact every phase with the Gauss distribution gives the
joint distribution for \emph{both} starting signs. For a
bounded test \(f\) of mean zero, continuous almost everywhere,
put
\[
   D_k(z)=\max_e\left|\frac1k\sum_{i=0}^{k-1} f(F^i(z,e))\right|.
\]
By ergodicity and bounded convergence \(\int D_k\,\dd\gamma\to0\).
For fixed \(k\), \(D_k\) is bounded and continuous almost
everywhere by invariance and the piecewise continuity of
\(F\). Its orbit average therefore tends to this integral.
Replacing each summand in an average of \(f\) over \(N\)
eras by the next \(k\)-term average costs at most
\(2k\|f\|_\infty/N\). Letting \(N\), then \(k\), tend to
infinity proves the assertion. The test for \(q=m+Gz\)
in \eqref{extend} selects the sign at the next entrance
shifted back by \(m\) passages. Hence each pole receives
half the rate, in either clock by \eqref{actualclock}
and \eqref{proper}.

\emph{Spike eras.}
In the terminology of \cite{HU}, a spike era continues by
subtracting two and ends at \(1<q_j<3\). The test at \(3\)
is eventually exact. Thus each polar clock counts
\(3\log3/\pi^2\) eras per unit double logarithm of inverse
remaining proper time. The last readings have law
\(\dd q/(q\log3)\) on this interval.

To count first readings below \(v>1\), take all readings
below \(v\) and subtract those continuing an era already under way.
The latter correspond exactly to predecessors in
\([3,v+2)\) on the shadow orbit, up to the two ends of
the record. With \(V\) the first reading, the half-rate
law therefore gives
\[
 \Pr(V<v)=\frac{\log v-\log((v+2)/3)}{\log3},\qquad
 \frac{\dd\Pr}{\dd v}=\frac1{\log3}
                 \left(\frac1v-\frac1{v+2}\right).
\]
The same count holds for the measured readings by bracketing
\(v\) from both sides. The era has length \(n\) for
\(2n-1<V<2n+1\) on the shadow orbit. Taking the difference
at the two endpoints gives the Heinzle--Uggla law \cite{HU}
\[
        \Pr(\text{length}=n)
           =\log_3\frac{(2n+1)^2}{(2n-1)(2n+3)} .
\]

\section{Starting from a homogeneous universe}\label{sec:local}

We use a long wavelength on a coordinate arc. Changing the period
of the whole universe would make the comparison of initial data
ambiguous. Instead we make the remaining causal horizon small
relative to the chosen arc and impose the periodic constraint across
its collars.

\subsection{A homogeneous branch}
Let \(Q\) be constant and let \(f,n,d\) depend only on \(T\).
Take \(p=n f_T>0\) and any smooth periodic initial connection.
Equations~\eqref{firstorder} and \eqref{pde3} conserve
\(p\) and \(H=n+(p^2+\phi)/(4n)\). Write
\(\alpha+\beta=H,\ 4\alpha\beta=p^2\) with \(\alpha>\beta\).
Then
\[
   \phi=4(\alpha-n)(n-\beta)>0,\qquad \alpha>n>\beta>0 .
\]
The same two roots give the Kasner axes. Put \(\zeta=\dd x/K\)
and set
\[
   \sigma=\theta^1+Q\theta^2,\qquad
   \rho_a=\theta^2+2(n-a)\zeta,\qquad a=\alpha,\beta .
\]
Since \(2n_T=-nD^2\), equation~\eqref{connection} makes
all three forms independent of time. They are closed and give
global coordinates on the universal cover by integration.
Indeed \(\rho_\beta-\rho_\alpha=2(\alpha-\beta)\zeta\) recovers
\(x\) first, and the other two integrations just shift the
Killing coordinates by functions of \(x\) and apply a constant
shear. The period lattice acts by translations.

Completing the squares in \eqref{metric} gives
\begin{equation}\label{kasnerframe}
  g=-N^2\dd T^2+Y\sigma^2+
    \frac{R^2}{Y}\left(
    \frac{\alpha-n}{\alpha-\beta}\rho_\beta^2+
    \frac{n-\beta}{\alpha-\beta}\rho_\alpha^2\right).
\end{equation}
For \(\tau=2nN/(p+2H)=1/\Theta\),
\((\log\tau)_T=-(p+2H)/(2n)<-1\), so \(\dd\tau=-N\dd T\)
and \(\tau\) ranges over \((0,\infty)\). The three spatial
coefficients have logarithmic derivatives with respect to
\(\log\tau\) equal to
\[
   \frac{2}{p+2H}(-p,\ p+2\beta,\ p+2\alpha).
\]
Thus \(\tau\) is the remaining proper time and
\eqref{kasnerframe} is the Kasner metric with ordered parameter
\(\sqrt{\alpha/\beta}>1\). For example, \(n=q,\ w=2,
D^2=4(q-1)^2/q\) at one instant give
\((\alpha,\beta)=(q^2,1)\) for any \(q>1\).
The variation of \(n\) reflects the choice of Killing plane in
the Kasner spacetime.

\subsection{Controlling the horizon at small wave number}
On a later slice \(R=R_i\), set \(t=\log(R_i/R)\),
\(\kappa=\omega R_i\), and start \eqref{motion} at \(s=0\) with
\(D_i=(p_i,n_i,\log\phi_i)\) in a compact box with \(p_i,n_i>0\).
At \(\kappa=0\) this is the vertical solution just described.
For \(\kappa>0\) use the radial solution on the real line before
localization. The remaining distance a light signal can travel in
the quotient is
\[
  \HH_\kappa(t)=\int_t^\infty R_i e^{-u}\frac{\dd u}{n_\kappa(u)}.
\]
Although the spatial force changes sign infinitely often on a
returning solution, its effect on the causal reach has a fixed sign.

\begin{lemma}\label{lem:horizon}
At every positive wave number, \(n_\kappa(t)<n_0(t)\) for \(t>0\)
and \(\HH_\kappa(t)>\HH_0(t)\) for \(t\ge0\).
There are \(B,\gamma>0\), uniform on the box, such that for
\(0<\kappa\le1\)
\begin{equation}\label{horizon}
 \left|\left\{D_i:
   \sup_{t\ge0}\big(\HH_\kappa(t)-\HH_0(t)\big)>
       B R_i\kappa^\gamma\right\}\right|
 \le B\kappa^\gamma .
\end{equation}
\end{lemma}

\begin{proof}
Compare at equal area, writing \(n=n_\kappa(t)\), \(N_v=n_0(t)\).
The radial energy losses enter through a single difference
\[
 \mathcal D=E_i-E-4n(H_i-H),\qquad
 \mathcal D'=2\phi(H_i-H).
\]
The \(J^2\) terms cancel by \eqref{energy}. Since \(s'=p_i\ne0\)
at launch, \(H<H_i\) and \(\mathcal D>0\) at every later time.
Using \(n_t=2n-2H+E/(2n)\) and \(E_i=p_i^2\) gives
\[
  W=e^{-2t}(N_v-n),\qquad
  W_t+\frac{E_i}{2nN_v}W=e^{-2t}\frac{\mathcal D}{2n}.
\]
Hence \(W(0)=0\) and \(W(t)>0\) for \(t>0\). Integration proves
the strict horizon comparison, allowing infinite radial reach.
The excess is largest on the initial slice.

Write \(S=-\log\kappa,\ \sigma=-\log(\omega R)=S+t\).
Fix \(C\ge1,\ a>0,\ 0<b\le1\) with \(H_i\le C,\ p_i\ge2a\)
and \(16Cb\le a^2\). We first show that for any fixed
\(0<\delta\le1\), outside a set of volume \(O(e^{-\eta S})\)
for some \(\eta>0\),
\begin{equation}\label{htail}
                  n\ge e^{-\delta\sigma}\qquad(t\ge0).
\end{equation}
It suffices throughout to take \(S\) large.

In the divergence-free coordinates
\((\sigma,s,p,\log n,\log\phi)\), thicken the launch section
by multiplying \((\omega R,p,n,\sqrt\phi)\) by \(e^{-u}\), then
flowing for time \(v\) in \(\lambda\), with \(0<u,v<r\).
The scaling multiplies \(H\) by \(e^{-u}\) and rescales elapsed
\(\lambda\) by \(e^u\). The absolute Jacobian of the five
parameters \((v,u,D_i)\) is
\[
                   e^{-2u}p_i/n_i .
\]
Indeed the time column can be taken at the scaled launch, where
its \(s\) component is \(e^{-u}p_i\). Expanding along that row
leaves a triangular determinant \(e^{-u}/n_i\).
Choose \(r>0\) small, independently of \(S\). On this short strip
\(p\ge a/2\), since \(p\ge a\) at scaled launch,
\(|s|\le Cr\) and \(|p'|\) is uniformly bounded.
Consequently \(n\ge b\) by \(p^2\le4Cn\), and
\(S\le\sigma<S+b\) after decreasing \(r\). The map is injective
since \(s=0\) is crossed only once on the short strip.
A violation of \eqref{htail} persists under the scaling since
\(\delta\le1\), and must lie beyond the short strip.

For \(L\ge16/\delta\), separate the possible violations into
\(Lk\le\sigma<L(k+1)\), \(k\ge1\). Each entails a passage through
\(n=z=e^{-8(k+1)}\) by \(\sigma=L(k+1)\), since
\(\delta Lk\ge8(k+1)\). As in Lemma~\ref{lem:flux} the flux there
is \(\dd\sigma\,\dd s\,\dd p\,\dd\phi/(2z)\).
On this section \(p^2+\phi\le4Cz\) and
\(|s|\le\sigma+\log(1+2C)\) by \(|J|\le C\).
The flux is \(O((k+1)^2\sqrt z)\). This also bounds the
five-volume of thickened launches reaching the section. Indeed,
follow the field back from the hit and integrate over the time
spent in \(S\le\sigma<S+b,\ n\ge b\), at most one unit since
\(\sigma'=n\). The Jacobian lower bound now gives the same
estimate up to a constant in the three launch coordinates.
Summing from \(k\ge S/L-1\) proves \eqref{htail}.

Choose \(\delta=b/(4C+2b)\). On the initial interval of
\(\lambda\)-length \(S/(2C)\), \(|s|\le S/2\), so
\(J^2,|p'|\le e^{-S}=\kappa\). Thus \(p\ge a,\ n\ge b\)
for \(S\) large. At the end of this interval
\(bS/(2C)\le t_*\le S/2\). On it,
\[
  0\le\mathcal D\le E_i-E\le2\kappa t,\qquad
  W_t\le(\kappa/b)t e^{-2t}\le(\kappa/b)e^{-t}.
\]
Hence \(0\le N_v-n\le\kappa e^{2t}/b\) and the contribution
to the horizon excess up to \(t_*\) is at most
\(R_i\kappa e^{t_*}/b^3\). For \(t\ge t_*\),
\(\delta(S+t)\le t/2\). By \eqref{htail}, the bound
\(n\ge b e^{-t/2}\) therefore holds for the entire motion.
The remaining radial horizon is at most \(2R_i e^{-t_*/2}/b\).
Together the bounds give
\[
  0<\HH_\kappa(t)-\HH_0(t)
    \le (b^{-3}+2/b)R_i\kappa^\delta
        \qquad(t\ge0).
\]
Take \(\gamma=\min(\eta,\delta)\), enlarging \(B\) for the
bounded range of \(S\).
\end{proof}

\subsection{Placing the wave on the torus}
We prove the first part of Theorem~\ref{thm:start}, including a
choice of perturbations along a smooth curve. Choose closed disjoint arcs \(J_o,J_q\) of
positive length, the first longer than \((1-\delta/2)P_0\),
and give each a disjoint open margin. Select \(R_i\) on the
homogeneous solution so late that \(R_i/\beta\) is smaller than
half of either margin. Since \(n>\beta\), the same strict horizon
condition with a slightly reduced margin holds for a box about
the vertical datum \(D_b\) there. Use subscript \(b\) for the
background values on this slice.

One may prescribe how fast the fraction of exceptional amplitudes
vanishes. Given an integer \(m\ge2\), choose \(M_0\ge2\) with
\(M_0\gamma\ge m+3\). Set
\[
   \kappa=\epsilon^{M_0},\qquad
   D_i=D_b+\epsilon v,\qquad \epsilon>0 .
\]
The statistical exceptions are null jointly in \((\epsilon,v)\).
Indeed \((-\log\kappa,D_i)\) are regular coordinates for
\(\epsilon>0\). The crossing flux \eqref{crossflux} gives the
claim, or one can flow the crossing through a short open time
interval and use the full volume law.
By \eqref{horizon}, at fixed \(\epsilon\) the volume of directions
with \(D_i\) in the box violating the horizon bound is at most
\(B\epsilon^{M_0\gamma-3}\). The exceptional event is measurable
by finite-time flow and passage to the limit. Integrate against
\(\epsilon^{-m}\dd\epsilon\) on \((0,1)\) and apply Fubini.
For almost every fixed \(v\), the bad amplitudes in \((0,h)\)
then have length \(O_v(h^m)\). Here \(D_b\) is interior to the
box, so every fixed direction eventually stays inside.

On a coordinate interval containing the widened \(J_o\), put
\(u=x+x_0>0\), \(\theta=\epsilon+\omega u\),
\(\omega=\kappa/R_i\). The interval avoids the poles for each
sufficiently small positive amplitude. Let \(\zeta_1=1\) on the
widened \(J_o\), \(\zeta_2=1\) near \(\operatorname{supp}\zeta_1\),
both smooth and supported in the coordinate interval away from
the widened \(J_q\). Write
\[
  w_b=p_b/n_b,\qquad \delta_d=\tfrac12\log(\phi_i/n_i^2)-d_b,
  \qquad Y_i=Y_b e^{-2\delta_d/w_b}.
\]
Use the following regular data at \(R_i\):
\begin{equation}\label{patch}
 \begin{aligned}
 d&=d_b+\delta_d\zeta_2,& f&=f_b-2\delta_d\zeta_2/w_b,\\
 \log n&=\log n_b+\zeta_1\log(n_i/n_b),&
 w&=w_b+\zeta_1[(p_i/n_i)\cos\theta-w_b],\\
 Q&=Q_b+\frac{p_i}{Y_i}\zeta_1
             \int_0^u\sin(\epsilon+\omega a)\,\dd a,& M&=0 .
 \end{aligned}
\end{equation}
Keep the background connection. In the support of \(\zeta_2'\),
\(w=w_b\), so \(2d_x=-wf_x\); elsewhere the two derivatives vanish.
This solves \eqref{mom} exactly. On the widened \(J_o\) the data
are radial crossing data with the target dilation
\((\chi,Y)\mapsto Y_i(\chi,Y)\) and an additive constant in \(Q\).
In the physical metric the dilation divides \(Q\) by \(Y_i\) and
\(N,b\) by \(\sqrt{Y_i}\). A constant local orbit shear and a
rescaling of the first orbit coordinate identify the metrics up
to a constant factor. All dimensionless readings and the horizon
are unchanged.

The integral in \eqref{patch} is smooth through \(\epsilon=0\);
\(Q_x=(p_b/Y_b)\epsilon+O(\epsilon^2)\) in the protected interval.
The data converge smoothly on the circle. For the good amplitudes
the two horizon bounds protect the reference solutions on \(J_o,J_q\)
all the way to zero area. The phase \(\varpi\) of the radial
reference runs through less than a semicircle on the protected
interval. The polynomial test following \eqref{polarwedge}
therefore leaves at most six points of \(J_o\) where the two
curvature differentials can be dependent on any late slice.
The constant metric rescaling multiplies both scalars by the
same nonzero constant.

Keep a positive margin around \(J_o\) in the protected region.
Once the remaining radial light travel is smaller than this
margin, every causal observer launched over \(J_o\) stays in the
region. Indeed the travel bound holds up to a first exit and
excludes that exit. The launch threshold is uniform in the
initial Lorentz factor. By the cancellation following
\eqref{hamilton}, the reduced fields alone determine the radial
motion and clock from the observer's position and mechanical
momentum at entry. The constant
metric factor merely changes the unit of proper time in
\eqref{rate}. Both windows eventually lie in this interval, and
the product \(\CC\,\dd\eta\) is unchanged. Thus the event times
in the common area coordinate, their readings and all choices of
sampling time in \eqref{gausslaw} agree on a tail.

Finally return over the finite regular strip to the original
homogeneous slice. Smooth Cauchy dependence gives convergence there
and the initial length density tends uniformly to its constant
background value. This gives the fraction \(1-\delta\).
A diagonal choice as \(\delta\downarrow0\) proves the first assertion.
For each fixed choice of margins the smooth curve above gives the
same conclusion on the prescribed arcs with exceptional length
\(O_v(h^m)\) in \((0,h)\).

\section{Prescribing a finite jet from a final Kasner state}\label{sec:inverse}

We turn to the converse construction. The aim is to end a sequence
of transitions without disturbing the early part of the evolution.
A direct cutoff of a polarization on a late slice can change a low
spatial derivative by order one. Instead we match finitely many
derivatives \emph{at a point}. The next free derivative is used to
remove the driving term of a later transition. This leaves room to
cut off on very small intervals.

All statements in this section are local in \(x\). Write \(A\to\infty\)
for the time of a regular matching slice. Bounds \(e^{o(A)}\) mean
upper bounds by numbers at least one with logarithm \(o(A)\);
a radius \(e^{-o(A)}\) is bounded below by their reciprocals.
Only finitely many such losses will be taken, with the order of the
jet fixed first. An exponentially small quantity is \(O(e^{-cA})\)
with some \(c>0\) that may decrease from line to line.

\begin{proposition}[Local prescription]\label{prop:inverse}
Fix an even integer \(m\ge2\), \(\delta>0\) and \(G_0<\infty\).
At a point \(x_*\) on \(T=A\), prescribe the spatial jets through
order \(m-1\) of \(f,w,n,M,F\), and the value of \(d\).
Suppose all these numbers and \(1/n\) are bounded by \(e^{o(A)}\),
\(n>0\), and
\begin{equation}\label{jetmargin}
  -1+\delta\le f/A\le-\delta,\qquad d\le-\delta A,\qquad
  m+2+\delta\le g:=w\le G_0 .
\end{equation}
Form the successive central values by differentiation of the jets:
\begin{equation}\label{jetrec}
 b_{-1}=M,\quad b_0=F,\quad c_i=2n(g-i),\qquad
 b_{i+1}=b_{i-1}+\partial_x(c_i/b_i).
\end{equation}
Compute up to \(b_{m-1}\) and assume
\(|b_i|+|b_i|^{-1}\le e^{o(A)}\) for \(0\le i<m\).

Let \(\mathcal B\ge A+2\), \(\log\mathcal B=o(A)\), bound the
magnitudes of the data, the computed slopes and the required reciprocals.

For all sufficiently large \(A\) an exact vacuum solution realizes
these data and any chosen value of \(Q\) at the point.
For each fixed \(j>0\) there is a constant \(\nu>0\) such that, with
\(C=\mathcal B^\nu\), the same solution on \(|x-x_*|\le C^{-1}\)
satisfies
\[
  |\partial_x^k v(A,x)|\le k!\,C^{k+1}
  \qquad(k\ge0,\quad v=f,w,n,M,F,d).
\]
It exists there to \(T=\infty\) with \(1/n\le C\), total transverse
travel at most \(Ce^{-A}\), and
\[
    w\to w_\infty>2+\delta/2,\qquad
    n\to n_\infty>0,\qquad Q\to Q_\infty=\text{constant}.
\]
The limits \eqref{terminal} are nonflat, with \(q_{\rm f}=w_\infty/2\)
satisfying
\begin{equation}\label{terminalaccuracy}
    \left|q_{\rm f}(x)-\frac{g-m}{2}\right|\le\mathcal B^{-j}
\end{equation}
throughout the interval.
\end{proposition}

We prove the proposition below. Analyticity will be used only for
local model solutions. The jets may come from arbitrary smooth
data, and the final assembly on the circle will be smooth.

\subsection{An analytic estimate for backward evolution}
A growing mode becomes harmless on solving backwards. What
limits the length of a comparison is then the loss of a spatial
derivative. We use a shrinking domain of analyticity, as in
the Fuchsian construction of Kichenassamy and Rendall~\cite{KR}.
Here the radius spent between two slices is proportional to the
integrated size of the coefficients coupling the modes.

\begin{lemma}\label{lem:analytic}
For \(a\le t\le b\le\infty\) consider the system of \(k\) equations
\begin{equation}\label{major}
     u_t-\mathsf L(t,X)u
         =A_0(t,X,u)+A_1(t,X,u)u_X,\qquad u(b)=0 .
\end{equation}
The diagonal matrix \(\mathsf L\) has holomorphic entries with
nonnegative real part on \(|X|<1\). The \(A_i\) are holomorphic
for \(|X|<1,\ |u_j|<1\), with each entry bounded by
\(\epsilon(t)\). Assume joint continuity of the coefficients in
time and their arguments, and integrability of \(\epsilon\).
Use the maximum norm and put
\[
   h=(k+1)\epsilon,\qquad H(t)=\int_t^b h(s)\,\dd s .
\]
If \(512 H(a)\le1\), there is a solution holomorphic for
\(|X|<1/2\) with
\[
      |u(t,X)|\le4H(t),\qquad |u_X(t,X)|\le64H(t).
\]
At an infinite endpoint the terminal condition means uniform
convergence to zero. Real data give real solutions. Additional
complex parameters on a unit polydisk may be included in \(X\)
under the same hypotheses, taking \(u_X\) along the spatial
coordinate. The bounds then hold on the joint half polydisk and
the derivative bound holds for the full differential \(D u\).
\end{lemma}

\begin{proof}
On the moving polydisk
\[
   d_t=1-|X|-128H(t)>0
\]
use the norm \(\sup_{t,X}\max\{|u|,\sqrt{d_t}\,\|D u\|\}\).
Continuous functions holomorphic in \(X\) form a complete space
in this norm when it is finite. Indeed, uniform convergence gives
a holomorphic limit on each slice and the derivatives converge
locally by Cauchy's formula.

The backward propagator \(P(t,s)=\exp(-\int_t^s\mathsf L)\)
has norm at most one for \(s\ge t\). The integral equation is
\(u=\mathcal T u\), where
\[
   \mathcal T u(t,X)=-\int_t^b P(t,s)
       \bigl[A_0(s,X,u)+A_1(s,X,u)u_X\bigr]\,\dd s .
\]
Here \(u,u_X\) are evaluated at \((s,X)\). On the closed ball of radius \(1/2\) the integrand has norm at most
\(2h(s)/\sqrt{d_s}\). For two functions at distance \(r\) its
difference is bounded by \(8r h(s)/\sqrt{d_s}\). In fact both
coefficient norms are at most \(h\), including the operator norm
of \(A_1\). Their Lipschitz constants in \(u\) on the half ball
are at most \(4h\) by Cauchy's estimate on complex lines of
radius \(1/4\).

For either bound \(M h(s)/\sqrt{d_s}\), apply Cauchy's estimate
to the \emph{whole} integrand or difference on lines of radius
\(d_s/2\). The margin there is at least \(d_s/2\), giving a
derivative bound \(4M h(s)/d_s^{3/2}\), independent of the size
of \(\mathsf L\). At fixed \(X\), \(d_s\) is absolutely continuous
with derivative \(128h(s)\) almost everywhere. Thus
\begin{equation}\label{radialcost}
  \int_t^b\frac{h(s)}{\sqrt{d_s}}\,\dd s
     \le\frac1{64},\qquad
  \int_t^b\frac{h(s)}{d_s^{3/2}}\,\dd s
     \le\frac1{64\sqrt{d_t}} .
\end{equation}
Since \(d_s\ge d_t\), the estimates also justify continuity and
differentiation under the integral locally. The output norm is at
most \(M/16\). Taking \(M=2\) and \(8r\) proves invariance of the
ball and contraction by a factor \(1/2\).

Iteration from zero preserves reality. The integrating factor
on each component gives \eqref{major} by differentiation in time.
For \(|X|<1/2\) the margin is at least \(1/4\), hence
\(|u|\le4H(t)\). Within \(1/8\) of this polydisk the same
argument gives \(|u|\le8H(t)\). Cauchy's estimate gives the
claimed derivative bound.
\end{proof}

We use the following consequence on intervals in \(T\ge A\).
Suppose the right side is affine in the spatial derivative and
is exponentially small in \(T\) on testing that argument at zero
and the coordinate vectors. Take the bounds uniform for the
spatial label, parameters and unknowns in a common polydisk of
radius \(r=e^{-o(A)}\). Subtraction gives the bounds on the
columns of the linear part. Scaling both the independent
variables in the polydisk and the unknowns by \(r\) leaves the
spatial derivative unchanged and costs just \(1/r\) in the source.
With the other hypotheses of Lemma~\ref{lem:analytic}, this gives
a solution exponentially small in \(T\) on the half polydisk.
Cauchy's inequalities preserve this accuracy for each fixed
number of spatial or parameter derivatives on smaller disks.

\subsection{Choosing the last reflection}
Vary the prescribed numbers by a vector \(\pi\), including an
independent variation of the central \(d\). Use Taylor polynomials
for \(f,g,n,M,F\) with these coefficients. Write \(a_{-1}=M\),
\(a_0=F\) and use \eqref{jetrec} to generate
\(a_1,\ldots,a_{m-1}\) as functions of \(x\). Our aim is to set
the next slope identically to zero. We have the freedom to change
both incoming functions above the prescribed order.

Start with \(b_i^{(0)}=a_i\) for \(0\le i<m\). Keep
\(b_{-1}^{(j)}=M\), \(b_m^{(j)}=0\) and integrate simultaneously:
\begin{equation}\label{jetpass}
 \frac{c_i(x)}{b_i^{(j+1)}(x)}
 =\frac{c_i(x_*)}{a_i(x_*)}
 +\int_{x_*}^x\!\bigl(b_{i+1}^{(j)}-b_{i-1}^{(j)}\bigr)(y)\,\dd y ,
 \qquad 0\le i<m .
\end{equation}
Each integration gains one order of agreement at \(x_*\).
Indeed all iterates have the same central values, and agreement
through order \(k\) of the two integrands gives agreement through
order \(k+1\) of the resulting slopes. Thus successive iterates
\(j,j+1\) agree through order \(j\). Also \(b_i^{(j)}\) agrees
with \(a_i\) through order \(m-1-i\) for every \(j\):
the change at the right boundary reaches at most one neighbor
per derivative.

Stop at \(N=2m-1\). Keep \(b_m=0\),
\(b_{m-1}=b_{m-1}^{(N)}\) and run \eqref{jetrec} backwards,
\[
       b_{i-1}=b_{i+1}-\partial_x(c_i/b_i),
       \qquad i=m-1,\ldots,0 .
\]
For the \(N\)th iterate the residual in this identity vanishes
through order \(N-1\) by \eqref{jetpass}. Each backward step
loses at most one order, so \(b_{i-1}\) agrees with
\(b_{i-1}^{(N)}\) through order \(m+i-1\). We take \(b_{-1},b_0\)
as the new \(M,F\). Both have the full varied jets, and the
recursion is now exact throughout an interval.

For the uniform estimates take a common bound \(\mathcal B\ge A+2\),
\(\log \mathcal B=o(A)\), for the input numbers and the required central
reciprocals. The construction uses finitely many sums, products,
spatial derivatives, integrations and inversions. Each preserves
bounds by powers of \(\mathcal B\) on a joint complex polydisk in \(x,\pi\)
of radius at least an inverse power of \(\mathcal B\), allowing the powers
to change. For derivatives use Cauchy's estimate on a smaller
disk. For inversions the central values are controlled by
\eqref{jetmargin}, the slope hypotheses and \eqref{jetpass};
the derivative estimate then keeps the denominator at least
half its central modulus on a smaller polydisk. This also fixes
its sign on the real slice. We can likewise make any finite
list of variations smaller than any prescribed inverse power of
\(\mathcal B\).

\subsection{The elementary reflection}
There are two alternating descriptions of \eqref{pde1}--\eqref{pde3}.
Use \(\iota=0\) for a spatial curvature reflection and \(\iota=1\)
for a polarization reflection. Define the active height \(B\),
its velocity \(V\), an active slope \(J_*\), and the other potential
\(X_*\) by
\begin{equation}\label{legs}
 \begin{array}{c|cccc}
 \iota&B&V&J_*&X_*\\ \hline
 0&-f&-w&F&\chi\\
 1&T+f&1+w&M&Q .
 \end{array}
\end{equation}
Write \(S_*=B_x,\ O_*=(X_*)_x\) and
\(r^2=V^2+e^{-2B}J_*^2/n^2\). With the other height and the twist
suppressed, the reflection is exactly
\begin{equation}\label{soliton}
 \begin{gathered}
 B=\log\frac{|J_*|}{nr}+\log\cosh\xi,\qquad
 V=r\tanh\xi,\qquad \xi_T=r,\\
 n,\ J_*,\ r,\ X_*-nV/J_* \ \text{constant in }T,\qquad
 (d-\iota B/2)_T=1-(r^2+\iota^2)/4 .
 \end{gathered}
\end{equation}
In particular the full displacement in \(X_*\) between its two
asymptotes is \(2nr/J_*\). Its spatial derivative updates the
other slope by precisely \eqref{jetrec}.

Number the reflections by \(i=0,\ldots,m-1\). At reflection
\(i\) put \(\iota=i\bmod 2,\ r=g-i,\ J_*=b_i\) and
\(\ell_i=\log|b_i/c_i|\). Write the incoming lines as
\[
 B_-=H_i-rT,\qquad d_-=h_i+[1-(r+\iota)^2/4]T ,
\]
starting with \(H_0=gA-f(A)\) and \(h_0=d(A)-(1-g^2/4)A\).
For now extend \(d(A)\) constantly in space. The phase is \(\xi=\ell_i-B_-\). The outgoing lines are
\(B_+=\ell_i+\xi,\ d_+=d_-+\iota\xi\), since
\(d-\iota B/2\) is a single line. The new incoming height is
\(T-B_+\), so both types of reflection obey
\begin{equation}\label{lineupdate}
 H_{i+1}=H_i-2\ell_i,\qquad
 h_{i+1}=h_i-\iota(H_i-\ell_i).
\end{equation}
After \(m\) reflections \(B=-f\) again, the slope of \(f\)
is \(g-m>2\), and \(F=b_m=0,\ M=b_{m-1}\).

All \(\ell_i=o(A)\) at the center. Thus the leading height
intercept \(W=H_0(x_*,0)\) is unchanged throughout the sequence.
For the matching times use the unvaried central velocities
\(r_i=g(x_*,0)-i\). Take
\[
  t_0=A,\qquad
  t_{i+1}=\frac12\left(\frac{W}{r_i}+\frac{W}{r_i-1}\right),
  \qquad T_e=t_m .
\]
These are midpoints between nominal reflection centers, the last
computed without using \(b_m\). At \(t_{i+1}\), the outgoing height
and its complement are, to leading order,
\[
   r_i t_{i+1}-W=\frac{W}{2(r_i-1)},\qquad
   W-(r_i-1)t_{i+1}=\frac{W}{2r_i}.
\]
Both are bounded below by a fixed positive multiple of \(A\),
as are the two initial heights by \eqref{jetmargin}. Hence on
\([t_i,t_{i+1}]\) the phase goes from below \(-\epsilon A\) to
above \(\epsilon A\), and \(T=O(A)\). Both lines \(T-B_\pm\)
are at least \(\epsilon A\), since \(T-B_-\) increases and
\(T-B_+\) decreases. Both \(d_\pm\) decrease and the outgoing
line starts no higher than the incoming one. Induction gives
\(d_\pm\le-\delta A\) on every interval.

For the complex extension use the logarithm of each ratio with
its central sign fixed. Cauchy's estimate and the bounds after
\eqref{jetpass} allow us to keep the affine lines within one of
their central values and \(|\operatorname{Im}\xi|\le1/2\) on the
entire interval, still on disks of radius \(e^{-o(A)}\).
There \(B=\ell_i+\log(2\cosh\xi)\) and
\[
 |\log(2\cosh\xi)\mp\xi|\le e^{\mp2\operatorname{Re}\xi},\qquad
 |\tanh\xi\mp1|\le 2e^{\mp2\operatorname{Re}\xi}.
\]
Indeed \(e^\xi+s e^{-\xi}\), \(0\le s\le1\), lies in the right
half-plane and has modulus at least \(e^{\operatorname{Re}\xi}\).
Integrate its logarithmic derivative in \(s\), then use symmetry.
Thus the profiles agree exponentially well with their respective
asymptotes at the matching ends, also after fixed spatial
differentiations on smaller disks. Throughout a reflection
\(\operatorname{Re} B\ge-o(A)\) since
\(|2\cosh\xi|\ge e^{|\operatorname{Re}\xi|}\). The nearer
asymptote bounds the error in \(B\) by one and in \(d\) by
\(1/2\). Hence \(\operatorname{Re}(T-B)\ge\epsilon A\) and
\(\operatorname{Re}d\le-\epsilon A\) after reducing \(\epsilon\).

\subsection{Solving from the singularity}
Let \(g_e=g-m,\ n_e=n,\ M_e=b_{m-1}\). Take \(f_e\) from the
last line at \(T_e\), and \(d_e(x_*)\) from \eqref{lineupdate}.
Extend the latter in space by
\[
          2\partial_x d_e=-g_e\partial_x f_e .
\]
This guarantees the terminal momentum constraint. The extension
keeps the strict upper bound on \(d_e\) after shrinking the disk.
For \(t=T-T_e\ge0\) put
\[
 f^0=f_e+g_e t,\qquad
 d^0=d_e+(1-g_e^2/4)t,\qquad l_e=\log n_e .
\]
The terminal solution must suppress an otherwise growing \(YF\).
Introduce \(P_*=F/Z^2,\ S_0=f_x\), initially as independent unknowns.
The exact equations to solve, besides \eqref{pde3} and \(f_t=w\),
are
\begin{align}
 (P_*)_t&=2(1+w)P_*+(M/n)_x-2S_0 M/n,&
 M_t&=R^2(P_*/n)_x,\label{terminal1}\\
 (S_0)_t&=w_x,&
 w_t&=\frac{R^2}{n}(S_0/n)_x
       +\frac{Z^2}{n^2}(M^2-R^2P_*^2)+\tfrac12D^2w .
 \label{terminal2}
\end{align}
In \eqref{pde3} use \(u=ZM/n,\ y=cS_0,\ z=RZP_*/n\).
The growing homogeneous mode of the first equation disappears on
solving backwards.

The three margins at \(T_e\) give, on a smaller complex polydisk,
\[
 \operatorname{Re}g_e>2+\gamma,\qquad
 \operatorname{Re}(T+f^0)\ge 2\gamma T,\qquad
 \operatorname{Re}d^0\le-2\gamma T
\]
for all \(T\ge T_e\) and some \(0<\gamma\le1/4\). Indeed the
last two inequalities hold initially since \(T_e=O(A)\). They
persist by the strict gaps in the real parts of \(1+g_e\) and
\(g_e^2/4-1\).

Put \(\rho=e^{-\gamma T}\) and use the seven unknowns
\begin{equation}\label{terminalweights}
 \omega=\frac{w-g_e}{\rho^2},\quad \frac{f-f^0}{\rho},\quad
 \frac{d-d^0}{\rho},\quad \frac{l-l_e}{\rho},\quad
 \frac{M-M_e}{\rho},\quad \frac{S_0-f_x^0}{\rho},\quad
 p_*=\rho P_* .
\end{equation}
Their diagonal \(\mathsf L\) in \eqref{major} is
\[
       \diag(2\gamma,\gamma,\gamma,\gamma,\gamma,\gamma,
                         2(1+g_e)-\gamma).
\]
On the unit polydisk of these variables let
\[
 (\mathcal R,\mathcal Z,\mathcal D)=\rho^{-2}(R^2,Z^2,D^2).
\]
All three are \(O(\rho^2)\). In particular the equation with
the largest inverse weight becomes
\[
 \omega_T-2\gamma\omega
   =\frac{\mathcal R}{n}(S_0/n)_x
    +\frac{\mathcal Z}{n^2}(M^2-\mathcal R p_*^2)
    +\frac{\mathcal D}{2}w .
\]
The equation for the correction to \(M\) has source
\(\mathcal R(p_*/n)_x\). In the equation for \(p_*\) the source is
\(2\rho^2\omega p_*+\rho[(M/n)_x-2S_0 M/n]\).
The corrections to \(f,S_0\) have sources \(\rho\omega,\rho\omega_x\).
The remaining two equations gain a factor \(\rho\) since
\(w^2-g_e^2=\rho^2\omega(w+g_e)\) and each of \(D^2,u^2,y^2,z^2\)
contains \(\rho^2\). Thus all source coefficients are bounded by
\(e^{o(A)}(1+t)^C\rho\), uniformly up to infinity.
Lemma~\ref{lem:analytic} gives a solution with exponentially small
corrections.

On smaller disks the differences
\((f-f^0,w-g_e,d-d^0,l-l_e,M-M_e,S_0-f_x^0,F)\)
and all their fixed spatial derivatives are exponentially small
in \(T\). In fact \(F=\rho\mathcal Z p_*\).
The difference \(S_0-f_x\) is constant in time and tends to zero.
Integrate \(Q_T=Z^2 M/n\) from a constant value at infinity.
Both \(Q_x\) and \(F\) tend to zero and have the same time
derivative by \eqref{terminal1}. The differentiations under
the integral follow from the same exponential bounds and Cauchy's
formula. Finally \(2d_x^0+g_e f_x^0=0\) at all times, so
\[
       \frac{n}{n_e}(2d_x+w f_x)+\frac{FM}{n_e}
\]
tends to zero. It is conserved by \eqref{constraint} and hence
vanishes identically. This gives the required accuracy on the
moving slice \(T_e\), including the exact momentum constraint.

\subsection{Transport through a finite reflection}
On any one of the comparison intervals \([a,b]\subset[A,T_e]\)
use \eqref{legs}. The exact system for
\(Y_*=(B,V,J_*,l,d)\) and \(S_*,O_*\) is
\begin{align}
 B_T&=V,\qquad l_T=-D^2/2,\qquad
 (J_*)_T=(e^{-2(T-B)}O_*/n)_x,\notag\\
 V_T&=e^{-2B}J_*^2/n^2+c(cS_*)_x-e^{-2(T-B)}O_*^2/n^2
                       +D^2(V-\iota)/2,\label{exactleg}\\
 (d-\iota B/2)_T&=1-(r^2+\iota^2)/4+
       (D^2-c^2S_*^2-e^{-2(T-B)}O_*^2/n^2)/4,\notag\\
 (S_*)_T&=V_x,\qquad (O_*)_T=(e^{-2B}J_*/n)_x .\notag
\end{align}
These formulas follow directly from \eqref{pde1}--\eqref{pde3}.
The last two equations keep the system first order in space.

Use bars for the ideal solution \eqref{soliton}, with
\(\bar S_*=\bar B_x\) and \(\bar O_*=(\bar X_*)_x\). To fix
\(\bar d\) on every interval, propagate the terminal extension of
\(d_e\) back along the asymptotic lines \eqref{lineupdate}.
This adds the same function of \(x,\pi\) to all the original
profiles of \(d\). It vanishes at \(x_*\) for each \(\pi\), so
the negative margin persists on a smaller disk.

We show that exponentially small errors at \(b\) stay
exponentially small back to \(a\). Only the pair \(B,V\) needs
a variational equation. Put
\[
 K=e^{-2B}J_*^2/n^2,\qquad E=\bar V^2+\bar K,\qquad
 G=V_T-K
\]
with \(G\) given by the last three terms in the second line
of \eqref{exactleg}. The ideal equations give
\(\bar V_T=\bar K,\ \bar K_T=-2\bar V\bar K\), hence
\(E=(g-i)^2\). Choose \(\sigma=e^{-\gamma b}\) with \(\gamma>0\)
so small that the right errors and the three coefficients
\(R^2,e^{-2(T-\bar B)},e^{2\bar d}\) remain exponentially small
after division by \(\sigma^3\).
Write \(\Delta\) for the difference from the ideal solution and set
\begin{equation}\label{conjugate}
 \begin{gathered}
 \zeta=T p+q,\qquad C_B=\bar V\zeta-p,\qquad
 C_V=\bar K\zeta+\bar Vp,\\
 (\Delta B,\Delta V)=\sigma^2(C_B,C_V),\qquad
 (\Delta l,\Delta J_*)=\sigma^3(u_1,u_2),\\
 (\Delta d,\Delta S_*,\Delta O_*)=\sigma(u_3,u_4,u_5).
 \end{gathered}
\end{equation}
For constant \(p,q\) the first line gives the two homogeneous
variations through the reflection. The map from \((q,p)\) to
\((C_B,C_V)\) has determinant \(E\), uniformly separated from
zero. Thus the seven new right values are exponentially small.

The equations for \(B,V\) reduce to
\[
 p_T=\bar V N/E,\qquad q_T=(1-T\bar V)N/E,\qquad
 N=\frac{K-\bar K+G}{\sigma^2}+2\bar K C_B .
\]
Indeed \(\zeta_T=p+N/E\), giving
\((C_B)_T=C_V\) and \((C_V)_T=-2\bar K C_B+N\).
On the unit polydisk of the new variables,
\[
 K=e^{-2\bar B-2\bar l}
   e^{-2\sigma^2(C_B+\sigma u_1)}
   (\bar J_*+\sigma^3u_2)^2
   =\bar K-2\sigma^2\bar K C_B+O(e^{o(A)}\sigma^3).
\]
Thus the terms of order one in \(N\) cancel. In \(G/\sigma^2\)
each coefficient of the affine dependence on the spatial
derivatives, including the constant term, is exponentially small.

In the equations for \(u_1,u_2\) the factors \(D^2\) and
\(e^{-2(T-B)}\) absorb the divisor \(\sigma^3\). In the last three equations
the unsuppressed terms depend only on \(B,V,l,J_*\) and their
spatial derivatives. Their differences cost at most
\(e^{o(A)}\sigma^2\) before division by \(\sigma\). Here one
differentiates \(B\) itself in the fluxes of \eqref{exactleg},
keeping \(S_*\) independent until the end. These estimates hold
for the derivative coefficients as well, by the same product
rule and Cauchy's estimate on smaller disks.

Subtract the seven right values, extended constantly in time.
Their spatial derivatives are still exponentially small.
Lemma~\ref{lem:analytic} with \(\mathsf L=0\) now applies over
the whole interval of length \(O(A)\). This proves exponential
accuracy of all seven fields and their fixed spatial derivatives.
The difference \(S_*-B_x\) is constant in time and vanishes at
\(b\). The momentum constraint propagates by \eqref{constraint}.
Integrating \(Q_T=Z^2 M/n\) from its right value recovers \(Q\)
with \(Q_x=F\), since the two sides have the same time derivative.

Apply this argument from the last reflection to the first.
The outgoing slopes at the last reflection are \(b_{m-1}\)
and \(b_m=0\) up to exponential errors. On interval \(i\) the
ideal displacement in \(\bar X_*\) subtracts
\(\partial_x(c_i/b_i)\) on going backwards, taking \(b_{i+1}\)
back to \(b_{i-1}\) up to the exponential tails. At a change of
description the slopes exchange roles and \(B\) changes to
\(T-B\). The two ideal profiles agree with their common line
to exponential accuracy at the matching time. This supplies the
right data estimate for the next step. The only slope denominators
are \(b_{m-1},\ldots,b_0\).

\subsection{Exact matching and the final tide}
Take the jet of the resulting exact data on \(T=A\), including
the value of \(d\) at the center, and subtract the originally
prescribed vector. The result is
\[
             \mathcal R_*(\pi)=\pi+O(e^{-cA})
\]
uniformly on a parameter polydisk of radius \(e^{-o(A)}\).
On the half polydisk Cauchy's estimate makes the derivative of
the error exponentially small as well. On a closed real ball there
\(\pi\mapsto\pi-\mathcal R_*(\pi)\) thus has Lipschitz constant at
most \(1/2\) and maps the ball into itself. The unique fixed point
in this ball gives the exact prescription, with
\(|\pi|\le2|\mathcal R_*(0)|\). In particular the value of \(d\)
has been matched even though its spatial profile was extended
at the far end of the construction. An additive constant in \(Q\)
sets its initial central value.

At the corrected parameter the final velocity \(g_e\) is the varied
Taylor polynomial for \(w\) minus \(m\). Its central error relative
to \(g-m\) is exponentially small and its derivative costs at most
a fixed power of \(\mathcal B\). Thus \eqref{terminalaccuracy} holds
on \(|x-x_*|\le C^{-1}\) for \(C=\mathcal B^\nu\) with \(\nu\) sufficiently
large. Increase \(\nu\) so that \(1/n\le C\) there for all \(T\ge A\)
and all six initial fields are holomorphic and bounded by \(C\) on
\(|x-x_*|<3/C\). These choices cost only fixed powers by construction.
The circle of radius \(1/C\) about each point of the closed interval
lies in this disk, so Cauchy's estimate gives \(k!\,C^{k+1}\) for
every \(k\) at once. Integrating \(c=e^{-T}/n\) gives the travel bound.

To see the limiting tide, observe that
\[
          YF=e^{-(1-\gamma)T} Zp_* .
\]
Thus \(u,y,z,D\) decay exponentially on the terminal disk.
The exponential factors in \(Z,D\) come from the two strict
linear margins, and \(S_0\) grows at most linearly in time.
The spatial derivatives needed for curvature obey the same
decay estimate after a reduction of the disk and the decay rate.
In particular \(c\,\partial_x U\to0\) since \(w\to g_e\)
and \(c\to0\) there. The constraint gives
\(2c(\log N)_x=-wy-uz-y\).
Hence the spatial brackets and the acceleration in expansion
units tend to zero, as do the spatial derivatives of \(k\)
in units of \(\Theta^2\). Indeed \(Nk\) is polynomial in \(U,D\)
by \eqref{matrix}, and \(2cD_x=-(wy+uz)D\).
The spatial Ricci tensor in the same units vanishes in the
limit by \eqref{brackets}.

With \(\lambda_*=g_e(g_e+2)/4\), \eqref{expansion}--\eqref{matrix}
give the limiting diagonal of \(\Pi\),
\begin{equation}\label{finalexponents}
 (p_1,p_2,p_3)=\frac1{1+\lambda_*}
       \left(-\frac{g_e}{2},1+\frac{g_e}{2},\lambda_*\right).
\end{equation}
Consequently \eqref{weyl} gives the full matrix limit
\[
       \WW/\Theta^2\longrightarrow \diag\bigl(p_i(1-p_i)\bigr),
       \qquad
       \frac{|\EE|}{\Theta^2}\longrightarrow
                   \sqrt{8\sk(g_e/2)/27}
\]
by \eqref{KS}. The convergence is uniform on the closed interval.
Here \(g_e>2+\delta/2\), so the limit is nonflat and the limiting
index stays in a compact subinterval of \((0,1)\). Neither cut is
crossed again, and \(w>0\) eventually excludes further length
maxima. This proves Proposition~\ref{prop:inverse}.

\section{Ending the oscillations of a given solution}\label{sec:stop}

We now prove Theorem~\ref{thm:stop}. Begin with a radial solution
satisfying the almost sure conclusions of
Sections~\ref{sec:statistics} and \ref{sec:observers}.
The integer part of a long era gives room to match many derivatives.
By choosing the era more precisely we can also select the final
Kasner shape. We first do this in one region. Different regions
will in general use different eras.

\subsection{A slice inside a long era}
Fix a target \(q_*\in\mathcal J\), where \(\mathcal J\) is a
bounded open interval with closure in \((1,\infty)\). For the
local construction any even \(m\ge4\) will do. By the era law we
can select a sequence of entrances with
\begin{equation}\label{select}
   r_j\longrightarrow r_*=(1+m/2+q_*)^{-1}<1/4 .
\end{equation}
Indeed the entrance law has full support on \((0,1)\), and the
error in \eqref{shadow} tends to zero. We keep \(m,q_*\) fixed
while \(j\to\infty\). Write \(v=v_j,\ w_+=v_{j+1}\),
\(\sigma=\sgn p(T_j)\). Equations~\eqref{returnv} and
\eqref{oneenergy} give
\begin{equation}\label{longera}
  \frac{H_j}{v}\to\frac{1+r_*^2}{2r_*},\qquad
  \frac{w_+}{v}\to1-r_*,\qquad
  \frac{H_{j+1}}{v}\to\frac{(1-r_*)^2+r_*^2}{2r_*}.
\end{equation}
The preceding branch is right. Hence the smaller root gives
\(2n(T_{j-1})\ge v_{j-1}r_{j-1}\ge v/2\).
Also \(H_{j-1}\le3H_j\) by \eqref{returnH} and \(v_i<H_i\).

On the returning side of the turn take the successive slices
\[
            \sigma s(B_0)=B_0/2,\qquad \sigma s(A)=A/4 .
\]
At the turn \(|J|\ge w_+\) by monotonicity of \(E\).
Where \(|s|\le T/2\) we have
\(|J|\le\omega e^{-T_j/2}=o(v)\) by \eqref{rough}.
Thus both slices exist. On \([B_0,T_{j+1}]\), put
\(P=\sigma p\) and \(u=-P\). Throughout this interval
\(w_+-|J|\le u\le w_+\) by monotonicity of \(E\) and \(P\).

An exact work estimate determines the density. With
\(\widehat E=E+(\omega R)^2/2\), we have
\[
 \widehat E'=-n(\omega R)^2\cosh(2s),\qquad
 2P'=-\sigma(\omega R)^2\sinh(2s).
\]
For any fixed endpoint \(T\), the quantity
\(\widehat E-2n(T)P\) is nonincreasing up to that endpoint.
Comparison with \(T_j\) gives
\begin{equation}\label{work}
  2n(T)(v+u)\le v^2-w_+^2+(\omega R_j)^2/2 ,
  \qquad R_j=e^{-T_j}.
\end{equation}
On the other hand \(2n(T)\ge w_+r_{j+1}\), and
\(r_{j+1}\to r_* /(1-r_*)\). The bounds agree to leading order.
Uniformly on the returning interval,
\begin{equation}\label{speedleg}
  2n/v\to r_*,\qquad |p|/n\to 2/r_*-2=m+2q_*,\qquad D\to0 .
\end{equation}
For the last limit, \(H-P/2\) is nondecreasing on this turn, so
\(0\le H-H_{j+1}\le(w_+-u)/2\). Now use
\(n^2D^2=4n(H-n)-p^2-J^2\).

To quantify the decay at \(A\), put \(K_*=1/(4r_*)\).
On \([B_0,A]\) the derivative in \(\lambda\) of
\(\log\phi+K_*(T/2-\sigma s)\) is at most
\[
  4n(B_0)-2H_{j+1}+K_*(n(B_0)/2+w_+).
\]
Dividing by \(v\) gives a strictly negative limit by
\eqref{longera} and \eqref{speedleg}. Since
\(\phi(B_0)\le H_j^2\le1\) and \(|\log n(A)|=o(A)\), it follows that
\(d(A)=\tfrac12\log\phi(A)-\log n(A)\le-A/(64r_*)\).

On a compact arc avoiding the two poles put
\[
    \rho=e^{-A/2},\qquad C_\pm=1\pm\sigma\cos\theta,\qquad
    V=C_-+\rho C_+,\qquad H_*=(C_--\rho C_+)/V .
\]
With \(g_*=|p(A)|/n(A)\), equations \eqref{polar} and
\eqref{reconstruct} give the exact data
\begin{equation}\label{takeoff}
  \begin{aligned}
   f&=-A/4+\log(2/V),& w&=g_* H_*,\\
   F/n&=-\sigma g_*\sin\theta,&
   M&=-\omega(1-\rho) H_*/V .
  \end{aligned}
\end{equation}
Thus the spatial profiles of \(f+A/4,w,F/n,M\) extend smoothly
to \(\rho=0\). The same holds for every slope we need. Indeed,
write \(B_{2i}=b_{2i-1}\), \(B_{2i+1}=b_{2i}/n\). The spatially
constant density drops out of \eqref{jetrec}, giving
\[
 B_{k+2}=B_k+\partial_x\frac{2(w-k)}{B_{k+1}} .
\]
At \(\rho=0\) the entire sequence through \(B_m\) is
\[
 B_{2i}=-\frac{\omega}{1-\tau_i\cos\theta},\qquad
 B_{2i+1}=-\tau_i(g_*-2i)\sin\theta,\qquad \tau_i=(-1)^i\sigma .
\]
To pass from one pair to the next, the two quotients to be
differentiated are successively
\[
 -\frac{2\tau_i}{\sin\theta},\qquad
 -\frac{2(g_*-2i-1)(1+\tau_i\cos\theta)}{\omega}.
\]
By \eqref{speedleg} and \eqref{select},
\(m+2+\delta<g_*<m+2q_*+1\) for a fixed \(\delta>0\).
All limiting denominators are therefore uniformly separated from
zero. Induction gives smooth extension at each step and hence
\(O_m(\rho)\) errors in every fixed spatial derivative on the arc.
The bounds on \(1/n\) and \(|d(A)|\) in \eqref{rough} now give
all the hypotheses of Proposition~\ref{prop:inverse} uniformly.

In \eqref{finalexponents} the ratio of the two positive exponents
is \(g_e/2\). By \eqref{terminalaccuracy} and \eqref{takeoff}, throughout
each local interval we have
\begin{equation}\label{selectedend}
       q_{\rm f}=\frac{g_e}{2}
             =\frac1{r_j}-1-\frac m2+o(1)\longrightarrow q_* .
\end{equation}
This convergence is uniform in the center and across the local
interval. All these final parameters therefore lie in \(\mathcal J\)
for sufficiently late entrances.

\subsection{Joining the local solutions}
On a selected arc of length \(L\) take \(N=\lceil Le^{A/2}/2\rceil\)
equal intervals of half-width \(h=L/(2N)\). At each center use
Proposition~\ref{prop:inverse} with the actual radial jets and
the original value of \(Q\). Each model extends well beyond its
interval. Fix \(0<\eta<1\) and choose a smooth cutoff equal to one
on \(|x|\le(1-\eta)h\) and zero near \(|x|=h\), in coordinates
centered on the interval. Use the same function of \(x/h\) for
all intervals. On \(T=A\) interpolate \(f,w,n,d,Q\) with this
cutoff, put \(F=Q_x\), and solve \eqref{mom} by
\begin{equation}\label{solveM}
              M=-n(2d_x+w f_x)/Q_x .
\end{equation}
Outside the arc keep the original data. This gives a smooth
periodic \(Q\), with no condition needed on the integral of \(M\).

The constraint prevents the loss of a derivative in \eqref{solveM}.
Use a superscript \(0\) for the radial background and \(\delta\) for a difference
from it. Measure errors with the sum of the supremum norms of
\((h\partial_x)^i\) through order \(m-1\). Before interpolation,
\(\delta(f,w,n,F,M)\) is \(O(h^m)\) in this norm by Taylor's
theorem, suppressing factors \(e^{o(A)}\). The jets of \(d\)
agree through \(m-1\) by \eqref{mom}, and those of \(Q\) through
\(m\). Thus \(\delta d=O(h^m)\) and \(\delta Q=O(h^{m+1})\),
the latter even through order \(m\). Multiplication by the cutoff
preserves all these estimates on the interpolated fields.
In particular \(\delta Q_x=O(h^m)\), and the denominator in
\eqref{solveM} stays away from zero on the scale \(e^{-o(A)}\).

Consider the combination \(\mathcal V=2\delta d+w^0\delta f\). It satisfies
\[
 \mathcal V_x=\delta(2d_x+w f_x)+w^0_x\delta f-\delta w\, f_x .
\]
Before interpolation the first term is \(-\delta(FM/n)\).
Hence \(\mathcal V_x=O(h^m)\), and integration from the center gives
\(\mathcal V=O(h^{m+1})\) through weighted order \(m\). Interpolation
multiplies \(\mathcal V\) by the cutoff. Reading the identity back
after interpolation gives \(\delta(2d_x+w f_x)=O(h^m)\) and
therefore \(\delta M=O(h^m)\). Here \(f_x\) stays bounded up to
the suppressed factor. In \(U\) it is multiplied by \(c\), with
\(e^{-A}\le h\), and \(e^f,Z\) are small by \eqref{takeoff}.
Consequently, on the entire circle, for \(0\le i\le m-1\),
\begin{equation}\label{glue}
 \|\delta(f,w,l,d,F,M,U)\|_{C^i}
       \le e^{o(A)} h^{m-i}.
\end{equation}
The number of intervals does not enter a supremum bound.

Let \(b_A=e^{-A+o(A)}\) bound the remaining transverse travel in
each model by Proposition~\ref{prop:inverse}. Retain the closed
intervals of radius \((1-\eta)h-2b_A\). One travel allowance
covers the inward motion of the boundary of the domain of dependence
and one covers any causal observer launched in the retained part.
The exact length discarded is
\[
               L(\eta+2b_A/h)=L\eta+e^{-A/2+o(A)} .
\]
This use of a local exact solution on a domain of dependence is
related to the localization of curvature spikes by Rendall and
Weaver~\cite{RW}.

\subsection{Cost of the return to the original slice}
Write
\(\mathcal U=|U^0|=\sqrt E/n\), which depends only on time. In
the next estimates \(n,D,H,J\) without a superscript denote the
background quantities. From \eqref{rough} and \eqref{energy},
\begin{align}
 \mathcal U+D&\le C(1+\log(2+|T|))^{3/2},\notag\\
 \int_{T_0}^A(J/n)^2\,\dd T&=O((1+\log A)^4),&
 \int_{T_0}^A D^2\,\dd T&=O(1+\log A).
 \label{integrals}
\end{align}
These are the estimates \eqref{varint} and the change of \(-2l\),
including the bounded initial strip.

The coefficient governing backward amplification has an integral
bound independent of both \(m\) and the target interval. On every
sufficiently late selected slice,
\begin{equation}\label{kinetic}
 B=(1+\mathcal U)(1+D^2)+\mathcal U|J|/n,\qquad
        \int_{T_0}^A B\,\dd T\le 24 A .
\end{equation}
The point is to estimate the distance travelled by \(s\), even
when the final speed is large. Between \(T_{j-1}\) and \(A\)
the density drops by at least a factor two by \eqref{longera}
and \eqref{speedleg}. As \((n^2)_T=-\phi\), some \(T_*\)
in this interval has \(\phi(T_*)\ge n(A)^2/A\).
Up to \(T_*\), use \(|p|\le H\) and
\((\log\phi)'=4n-2H\) to obtain
\[
   \int^{T_*}_{T_0}|s_T|\,\dd T
   \le 2(T_*-T_0)+\tfrac12\log(\phi(T_0)/\phi(T_*))
   \le 2A+O(\log A).
\]
There remain at most three monotone pieces of \(s\), each
of variation at most \(2A+O(1)\) since \(|s|\le T+C\).
Finally \(\mathcal U\le(|p|+|J|)/n\), so \eqref{integrals}
gives \(\int\mathcal U\,\dd T\le8A+o(A)\).
The terms involving \(D^2\) or \(\mathcal U|J|/n\) contribute
\(o(A)\) by the same estimates and Cauchy--Schwarz.
This proves \eqref{kinetic} with room to spare.

Fix \(k\ge2\) and keep the length \(a_*=e^{-2A}\) constant
during the return. In \(\|\cdot\|_{k,a_*}\) take the maximum of
the supremum norms of \((a_*\partial_x)^i\), \(0\le i\le k\).
The change of data avoids the poles, but the evolution samples
the whole circle. We need the global bounds
\begin{equation}\label{grad}
 \|U^0\|_{k,a_*}\le C_k\mathcal U,\qquad
 \|c^0 U^0_x\|_{k,a_*}\le C_k\mathcal U(c^0+|J|/n).
\end{equation}
At each time first use the length \(a_s=e^{-|s|}/\omega\).
The direction pair in \eqref{hj} obeys
\[
 a_s\partial_x(h,\zeta)
    =e^{-|s|}(\cosh s-h\sinh s)(\zeta,-h).
\]
The coefficients on the right are bounded, so induction gives
bounded derivatives of every fixed order on this scale. Apply
\eqref{reconstruct} and use \(a_*\le a_s\) for large \(A\),
since \(|s|\le T+C\). One extra derivative costs
\(c^0/a_s\le\omega c^0+2|J|/n\), proving \eqref{grad}.

Use the diagonal variables
\(v=(\log c,2d-\log 2,w\pm y,u\pm z)\) of
Section~\ref{sec:geometry}. Let \(e(T,x)\) be the largest absolute
component of \((a_*\partial_x)^i\delta v\) at that point, over
\(0\le i\le k\). Wherever \(e\le e^{-3A}\), every such component
has derivative of magnitude at most \(C_k B e\) along its own
perturbed characteristic. Indeed, at the point in question freeze
the perturbed speed, say \(c_1=c(T,x)\). The transport terms to
differentiate in the spatial variable are, up to sign,
\[
             (c-c_1)\partial_x\delta U+(c-c^0)\partial_x U^0 .
\]
In the first product the coefficient of the highest derivative
vanishes at the point. Every other term costs at most
\(C_k c^0 e^2/a_*\), since \(c^0\) is spatially constant and
\(c/c^0=e^{-\delta l}\). Here \(c^0\) is bounded and
\(e/a_*\le e^{-A}\). The second product uses \eqref{grad}.
In the sources use \(D^2_{\rm pert}=D^2 e^{2\delta d}\) in
\eqref{firstorder} and \eqref{pde3}. Differencing the quadratic
wave terms costs only one power of \(\mathcal U\). Thus \(C_k\)
is independent of \(m\) and the target.

The maximum argument of Section~\ref{sec:geometry} now gives
\begin{equation}\label{back}
 \min\{e(T,x),e^{-3A}\}\le
     \sup_y e(A,y)\exp\!\left(1+C_k\int_T^A B(t)\,\dd t\right).
\end{equation}
Indeed maximize the truncated error times
\(\exp[-C_k\int_T^A B-(A-T)/(1+A-T_0)]\).
At a positive maximum with \(T<A\), the truncation is inactive
at every later time. By continuity \(e\le e^{-3A}\) at contact,
and the extra term in the exponent makes the derivative along
the maximizing component's characteristic strictly too large.
The solution exists on the strip by the positive wave energy
of the unchanged data near the poles.

Choose the even \(m>k+2\) large enough that
\begin{equation}\label{choice}
       m/2>24C_k+2k+6 .
\end{equation}
At sufficiently late entrances satisfying \eqref{select},
\eqref{glue} gives \(\sup_y e(A,y)\le\exp\{-mA/2+o_m(A)\}\).
By \eqref{kinetic} the right side of \eqref{back} is then at most
\(e^{-(2k+4)A}\), strictly below the truncation. Removing the
weights leaves an error at most \(e^{-4A}\) through order \(k\).

\subsection{Returning the data and the observers}

The potentials can be recovered with all \(k\) derivatives
throughout the return. Integrate \(f_T=w\) and \(Q_T=Zu\)
from the interpolated values at \(A\). The errors there are
at most \(e^{-4A}\) through order \(k\) by \eqref{glue},
the extra order of matching for \(Q\) and \eqref{choice}.
Thus \(\delta f=O_k((1+A)e^{-4A})\) in \(C^k\).
For the other potential the identity
\[
 \partial_T\big(Q-e^{-\delta f}Q^0\big)
       =e^{-\delta f}\big(Z^0\delta u+Q^0\delta w\big)
\]
eliminates the background wave. Both coefficients \(Z^0,Q^0\)
are uniformly bounded in every spatial derivative. Indeed
\[
 \omega Z^0=\omega R\cosh s-J\cos\theta,\qquad
 \omega(Q^0-Q_0)=2H-p\cos\theta ,
\]
where \(\omega R\cosh s\le\omega R+|J|\) and \(H\) decreases.
Integration gives the same \(C^k\) bound for \(\delta Q\).
Hence, uniformly for \(T_0\le T\le A\),
\begin{equation}\label{stripclose}
 \|\delta(f,Q,d,l,U)\|_{C^k}\le e^{-3A}.
\end{equation}

On each fixed slice \(T=B\ge T_0\) recover
\(F=n e^{-f}z\) and \(M=n e^{T+f}u\).
The factors are bounded in ordinary smooth norms there.
Specify the original connection on \(T_0\). Its two components
enter the diagonal system as fields of speed zero with sources
\eqref{connection}. The comparison in Section~\ref{sec:geometry}
therefore controls all mixed derivatives on compact regular
strips as \(k\) increases. In particular it controls the metric
and \(-(2N)^{-1}\partial_T g_{\rm space}\) in the original
coordinates. Any strict inequality in finitely many derivatives
on a compact set persists, including the nonvanishing of a
minor testing independence of curvature invariants.

A geodesic changes its label. On any substrip where it follows
this replacement use \(\rho=\pi-\mu_a A^a\) in \eqref{hamilton},
an area-preserving translation at fixed time. For \(|\rho(B)|\le M_0\) and \(B\le T\le A\) we have
\begin{equation}\label{momcompact}
 |\rho(T)-\rho(B)|\le C_{\mu,M_0}
 \big[H(B)(R(B)-R(T))+2(n(B)-n(T))\big] .
\end{equation}
Here \(H,n,\phi\) are radial. The constant is uniform for bounded
Killing momenta and compact sets of nontrivial radial data.

Since \(E/R^2\) is positive and nondecreasing by \eqref{energy}, \(R\le C\sqrt E\) and \(R^2\le C nH\). In the vector
\(\Lambda\) of \eqref{geobound}, factor out \(RD^0/K\).
The remaining entries are
\[
 \left(e^{\delta d-\delta f/2}\sqrt{RZ^0},\
       \mu_1 e^{\delta d-\delta f} Z^0,\
       e^{\delta d}(\mu_2-\mu_1 Q)\right).
\]
They are bounded and have spatial derivatives \(O_\mu(\sqrt E)\).
For the square root use \(Z^0_x=J\sin\theta\) and
\(R|\sin\theta|\le Z^0\) from \eqref{hj}. All errors in
\eqref{stripclose} are at most \(\min(1,R,R^2)\) in \(C^1\).
Since \(D^0\sqrt E\le 2H\) and
\(|c_x|=c|\delta l_x|\le C R^3/n\), both
\(|\partial_x\Lambda|\) and \(|c_x|\) are \(O_\mu(RH)\).
Consequently
\[
 |\rho_T|\le C_\mu (RH+\phi/n)(1+|\rho|).
\]
As \(H\) decreases and \(2n_T=-\phi/n\), the integral of
\(RH+\phi/n\) is bounded by the bracket in \eqref{momcompact}.
Integration first bounds \(\log(1+\rho^2)\), then gives
\eqref{momcompact} directly.

\subsection{Using different eras in different places}

Fix finitely many disjoint closed arcs \(K_i\) away from the poles.
Enlarge them to disjoint open arcs \(O_i\) still away from the poles.
Assign to each \(K_i\) either a target interval \(\mathcal J_i\) as
in \eqref{select} or the original radial history. For a common time
\(B\), put
\[
         h_B=\int_B^\infty c^0(T)\,\dd T .
\]
Take \(B\) so large that the closed \(4h_B\)-neighborhood
of each \(K_i\) lies in \(O_i\). At this stage \(B\) is fixed.

Replace each target arc \(K_i\) separately at a time \(A_i>B\)
selected for \(\mathcal J_i\) and return to \(B\). In the backward
comparison of Section~\ref{sec:geometry} use the radial solution
as reference. The support of each change expands by at most
\(\int_B^{A_i} c^0\,\dd T<h_B\), including for \(Q\).
At \(B\) use the returned data on \(O_i\) and the radial data
elsewhere. They already agree on open collars, so \(Q\) is
single valued and \eqref{mom} holds without another correction.
The error in each spatial derivative is bounded by the largest
individual error. The unchanged wave energy near the poles gives
the full area range.

Taking the \(A_i\) sufficiently late therefore gives arbitrary
accuracy through any fixed order on the regular strip back to
\(T_0\). Use the original connection there. The rank condition
on a fixed regular neighborhood persists. For the geodesic
flow up to \(B\), first order suffices. In \((x,\rho)\) the
equations are smooth functions of the reduced fields and their
first spatial derivatives. Compare at the perturbed position,
using the Lipschitz bound of the reference flow field in a unit
neighborhood of each reference trajectory. Gronwall's inequality
and compactness give uniform approximation on compact sets of
launch data, including both Killing momenta.

Now compare forward, using each separate solution as reference.
By \eqref{stripclose} its speed of light is at most \(2c^0\)
up to \(A_i\). Thus the combined solution agrees with it along
every causal observer starting over \(K_i\) at \(B\).
Indeed each boundary moves by at most \(2h_B\)
and so does the observer. No knowledge of the speeds in the gaps
is needed. On arcs assigned the original history the same argument
uses the radial solution all the way to zero area. Equality here
is of the reduced fields; the metrics are locally isometric by
adjusting the initial connection. On each surviving model interior, as \(T\to\infty\) and
\(x\to x_*\) jointly,
\[
   (U,D,c\,\partial_x U)(T,x)
       \longrightarrow \big((2q_{\rm f}(x_*),0,0,0),0,0\big).
\]
Indeed the model limits are uniform with continuous final
parameter, and the travel margin gives agreement on a neighborhood
of \(x_*\). This gives the normal limits uniformly on every compact
part of these interiors, with \(q_{\rm f}\in\mathcal J_i\) by
\eqref{selectedend}. The total length lost inside the \(K_i\)
can be made arbitrarily small.

A geodesic over \(K_i\) at \(B\), more than \(2h_B\) from its
ends, is still over \(K_i\) at \(A_i\). If it lands in one of the
smaller model interiors there, it stays in the model and has a
limiting label by the integrable speed bound. The same joint
limit gives
\[
       \frac{\dd f}{\dd T}=w+yv^3\longrightarrow w_\infty>2 .
\]
The scalar \(S\) tends to \(\sk(q_{\rm f})\) at that label,
independently of the boost. Write \(\lambda_i\) for the coordinate
length discarded in \(K_i\) at \(A_i\). In a fixed bounded range of
initial \(\pi\), the momenta \(\rho(B)\) are bounded uniformly by
the radial bound in Proposition~\ref{prop:liouville} and the chosen
finite-time closeness. By \eqref{momcompact} and area preservation
the initial area of these geodesics landing in the discarded part
is at most \(2C_{\mu,M_0}\lambda_i\). To see this on the cover,
cut the target strip by the translated images of a fundamental
cell of launch points. These images are disjoint by uniqueness
and periodicity. Pull the pieces back, translate into the launch
cell and sum their areas. The bound is independent of the number
of turns around the circle. We can sum it over \(i\) even though
the arrival times \(A_i\) differ.

\subsection{Passing to a given spatial profile}

We can allow the radial reference to change with \(j\). This costs
nothing for a normal, whose label is fixed. For a particle the
relevant label \(x_{\infty,j}\) is its landing point in the
\(j\)-th reference solution. We will make errors both in label
space and in launch phase space summable, independently of how
far the references carry the particles.

Fix the reference for step \(j\), a precision \(0<e\le2^{-j}\)
and a bound \(L\ge j\). Work with
\(\|\mu\|_\infty,|\rho(T_0)|\le L\), increasing \(L\) if necessary
to cover the desired box in \((\mu,\pi)\). This is possible since
the initial connection is bounded, and for each \(\mu\) the change
from \(\pi\) to \(\rho\) preserves area. Let \(W_j\) bound
\(|\rho|\) at all later times in the reference solution and \(V_j\)
bound it on any separate return starting at \(B\) with
\(|\rho(B)|\le W_j+1\). Both bounds follow from \eqref{momcompact},
the first with zero perturbation. They can be chosen before \(B\)
and the arcs. Choose \(d_j>0\) so that
\[
             2(1+W_j+V_j)d_j<e.
\]

Give the measurable target \(q_*\) the value zero on any region
reserved for the radial history. By Lusin's theorem there is a
compact set away from the poles and the cut of the circle, missing
less than \(d_j/2\) in length, on which this function is continuous.
Take a finite mesh so fine that on the compact part of each cell
the oscillation is less than \(e/2\). The zero value is isolated.
For a cell with positive targets choose an open interval \(\mathcal
J_i\) as in \eqref{select} all of whose values differ from every
such target by less than \(e\). This works even at a target of
one by choosing the interval just above it. Delete thin strips
at the mesh boundaries at a total cost below \(d_j/2\).
The remaining compact pieces fit inside disjoint closed arcs
\(K_i\) with a common positive margin \(4r\) to their ends and
room for disjoint \(4r\)-enlargements away from the poles.

Choose \(B\) with \(h_B<r\). By taking the collar fractions small
and then the \(A_i\) late, arrange \(\sum_i\lambda_i<d_j\).
At \(T_0\) require accuracy \(e\) through order \(j\), and
at \(B\) require the positions and mechanical momenta to agree
with those in the reference to within \(\min(r,1)\) throughout
the launch range. A surviving label \(x_{\infty,j}\) places
the new geodesic within \(2r\) of it at \(B\), hence more than
\(2h_B\) inside the correct arc.

Here is an area estimate useful for either outcome. At fixed
\(\mu\), take any set of particles whose positions converge to
labels in \(U\) and whose mechanical momenta eventually satisfy
\(|\rho|\le W\). For every open \(V\supset U\) these particles
eventually lie in \(V\times[-W,W]\). At each integer time the
preimage of this strip has area at most \(2W|V|\), including
all windings. Intersect over times past a cutoff, then let the
cutoff increase. By outer regularity the initial area is at most
\(2W|U|\). In particular, on retained radial tails
\eqref{momcompact} gives an eventual bound for each particle.
Taking the union over integer \(W\) excludes arrivals at poles
up to a null set, even in the new solution. Thus the radial
record laws apply on the retained tails.

Discarded reference labels cost at most \(2W_jd_j\) in launch
area. The losses at the different \(A_i\) cost at most
\(2V_jd_j\) more. For normals the two losses total at most
\(2d_j\). These estimates are uniform in the chosen range of
\(\mu\). Borel--Cantelli therefore applies also for any prescribed
sequence of allowed momenta. For each fixed initial connection
the increasing mechanical launch strips exhaust the cylinder.
The protected terminal sets are finite unions of closed arcs.
When every target is positive their indicators tend to one
almost everywhere, giving the length conclusion also for the
converging initial densities.

For a typical radial datum use the same reference throughout.
Then \(x_{\infty,j}=x_\infty\), including for the option of
retaining the original radial geometry. For any nontrivial radial
datum choose typical parameters converging to the given ones on
the same area slice, keeping the wavelength, phase and additive
constant of \(Q\) fixed. Such parameters are dense by the
full-measure assertion. The initial fields and all their spatial
derivatives depend smoothly on these parameters. The initial
data still converge, and the terminal parameter error at
\(x_{\infty,j}\) is less than \(e\) outside the exceptional sets.
For a constant target the reference labels drop out. On cells
assigned zero the new solution retains the radial history of
the chosen reference.

\subsection{Spatial prescription near homogeneous data}

We finish Theorem~\ref{thm:start}. The long wave and the separate
replacements can all be inserted on the same slice \(B\).
This lets us compare the geodesics directly with those in the
homogeneous universe.

First consider the launch labels there. At fixed \(\rho\),
\(\mathsf H\) in \eqref{hamilton} has no spatial derivative.
Since \(n_T=-nD^2/2\), the connection term integrates exactly:
\[
 \rho(T)-\rho(T_0)
   =2\frac{\mu_2-Q\mu_1}{K}\big(n(T)-n(T_0)\big).
\]
Thus at fixed initial mechanical and Killing momenta the label
map is a translation. Its limit exists since the remaining
travel is at most \(e^{-T}/\beta\). In the launch strip
\(|\rho(T_0)|\le L\), a set of limiting labels of length \(d\)
costs at most \(2Ld\) in area. This bound is independent of
the initial connection.

At step \(j\) take a coordinate interval inside \((0,P_0)\)
and choose the compact pieces and cells \(K_i\) of the preceding
argument inside it, including their \(4r\)-enlargements.
Assign the zero value to the prescribed oscillating region.
Choose the losses from the ends of the interval, Lusin's theorem
and the mesh boundaries to total less than \(d_j\), with
\(4(1+L)d_j<e\), using the same \(L,e\) as above. Take \(B\) so late that
\(e^{-B}/\beta<r\). By Lemma~\ref{lem:horizon} and the
construction of Section~\ref{sec:local}, we can place an
arbitrarily small radial perturbation on this interval at \(B\)
with remaining travel less than \(r\). Indeed the smaller root
\(\beta\) varies continuously with the three data at \(B\).
Choose a pole-free phase on the interval.

Perform the separate replacements on the extended radial
solution of period \(2\pi/\omega>P_0\). At \(B\) restore the
target dilation and copy just the enlarged cells onto the
circle of period \(P_0\) in \eqref{patch}. Each replacement
agrees with the radial fields near the boundary of its enlarged
cell, so the constraint continues to hold. For a dilation by
\(Y_i=e^{F_0}\) the equations for \(x,\rho\) in the dilated
solution are exactly those in the undilated one with
\[
     (K,\mu_1,\mu_2)\longmapsto
     (K e^{F_0/2},\mu_1 e^{-F_0/2},\mu_2 e^{F_0/2}).
\]
This follows by substitution in \eqref{hamilton} and the
connection term. The additive constant in \(Q\) is already
included in the extended solution. The dilation leaves the
light speed and the normalized expansion unchanged.

Because the strip from \(T_0\) to \(B\) is fixed, choose the
size of the long wave and then the errors of the separate
returns at \(B\) so that the combined data at \(T_0\) agree
with the homogeneous data through order \(j\) to within
\(e\). Require also position and momentum errors below
\(\min(r,1)\) at \(B\) on the launch range of step \(j\).
For a surviving homogeneous label the new position is then
within \(2r\) of that label at \(B\), after translation by
an integer multiple of \(P_0\). This leaves the required
margin inside \(K_i\). From here use the separate solutions
on the cover. A retained trajectory has its limiting position
inside the pole-free interval. Translating its lift by \(kP_0\)
only adds \(k\omega P_0\) to the phase of the long wave. The
equations for \(x,c\rho\) and the remaining proper time then give
the same radial record in the original coordinates, as in
Section~\ref{sec:local}.

The momentum bound at \(B\) and the constants in
\eqref{momcompact} are fixed before choosing the collar
fractions and \(A_i\). Choose these last so the discarded
parts cost less than \(e/2\) both in length and in initial
phase area, uniformly in the bounded range of Killing momenta.
The area estimate uses the flow of the combined solution on
the original circle up to each \(A_i\), even though the
momentum bound comes from a solution of longer period.
Adding the losses of reference labels gives the claimed bounds.

\subsection{Choosing the profile after the data}

Fix the references as above. For any \emph{fixed} box
\(\|\mu\|_\infty,|\pi|\le L\), the launch area of particles
with reference label in a set \(U\) is at most
\(C_L|U|\), uniformly over the entire sequence of references.
Indeed, first enlarge the box to cover the mechanical momenta.
In the homogeneous case use the translation just computed.
In the radial case apply \eqref{momcompact} from \(T_0\)
with zero perturbation, then use the strip estimate. The initial
\(H,n,R\) stay bounded and \(E/R^2\) stays bounded away from
zero there, since the limiting datum is nontrivial. Only the
reference solutions enter this uniform estimate.

On equal subdivisions of the label circle, list all step
functions with rational values in \(\{0\}\cup[1,\infty)\),
repeating each infinitely often. For entry \(n\) use the
preceding construction with precision \(2^{-n}\), through
order \(n\), covering the box of size \(n\). This fixes a single
sequence of initial data converging to the given datum.

For a successful normal the same outcome, with the target
held fixed at its value at that label, holds on a neighborhood.
Indeed the retained radial cells have a margin, and the label
is off the poles. In a terminal cell discard the finitely many
endpoints of the protected arcs and use continuity of the final
parameter and the strict error bound. These discards cost zero
length. Take \(G_k,V_{k,\mu}\) to be the observers successful
in every member from \(k\) on for its own step function. Summing
\(2^{-n}\) on the tail gives \eqref{chosen}, since all the later
boxes contain the box of size \(k\).

Now take the requests of step \(j\) and put \(L=\max(j,L_j)\).
Encode \(O_j\) by zero. Keep the specified closed part and
apply Lusin's theorem on its complement. The union of the
closed part and the resulting compact set misses length less
than \(e_j/(2+2C_L)\). The encoded function is continuous
there, since both pieces are closed. On sufficiently small cells
a rational step function can match its zero set there exactly
and approximate its positive values to within \(e_j/2\).
Choose such an entry later than the previous choice with
\(n\ge\max(L,k_j)\) and \(2^{-n}<e_j/2\). This gives the claim
for the selected observers. The omitted labels cost at most
\(e_j/2\) both in length and in launch area for each allowed
\(\mu\). The construction costs at most \(2^{-n}\) more in
either measure. The two errors in the terminal parameter also
add to less than \(e_j\). Summability gives the almost everywhere
conclusions of Theorems~\ref{thm:stop} and~\ref{thm:start}.

For the second choice fix a countable dense set of labels in
\(\bigcup_k G_k\). Concatenate all finite lists of rational
targets, including zero, repeating each list infinitely often.
Give every label in the dense set the \(j\)-th entry at step
\(j\), leaving the requests elsewhere intact. This costs nothing
in either measure by the reference area estimate. Require success
at the first \(j\) of these labels. Each of them then gets the
assigned outcome on a neighborhood, which may shrink with \(j\).

Fix one list and a cutoff. For each occurrence beyond the cutoff
take the interior of the set of labels where the whole list is
realized with the stated stepwise tolerances. The union of these
open sets contains every label in the dense set, by going far
enough for that label. Intersect over the lists and cutoffs.
Baire's theorem gives a dense \(G_\delta\), and \(e_j\to0\)
allows arbitrary real terminal parameters by approximation.

\medskip
\noindent\textit{Comparison through the endpoints.}
To prove \eqref{allclocks} we use only convergence of the
reduced data on the initial slice and one property of the
reference solution. Its minimum expansion \(m(B)\) can be
arbitrarily large. Indeed on a radial slice with \(s=0\),
\[
   \Theta=\frac{H-ph/2}{\LL}>
       \frac{H}{2\LL}\ge\frac K{2R^2}
\]
by \(\sqrt\phi\le H\). In a homogeneous solution the lapse is
independent of position and integrable by
Sec.~\ref{sec:lifetime}. Thus \(N\) is arbitrarily small on
some slices, while \(N\Theta=L\ge3/4\).

Given \(\epsilon>0\), choose one such \(B\) with
\(m(B)>3/\epsilon\). Smooth convergence on the fixed strip
\([T_0,B]\) preserves this strict inequality. The focusing
bound from Sec.~\ref{sec:lifetime} leaves less than \(\epsilon\)
on \emph{every} clock after \(B\), throughout the tail of the
sequence and in the reference solution.

On the strip, geodesic motion converges uniformly on compact
launch sets. The rates \(N/\Gamma\) and boosted tidal tensors
are continuous in the fields, their first spatial derivatives
and the phase point. Take \(\Gamma=1\) for normals. Integrate
the rates and invert the clocks, using the positive minimum
of the reference rates up to \(B+1\). This gives uniform
convergence of the tensors at equal elapsed times.

For clocks we can remove the boost restriction. In the time
component of the geodesic equation, division by \(\Gamma^2\)
leaves a quadratic form in the four-velocity divided by
\(\Gamma\). The coefficients are uniformly bounded on the
strip and each argument has modulus at most one. Hence for
some \(C_B\) also bounding \(N\),
\[
   \frac{\dd\log\Gamma}{\dd T}\ge-C_B,\qquad
   \tau(B)\le\frac{C_B(B-T_0)e^{C_B(B-T_0)}}{\Gamma(T_0)} .
\]
Bounded \(\Gamma(T_0)\) puts the three initial momenta in a
common compact set by \eqref{metric}. Outside a sufficiently
large set the entire lifetime is thus below \(2\epsilon\).
Inside, uniform convergence up to \(B\) and the tail bound
give \eqref{allclocks} since \(\epsilon\) is arbitrary.

\section{Discussion}

Within the radial family the normal can read the area even
at a pole. In fact the ratio of the first readings
in \eqref{tidalcoordinates} at any two events gives their area
ratio to the inverse fourth power, with no need to know the
twist. The two readings use directions picked out by the
symmetry. The passage count from \eqref{alignment} survives
a change of frame and requires only the complex speciality index.

A length maximum gives the normal a local measure of the growth
of the oscillations. The two tidal tensors at that instant give
both \(\Delta\) and its logarithmic derivative by \eqref{tidalamp}.
Their strengths alone predict the leading axial acceleration.
The product \((3\RR+1)\,\dd\Pi_{11}/\dd\eta\) approaches \(2\)
with the uniform error in \eqref{peakcheck}, however large the
magnetic excess. The two windows and the integrated curvature
test the same passage over a much longer interval.

An observer at one position can thus check a positive era reading
against the last negative reading at another position. The absolute
error in the cube root test of Sec.~\ref{sec:agreement} tends to
zero even as both readings become arbitrarily large. In two
independent histories the test can still succeed arbitrarily
late at precision \(1/a\). Yet if \(a_j\) is the era of the
\(j\)-th accidental match, then \(j\sim c_*\log a_j\).
The geometric mean of the successive ratios \(a_{j+1}/a_j\)
tends to \(e^{1/c_*}\), about \(6.6\times10^8\).
There is a long tail in the sizes of these excursions. For any
fixed \(s>1\) let \(q_s\in(1,2)\) solve \(S_{\rm e}(q_s)=s\).
The limiting fraction of era crossings above \(s\) is
\begin{equation}\label{tail}
      \log_2 q_s
       \ \sim\ \frac{(27/32)^{1/3}}{\log2}\,s^{-1/3}
                 \qquad(s\to\infty).
\end{equation}
This follows from \eqref{gausslaw} and the cubic pole at one.
A large excursion reflects cancellation in \(\tr\WW^2\).
Resolving this invariant in free fall is particularly demanding:
the transverse boost makes the electric and magnetic strengths
large and nearly equal even for moderate values of \(S\).

The proper time law has a direct implication for resolution.
If \(\Delta\tau_a\) is the time remaining at the \(a\)-th retained
passage, then
\[
     \Delta\tau_a/\tau_0
       =\exp\!\left\{-\exp\!\left[
                \left(\frac{\pi^2}{6\log2}+o(1)\right)a\right]\right\}.
\]
Even a large gain in resolution adds few eras. Brizuela, Uria and
Wilson-Ewing \cite{BUW} studied numerically how much chaotic
evolution precedes a fixed curvature cutoff in Bianchi IX.
Here \eqref{cutoff} gives an asymptotic count of
\((6\log2/\pi^2)\log\log(\tau_0\mathcal K_{\rm cut})\)
complete eras. Equivalently, fix the cutoff and scale up
all lengths in the classical solution, since Weyl eigenvalues
scale as inverse length squared.

Counting the passages in successive eras gives the clock \eqref{watch}.
The full electric and magnetic tensors at a single crossing give
a relative time estimate \eqref{instant}. The latter is possible
because, in the limit, a bounded part of one Taub transition
accounts for all but an arbitrarily small fraction of the time
left.

A very long era advances this clock unusually far. Its
length also selects a nearly uniform phase for the next
era. The same selection that limits a joint forecast
therefore lets one observer measure the optimal error
from past crossings. In a record of era lengths and bits
the second site is needed to predict the two dates.
A single record suffices to calibrate the warning.

The instability in Theorem~\ref{thm:stop} places a different
restriction on inference from a finite record. In fact,
arbitrarily close initial data can reproduce it to any fixed
tolerance and still end the oscillations on most of the circle.
Even knowledge of the total proper lifetimes of all timelike
geodesics to any fixed absolute accuracy leaves the final shape
undetermined, by \eqref{allclocks}. One may arrange that a selected region ends near
the axisymmetric Kasner state, near the flat limit, or with a
spatial variation of the two positive exponents chosen in advance.

The step that uses the radial ansatz most strongly in the inverse
construction is the selection of a slice with enough nonvanishing
successive slopes and controlled growth back to the initial slice.
The local prescription itself uses no such symmetry of the dual map.
Which other two-symmetry solutions supply such slices? Could
oscillations persist on an open set elsewhere in the constraint
space?

\bigskip
\pdfbookmark[1]{Data availability and AI use}{availability}
\noindent\textit{Data availability.}
The \href{https://github.com/l46430640-del/Tidal-Correlations-and-Returns/tree/a036b65ba897ccaee034a803cf6795bb14e1100e/formal}{Lean~4 proofs and verification scripts}
for this revision are available at
\begin{center}
  \url{https://github.com/l46430640-del/Tidal-Correlations-and-Returns}
\end{center}
\noindent
The \href{https://github.com/l46430640-del/Tidal-Correlations-and-Returns/blob/a036b65ba897ccaee034a803cf6795bb14e1100e/formal/RETURNS.md}{theorem index}
links the 24 numbered results, the 218 numbered equations and the
analytic construction in Figure~\ref{fig:align} to the corresponding
Lean declarations. For Theorem~\ref{thm:returns} it gives separate
links to the reconstruction from one tidal matrix and to the
counting laws in proper time. The proofs of Theorems~\ref{thm:stop}
and~\ref{thm:start} include the choice of a single approximating
sequence before the spatial profiles are prescribed. For
Theorem~\ref{thm:dates} the proofs give both the rule attaining
the minimum failure rate and its calibration from a single tidal
record. No external dataset was used.

\medskip
\noindent\textit{AI use disclosure.}
This paper presents selected results from a series of studies
of the BKL conjecture by OpenAI's GPT-6.0, GPT-6.2 and GPT-6.3 Astra.
GPT-6.3 Astra completed the original Lean proofs and prepared
most of the preprint. OpenAI Codex assisted in developing the new
results, including the extension to arbitrary forecast tolerances,
the geometric reconstruction and the spatial prescriptions,
in formalizing the mathematics of this revision and in revising the text.
The author checked the
hypotheses and conclusions of the original formal theorems
and takes responsibility for the results. This version is provided for
reference. Before submitting the paper to a journal, the author
will ensure a full understanding of the arguments and may
reorganize the manuscript.

\clearpage
\linespread{0.96}

\end{document}